\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=27mm,bottom=29mm,headheight=14pt]{geometry}
\input{glyphtounicode}
\newcommand{\sizedglyph}[2]{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\sizedglyph{parenleft}{0028}\sizedglyph{parenright}{0029}
\sizedglyph{bracketleft}{005B}\sizedglyph{bracketright}{005D}
\sizedglyph{braceleft}{007B}\sizedglyph{braceright}{007D}
\sizedglyph{angbracketleft}{27E8}\sizedglyph{angbracketright}{27E9}
\sizedglyph{floorleft}{230A}\sizedglyph{floorright}{230B}
\sizedglyph{ceilingleft}{2308}\sizedglyph{ceilingright}{2309}
\pdfglyphtounicode{parenlefttp}{239B}\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightex}{239F}\pdfglyphtounicode{parenrightbt}{23A0}
\pdfglyphtounicode{bracelefttp}{23A7}\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,mathtools}
\usepackage{fancyhdr,xcolor,tikz,booktabs,array,longtable}
\definecolor{ink}{RGB}{27,66,100}
\usepackage[colorlinks,allcolors=ink,pdftitle={Mahler Equations in Several Bases: Rank and Algebraic Relations among Values},pdfauthor={Alberto Ezpondaburu Merino},pdfsubject={Specialization and the ideal of algebraic relations},pdfkeywords={Mahler's method, multiplicatively independent bases, algebraic independence, specialization, Lambert series, Pisot numbers, p-adic transcendence},pdfdisplaydoctitle=true,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\newtheorem*{introthm}{Theorem A}
\newtheorem*{valtheorem}{Theorem B}
\newtheorem*{thinintro}{Theorem~\ref*{thin}}
\theoremstyle{plain}
\newtheorem*{conjC}{Conjecture C}
\newtheorem{thm}{Theorem}[section]
\newtheorem{principle}[thm]{Lemma}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{orbitcor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\theoremstyle{plain}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N_0}
\newcommand{\R}{\mathcal R}

\newcommand{\V}{\mathcal V}
\newcommand{\htq}{\operatorname{ht}}
\newcommand{\tr}{\operatorname{trdeg}}
\newcommand{\coef}[1]{[z^{#1}]}
\newcommand{\sm}{M_S}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm d}
\newcommand{\OF}{\mathcal O_E}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\house}[1]{\lVert #1\rVert}
\allowdisplaybreaks[2]
\title{\vspace{-2.6em}\bfseries\Large Mahler Equations in Several Bases:\\Rank and Algebraic Relations among Values}
\author{Alberto Ezpondaburu Merino}
\date{\small 1 January 2027}
\begin{document}
\maketitle\vspace{-2.3em}

\begin{abstract}
Let $G(0)=0$ and $G(z)=z+G(z^2)+G(z^3)$. For every nonzero algebraic
$\alpha$ in the open unit disc, any two of $G(\alpha)$, $G(\alpha^2)$ and
$G(\alpha^3)$ are algebraically independent. The equation generates all
relations among the three values.

We study linear equations with constant coefficients in several
substitutions $z\mapsto z^d$ and rational right-hand sides whose finite
poles are roots of unity. Let $K=\overline{\Q}$. For any finite list
of solutions in $zK[[z]]$, the transcendence degree over $K(z)$
equals the $K$-linear rank modulo $K(z)$.

For each nonzero algebraic $\alpha$ with a contracting place
($|\alpha|_v<1$), one such place preserves this rank for every list.
Every contracting place works for polynomial right-hand sides or
when the limiting prime proportions of the support meet a coordinate
face in finitely many points. The latter includes lists with at most two
exponent directions, regardless of the number of primes. At reciprocals
of Pisot or Salem numbers all lists preserve their rank in the given
complex embedding.

Theorem~B treats series whose coefficients are polynomials in finitely
many prime valuations, possibly varying by residue class. At each contracting place the transcendence degree of the values
equals the rank of the coefficient sequences modulo periodic ones. Restricting
$\sum_{d\ge1}z^d/(1-z^d)$ to $d$ with all prime factors in a finite set $S$
gives the coefficient $\prod_{p\in S}(1+\nu_p(n))$ at $z^n$.
For algebraic $\alpha$ with $0<|\alpha|<1$, the values are algebraically
independent as $S$ ranges over all nonempty finite sets of primes.
This extends to all nonempty subsets of a suitable set of primes of
upper relative density one. At $\alpha=1/2$ we obtain $2^{\aleph_0}$
algebraically independent subsums of the Erd\H{o}s--Borwein series.
\end{abstract}

\smallskip
\begingroup\small\setlength{\baselineskip}{11.6pt}\setlength{\parskip}{0pt}
\pdfbookmark[1]{Contents}{contents}
\newcommand{\lineentry}[1]{%
\noindent\hyperref[#1]{\makebox[2.15em][l]{\ref*{#1}.}\nameref*{#1}}\nobreak\tocdots\makebox[1.6em][r]{\pageref{#1}}\par}
\newcommand{\tocdots}{\nobreak\leaders\hbox{$\mkern4.5mu\hbox{.}\mkern4.5mu$}\hfill\nobreak}
\noindent\textbf{Contents}\par\vspace{2pt}
\lineentry{opening}
\lineentry{operatorspace}
\lineentry{normal}
\lineentry{engine-sec}
\vspace{2pt}\noindent\textbf{I.\ Specialization at a prescribed place}\par
\lineentry{ordersec}
\lineentry{pointsec}
\lineentry{phasepart}
\lineentry{localpart}
\lineentry{thinsec}
\vspace{2pt}\noindent\textbf{II.\ Degree descent over all contracting places}\par
\lineentry{bandsec}
\lineentry{filters}
\lineentry{window}
\lineentry{proof}
\vspace{2pt}\noindent\textbf{III.\ Polynomial right-hand sides}\par
\lineentry{sparsesec}
\vspace{2pt}\noindent\textbf{IV.\ Polynomial weights on valuations}\par
\lineentry{valpart}
\vspace{2pt}\noindent\textbf{V.\ Applications and limits}\par
\lineentry{applications}
\lineentry{question}
\vspace{2pt}\noindent\hyperref[verification]{Verification and methodology}\tocdots\makebox[1.6em][r]{\pageref{verification}}\par
\noindent\hyperref[references]{References}\tocdots\makebox[1.6em][r]{\pageref{references}}\par
\endgroup

\clearpage
\section{Introduction}\label{opening}
Each ordering of $a$ squarings and $c$ cubings gives the same
exponent $2^a3^c$. Counting these orderings gives the series
\begin{equation}\label{pas}
 G(z)=\sum_{a,c\ge0}\binom{a+c}{a}z^{2^a3^c},
 \qquad G(z)-G(z^2)-G(z^3)=z.
\end{equation}
At an algebraic point $\alpha$ with $0<|\alpha|<1$, this is one
relation among three values. Does every algebraic relation among
them follow from this one?

For a single substitution $z\mapsto z^q$, the lifting theorems of
Philippon \cite{P} and Adamczewski and Faverjon \cite{AF17} show that
every algebraic relation among values at a regular algebraic point
comes from one among the functions. In \eqref{pas} two multiplicatively
independent substitutions occur in the same equation. In fact $G$
satisfies no linear Mahler equation in any single base
(Remark~\ref{one}). We answer the question by computing a rank,
first for the functions and then for their values.

Let $K=\overline{\Q}\subset\C$ and put $V_d f(z)=f(z^d)$.
Given a finite set $S$ of primes, consider the equation
\[
 P((V_p)_{p\in S})f=R(z),\qquad
 0\ne P\in K[X_p:p\in S],\qquad R\in K(z).
\]
We assume that $R(0)=0$ and that every finite pole of $R$ is a root
of unity. We consider normalized solutions $f\in zK[[z]]$, so
$f(0)=0$. Every such series converges in the open unit disc.
Let $\mathcal F$ be the family of these solutions as $S$, $P$ and $R$ vary. Write $[f]$
for the class of $f$ in the $K$-vector space $K((z))/K(z)$.

\paragraph{Functional rank.}
For every finite list in $\mathcal F$ we prove, without further
hypotheses (Theorem~\ref{main}(a)), that
\[
 \tr_{K(z)}K(z)(f_1,\ldots,f_t)
 =\dim_K\operatorname{span}_K\{[f_1],\ldots,[f_t]\}.
\]
To compute the right-hand side, which we call the \emph{rank} of the
list, we express each solution as a sum of dilates of rational
functions. The dilation indices have prime factors in a fixed finite
set, and the computation reduces to linear algebra
(Section~\ref{operatorspace}).

For example, write $X,Y$ for the squaring and cubing operators.
For the three functions in \eqref{pas} the calculation amounts to
reducing the numerators
\[
  1,\ X,\ Y\qquad\text{modulo } 1-X-Y.
\]
Substitution of $Y=1-X$ leaves $1,X,1-X$. Their span has dimension
two, and any two of them form a basis. We conjecture that evaluation
preserves the rank for every list.

\begin{conjC}[Rank preservation]\phantomsection\label{conjC}
Let $f_1,\ldots,f_t\in\mathcal F$ and let $\alpha\in K$ with
$0<|\alpha|<1$. Then, in the given complex embedding,
\[
 \tr_K K\big(f_1(\alpha),\ldots,f_t(\alpha)\big)
 =\dim_K\operatorname{span}_K\{[f_1],\ldots,[f_t]\}.
\]
\end{conjC}
The inequality $\le$ always holds. Indeed, a linear
dependence of classes gives an identity $\sum c_i f_i=r(z)$ for a
rational function $r$ regular at $\alpha$. It remains to show that the
values of a basis of classes are algebraically independent. This also
determines the entire ideal of relations, by Lemma~\ref{affine}.

A place $v$ of $\Q(\alpha)$ is \emph{contracting} if $|\alpha|_v<1$.
At each such place fix an embedding of $K$ extending the chosen
embedding of $\Q(\alpha)$ into a completed algebraic closure.

\paragraph{Choosing a place and prescribing one.}
For each nonzero algebraic $\alpha$ with a contracting place we can
choose one such place where the rank formula holds for \emph{every}
finite list, even as the prime set varies (Theorem~\ref{main}(c)
and Corollary~\ref{singleorbit}). Conjecture~C asks for the formula in
the given complex embedding. Equivalently, every relation among the
values should lift to a functional identity after adjoining finitely
many dilates (Proposition~\ref{equivCL}). Theorem~A gives three
sufficient conditions, on the operators, the point and the right-hand
sides, respectively.

To state the first condition, write $X^a=\prod_pX_p^{a_p}$ for $a\in\N^S$.
This monomial acts as $V_{s(a)}$ with $s(a)=\prod_pp^{a_p}$, so $a$ is
the vector of prime exponents of the substitution $z\mapsto z^{s(a)}$.
For $0\ne P\in K[X_p:p\in S]$ let $\operatorname{supp}P\subset\N^S$ be
the set of exponents of its monomials, and let
\[
 L(P)=\operatorname{span}_\Q\{a-b:\ a,b\in\operatorname{supp}P\}
 \subset\Q^S
\]
be the space of its exponent differences.

\pdfbookmark[2]{Theorem A. Rank preservation at algebraic points}{resultA}
\phantomsection\label{toc:rank}\begin{introthm}[Rank preservation at algebraic points]
Let $f_1,\ldots,f_t\in\mathcal F$ satisfy $P_i((V_p)_{p\in S_i})f_i=R_i$
as above and let $\alpha\in K$ with $0<|\alpha|<1$ in the given complex
embedding. Suppose that at least one of the following conditions holds.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\arabic{enumi})}}
\item \emph{Two exponent directions.} In $\Q^S$ with
$S=S_1\cup\cdots\cup S_t$,
\[
 \dim_\Q\big(L(P_1)+\cdots+L(P_t)\big)\le2 .
\]
\item \emph{Pisot--Salem condition.} For some integer $e\ge1$, $\alpha^{-e}$ is an algebraic integer
and each of its conjugates other than $\alpha^{-e}$ and
$\overline{\alpha}^{-e}$ has modulus at most one.
\item \emph{Polynomial right-hand sides.} Every right-hand side $R_i$ is a polynomial.
\end{enumerate}
Then, in the given complex embedding,
\[
 \begin{aligned}
 \tr_K K\big(f_1(\alpha),\ldots,f_t(\alpha)\big)
 &=\tr_{K(z)}K(z)(f_1,\ldots,f_t)\\
 &=\dim_K\operatorname{span}_K\{[f_1],\ldots,[f_t]\}.
 \end{aligned}
\]
The ideal of relations over $K$ among these values is generated by
the specializations of $\sum_i c_i f_i=r(z)$ with $c_i\in K$ and
$r\in K(z)$.
Under \textup{(1)} or \textup{(3)} the same conclusions hold, more
generally, with $\alpha$ replaced by any nonzero $\beta\in K$ and the
complex embedding by any contracting place $v$ of $\Q(\beta)$, the
values being taken in the embedding of $K$ fixed at $v$. No condition on
$\beta$ in the complex embedding is needed.
\end{introthm}
Condition~(2), denoted by \eqref{mark}, includes $1/b$ for integers
$b\ge2$, $1/\sqrt2$ and reciprocals of Pisot and Salem numbers.
Theorem~\ref{thin} below contains the qualitative conclusions of
case~(1) and extends them to supports in any number of directions,
under a condition on the limiting support at a single prime.

\paragraph{Two exponent directions.}
Condition~(1) counts directions. It holds when the $P_i$
together involve at most two primes, and also when all $P_i$ are
polynomials in $V_b$ and $V_{b'}$ for integers $b,b'\ge2$, which may
share prime factors. For instance $1-V_2-V_{15}$ involves three primes,
but its exponent differences are spanned by $(1,0,0)$ and $(0,1,1)$.
The differences are taken within each equation, so multiplying an
equation by a monomial changes nothing: for $X_7(1-X_2-X_3)$ the
exponents span three dimensions and the differences span two.

We can often reduce the number of directions before applying the
criterion. The normal form of Section~\ref{normal} represents each $f_i$
by a vector of rational functions in the $X_p$, its \emph{symbol}.
Let $\Delta$ be the least common multiple of the reduced denominators
of all entries, normalized by $\Delta(0)=1$. Its support lies in
$L(P_1)+\cdots+L(P_t)$, and it suffices that the support itself span
at most two dimensions (Corollary~\ref{twodirections}).

This last condition depends only on the span of the classes. It means
that a single nonzero operator $Q(V_b,V_{b'})$ in two integer bases
takes every $f_i$ to a rational function (Section~\ref{diffsec}).
Two separate Mahler equations in multiplicatively independent bases
would force rationality \cite{AB}. For a single function the dimension
of the span of $\operatorname{supp}\Delta$ is also the least
multiplicative rank of a monoid on which its dilates are algebraically
dependent (Proposition~\ref{orbitcriterion}).

\paragraph{The opening example.}
Evaluating \eqref{pas} at $\alpha$ gives
\[
 \begin{pmatrix}G(\alpha)\\G(\alpha^2)\\G(\alpha^3)\end{pmatrix}
 =
 \begin{pmatrix}0\\0\\-\alpha\end{pmatrix}
 +\begin{pmatrix}1&0\\0&1\\1&-1\end{pmatrix}
 \begin{pmatrix}G(\alpha)\\G(\alpha^2)\end{pmatrix}.
\]
To prove that the two coordinates on the right are algebraically
independent, we can apply Theorem~A(1) because there are
two exponent directions, or Theorem~A(3) because the right-hand side
is $z$.
Every two rows of the matrix are independent. Thus any two of the
three values are algebraically independent, even at $\alpha=2/3$,
and the displayed equation accounts for every relation among the three.
Theorem~\ref{localbound} gives the same conclusion in the $2$-adic
completion at both $2/3$ and $2$.

\par\smallskip\noindent
\begin{minipage}[c]{.76\linewidth}
For $G$ on a rectangle of iterates, the last row and column form a
transcendence basis. The equation determines every other entry
from its neighbours to the right and below. The nine filled
points give this basis for a $5\times5$ grid.
On a $10\times10$ grid of arguments $\alpha^{2^i3^j}$ the rank is
$19$. Including the first two derivatives at each argument gives
$300$ numbers of transcendence degree $57$ (Corollary~\ref{rectangle}).
\end{minipage}\hfill
\begin{minipage}[c]{.22\linewidth}
\centering
\begin{tikzpicture}[x=4.5mm,y=-4.5mm]
 \draw[step=1,black!26,thin] (0,0) grid (4,4);
 \foreach \i in {0,...,3} {
  \foreach \j in {0,...,3} \draw[fill=white] (\i,\j) circle (1.7pt);
  \fill (\i,4) circle (2.15pt);
  \fill (4,\i) circle (2.15pt);
 }
 \fill (4,4) circle (2.15pt);
 \draw[ink,semithick,->] (1.14,1)--(1.86,1);
 \draw[ink,semithick,->] (1,1.14)--(1,1.86);
\end{tikzpicture}
\end{minipage}\par

\paragraph{Geometry of the support.}
To go beyond two directions, we look at the dilations that actually
occur in the list. The equations specify which dilations are possible,
but cancellations can remove many of them.

A \emph{seed} is one of the rational functions that are dilated:
$\iota(z)=z$, or $\Theta_{k,\chi}(z)=\sum_{t\ge1}t^k\chi(t)z^t$, the
kernel of a twisted Lambert series, where $k\ge0$ is an integer and
$\chi$ a primitive Dirichlet character. The \emph{support} of a list is the
set of dilations $s$ that carry a nonzero coefficient in its symbols,
before the seeds are expanded (Section~\ref{operatorspace}). For each supported $s>1$, record its logarithmic
prime proportions
\[
 x(s)=\Big(\frac{\nu_\ell(s)\log\ell}{\log s}\Big)_{\ell\in S},
\]
a point of the standard simplex. The limit points of $x(s)$ as
$s\to\infty$ in the support form the \emph{limiting support}
$\Lambda$, and $\Lambda\cap\{x_p=0\}$ is its \emph{trace} at a prime
$p$. Both depend only on the span of the classes of the list
(Lemma~\ref{thininv}).

Theorem~\ref{paircones} applies when $\Lambda$ is
covered by regions $\{x\ge b_i\}$ of total cost
$\sum_i(1-\|b_i\|_1)<1$. Theorem~\ref{face} fixes two primes $p,q$.
Each supported $s$ must have bounded cofactor outside $\{p,q\}$,
satisfy $\nu_p(s)\log p\ge c\log s-C$ for fixed $c>0,C\ge1$, or
be a bounded integer multiple of a power of one of finitely many bases.
The following theorem asks for a condition at a single prime.

\begin{thinintro}[Finite trace of the limiting support]
Let $f_1,\ldots,f_t\in\mathcal F$, and suppose that the trace of their
limiting support at some prime is finite. Then the conclusions of
Theorem~A hold for every nonzero algebraic $\alpha$ at every
contracting place.
\end{thinintro}

Fix a contracting place $v$ and write $y$ for the list of values at $v$. For polynomials $R$ of
bounded degree with coefficients in a fixed number field,
Theorem~\ref{thin} also gives
$|R(y)|_v\ge\exp(-C(1+h))$ outside the ideal of relations,
where $h$ is the absolute logarithmic affine height of the
coefficient vector.
The linear bound uses Evertse's consequence of the subspace theorem
(Lemma~\ref{ev}) and gives no effective constant. Without that lemma the
theorem gives $|R(y)|_v\ge\exp(-C_\eps(1+h)^{1+\eps})$.
Proposition~\ref{thintest} characterizes finiteness of the trace at
$p\in S$ in terms of supported exponents. A sufficient condition is that
each reduced denominator restrict at $X_p=0$ to a polynomial in one
monomial, which may depend on the entry.

We need no estimate for how fast $x(s)$ approaches the trace as
$s\to\infty$ and $x_p(s)\to0$.
Each list covered by Theorem~\ref{face} or
Corollary~\ref{twodirections} has finite trace at some prime, so
Theorem~\ref{thin} contains their qualitative conclusions. It does not
contain Theorem~\ref{paircones}, and one prime must serve for the
whole list (Remark~\ref{thinscope}). The bases $6$, $10$ and $15$ give
an example covered by Theorem~\ref{thin} and by none of the other
support criteria. Their exponent vectors $(1,1,0)$, $(1,0,1)$ and $(0,1,1)$
are independent, so neither Theorem~A(1) nor
Corollary~\ref{twodirections} applies, and no prime divides all three.
Their limiting support is the triangle with vertices
$x(6)$, $x(10)$ and $x(15)$, which regions $\{x\ge b_i\}$ of total cost
less than one do not cover. But $x_2$
vanishes on this triangle only at $x(15)$. Thus, if $F_{6,10,15}(0)=0$ and
\[
 F_{6,10,15}(z)=\frac z{1-z}+F_{6,10,15}(z^6)+F_{6,10,15}(z^{10})+F_{6,10,15}(z^{15}),
\]
then for every nonzero algebraic $\alpha$, at every contracting place,
the values $F_{6,10,15}(\alpha^n)$ with $1\le n\le100$ have transcendence
degree $94=100-\lfloor100/15\rfloor$ (Corollaries~\ref{steps}
and~\ref{firstpowers}).

The geometry alone does not determine the scope of our results.
For $(1-V_2-V_3-V_5)F=\Theta$ with either $\Theta=z$ or
$\Theta=z/(1-z)$, the limiting support is the whole simplex.
Theorem~A(3) applies to the first input. With the second, even
transcendence of $F(2/3)$ in the real embedding remains open
(Section~\ref{opencases}). Theorem~B below covers a different
full simplex example, with weight $\nu_2\nu_3\nu_5$.

\begin{center}
\begin{tikzpicture}[x=1.69cm,y=1.69cm,font=\footnotesize]
\begin{scope}[xshift=-4.65cm]
\draw[black!42,line width=.55pt] (0.0000,1.5200)--(-0.8800,0.0000)--(0.8800,0.0000)--cycle;
\draw[ink,line width=1.45pt,line cap=round] (0.0000,1.5200)--(-0.2118,1.1541);
\draw[ink,line width=1.45pt,line cap=round] (0.0000,1.5200)--(0.2791,1.0380);
\draw[ink,line width=1.45pt,line cap=round] (-0.8800,0.0000)--(-0.7814,0.1703);
\draw[ink,line width=1.45pt,line cap=round] (-0.8800,0.0000)--(-0.4812,0.0000);
\draw[ink,line width=1.45pt,line cap=round] (0.8800,0.0000)--(0.8102,0.1205);
\draw[ink,line width=1.45pt,line cap=round] (0.8800,0.0000)--(0.6686,0.0000);
\node[above,inner sep=2pt] at (0.0000,1.5200) {$e_2$};
\node[left,inner sep=2pt] at (-0.8800,0.0000) {$e_3$};
\node[right,inner sep=2pt] at (0.8800,0.0000) {$e_5$};
\node[below] at (0,-.32) {\textbf{Strict cover}};
\end{scope}
\begin{scope}[xshift=0.0cm]
\draw[black!42,line width=.55pt] (0.0000,1.5200)--(-0.8800,0.0000)--(0.8800,0.0000)--cycle;
\draw[ink,fill=ink!14,line width=.85pt] (-0.5396,0.5880)--(0.6151,0.4576)--(0.1660,0.0000)--cycle;
\fill[ink] (-0.5396,0.5880) circle(1.45pt) node[left,inner sep=3pt] {$x(6)$};
\fill[ink] (0.6151,0.4576) circle(1.45pt) node[right,inner sep=3pt] {$x(10)$};
\fill[ink] (0.1660,0.0000) circle(1.45pt) node[below,inner sep=2pt] {$x(15)$};
\node[above,inner sep=2pt] at (0.0000,1.5200) {$e_2$};
\node[left,inner sep=2pt] at (-0.8800,0.0000) {$e_3$};
\node[right,inner sep=2pt] at (0.8800,0.0000) {$e_5$};
\node[below] at (0,-.32) {\textbf{Finite trace}};
\end{scope}
\begin{scope}[xshift=4.65cm]
\draw[black!42,line width=.55pt] (0.0000,1.5200)--(-0.8800,0.0000)--(0.8800,0.0000)--cycle;
\draw[ink,fill=ink!14,line width=.85pt] (0.0000,1.5200)--(-0.8800,0.0000)--(0.8800,0.0000)--cycle;
\node[above,inner sep=2pt] at (0.0000,1.5200) {$e_2$};
\node[left,inner sep=2pt] at (-0.8800,0.0000) {$e_3$};
\node[right,inner sep=2pt] at (0.8800,0.0000) {$e_5$};
\node[below] at (0,-.32) {\textbf{Full simplex}};
\end{scope}
\end{tikzpicture}\par\smallskip
\begin{minipage}{.94\linewidth}\small
\textit{Three limiting supports for $S=\{2,3,5\}$}
(Remark~\ref{thinscope}). The six segments on the left admit a strict
cover, though every trace contains a segment. The middle triangle
meets the face $x_2=0$ only at $x(15)$ and admits no strict cover.
On the right all three traces are edges.
\end{minipage}
\end{center}

\paragraph{Methods.}
In Parts~I--III we compare an algebraic partial sum with the tail
after a gap. Part~IV counts zeros at preimages of $\alpha$. The
table records which arithmetic results each proof uses.
Section~\ref{toc:proof} explains how we construct the auxiliaries.

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.20\linewidth}p{.53\linewidth}>{\raggedright\arraybackslash}p{.20\linewidth}@{}}
\toprule
Result & Argument & External input\\
\midrule
Theorem~\ref{main}(a) & Order of contact by rotations of prime power order
(\S\ref{ordersec}) & ---\\
Theorem A(1), Corollary~\ref{twodirections} & Separation for two
coprime bases, or a common prime, and exponent differences
(\S\S\ref{pointsec}--\ref{localpart}) & ---\\
Theorem A(2), Theorem~\ref{main}(b), Corollary~\ref{markedbound} & Degree descent over all
contracting places, then rotation and conjugation
(\S\S\ref{bandsec}--\ref{proof}) & Evertse \cite{Ev}\\
Theorem A(3) & Sections modulo an integer and contact in finite
characteristic (\S\ref{sparsesec}) & Matveev \cite{mat}\\
Theorem B & A common auxiliary function at preimages and Jensen's
formula (\S\ref{valpart}) & ---\\
\midrule
Theorem~\ref{face} & A pair of primes with additional directions
(\S\ref{phasepart}) & ---\\
Theorem~\ref{paircones} & Covering the support by regions of prime exponents
(\S\ref{pointsec}) & Evertse \cite{Ev}\\
Theorem~\ref{localbound} & Either of the two preceding criteria
(\S\ref{localpart}) & as for the criterion\\
Theorem~\ref{thin} & Packets of shifts and a linear Pl\"unnecke inequality
(\S\ref{thinsec}) & Evertse \cite{Ev}, for the linear bound only\\
Theorem~\ref{main}(c), Corollary~\ref{singleorbit} (existence)
& Degree descent over the contracting places
(\S\S\ref{bandsec}--\ref{proof}, \ref{question}) & Evertse \cite{Ev}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Two ways to count a dilation}

For a set $S$ of primes let $M_S$ consist of the positive integers
all of whose prime divisors lie in $S$. In particular $1\in M_S$.

\paragraph{Ordered factorizations.}\phantomsection\label{orderedfact}
For finite nonempty $S$, count each ordered factorization of $d\in M_S$
into primes of $S$, including the empty factorization of $1$. The
generating series $G_S$ of these counts can be computed by separating
the first factor. This gives
\[
  G_S(z)=z+\sum_{p\in S}G_S(z^p),\qquad G_S(0)=0.
\]
Thus $G_{\{2,3\}}=G$. For distinct nonempty finite prime sets $S_1,\ldots,S_t$, the values $G_{S_i}(\alpha)$ are algebraically
independent at any contracting place of any nonzero algebraic $\alpha$.
Indeed, in the notation of Section~\ref{operatorspace}, these series
have seed $z$ and symbols $1/(1-\sum_{p\in S_i}X_p)$. The denominators
are distinct linear polynomials with constant term one, hence pairwise
coprime. Lemma~\ref{privfactors} gives independent classes and
Theorem~A(3) gives the assertion. For $|S_i|\ge3$ the limiting support
of $G_{S_i}$ is the whole simplex, so none of the support criteria
above applies; the proof of Theorem~A(3) uses the seed $z$ instead.

\paragraph{Divisors.}
Now count each $d\in M_S$ just once and include all its multiples. Put
\[
 T_S(z)=\sum_{d\in M_S}\frac{z^d}{1-z^d}
       =\sum_{n\ge1}\left(\prod_{\substack{p\mid n\\p\in S}}
                       (1+\nu_p(n))\right)z^n ,
\]
where $\nu_p(n)$ is the exponent of $p$ in $n$. The product counts
the divisors of $n$ in $M_S$. For finite $S$ one obtains
$\prod_{p\in S}(1-V_p)T_S=z/(1-z)$ by removing multiples of one prime
at a time. For $S=\{2,3\}$ this reads
\[
 T_{\{2,3\}}(z)-T_{\{2,3\}}(z^2)-T_{\{2,3\}}(z^3)
                    +T_{\{2,3\}}(z^6)=\frac z{1-z}.
\]
The term at $z^6$ restores the multiples removed twice. It is the
only term in this operator that has no counterpart in \eqref{pas}.

Passing from $G_S$ to $T_S$ replaces the seed $z$ by $z/(1-z)$ and
the operator $1-\sum_pV_p$ by $\prod_p(1-V_p)$. These two changes can be
made separately. With three primes, keeping the operator of $G_S$ but
taking the seed $z/(1-z)$ leads to the first open case of
Section~\ref{opencases}.

\paragraph{The numerator also matters.}
Write $X,Y$ for the variables corresponding to $V_2,V_3$.
The same denominator $(1-X)(1-Y)$ gives
\[
  \frac{1}{(1-X)(1-Y)},\qquad
  \frac{2-X-Y}{(1-X)(1-Y)}=\frac1{1-X}+\frac1{1-Y}.
\]
The support of the first fraction fills a quadrant. The second
has support on its axes. Applied to $z/(1-z)$, they give
$T_{\{2,3\}}$ and $T_{\{2\}}+T_{\{3\}}$, respectively.

\subsection{Polynomial weights on valuations}
The coefficient of $z^n$ in $T_S$ is a polynomial in the prime
valuations of $n$. We allow the polynomial to vary with the residues
of $n$ and of the valuations themselves. Put
$\nu(n)=(\nu_p(n))_{p\in S}$ and write
\begin{equation}\tag{W}\label{valform}
 a(n)=A_{n\bmod M,\,\nu(n)\bmod b}(\nu(n)),\qquad
 f_a(z)=\sum_{n\ge1}a(n)z^n ,
\end{equation}
where $M,b\ge1$ and the $A_{r,\tau}$ are polynomials over $K$ of
degree at most $D$. Periods can be made common in any finite list.

\pdfbookmark[2]{Theorem B. Rank for valuation weights}{resultB}
\phantomsection\label{valrank}
\begin{valtheorem}[Rank for valuation weights]
Let $a_1,\ldots,a_t$ be weights \eqref{valform} on a finite prime set $S$.
Write $[a]$ for the class modulo periodic sequences. For $\alpha\in K$
with $0<|\alpha|<1$ in the given complex embedding,
\[
 \tr_K K\big(f_{a_i}(\alpha):i\le t\big)
 =\tr_{\C(z)}\C(z)\big(f_{a_i}:i\le t\big)
 =\dim_K\langle[a_i]:i\le t\rangle .
\]
The ideal of relations among the values is generated over $K$ by
$\sum_i c_i Z_i-f_a(\alpha)$ for $c_i\in K$ with
$a=\sum_i c_i a_i$ periodic.
\end{valtheorem}

The value and ideal assertions extend to every contracting finite place
of every nonzero algebraic point (Corollary~\ref{valfinite}).
The middle term may equally be taken over $K(z)$, as in Theorem~A.
The transcendence degree over $K(z)$ is at least that over $\C(z)$,
and it is at most the class rank, since a periodic weight with values
in $K$ gives a rational function over $K$.

With $M=b=1$ the only periodic weights are constants
(Lemma~\ref{valperiod}). For $P\in K[x_p:p\in S]$ put
\[
  \Phi_P(z)=\sum_{n\ge1}P\big((\nu_p(n))_{p\in S}\big)z^n.
\]
\begin{cor}[Weighted valuations]\label{valuation}
For every finite list $P_1,\ldots,P_t$ and every $\alpha\in K$ with
$0<|\alpha|<1$ in the given complex embedding,
\[
 \tr_K K\big(\Phi_{P_1}(\alpha),\ldots,\Phi_{P_t}(\alpha)\big)
   =\dim_K\langle 1,P_1,\ldots,P_t\rangle-1 .
\]
In particular the values for distinct nonconstant monomials in prime
exponents are jointly algebraically independent.
\end{cor}

The assertion extends to the family of all nonconstant monomials
in all primes, since each relation uses only finitely many of them.
For a single base $q$, the series $\sum_n\nu_q(n)z^n$ is shown in
\cite{CPZ} to be non-holonomic, and its values at certain rational
points to be transcendental, by Roth's theorem. As the series satisfies
$f(z)=f(z^q)+z^q/(1-z^q)$, Mahler's method~\cite{Mahler} gives
transcendence at every algebraic $\alpha$ with $0<|\alpha|<1$; for
prime $q$ this is also a case of Corollary~\ref{valuation}.
We record the consequence for Lambert series.
\begin{cor}[Lambert sums with restricted prime factors]\label{smoothlambert}
For fixed algebraic $\alpha$ with $0<|\alpha|<1$, the values
$T_S(\alpha)$, indexed by all nonempty finite sets of primes $S$,
are algebraically independent over $K$. In particular this holds
for the sums $\sum_{d\in M_S}1/(2^d-1)$.
\end{cor}
\begin{proof}
For finitely many distinct sets take their union as the prime set in
Corollary~\ref{valuation}. In a linear relation among $1$ and the
polynomials $\prod_{p\in S}(1+x_p)$, take an inclusion-maximal $S$
with nonzero coefficient. Only this term contributes to
$\prod_{p\in S}x_p$, a contradiction. Now put $\alpha=1/2$.
\end{proof}
At $1/2$ these sums restrict the Erd\H{o}s--Borwein series to
integers supported on $S$. Erd\H{o}s \cite{Erdos48} proved the
irrationality of the full sum (see also \cite{Borwein92}).
Our independence result uses the restriction on the prime factors.
For comparison, when $b\ge2$ is an integer, Cook's criterion
\cite[Theorem~A.1]{Cook} gives irrationality of $T_S(1/b)$ since
$\sum_{d\in M_S}1/d<\infty$. The criterion for signed coefficients in
the preprint \cite[Theorem~1]{SparseLambert} would give linear
independence over $\Q$ together with $1$. Indeed, in a nontrivial
integral combination of the sums choose an inclusion-maximal $S$
with nonzero coefficient. That coefficient survives at every positive
power of $\prod_{p\in S}p$.

For arbitrary $S$, the coefficient of $z^n$ in $G_S$ or $T_S$ depends
only on which prime divisors of $n$ belong to $S$. This lets us pass
from finite to infinite sets. At each stage we leave a gap before
adding more primes, long enough to preserve finitely many nonvanishing
conditions on the finite sets chosen so far.

\begin{cor}[Infinite prime sets]\label{infiniteprimes}
There is a set $\mathcal P$ of upper relative density one among the
primes, with $\sum_{p\in\mathcal P}1/p=\infty$, such that at every
contracting place of every nonzero algebraic $\alpha$ each of the
families
\[
  \bigl(G_S(\alpha)\bigr)_S,\qquad \bigl(T_S(\alpha)\bigr)_S,
  \qquad S\ne\varnothing,\quad S\setminus\mathcal P\ \text{finite},
\]
is algebraically independent over $K$. If $\alpha$ has a contracting
place, the two families are jointly algebraically independent at one
such place. Under the hypothesis of Theorem~A(2) this holds in the
given complex embedding, in particular at $\alpha=1/b$ for integers $b\ge2$.
\end{cor}
\begin{proof}
For the families indexed by finite sets use Theorem~A(3) and Corollary~\ref{smoothlambert}
(with Corollary~\ref{valfinite} at finite places). The ranks add because
the seeds $z$ and $z/(1-z)$ belong to distinct summands in
Section~\ref{operatorspace}. For each eligible $\alpha$ fix one place
$v_\alpha$ for all finite lists at once. Apply Theorem~\ref{main}(c)
to a contracting complex image and pull back the place to $\Q(\alpha)$,
or use Corollary~\ref{singleorbit} if no such image exists. Under
\eqref{mark} take the given place by Theorem~\ref{main}(b).

Enumerate the countably many tests given by a nonzero polynomial
over $\Q$, a nonzero algebraic $\alpha$, a contracting place $v$ of
$\Q(\alpha)$ and a choice of $G$ or $T$ for each variable. Mixed tests
require $v=v_\alpha$. Start with $x_1=2$. Apply the first $j$ tests to
all tuples of nonempty subsets of the primes up to $x_j$, distinct
within each family. Choose $y_j>x_j^2$ so that these finitely many
results remain nonzero upon adding arbitrary primes above $y_j$ to
each set. Continuity suffices since each series changes by at most
$\sum_{n>y_j} n^2|\alpha|_v^n$, as both counts are at most $n^2$
(for $G$ use induction and $\sum_p p^{-2}<1$).

Since $\sum_p1/p$ diverges, choose $x_{j+1}$ so the primes in $(y_j,x_{j+1}]$ have reciprocal sum
at least $j$. They number more than $j y_j$, so the union $\mathcal P$
of these blocks has upper relative density one. For each fixed tuple,
eventually $x_j$ exceeds every exception outside $\mathcal P$ and
all primes needed to witness nonemptiness and distinctness within
each family. The tuple then avoids $(x_j,y_j]$ and passes every applicable
test among the first $j$. This suffices since $K/\Q$ is algebraic.
\end{proof}
With primes coloured by membership in $S$, the result stated in the
preprint \cite[Theorem~1]{PrimePatterns} would give irrationality of
$T_S(1/b)$ for any nonempty $S$ and integer $b\ge2$. Our selection leaves
arbitrarily long gaps and does not apply to the set of all primes.

For a single prime $p$, both series satisfy linear Mahler equations
in base $p$. For example, the Lambert series
$\sum_{j\ge0}z^{p^j}/(1-z^{p^j})$ studied in \cite{BV} has coefficient
$1+\nu_p(n)$. When each weight involves just one prime, linear
disjointness \cite[Theorem~1.1(b)]{Dis} reduces
Corollary~\ref{valuation} to one prime at a time. The weight
$\nu_p(n)\nu_q(n)$ involves two valuations of the same index.
Multiplying two generating functions would convolve their coefficients.
Lam \cite{Lam} varies the argument of a different one-prime function,
$\prod_{j\ge1}(1-z^{p^j})^{-1/p^j}$, over multiplicatively independent
points. Here we vary the weight at a fixed point.

\paragraph{Three primes at the same point.}
At $\alpha=2/3$ consider the five generating series with weights
$\nu_2,\nu_3,\nu_2\nu_3,\nu_5$ and $\nu_2\nu_3\nu_5$.
Their values are algebraically independent both at the real place
(Corollary~\ref{valuation}) and at the $2$-adic place
(Corollary~\ref{valfinite}). For the first four, the two-prime face
and the additional ray of powers of five already suffice.
The last weight involves every dilation $2^a3^b5^c$ with $a,b,c>0$.
Its limiting support fills the triangle, just as for
$G_{\{2,3,5\}}$. Theorem~B and Theorem~A(3) thus give two different
ways to handle a support beyond the criteria of Part~I.
Section~\ref{threeprime} contrasts both examples with a multinomial
weight on the same primes.

\subsection{Related work and open cases}\label{toc:related}
\paragraph{One transformation.}
Mahler's method \cite{Mahler} iterates a single transformation, possibly
in several variables \cite{LvdP1,LvdP82,NLNM,Ad19}. For a monomial
transformation, Nishioka \cite[Theorem~1 and its corollary, pp.~51--52]{N96}
treats systems with a constant matrix and a rational inhomogeneous term.
Under her hypotheses, linear independence modulo rational functions
implies algebraic independence of the corresponding values
(see also \cite{N90c,N94}). Philippon's lifting theorem \cite{P}
and its homogeneous refinement \cite{AF17} relate functional identities
to identities at regular points. Brechler \cite{Bre} strengthens lifting
for multivariate systems.

In one base, Litsey \cite[Theorem~1.3]{LitProducts} describes the
ideal of relations for weighted products together with a linear
system with constant matrix. The parameter derivatives studied in
\cite{LitParameters} arise from deformations of product equations.
In Corollary~\ref{app:weightder} the parameters weight the terms of
a sum over several substitutions.

A second question concerns the order of vanishing at zero.
For Mahler systems see the estimates of Nishioka \cite{N90} and
T\"opfer \cite{Top} and the vanishing theorem of Nishioka, Tanaka
and Tanuma \cite{NTT}. For coupled equations we prove a bound linear
in the $z$-degree of the polynomial, with the list of functions and
the degree in those functions fixed and the classes independent
(Theorem~\ref{fixedorder}).

\paragraph{Separate systems.}
Adamczewski and Faverjon \cite{AF} prove purity for separate systems
with pairwise multiplicatively independent spectral radii, among
other results. Their addendum \cite{AFadd} replaces multiplicative
independence of the points in \cite[Theorem~1.1(i)]{AF} by pairwise
multiplicative independence. For solutions of separate difference
equations see \cite{ADHW}, for consistent systems \cite{SS}, and for
differential relations in one base \cite{DHR}.

Adamczewski and Faverjon \cite[Theorem~5.1]{Dis} also describe
relations among values of Fredholm series and their derivatives.
Two recent preprints allow the radix to vary across a family.
Salp \cite{Salp} studies sums and products along power orbits with
terms chosen from finite sets of rational functions. At a fixed complex
or $p$-adic place, he describes the relations among the values and
derivatives at regular nonzero algebraic arguments in the open unit
disc, assuming nonzero product values.
Larsen \cite{Larsen} treats one Fredholm series per integer base
$d\ge2$ at a common nonzero algebraic point in the complex disc.
For nonzero coefficients in a fixed number field for each series,
of logarithmic height $o(d^h)$ at exponent $d^h$, he obtains algebraic
independence and a lower bound for nonzero polynomial evaluations
of bounded degree.

\paragraph{Coupled substitutions.}
In \eqref{pas} both substitutions act on the same unknown function.
Another example is $f(z)=\sum_{a,b\ge0}z^{2^a3^b}$, for which
$(1-V_2)(1-V_3)f=z$. The numerator $1$ is not divisible by
$(1-X_2)(1-X_3)$, so Corollary~\ref{scalar} gives transcendence of
$f(2/3)$. This answers the preliminary irrationality question in
\cite[Question~8.2]{Krisman}.

When can we separate the substitutions? Write $M_q$-function for
a solution of a linear Mahler equation in powers of $V_q$ alone.
Suppose that every symbol in a list is a sum of rational functions
of monomials $X^a$ in finitely many primitive directions $a$.
Grouping by direction expresses each function as a sum of
$M_{s(a)}$-functions. The bases $s(a)$ are pairwise multiplicatively
independent. At any fixed algebraic $\alpha$ with $0<|\alpha|<1$,
the $K$-algebras generated by the values of the summands, one algebra
per direction, are linearly disjoint over $K$
\cite[Theorem~1.1(b)]{Dis}. Our two-prime face criterion also covers
supports meeting infinitely many rays. Its proof gives a lower
bound at fixed degree and applies at finite contracting places as
well (Theorem~\ref{localbound}).

There is a shorter route to the transcendence of the single value
$G(1/b)$. For binary digit bounds see \cite{BBCP} and for independence
with sparse digits see \cite{K12}. The criterion of Kaneko \cite[Theorem~3.2]{Kaneko} applies at the reciprocal of any
real Pisot or Salem number. Indeed the support meets every $[R,2R)$
for $R\ge1$ by powers of two, has $O((1+\log R)^2)$ elements up to
$R$, and $\binom{a+c}{a}\le 2^{a+c}\le 2^a3^c$. In contrast, the
fixed-step gap hypothesis (ii) in \cite[Corollary~4]{CZ} fails for this
support. Finitely many multiples of $\log 3$ form an arbitrarily fine
net modulo $\log 2$. Translating by nonnegative multiples of $\log 2$
shows that the gaps on the logarithmic scale tend to zero.
Our question concerns all relations on a grid, including those
involving cancellations between translates. For another criterion,
covering triples of values at reciprocals of Pisot or Salem numbers
without assuming a Mahler equation, see \cite{KOT}.
If the coefficients form a Sturmian sequence, or are
$f(\lfloor n\theta+\rho\rfloor)$ with $0<\theta,\rho<1$, $\theta$
irrational and $f\in\Z[x]$ nonconstant, the value at every nonzero algebraic point of
the open disc is transcendental, by Mahler's method for a chain of
functional equations in two variables \cite{BL} or by the subspace
theorem \cite{LOW,LOWhm}. The coefficients of $G$ have neither form,
since they are unbounded and vanish off $\{2^a3^c\}$.

\paragraph{Variable coefficients.}
For powers of one base, at points where the functions are defined,
functional identities involving dilates
account for relations even at singular points
\cite[Th\'eor\`eme~1\,(M$_q$)]{AF24}. In the companion
paper~\cite{II}, Conjecture~L asks for such a lifting statement
when several substitutions occur with polynomial coefficients.
For constant coefficients and the inputs considered here, this is
equivalent to Conjecture~C (Proposition~\ref{equivCL}). Whenever rank
is preserved, the lift can be chosen without additional dilates. The companion proves a
lifting theorem under residual hypotheses for substitutions
$z^q,z^{q\ell},z^{qd}$ with a common factor $q$ in their exponents.
In both papers the final calculation has the form $y=b+M\xi$,
where $\xi$ has algebraically independent coordinates. Here one
chooses $M$ by expressing the classes in a basis before evaluating
at the point. The task is to prove independence of the corresponding
basis values. In~\cite{II}, iteration gives independent coordinates at
higher powers of the point. The entries of $M$ depend on the point,
and cancellation can lower its rank. Neither paper uses the other's
main theorem in its proofs.

\paragraph{What remains open.}
The solution $F_{2,3,5}$ of
$F_{2,3,5}-V_2F_{2,3,5}-V_3F_{2,3,5}-V_5F_{2,3,5}=z/(1-z)$ is not rational by the divisibility criterion of
Corollary~\ref{scalar}. Its limiting support is the whole simplex, so
none of the support criteria applies. At $2/3$, Theorem~\ref{main}(c) gives
transcendence of at least one of the real and $2$-adic sums.
We do not know whether the real sum is transcendental. At $3/2$ the only
contracting place is $3$-adic, so the sum there is transcendental
(Corollary~\ref{singleorbit}). Some restriction on the coefficients is
necessary. With logarithmically bounded weights on powers of two, even three
algebraically independent series can have values $x,y,xy$ at $1/2$
(Proposition~\ref{bandfailure}).

The solution $\widetilde F$ of
$\widetilde F-V_2\widetilde F-V_6\widetilde F-V_{10}\widetilde F=z/(1-z)$
uses the same three primes, but every supported dilation is
$s=2^k3^b5^c$ with $b+c\le k$, so $\nu_2(s)\log2\ge(\log2/\log10)\log s$.
The denominator $1-X_2-X_2X_3-X_2X_5$ does not divide the seed
numerator $1$, so $\widetilde F$ is not rational. Theorem~\ref{face}(ii)
with $p=2$ now gives transcendence of $\widetilde F(2/3)$.
In this example every sufficiently large dilation has a large power
of two as a divisor. This gives a direct proof of a quantitative bound
at the prescribed place (Section~\ref{localpart}).
Section~\ref{opencases} lists the open cases closest to these results.

\subsection{Proof guide}\label{toc:proof}
Once we choose a basis of classes, each function in the list is a
$K$-linear combination of the basis functions plus a rational function
regular in the disc. To determine all relations among the values
it suffices to prove independence for the basis. The difficulty is that iterating a
coupled equation can introduce new independent functions at each step.
The proofs differ in how they obtain enough information from this
growing family.

\paragraph{Terms used in the proofs.}
A \emph{two-prime face}
consists of the dilations supported on a fixed pair of primes. A
\emph{cover} (Section~\ref{pointsec}) encloses the limiting support in
finitely many regions $\{x\ge b_i\}$ of total cost less than one, and a
\emph{finite trace}
(Section~\ref{thinsec}) restricts its intersection with one coordinate
face. A \emph{band}
(Section~\ref{bandsec}) asks that the weights of each seed type have
full rank on the logarithmic intervals $[T,T^B]$, for a fixed $B>1$ and
all large $T$. A \emph{filter}
(Section~\ref{filters}) is a polynomial multiplier that clears selected
denominators, so that a prescribed range of Taylor coefficients of the
auxiliary series can be computed. A \emph{section} (Part~III) keeps the
Taylor coefficients in one residue class.

\paragraph{A prescribed place.}
For a fixed list with independent classes we can bound the order of
contact even without a Mahler equation in one base. A rotation of order $p^n$ fixes the
terms with dilation divisible by $p^n$. Subtracting the rotated
series removes these terms and lets us eliminate variables
(Section~\ref{ordersec}). The resulting bound proves the functional
rank formula and limits the possible positions of the first nonzero
Taylor coefficient of an auxiliary series.

In Part~I we look for a gap in the Taylor series. When a large power
of a prime divides all retained dilations, their multiples lie in a
single arithmetic progression. For two coprime bases
we separate shifts by phases. Under the finite trace hypothesis,
we can instead group shifts into short packets. Replacing a packet
by its weighted sum can lose rank. Rotations act diagonally on these
sums, and a linear Pl\"unnecke inequality ensures that enough rank
survives (Proposition~\ref{thinrank}). We then use the gap after the
first packet with nonzero sum (Lemma~\ref{thintransfer}).

\paragraph{All contracting places together.}
In Part~I the product formula bounds a nonzero partial sum from
below. In Part~II we use it to prove vanishing.
A filter creates a gap in the series attached to a proposed relation.
If its values are sufficiently small at every contracting place,
the algebraic sum before the gap must vanish. The coefficients
after the gap then give a polynomial of lower degree. For our equations, descent gives a
place for each list. Since there are only finitely many contracting
places, applying this to unions of lists gives one place for all of
them. Rotation and conjugation recover the prescribed place under
\eqref{mark}. For more general weights
the place may depend on the list, and in the quantitative estimate
even on the polynomial. For a single series, descent gives the
transcendence of $\sum_{s\in M_S}\omega(s)/(b^s-1)$ for integers
$|b|\ge2$ and integer weights of polynomial growth with infinite
support on $M_S$ (Theorem~\ref{scalarcells}).

\paragraph{Two special forms of the coefficients.}
For polynomial right-hand sides each dilation of the seed $z$
contributes just one Taylor index. Part~III groups those indices
by residue class. An order estimate over a finite field and
Matveev's lower bound give the required separation.

For the valuation weights of Theorem~B, Part~IV uses a single
auxiliary function at many preimages of $\alpha$. A uniform contact
estimate controls its order at zero, while Jensen's formula bounds
how many preimages can be zeros. This argument also treats pairwise
coprime integer bases. For prime valuations, Corollary~\ref{valrotations}
computes the rank after simultaneous rotations and dilations.

\section{Operator classes and the rank theorem}\label{operatorspace}
\paragraph{Notation.} We use the following conventions.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
$K=\overline{\Q}\subset\C$ & the algebraic closure fixed in Section~\ref{opening}\\
$E$ & a number field containing the data\\
$S$, $|S|$ & a finite set of primes and its cardinality\\
$V_p$ & $V_pf(z)=f(z^p)$\\
$\mathcal F$ & the family of normalized solutions (Section~\ref{opening})\\
$h(\cdot)$ & absolute logarithmic Weil height\\
$n_v$ & normalized local degree, $\sum_vn_v\log|x|_v=0$ (Section~\ref{engine-sec})\\
$H$ & a height or scale parameter\\
\midrule
$\iota$, $\Theta_{k,\chi}$ & the seeds \eqref{seeds}; $\Theta$ denotes a seed of either kind\\
$\theta$ & the Euler derivative $z\,d/dz$ (no subscript)\\
$s(a)$, $M_S$ & the dilation $\prod_pp^{a_p}$ and the set $M_S=s(\N^S)$ of dilations\\
$[z^n]$ & the coefficient of $z^n$\\
\bottomrule
\end{tabular}
\end{center}

For a finite set $S$ of primes introduce commuting indeterminates
$X_p$ acting as $V_p$. Write $\N=\{0,1,\ldots\}$ and put
\[
 A=K[X_p:p\in S],\qquad \mathfrak m=(X_p:p\in S),\qquad
 \R=A_{\mathfrak m},\qquad s(a)=\prod_{p\in S}p^{a_p}\quad(a\in\N^S).
\]
Thus $\R$ consists of rational functions regular at the operator origin,
$X^a$ acts as $V_{s(a)}$, and $s(\N^S)$ is the set $M_S$ of positive
integers supported on $S$ (Section~\ref{opening}). Our rational seeds are
\begin{equation}\label{seeds}
 \iota(z)=z,\qquad \Theta_{k,\chi}(z)=\sum_{t\ge1}t^k\chi(t)z^t
 \quad(k\in\N,\ \chi\text{ a primitive Dirichlet character}).
\end{equation}
Include the character of conductor one and enlarge $S$ to contain the
primes dividing every conductor used. A vector $B=(B_\Theta)_\Theta$ of
fractions in $\R$, indexed by the seeds and with only finitely many
nonzero entries, defines
\[
 F_B(z)=\sum_{\Theta,a}([X^a]B_\Theta)\Theta(z^{s(a)}).
\]
We call $B$ the \emph{symbol} of $F_B$: the monomial $X^a$ acts as
$V_{s(a)}$, and $F_B$ is obtained by applying $B$ to the seeds.
A polynomial vector gives a finite sum of rational functions, so its
values at algebraic points of the open disc are algebraic. We therefore
take classes $[B]$ in the $K$-vector space
\[
 \mathcal Q_S=\left(\bigoplus_\Theta\R\right)\Big/\left(\bigoplus_\Theta A\right)
             =\bigoplus_\Theta(\R/A).
\]
The seeds here have conductors supported on $S$. Enlarging $S$
preserves the rank of any list, as one sees by setting new variables
to zero. The converse arithmetic assertion is that independent classes
give algebraically independent values at the points specified below.

\paragraph{Computing the rank.}
In each component take a common denominator $D$. Reduce the
numerators modulo $D$ by polynomial division with a fixed monomial
order. A combination has zero remainder precisely when its fraction
is polynomial. Stacking the coefficient vectors of the remainders
therefore gives an ordinary matrix over $K$ whose rank is the desired
class rank. For the opening example, the coefficient vectors of the
remainders $1,X,1-X$ in the basis $1,X$ are precisely the rows of
the displayed matrix. The discarded multiple of $1-X-Y$ accounts
for the translation by $-\alpha$.

\begin{thm}[Rank of a list of rational operators]\label{main}
Let $B_1,\ldots,B_t$ be any such list, of class rank $r$ in $\mathcal Q_S$.
\begin{enumerate}\renewcommand{\theenumi}{\alph{enumi}}\renewcommand{\labelenumi}{(\theenumi)}
\item \textbf{Functions.} The germs at zero satisfy
\[
 \tr_{K(z)}K(z)(F_{B_1},\ldots,F_{B_t})
 =\dim_K\langle[B_1],\ldots,[B_t]\rangle_{\mathcal Q_S}.
\]
The same equality holds with $\C(z)$ as the base field on the left.
\item \textbf{Pisot--Salem condition.} Let $\alpha\in K$, $0<|\alpha|<1$.
Suppose that, for some integer $e\ge1$,
\begin{equation*}\tag{PS}\label{mark}
\begin{gathered}
 \beta_e=\alpha^{-e}\text{ is an algebraic integer},\\
 |\sigma(\beta_e)|\le1\quad
 \text{whenever }\sigma(\beta_e)\notin\{\beta_e,\overline{\beta_e}\},
\end{gathered}
\end{equation*}
where $\sigma$ runs through the embeddings of $\Q(\beta_e)$ into $\C$.
Then
\[
 \tr_K K\big(F_{B_1}(\alpha),\ldots,F_{B_t}(\alpha)\big)
 =\dim_K\langle[B_1],\ldots,[B_t]\rangle_{\mathcal Q_S}.
\]
\item \textbf{One place for all lists.} For any $\alpha\in K$ with $0<|\alpha|<1$
let $\V=\{v:|\alpha|_v<1\}$ in $\Q(\alpha)$, including finite places.
At each $v$ fix an embedding of $K$ extending the chosen realization of
$\Q(\alpha)$ in a completed algebraic closure, using the given complex
realization at the initial place. There exists a single $v\in\V$ such
that the value formula in part~(b) holds there for \emph{every} finite
$S$ and \emph{every} list. The point, coefficients and base field are
mapped by the fixed embedding at $v$.
\end{enumerate}
In each case the ideal of polynomial relations over the indicated field
is generated by the affine forms
\begin{equation}\label{ideal}
 \sum_i c_i Z_i-F_C,\qquad C=\sum_i c_i B_i\in\bigoplus_\Theta A,\quad c_i\in K,
\end{equation}
with $F_C$ evaluated at the point in the two value assertions.
\end{thm}

In part~(c) the place is chosen after fixing $\alpha$ and the
embeddings, but before choosing $S$ or the list.
Corollary~\ref{singleorbit} extends (c) to nonzero algebraic points
with a contracting place but no contracting complex image.

Throughout, a point satisfying \eqref{mark} means an algebraic
$\alpha$ with $0<|\alpha|<1$ in the specified complex embedding
and with the stated reciprocal-power property.

There is a useful test for \eqref{mark} without a specified exponent.
No finite place may contract $\alpha$, and each conjugate of $\alpha$
of modulus less than one must be a root of unity times $\alpha$ or
$\overline\alpha$. Indeed the first condition says exactly that
$\alpha^{-1}$ is integral. Raising to the power $e$ in \eqref{mark}
gives the second condition. Conversely, take a common multiple of the
orders of the finitely many rotations and extend embeddings from
$\Q(\beta_e)$ to $\Q(\alpha)$. Thus the two conditions characterize
\eqref{mark}. We do not know whether \eqref{mark} can be weakened in
part~(b) for arbitrary operators.

\begin{rem}[The case of a unique contracting place]\label{singleplace}
Condition \eqref{mark} holds with $e=1$ if and only if the given complex
place is the only contracting place of $\Q(\alpha)$. Indeed, put
$\beta=\alpha^{-1}$. A finite place contracts $\alpha$ exactly when
$|\beta|_v>1$, so no finite place does exactly when $\beta$ is integral.
An archimedean place corresponds to an embedding $\sigma$ of $\Q(\beta)$
up to complex conjugation and contracts $\alpha$ exactly when
$|\sigma(\beta)|>1$; the given place corresponds to
$\sigma(\beta)\in\{\beta,\overline\beta\}$. For $e>1$ an embedding with
$\sigma(\alpha)=\zeta\alpha\notin\{\alpha,\overline\alpha\}$, $\zeta^e=1$,
gives a further contracting place.
\end{rem}

Condition \eqref{mark} holds at $1/b$ for every integer $b\ge2$,
at $1/\sqrt2$ with $e=2$, and at reciprocals of Pisot and Salem numbers.
At $2/3$ Theorem~\ref{main}(c) yields the real or the $2$-adic place, possibly both.
When the exponent differences of the operators span at most two
dimensions, Theorem~A(1) gives both places.

The restriction on the point in hypothesis (P) of
\cite[Section~1]{LitParameters} is the case $e=1$ of \eqref{mark}.
That hypothesis also imposes regularity conditions along the orbit.
Theorem~1.4 of the same preprint treats a prescribed place under
a different set of hypotheses, including a degree bound.

\begin{cor}[Scalar equations]\label{scalar}
Let $0\ne P\in A$ and let $R\in K(z)$ be regular at zero with $R(0)=0$
and all finite poles roots of unity. After enlarging $S$ write
$R=\sum_\Theta A_\Theta(V)\Theta$ with $A_\Theta\in A$. The equation
\[
 P(V)F=R,\qquad F(0)=0
\]
has a solution in $zK[[z]]$ exactly when every reduced $A_\Theta/P$ is regular
at the operator origin. It is then unique, converges in the open unit
disc and equals $F_{(A_\Theta/P)_\Theta}$. Under \eqref{mark} in the
given complex embedding, and at every contracting place of every
nonzero algebraic $\alpha$ when $R$ is a polynomial or
$\dim_\Q L(P)\le2$,
\[
 F(\alpha)\in K\quad\Longleftrightarrow\quad F\in K(z)
 \quad\Longleftrightarrow\quad P\mid A_\Theta\ \text{for all }\Theta .
\]
Failure of divisibility for an existing solution gives functional
transcendence and transcendence at every such point.
\end{cor}

With no primes the equation is scalar multiplication, so every
solution is rational. One or two primes in $P$, or any number of primes
in two exponent directions, as in $1-X_2-X_3X_5$, fall under
Theorem~A(1). The same equivalences hold at every contracting place
of every nonzero algebraic $\alpha$ when the limiting support of $F$
has a finite trace at some prime, by Theorem~\ref{thin}, since a
nonzero class has rank one. Common factors must be cancelled before testing regularity; this
matters only when $P(0)=0$. Each member of a family may have its
own $P$ and $R$.

\begin{principle}[Affine elimination]\label{affine}
Let $k\subseteq L$ be fields and let the entries of $\xi$ be
algebraically independent over $L$. For $y=b+M\xi$ with $b\in L^t$
and $M$ a matrix over $k$, we have
\[
 \tr_L L(y)=\operatorname{rank}_k M,\qquad
 I_L(y)=\big(c^{\mathsf T}(Z-b):c\in\ker_k M^{\mathsf T}\big),
\]
where $I_L(y)$ is the ideal of relations in $L[Z_1,\ldots,Z_t]$.
\end{principle}
\begin{proof}
Subtract $b$ and use row operations over $k$ to leave independent
rows followed by zeros. The independent rows extend to an invertible
change of variables on $\xi$. Hence the remaining zero coordinates
generate the entire ideal in these coordinates. Undoing the row
operations and the translation proves both assertions.
\end{proof}

\paragraph{Deduction of Theorem A.}
Apply the normal form of Lemma~\ref{seed} in a common alphabet.
By the rationality criterion in Section~\ref{normal}, a linear
combination of the functions is rational exactly when the corresponding
operator vector is polynomial. Thus the two linear ranks agree.
Theorem~\ref{main}(a) identifies this rank with the
functional transcendence degree. It follows from
Theorem~\ref{fixedorder} at the end of Section~\ref{ordersec},
independently of Part~\ref{parttwo}.
For case~(1), Proposition~\ref{diffspan} places the support of the
reduced common denominator in $L(P_1)+\cdots+L(P_t)$, and
Corollary~\ref{twodirections} gives the conclusions at every
contracting place. When the $P_i$ involve at most two primes there is a
direct route. If only one prime occurs, adjoin an auxiliary prime to
$S$; this changes neither the rank nor the support. Each reduced
denominator divides a polynomial in the same two variables. The finitely many monomials in the numerators introduce
only a bounded cofactor outside those primes, even when the seed
expansions require extra primes. Theorem~\ref{face} therefore applies
with condition~(i), and Theorem~\ref{localbound} with the same support
covers the finite contracting places.
For case~(2) use Theorem~\ref{main}(b) with the exponent
of the hypothesis.
For case~(3) enlarge $S$ by the prime divisors of the positive
exponents in all $R_i$. Write $R_i=N_i(V)\iota$ with $N_i\in A$.
Lemma~\ref{seed} gives $B_i=N_i/P_i\in\R$ even if $P_i(0)=0$.
Indeed all rows with cofactor $y>1$ vanish by injectivity of
multiplication by $P_i$, and the row at $y=1$ is the formal quotient.
The local divisibility argument of that lemma makes it regular.
Now apply Theorem~\ref{sp:t} with $\beta_i=0$, or
Corollary~\ref{sp:finite} at a finite place. In the single
$\iota$-coordinate the quotient is exactly $\R/A$.
In all three cases the rational summands give precisely the constants
in the affine generators.

\begin{cor}[Lifting without an increase in degree]\label{liftdegree}
Let $\mathbf f=(f_1,\ldots,f_t)^{\mathsf T}\in\mathcal F^t$.
One can choose $\mathbf r\in K(z)^t$, regular on the open disc, such
that for every $\alpha\in K$ with $0<|\alpha|<1$ under any hypothesis of Theorem~A
or of Theorem~\ref{thin},
every nonzero $P\in K[\mathbf X]$ vanishing at
$\mathbf f(\alpha)$ has the lift
\[
  \widetilde P(z,\mathbf X)
   =P\big(\mathbf X+\mathbf r(\alpha)-\mathbf r(z)\big).
\]
Thus $\widetilde P(z,\mathbf f(z))=0$ and
$\widetilde P(\alpha,\mathbf X)=P(\mathbf X)$. The highest homogeneous
part in $\mathbf X$ is unchanged.
\end{cor}
\begin{proof}
Choose a sublist $\mathbf g$ whose classes form a basis modulo $K(z)$.
Write $\mathbf f=M\mathbf g+\mathbf r$ with $M$ over $K$. Each rational
entry of $\mathbf r$ is regular on the open disc by analyticity.
By Theorem~A or Theorem~\ref{thin}, which applies to $\mathbf g$ since
the trace depends only on the span of the classes (Lemma~\ref{thininv}),
$\mathbf g(\alpha)$ is algebraically independent
over $K$. Hence $P(M\mathbf Y+\mathbf r(\alpha))$ vanishes identically.
Substitution of $\mathbf g(z)$ proves the assertion. If a polynomial
lift in $z$ is desired, take a common denominator $D$ of the entries
of $\mathbf r$ with $D(\alpha)\ne0$ and multiply by
$(D(z)/D(\alpha))^{\deg P}$. This preserves the degree in $\mathbf X$
and the prescribed specialization.
\end{proof}

\begin{cor}[Homogeneous lifting]\label{homlift}
Let $f_0=1$, let $f_1,\ldots,f_t\in\mathcal F$, and let $\alpha\in K$,
$0<|\alpha|<1$, satisfy a hypothesis of Theorem~A or of
Theorem~\ref{thin}. For every nonzero homogeneous
$P\in K[X_0,\ldots,X_t]$ with $P(1,f_1(\alpha),\ldots,f_t(\alpha))=0$
there is $Q\in K[z][X_0,\ldots,X_t]$, homogeneous of degree $\deg P$ in
the $X_i$, such that
\[
 Q(z,1,f_1(z),\ldots,f_t(z))=0,\qquad Q(\alpha,X_0,\ldots,X_t)=P(X_0,\ldots,X_t).
\]
\end{cor}
\begin{proof}
With $\mathbf g$, $M$, $\mathbf r$ and $D$ as in the proof of
Corollary~\ref{liftdegree}, put
\[
 Q(z,X_0,\mathbf X)=\Big(\frac{D(z)}{D(\alpha)}\Big)^{\deg P}
 P\big(X_0,\ \mathbf X+(\mathbf r(\alpha)-\mathbf r(z))X_0\big).
\]
It is homogeneous of degree $\deg P$ in $(X_0,\mathbf X)$, it is
polynomial in $z$ because each monomial has degree at most $\deg P$ in
the entries of $\mathbf r$, and $Q(\alpha,X_0,\mathbf X)=P$. Moreover
$Q(z,1,\mathbf f(z))$ equals
$(D(z)/D(\alpha))^{\deg P}P(1,M\mathbf g(z)+\mathbf r(\alpha))$, which
vanishes because $P(1,M\mathbf Y+\mathbf r(\alpha))=0$ identically by
Theorem~A or Theorem~\ref{thin}.
\end{proof}

The lifting formula is an affine consequence of the rank statement.
Here the matrix $M$ is constant. With rational function entries one
would also have to control the rank of the matrix at the point.
Without the coordinate $X_0$ of Corollary~\ref{homlift} the lift is
not homogeneous in general.
For $g=\sum_{j\ge0}z^{2^j}$ and $f=g+z-2z^2$ both $(1-V_2)g$
and $(1-V_2)f$ are polynomials. At $1/2$ we have $f=g$.
The relation $Y-X$ lifts to $Y-X-z+2z^2$. A nonzero homogeneous
linear relation over $K(z)$ between $g$ and $f$ would make $g$
rational. Its coefficients have arbitrarily long runs of zeros
followed by a one, excluding an eventual linear recurrence.

\paragraph{Derivatives.}
The operator space also gives a rank test for a list containing
derivatives of different orders. Put $\theta=z\,d/dz$. For $s\ge0$
define $B^{[s]}$ by replacing every $X_p$ in each entry of $B$ by
$p^s X_p$ and moving the entry indexed by $\Theta_{k,\chi}$ to $\Theta_{k+s,\chi}$.
Keep the entry indexed by $\iota$ in that coordinate. All unassigned
entries are zero.

\begin{cor}[Rank of derivatives]\label{jetcor}
At a point satisfying \eqref{mark}, the transcendence degree over $K$
of any finite list $(\theta^{s_i}F_{B_i})(\alpha)$ equals the
dimension of the span of $[B_i^{[s_i]}]$ in $\mathcal Q_S$.
For ordinary derivative values the same dimension, computed from the
Euler symbols, gives the transcendence degree when the orders for
each function form an initial interval starting at zero.
If only the $\iota$-coordinate occurs, these conclusions hold at every
algebraic $0<|\alpha|<1$.
\end{cor}
\begin{proof}
The identities $\theta^s V_d=d^s V_d\theta^s$,
$\theta^s\iota=\iota$ and $\theta^s\Theta_{k,\chi}=\Theta_{k+s,\chi}$ give
$\theta^s F_B=F_{B^{[s]}}$ by coefficient comparison.
Apply Theorem~\ref{main} or, for the $\iota$-coordinate alone,
Theorem~\ref{sp:t}. For complete lists of orders the triangular
change from ordinary to Euler derivatives has diagonal $\alpha^s$.
\end{proof}

\subsection{Specialization at arbitrary algebraic points}

We can dispense with \eqref{mark} if we restrict the operators.
The support of a list consists of the dilations $s(a)$ with
$[X^a]B_\Theta\ne0$ for some entry, before expansion of any seed.

\begin{thm}[Two-prime face criterion]\label{face}
Fix distinct primes $p,q\in S$. Suppose there are fixed $c>0$, $C\ge1$
and finitely many integer bases $b_i>1$ such that every supported
dilation $s$ satisfies at least one of the conditions
\[
 \begin{aligned}
 &\text{(i)}   &&s/(p^{\nu_p(s)}q^{\nu_q(s)})\le C,\\
 &\text{(ii)}  &&\nu_p(s)\log p\ge c\log s-C,\\
 &\text{(iii)} &&s=u b_i^j\quad(1\le u\le C,\ u\in\mathbb Z,\ j\in\N).
 \end{aligned}
\]
Then the value formula and affine ideal assertion of
Theorem~\ref{main}(b) hold for every algebraic $0<|\alpha|<1$
in the given complex embedding, without \eqref{mark}.
\end{thm}

Condition (i) covers both $G$ and $\sum_{a,c\ge0}z^{2^a3^c}$, giving
transcendence at $2/3$. Additional primes in the seed conductors
do not affect the support test. The rank argument of Corollary~\ref{liftdegree}
gives lifting here too. The proof of Corollary~\ref{jetcor} carries over
because Euler differentiation preserves the support condition.

The primes $p,q$ are fixed for the whole list, but the choice among
(i)--(iii) may vary with the dilation. Theorem~\ref{paircones} tests
the limiting directions instead, asking for a cover by finitely many
regions $x\ge b_i$ with $\sum_i(1-\|b_i\|_1)<1$. Under either test,
Theorem~\ref{localbound} gives the rank, the ideal and a fixed-degree
bound at every contracting place. The finite trace condition of
Theorem~\ref{thin} subsumes the face test. It is incomparable with
the cover test (Remark~\ref{thinscope}).

For example, consider $(1-X-Y-XZ)^{-1}$ for three distinct primes.
Its support consists of all $(a,b,j)$ with $0\le j\le a$. It contains
the entire $XY$ face, ruling out a strict cover. If the distinguished
prime is that of $Y$, take $(k^2,k,k^2)$, and otherwise take
$(k,k^2,k)$. Each coordinate tends to infinity, the distinguished
share tends to zero, and no finite union of translated rays contains
a tail of the sequence. Hence Theorem~\ref{face} does not apply either.
Theorem~\ref{thin} applies, however. Since $j\le a$, the share of the
prime of $Z$ is at most a fixed multiple of the share of the prime of
$X$. Hence the only limiting direction with no share of the prime of
$X$ is that of $Y$.
For $1-X-XY-XZ$ every step contains $X$. Its prime contributes at
least a fixed positive proportion of the logarithm of the dilation,
so condition (ii) of Theorem~\ref{face} applies directly.
A single region in Theorem~\ref{paircones} would also suffice.

\begin{rem}[Coprime bases in condition (i)]\label{coprimei}
Let $b,b'>1$ be coprime integers, not necessarily prime, and suppose
that every supported dilation of the list has the form
\[
 s=wb^rb'^k,\qquad 1\le w\le C,\quad w\in\Z,\quad r,k\in\N .
\]
Then the conclusions of Theorem~\ref{localbound} hold as under the
condition of Theorem~\ref{face}, at every contracting place of every
nonzero algebraic $\alpha$, including the complex one. Indeed the
argument of Section~\ref{twoprimeproof}, applied with $p=b$ and
$q=b'$, is written for coprime integers and uses only this
representation. Primality is used only for the additional rays of
Theorem~\ref{face}(iii), in Section~\ref{rayscale}. The rest of the proof of Theorem~\ref{localbound} does not use
the support condition.
\end{rem}

\section{Normal form and coefficient bounds}\label{normal}
We first justify the passage from scalar equations to operator
vectors. This description also identifies all rational combinations.

\paragraph{Minimum weight.}\label{minweight}
Let $N/Q$ be reduced and let $F$ be a formal power series with $QF=N$.
Suppose that for a real linear weight on exponents the support of $F$
is finite below every fixed bound. Then the lowest-weight part of $Q$
is a nonzero constant. Indeed, if it involves $X_j$, B\'ezout in $X_j$
over the fraction field of the other variables gives $AN+BQ=R\ne0$
with polynomial coefficients after clearing denominators and with $R$
independent of $X_j$. In $Q(AF+B)=R$ the second factor has the same
finiteness property. The lowest parts multiply in the polynomial ring,
so the lowest part of $R$ has positive degree in $X_j$, a contradiction.

\begin{lem}[Uniqueness of the seed expansion]\label{seed}
For a finite set of distinct seeds with conductors supported on $S$,
the following map is injective:
\[
  \bigoplus_\Theta K[[X_p:p\in S]]\longrightarrow zK[[z]],\qquad
  (B_\Theta)_\Theta\longmapsto\sum_{\Theta,a}([X^a]B_\Theta)\Theta(z^{s(a)}).
\] Every $R$
as in Corollary~\ref{scalar} has the asserted polynomial expression.
The formal existence and uniqueness criterion of that corollary holds.
\end{lem}
\begin{proof}
\emph{Existence.} Partial fractions give quasipolynomial coefficients up to a finite prefix,
which is a sum of multiples of $V_n\iota$. For a period $M$ separate the
indices $t$ by $d=(t,M)$. Writing $t=dy$, expand each coefficient of
each power of $y$ on the units modulo $M/d$ in characters. Each character
is induced from a unique primitive character, by the prime power
decomposition of the unit group. For extra primes outside its conductor
remove the unwanted multiples by inclusion and exclusion. Restricting
$y^k\chi(y)$ to multiples of $b$ gives $b^k\chi(b)V_b\Theta_{k,\chi}$.
The initial dilation by $d$ completes the expression.
All substitutions use prime factors of finitely many integers.

\emph{Freeness.}
For $y$ prime to every prime of $S$, send a series $F$ without constant
term to $\sum_a(\coef{s(a)y}F)X^a$. These rows together record every
coefficient, and $V_p$ becomes multiplication by $X_p$. The seed rows are
\[
 {\bf1}_{y=1},\qquad y^k\chi(y)\prod_{p\in S}(1-p^k\chi(p)X_p)^{-1}.
\]
Suppose the image of $(B_\Theta)_\Theta$ vanishes. Every row then
gives
\[
 c_\iota{\bf1}_{y=1}+\sum_{(k,\chi)}c_{k,\chi}\,y^k\chi(y)=0,\qquad
 c_\iota=B_\iota,\quad
 c_{k,\chi}=B_{\Theta_{k,\chi}}\prod_{p\in S}(1-p^k\chi(p)X_p)^{-1},
\]
an identity in $K[[X_p:p\in S]]$. Let $N$ be a common modulus divisible
by all conductors and all primes in $S$. Fix a unit $u$ modulo $N$. For
$y>1$ with $y\equiv u\bmod N$ the characters take the constant values
$\chi(u)$. Choosing as many such $y$ as there are powers $k$, the
generalized Vandermonde determinant in the powers $y^k$, which is
nonzero for distinct positive $y$, gives
$\sum_\chi c_{k,\chi}\chi(u)=0$ for every $k$.
Distinct primitive characters of conductor dividing $N$ induce
distinct characters modulo $N$, so orthogonality over $u$ gives
$c_{k,\chi}=0$. The row $y=1$ then gives $c_\iota=0$. The products
over $p\in S$ are formal units, hence every $B_\Theta=0$. Only finitely
many rows were used, so finitely many rows suffice to invert the
scalar matrix with entries ${\bf1}_{y=1}$ and $y^k\chi(y)$ on its
columns.

If a solution exists, multiplication by $P$ on each row is injective.
Inverting the finite matrix shows that $A_\Theta/P$ is formal for every $\Theta$.
Reduce the fraction in the polynomial ring. If $A_\Theta=GA'$
and $P=GP'$, the corresponding formal solution $B_\Theta$ satisfies
$GP'B_\Theta=GA'$. Cancelling the nonzero factor $G$ in the power
series domain gives $P'B_\Theta=A'$. By the
\hyperref[minweight]{minimum-weight argument} with total degree, the
reduced denominator has nonzero constant term. Thus $A_\Theta\in P\R$.
The converse follows by substitution. For example $P=X_2+X_3$ permits
numerator $P$ but excludes $X_2$.
\end{proof}

\begin{principle}[Rationality criterion]\label{ratcriterion}
For each operator vector $B$ we have $F_B\in K(z)$ if and only if
$[B]=0$.
\end{principle}
\begin{proof}
Only the forward implication needs proof. Clear the
operator denominators by a polynomial $D$ with $D(0)\ne0$.
Every finite pole of $D(V)F_B$ is a root of unity of order supported
on $S$. If $F_B$ is rational, let $u$ be the sum of its principal
parts at all other finite poles. It is regular at zero. Each $V_s u$
for $s\in\sm$ is strictly proper, with poles only of this other kind, since
a root of unity of order supported on $S$ keeps this property under
taking $s$th powers and $s$th roots. Thus $D(V)u$ is strictly proper and has
no finite pole, so it vanishes. If $u\ne0$, strict properness rules out
a constant. Let $j\ge1$ be least with $[z^j]u\ne0$. All dilations
with $s>1$ have zero coefficient at $j$, whence
$[z^j]D(V)u=D(0)[z^j]u\ne0$, a contradiction.

Lemma~\ref{seed} now represents $F_B$ by a polynomial vector, possibly
in a larger alphabet. Freeness identifies this vector with $B$.
Setting the extra variables to zero gives the assertion in the
original alphabet.
\end{proof}

\paragraph{Rational coordinates and sizes.}
For each conductor $f$ change from primitive characters to an integral
basis of functions $\psi$ spanning the same space over $K$ (a basis
with integer entries). On units this space is the orthogonal complement
of the sum of spaces inflated from proper divisors. The equations
expressing zero sums on fibres are rational, so a rational basis may be
scaled to have integer entries. Extend by zero off the units. We use
$\Theta_{k,\psi}$ for the corresponding seeds. In particular
$\psi$ need not be multiplicative.
Explicitly, put $U_m=(\Z/m\Z)^\times$ and let $P_f$ be the
$K$-span of characters of exact conductor $f$ on $U_f$, with
$P_1=K$. Then
\[
 K^{U_m}=\bigoplus_{f\mid m}\operatorname{Inf}_{f}^{m}P_f .
\]
Indeed the characters form a basis, and each has a unique primitive
conductor. A function factoring through $U_{m/p}$ therefore has
zero projection on $P_m$ for $p\mid m$. Any $K$-basis with integral
entries will do.

Every algebraic operator fraction is a $K$-linear combination of rational
ones over $\Q$. Multiply by the other conjugates of its denominator in
a finite normal field and expand the numerator in a field basis.
For a rational fraction $N/D$ with $D(0)=1$, the coefficient at $a$
uses at most $1+|a|_1$ powers of $1-D$ in the geometric expansion.
The coefficient sum norm is submultiplicative. Thus the
coefficient has absolute value at most $C^{1+|a|_1}$ and denominator
dividing $C^{1+|a|_1}$ for a sufficiently divisible fixed integer $C$.
Since $|a|_1\le\log_2 s(a)$, the coefficients through index $x$ of
each rational series, and of any fixed polynomial in them over $\Q$,
have polynomial size and a \emph{common} denominator of polynomial size
in $2+x$. Indeed only divisors of the index occur in a single series,
and a fixed product uses a fixed power of the common denominator.
This proves convergence everywhere required, including at finite places.

\paragraph{Two arithmetic inputs.}
We use two results from Diophantine approximation. The first enters
the strict-cover argument, the linear bound of Theorem~\ref{thin}(b)
and the filters of Part~\ref{parttwo}. The proof of Theorem~\ref{face},
including the additional rays, does not use it. The second is used
only in Part~\ref{partthree}.
\begin{enumerate}
\item[(a)] \emph{Evertse} \cite[Corollary~1, (9)--(12), p.~227]{Ev}.
For $n\ge1$, a finite set $S$ of primes and $\eps>0$, there are only
finitely many tuples $(z_0,\dots,z_n)$ of nonzero integers with
$\gcd(z_0,\dots,z_n)=1$, $z_0+\dots+z_n=0$, no vanishing nonempty
proper subsum, and
\[
 \prod_i\left(|z_i|\prod_{p\in S}|z_i|_p\right)\le (\max_i|z_i|)^{1-\eps}.
\]
(It suffices to treat $0<\eps<1$. Take $c=1$ and $d=1-\eps$
in that corollary.) The cited argument
gives no effective enumeration of these tuples.
\item[(b)] \emph{Linear forms in logarithms} \cite[Corollary~2.3,
p.~1219]{mat}, applied over the number field $\Q$, of degree $1$, with
the parameters $A_j=\log p_j$ of that corollary. For distinct
primes $p_1,\dots,p_k$ there is $C=C(p_1,\dots,p_k)$ such that
\[
 \Big|\sum_i b_i\log p_i\Big|\ge B^{-C}
\]
whenever this sum is nonzero, $b_i\in\Z$, $|b_i|\le B$ and $B\ge2$.
Indeed $\log p_j\ge\log 2>0.16$ and
we may omit zero coefficients and put the largest remaining prime last.
Then $A_j/A_k\le1$ and $b_k\ne0$, so $B$ bounds the parameter
in the cited corollary. A single term is immediate. Taking a maximum
over the finitely many subsets gives a common constant.
\end{enumerate}

For nonzero integers $y$ put $b(y)=|y|\prod_{p\in S}|y|_p$,
where $|p|_p=p^{-1}$. Write $\htq(a/b)=\max(|a|,|b|)$ in lowest terms.

\begin{lem}[Minimal sums]\label{ev}
Fix $\gamma,\eps>0$ and a length bound. For sufficiently large $L$, if
nonzero integers $y_i$ sum to zero with no nonempty proper zero subsum
and $\prod_i b(y_i)\le L^\gamma$, then
$\htq(y_i/y_j)\le L^{\gamma+\eps}$ for every pair.
\end{lem}
\begin{proof}
Divide by the gcd of all the $y_i$, obtaining $z_i$, and set
$Y=\max|z_i|$. Since $b$ is multiplicative,
$\prod_ib(z_i)\le\prod_ib(y_i)\le L^\gamma$. A violating pair forces
$Y>L^{\gamma+\eps}$, and then
$\prod_i b(z_i)<Y^{\gamma/(\gamma+\eps)}$. By input (a) with exponent
$1-\eps'=\gamma/(\gamma+\eps)$, only finitely many such primitive
tuples exist for each length. This contradicts unbounded $Y$. For two
summands $y_1/y_2=-1$. This use of input~(a) gives no effective
threshold on $L$.
\end{proof}

\section{Gaps and the product formula}\label{engine-sec}
Every value estimate in Parts~\ref{partone}--\ref{partthree} ends in
the same way. An auxiliary series has a gap in its Taylor coefficients,
the algebraic number formed by the coefficients before the gap is
small at the places where the series is evaluated, and the product
formula compares this smallness with the size of the same number at the
other places.

Let $E$ be a number field. For a place $v$ of $E$ lying over the place
$p(v)$ of $\Q$ (with $\Q_\infty=\mathbb R$), let $|\cdot|_v$ extend the
standard absolute value of $\Q_{p(v)}$ and put
$n_v=[E_v:\Q_{p(v)}]/[E:\Q]$. Then $\sum_{v\mid p}n_v=1$ for every
place $p$ of $\Q$, and
\begin{equation}\label{productformula}
 \sum_v n_v\log|x|_v=0\qquad(x\in E^\times).
\end{equation}
For $\alpha\in E^\times$ the contracting places are those with
$|\alpha|_v<1$.

\subsection{A gap over a set of places}

\begin{lem}[A Taylor gap at several places]\label{gaplemma}
Let $\alpha\in E^\times$ and let $\Sigma$ be a nonempty set of places
of $E$ with $\lambda_v=\log|\alpha|_v^{-1}>0$ for $v\in\Sigma$. Let
$Z(z)=\sum_{n\ge0}z_nz^n$ with $z_n\in E$, and let $k\ge0$ and $G\ge1$
be integers with $z_n=0$ for $k<n<k+G$. Put
\[
 \delta=\sum_{n=0}^{k}z_n\alpha^{n-k}\in E .
\]
\begin{enumerate}
\item Suppose that $C\ge0$ and, for $v\in\Sigma$, $B_v\ge1$ satisfy
$|z_n|_v\le B_v(2+n)^C$ for all $n\ge k+G$. Then $Z$ converges at
$\alpha$ in $E_v$ for $v\in\Sigma$, and
\[
 \bigl|\alpha^{-k}Z(\alpha)-\delta\bigr|_v
 \le c_vB_v\bigl((2+k)(1+G)\bigr)^Ce^{-\lambda_vG},
\]
where $c_v=\sup_{j\ge0}(1+j)^Ce^{-\lambda_vj}$ at finite $v$ and
$c_v=\sum_{j\ge0}(1+j)^Ce^{-\lambda_vj}$ at infinite $v$.
\item If $\delta\ne0$, then
\[
 \sum_{v\in\Sigma}n_v\log|\delta|_v^{-1}
 \le\sum_{v\notin\Sigma}n_v\log^+|\delta|_v .
\]
\end{enumerate}
\end{lem}
\begin{proof}
For $v\in\Sigma$ we have
$\alpha^{-k}Z(\alpha)-\delta=\sum_{j\ge0}z_{k+G+j}\alpha^{G+j}$.
Since $2+k+G+j\le(2+k)(1+G)(1+j)$, the term of index $j$ has modulus
at most $B_v((2+k)(1+G))^C(1+j)^Ce^{-\lambda_v(G+j)}$. Sum these bounds
at an infinite place and take their maximum at a finite place. This
proves the first assertion. The second is \eqref{productformula} for
$\delta$, with $\log|\delta|_v\le\log^+|\delta|_v$ outside $\Sigma$.
\end{proof}

At finite $v$ the maximum of $(1+x)^Ce^{-\lambda_vx}$ on $x\ge0$ gives
$\log c_v\le C\log^+(C/\lambda_v)$, with $c_v=1$ when $C\le\lambda_v$. At
infinite $v$, comparison of $(1+j)^Ce^{-\lambda_vj/2}$ with its maximum
gives
$\log c_v\le C\log^+(2C/\lambda_v)+\lambda_v/2-\log(1-e^{-\lambda_v/2})$.
In Sections~\ref{pointsec} and~\ref{bandsec} the exponent $C$ is fixed
before the scale, so $\log c_v=O(1)$; in Section~\ref{sparsesec} it is
$O(d)$ with $d=m^{o(1)}$, so $\log c_v=m^{o(1)}$.

\paragraph{Two special cases.}
\begin{itemize}
\item \emph{One place, lower bound.} If $\Sigma=\{v\}$, $z_k\ne0$
and $z_n=0$ for $n<k$, then $\delta=z_k$, and the second assertion gives
$\log|z_k|_v\ge-n_v^{-1}\sum_{w\ne v}n_w\log^+|z_k|_w$. When the
bound in the first assertion is at most $|z_k|_v/2$, it follows that
$|Z(\alpha)|_v\ge|\alpha|_v^k|z_k|_v/2$.
\item \emph{All contracting places, vanishing.} If $|Z(\alpha)|_v$ is
small at every $v\in\Sigma$, then so is $|\delta|_v$. When
$\sum_{v\in\Sigma}n_v\log|\delta|_v^{-1}$ exceeds
$\sum_{v\notin\Sigma}n_v\log^+|\delta|_v$, the second assertion forces
$\delta=0$.
\end{itemize}

\subsection{The four arguments compared}
In Lemma~\ref{transfer} and Part~III an order estimate locates the
leading coefficient. In Section~\ref{thinsec} it helps establish the
rank of the weighted packet sums. Let $\mathcal C_*$ be the first
packet with nonzero sum and $k_*=\max\mathcal C_*$. Earlier packets
can have zero sum even when some of their coefficients are nonzero.
In Part~II the partial sum may vanish, and its vanishing lowers the
degree of the proposed relation. In Part~IV the corresponding
nonvanishing question concerns a single auxiliary function at many
preimages.
\begin{center}\small
\begin{tabular}{@{}p{.05\linewidth}>{\raggedright\arraybackslash}p{.22\linewidth}p{.15\linewidth}p{.48\linewidth}@{}}
\toprule
Part & $\delta$ & $\Sigma$ & The gap, and the bound outside $\Sigma$\\ \midrule
I & first nonzero coefficient & one place $v$ &
Lemma~\ref{transfer} uses shifts separated by a strict cover, a
common prime or phases. The auxiliary polynomial has coefficients of absolute
value at most $\exp(\rho G)$.\\
I & $\displaystyle\sum_{n\in\mathcal C_*}z_n\alpha^{n-k_*}$ &
one place $v$ &
Lemma~\ref{thintransfer} uses separated packets and
Proposition~\ref{thinrank}. The packet diameter and the same bound on
auxiliary coefficients control the height of the normalized sum.\\
II & prefix before a window & all contracting
places & Lemma~\ref{prefixlemma}: the filter of Section~\ref{filters} makes the gap; only
nonnegative powers of $\alpha^{-1}$ occur, so the bound outside $\Sigma$ is logarithmic\\
III & first nonzero coefficient & one place $v$ &
Theorem~\ref{sp:t}: all exponents lie in $m\Z$; coefficients of size $\exp(\eps m)$ by
counting\\
IV & --- & --- & Theorem~B is not an instance: Jensen's formula averages
over many prescribed zeros instead of using one gap\\ \bottomrule
\end{tabular}
\end{center}

\part{Specialization at a prescribed place}\label{partone}
\section{Order of contact for a fixed list}\label{ordersec}

The auxiliary polynomial in Section~\ref{pointsec} is chosen before
we know which Taylor coefficient will be its first nonzero one.
A bound linear in its degree in $z$ lets us protect an entire interval
of possible indices. Rotating by a root of unity of order $p^n$
removes the terms whose dilation is divisible by $p^n$. The increments
that remain need not all be rational. We first separate the subspace
where they are rational, then use independent rotated copies on the
other part.

Write $w=\operatorname{ord}_0 P(z,\mathbf f(z))$, with $w=\infty$ for
the zero series. We fix the list and the degree $d$ in its entries
before letting the degree in $z$ grow.

\begin{thm}[Order of contact]
Fix a list\label{fixedorder} $\mathbf f$ of functions $F_B$ whose classes in $\mathcal Q_S$
are independent. For each $d\ge0$ there is $C_d$ such that
\[
  \operatorname{ord}_0 P(z,\mathbf f(z))\le C_d(H+1)
\]
for every $H\ge0$ and every nonzero $P\in K[z,\mathbf U]$ of $z$-degree
at most $H$ and total $\mathbf U$-degree at most $d$. The constant $C_d$
depends only on $S$, on the chosen representatives $B$ of the list,
including their polynomial parts, and on $d$; it does not depend on $H$
or on the coefficients of $P$.
\end{thm}

The empty list and $d=0$ give the elementary bound $H$.

Since the estimate is uniform over the coefficients of $P$, it
applies to the particular polynomial selected by divisibility
in Section~\ref{pointsec}. The proof uses the description of rational functions in
Section~\ref{normal}. We first treat the classes fixed by rotations
of prime power order. Their increments are rational, which allows us
to eliminate the variables of largest growth. For the other classes,
differences of suitably chosen rotations reduce the number of primes
in the denominator. The degree of a rational function below is the
larger of its reduced numerator and denominator degrees.

\paragraph{Structure of the proof.} The table lists the dependencies
in the proof of Theorem~\ref{fixedorder} beyond Section~\ref{normal}.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Statement & Content & Uses\\
\midrule
Section~\ref{rotinv} & (F1)--(F3) on increments and on $I_p$ & Lemma~\ref{seed}\\
Lemma~\ref{edgedetection} & a coefficient near the edge of the support & slopes of Section~\ref{detect}\\
Lemma~\ref{polecheck} & poles of a rational increment & Lemma~\ref{seed}\\
Lemma~\ref{incrementtests} & increments at positive slope & Lemmas~\ref{edgedetection}, \ref{polecheck}\\
Lemma~\ref{onestepfixed} & one elimination step on $I_p$ & Lemma~\ref{incrementtests} if $\sigma>0$\\
Proposition~\ref{fixedspace} & Theorem~\ref{fixedorder} on $I_p$ & Lemma~\ref{onestepfixed}\\
Lemma~\ref{stab} & unions of subspaces stabilize & none\\
Lemma~\ref{rotcopies} & independent rotated copies & Lemma~\ref{stab}\\
Lemma~\ref{simelim} & simultaneous elimination & none\\
Lemma~\ref{rotatedelim} & orders after rotation & Lemma~\ref{simelim}\\
Theorem~\ref{fixedorder} & induction on $|T|$ & Proposition~\ref{fixedspace}, Lemmas~\ref{rotcopies}, \ref{rotatedelim}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Rotation invariants}\label{rotinv}

Let $T\subset S$ be the set of variables allowed in reduced denominators.
Numerators and seed conductors may still use all of $S$. Write $\mathcal Q_T$
for this subspace of classes. Fix $p\in T$, put $T'=T\setminus\{p\}$,
put $\Gamma_n=\mu_{p^n}$, and let $\Gamma=\bigcup_{n\ge1}\Gamma_n$ act by
$g_\xi f(z)=f(\xi z)$. Write $\Delta_\xi=g_\xi-1$.
By the rationality criterion of Section~\ref{normal}, the zero class
consists precisely of rational functions in this family. The
$X_p$-section of index $a$ of a symbol collects its terms of
operator index $(a,\mathbf b)$, that is, of dilations $s$ with
$\nu_p(s)=a$. Let $I_p\subset\mathcal Q_T$ be the subspace of classes
fixed by $\Gamma$. We use three facts.
\begin{enumerate}\renewcommand{\labelenumi}{(F\arabic{enumi})}
\item $\Delta_\xi\mathcal Q_T\subset\mathcal Q_{T'}$ for $\xi\in\Gamma$,
and $\mathcal Q_{T'}$ is stable under $\Gamma$. For $\xi^{p^n}=1$ only the
sections of index $a<n$ contribute to the increment, and the reduced
denominators of a filtered section divide products of twists
$D_0(\lambda X)$, $\lambda$ a vector of roots of unity, of the
restrictions $D_0=D|_{X_p=0}$ of the given reduced denominators $D$.
\item $I_p$ consists precisely of the classes whose every $X_p$-section
is polynomial in the remaining variables. Equivalently, each reduced
denominator, normalized at the origin, restricts to $1$ at $X_p=0$.
\item $I_p\cap\mathcal Q_{T'}=0$.
\end{enumerate}

\emph{Proof of~(F1).} For $\xi^{p^n}=1$ only sections of operator index
$a=\nu_p(s)<n$ can change, since $\xi^s=1$ when $p^n\mid s$. Each such
section is rational in the remaining variables, with denominators
involving only $T'$. Indeed, write $N/D=\sum_a C_a X_p^a$ and
$D=\sum_i D_i X_p^i$, so $D_0=D|_{X_p=0}$. The recurrence
$D_0 C_a=N_a-\sum_{1\le i\le a}D_iC_{a-i}$ puts $D_0^{a+1}C_a$ in the
polynomial ring. The residue of the remaining dilation modulo $p^n$ is
periodic in each exponent. Split the other exponents into residue
classes modulo the respective orders of the primes in
$(\Z/p^n\Z)^\times$. On a residue box $b_j\equiv t_j\bmod e_j$ the
projector on the remaining variables is
\[
 \prod_{j\ne p}\left(\frac1{e_j}\sum_{\omega^{e_j}=1}
            \omega^{-t_j}[X_j\mapsto\omega X_j]\right),
\]
a finite linear combination of substitutions $X_j\mapsto\lambda_jX_j$
by roots of unity in $K$. So no new denominator variable occurs, and
only twists of $D_0$ occur in the denominator of a filtered section.
On a given part the seed $\Theta(t)$ is replaced by
$\Theta(\xi^s t)-\Theta(t)$ with a constant phase. For $\iota$ this is
a scalar multiple of $\iota$. For a dense seed the positive
coefficients are powers times periodic functions of period dividing
the product of its conductor and $p^n$. The character expansion uses
only primes of $S$, and each extra dilation multiplies the filtered
section by a monomial. Fourier filtering and the seed expansion in
Lemma~\ref{seed} therefore show that $\Delta_\xi\mathcal Q_T\subset
\mathcal Q_{T'}$. For a class of $\mathcal Q_{T'}$ the restrictions
$D_0$ are the denominators themselves, so its increments have
denominators in $T'$, and $g_\xi=1+\Delta_\xi$ preserves
$\mathcal Q_{T'}$.

\emph{Proof of~(F2).} If every section is polynomial, the sections of
index $a<n$ of the increment are finite sums of dilated seeds, so each
increment is rational. Conversely let $\pi_n$ average over
$\mu_{p^n}$. For $a<n$ it kills the $\iota$ term and moves a term of
$\Theta_{k,\chi}$ to index $n$ with factor $(p^k\chi(p))^{n-a}$, by
retaining only multiples of $p^n$ in the power series, so $1-\pi_n$
preserves every operator section below $n$. The factor is zero if $p$
divides the conductor. For an invariant class
$(1-\pi_n)F=-p^{-n}\sum_{\xi\in\mu_{p^n}}\Delta_\xi F$ is rational and
hence has only polynomial entries by the rationality criterion. Taking
$n>a$ proves that the section of index $a$ is polynomial.

For the second description, if the normalized reduced denominator $D$
restricts to $1$ at $X_p=0$, then $D=1-X_pD'$ with $D'$ polynomial, and
the geometric expansion of $1/D$ has polynomial $X_p$-sections.
Conversely, polynomial $X_p$-sections give finite support below every
bound for the weight $a\mapsto a_p$. The lowest-weight part of $D$ is
$D_0$, and the \hyperref[minweight]{minimum-weight argument} makes it
constant, hence equal to $1$.

\emph{Proof of~(F3).} A vector with denominators in $T'$ has only
finitely many $X_p$-sections. If its class is fixed, these sections are
polynomial by~(F2), so the vector is polynomial and its class is zero.

For example, for $G$ of \eqref{pas} and $p=2$, the $a$th section is
$(1-X_3)^{-a-1}$, whereas for the symbol $1/((1-X_2)(1-X_3))$ all
sections are $(1-X_3)^{-1}$. In both examples the variable $X_2$
disappears from the denominator.

\subsection{Detecting a section at the largest growth rate}\label{detect}

We first prove the theorem for classes in the fixed space.
\begin{prop}[The subspace fixed by rotations]\label{fixedspace}
Let $p\in T$. The bound of Theorem~\ref{fixedorder} holds for every list
whose classes are independent and lie in $I_p$, with $C_d$ depending only
on $S$, the representatives of the list and $d$.
\end{prop}
The proof occupies the rest of this subsection and the next. Write an operator
index as $(a,\mathbf b)$ with first variable $X_p$, and put
$L(\mathbf b)=\sum_{j\ne p}b_j\log j$. For the denominators of the
list take the largest slope
\[
 \sigma=\max L(\mathbf b)/a,\qquad \beta=p\exp(\sigma),
\]
over nonconstant denominator monomials. They all have $a>0$.
A nonzero class has a nonconstant denominator in at least one entry.
There are only finitely many reduced denominators up to normalization,
since each divides a fixed common denominator. The largest slope of
a product is the larger of the two slopes, by multiplication of the
leading forms for $L(\mathbf b)-\sigma a$. Combinations of smaller
slope therefore form a subspace, including zero: a sum uses a
denominator dividing the product, and no factor of a smaller-slope
product can have larger slope. Choose a basis $\mathbf y$ of
it and complete with $\mathbf f_*$, so every nonzero combination of
$\mathbf f_*$ has slope $\sigma$. Repeating
on the smaller space terminates by dimension. A constant change of basis preserves
the desired estimate.

Two maximizing pairs $(a,\mathbf b),(a',\mathbf b')$ give
$\prod_{j\ne p}j^{a'b_j}=\prod_{j\ne p}j^{ab'_j}$.
Unique factorization gives $\mathbf b/a=\mathbf b'/a'$.
Call this vector $\mathbf v$. On the support of any entry we have
the \emph{support estimate}
\begin{equation*}\tag{SE}\label{supportest}
 \|\mathbf b-a\mathbf v\|\ll 1+\sigma a-L(\mathbf b)+C
\end{equation*}
with a fixed sufficiently large $C$. Indeed, write
$\operatorname{dist}(a,\mathbf b)=\|\mathbf b-a\mathbf v\|$ and
$\operatorname{def}(a,\mathbf b)=\sigma a-L(\mathbf b)$. The defect is
linear and the distance is subadditive. On each nonconstant
denominator monomial the defect is nonnegative, and it vanishes only
on the maximizing monomials, where $\mathbf b=a\mathbf v$ and the
distance vanishes too. As there are finitely many such monomials, some
$\kappa$ satisfies $\operatorname{dist}\le\kappa\operatorname{def}$
on all of them. The expansion $1/D=\sum_{k\ge0}(1-D)^k$ of a reduced
denominator, normalized by $D(0)=1$, has its support in the sums of
such monomials. Hence $\operatorname{dist}\le\kappa\operatorname{def}$
on the support of $1/D$. A numerator translates the support by
finitely many vectors, which changes distance and defect by bounded
amounts, and this gives~\eqref{supportest}. At fixed $a$, the slice where
$\lfloor C+\sigma a-L(\mathbf b)\rfloor=j$ has $O((1+j)^{|S|})$
terms of dilation at most $e^{C+1}\beta^a e^{-j}$. Summing first on $j$
and then on $a<n$ shows that the increments for $\xi\in\mu_{p^n}$
have degrees $O(\beta^n)$, since each dilated rational seed costs $O(s)$.
If $\mathbf y$ is nonempty, repeat this count for its own largest
slope $\sigma_0<\sigma$ and its own maximizing direction. It gives
degrees $O(\beta_0^n)$ for the slow increments, where
$\beta_0=p\exp(\sigma_0)<\beta$. For an empty slow list take any $1<\beta_0<\beta$.
The same estimates hold for the common denominator and all cleared
numerators in either list, by taking a product of the finitely many
reduced denominators. These denominators are units at zero. In
particular every index $(a,\mathbf b)$ in the support with bounded
$n-a$ and bounded defect $\sigma a-L(\mathbf b)$ lies within bounded
distance of $(n,n\mathbf v)$.

We first locate a nonzero coefficient in the operator variables.
The passage to poles in the variable $z$ comes later.

\begin{lem}[Detection near an extreme ray]\label{edgedetection}
There are integers $J,n_0\ge1$, depending only on $p$ and on the list
$\mathbf f_*$, such that for every $n\ge n_0$ every nonzero combination of
$\mathbf f_*$ has an operator coefficient different from zero at some index
$(a,\mathbf b)$ with
\[
 n-J\le a<n,\qquad \|\mathbf b-n\mathbf v\|\le J .
\]
\end{lem}
\begin{proof}
The entries of all combinations have reduced denominators dividing a
fixed common denominator, hence finitely many up to normalization, and
numerators of degree bounded in terms of the list. All bounds below
depend only on these finitely many denominators and on that degree
bound, not on the combination.
Choose a reduced entry $N/D$ attaining the slope, put $x=X_p$ and
denote the remaining variables by $Y$. By taking the resultant in
$x$ we have
\[
 A N+C D=R(Y)\ne0
\]
with polynomial coefficients of uniformly bounded degrees, since
$N,D$ are coprime over $K(Y)$ and the Sylvester matrix and its
cofactors have bounded size and entry degrees. For $N$ independent
of $x$ take $A=1,C=0,R=N$.

Give $x^aY^{\mathbf b}$ weight $L(\mathbf b)-\sigma a$.
The weight-zero part of $D$ has the form $D_e(x^{v_0}Y^{\mathbf u})$
where $(v_0,\mathbf u)$ is the primitive integral generator of the
maximum ray, $D_e(0)=1$ and $m=\deg D_e>0$. This includes $(1,\mathbf0)$
at slope zero. The top part of $R$ is a single monomial
$rY^{\mathbf e}$, by unique factorization of integers.
In the identity
\[
 A(N/D)+C=R/D
\]
the part on the right of that same weight is exactly
$rY^{\mathbf e}/D_e(x^{v_0}Y^{\mathbf u})$: the geometric expansion in
$x$ is finite at each $x$-degree, and every use of a term of $D$
off the ray strictly lowers the weight. For $\ell v_0>\deg_x C$ we get
\[
 [x^{\ell v_0}Y^{\mathbf e+\ell\mathbf u}]\big(A(N/D)\big)
   =r[T^\ell](1/D_e(T)).
\]
No run of $m$ consecutive coefficients of $1/D_e$ can vanish,
since its recurrence would then make it polynomial. The $mv_0$
consecutive integers $n-mv_0,\ldots,n-1$ contain exactly $m$ multiples
$\ell v_0$, for $m$ consecutive values of $\ell$; this holds whether or
not $v_0$ divides $n$. For large $n$
we can therefore choose $\ell$ with $1\le n-\ell v_0\le mv_0$ for which
the displayed coefficient is nonzero. Subtract from
$(\ell v_0,\mathbf e+\ell\mathbf u)$ the exponent of a contributing
monomial of $A$ to obtain an occupied index of $N/D$. Its distance
from $(n,n\mathbf v)$ is uniformly bounded, since
$\mathbf u=v_0\mathbf v$, the denominator choices are finite and the
degrees of $A,C,R$ are uniformly bounded. If $c$ bounds $\deg_xC$ for
all combinations and $m,v_0$ are maximal over the finitely many
denominators, then $n_0=c+(m+1)v_0+1$ is admissible.
\end{proof}

\begin{principle}[Reading a rational increment]\label{polecheck}
Let $R(0)=0$ be rational with finite poles only at roots of unity.
Take an alphabet containing the prime divisors of the orders of
the poles and of all positive exponents of the polynomial part at
infinity. In the unique finite seed expansion of Lemma~\ref{seed},
each nonzero $\Theta_{k,\chi}$-term of dilation $s$
requires a pole whose order as a root of unity is divisible by $s$.
The $\iota$-terms are exactly the positive-degree monomials of the
polynomial part at infinity.
\end{principle}
\begin{proof}
Normalize each partial fraction by subtracting its value at zero.
At a root $\omega$ of order $b$, a term in $(1-z/\omega)^{-k}$
has coefficient at $n>0$ equal to
$\binom{n+k-1}{k-1}\omega^{-n}$. On the stratum $(n,b)=d$ write
$n=dy$. Expand in characters on the units modulo $b/d$, as in
Lemma~\ref{seed}. For a primitive conductor $f\mid b/d$ the extra
exclusions use squarefree $l\mid b/d$ prime to $f$, so the
dilations are $dl\mid b$. No finite prefix was changed at positive
indices, because $\Theta_{0,\chi}$ has numerator degree at most its period
over one minus the corresponding power of $z$, and applying
$z\,d/dz$ preserves boundedness at infinity. The remaining
positive powers of $z$ give the stated $\iota$-terms. If two finite
seed expansions of $R$ use alphabets $S_1$ and $S_2$ and finite sets of
seeds, both are expansions over $S_1\cup S_2$ with the union of the seed
sets. By the injectivity in Lemma~\ref{seed} over $S_1\cup S_2$ they
coincide term by term, so the restrictions just proved hold for every
finite seed expansion.
\end{proof}

The pole test applies to the poles remaining after addition.
Even at a fixed $p$-level several dilations can cancel. For example,
take $q\ne p$ prime and $s=(pq)^a$, and recall $\Theta_{0,1}(z)=z/(1-z)$. The terms of
$p$-level $a$ in $(1-qV_q)(1-V_pV_q)^{-1}\Theta_{0,1}$ give
$\Theta_{0,1}(z^s)-q\Theta_{0,1}(z^{qs})$. At every $\omega^s=1$ the two principal
parts in $z/\omega-1$ have opposite coefficients $-1/s$ and $1/s$.
For elimination we shall compare the full principal parts on a fibre.

\begin{lem}[Increments at positive slope]\label{incrementtests}
Suppose $\sigma>0$. There is a $\delta>0$ such that for all
sufficiently large $n$ and every $\xi$ of order $p^n$, an identity
\[
  \sum_{i>0} A_i(z)\Delta_\xi f_{*,i}=A_0(z),
  \qquad A_i\in K[z],\quad \deg A_i<\delta \beta^n\quad(i\ge0),
\]
forces all $A_i$ to vanish.
\end{lem}
\begin{proof}
Truncate each $f_{*,i}$ to the operator indices $a<n$, keeping
whole seeds at those indices. This is a finite sum by invariance
and has the same increments under $\mu_{p^n}$ as $f_{*,i}$. Take
integers $J\ge1$ as in Lemma~\ref{edgedetection} (using the maximum
norm) and $c\ge0$ bounding all conductor valuations.

Let $\mathcal I_n$ list the triples $(s,k,\chi)$ for which
$\Theta_{k,\chi}(z^s)$ occurs in at least one truncation. For a root
of unity $\omega$ write $o(\omega)$ for its order. After rotation
by $\tau$, every term with a pole at $\omega$ has its triple in
\[
 \mathcal C_n(\omega,\tau)=
 \{(s,k,\chi)\in\mathcal I_n:
       o(\tau\omega)\mid s\,\operatorname{cond}(\chi)\}.
\]
Indeed the periodic formula for $\Theta_{0,\chi}$ gives this restriction,
and applying $z\,d/dz$ introduces no new finite poles. For an
increment we use both $\tau=1$ and $\tau=\xi$.

Suppose such an identity holds with some $A_i\ne0$ for $i>0$.
Write $P_+=\{j\ne p:v_j>0\}$, where $j$ ranges over $S$.
Set
\[
 m_j=\lceil nv_j-J\rceil\quad(j\in P_+),\qquad
 Q=\prod_{j\in P_+} j^{m_j}.
\]
Every index detected by Lemma~\ref{edgedetection} has dilation
divisible by $Q$. We shall exclude such indices for each constant
row $([z^k]A_i)_{i>0}$ separately.

We choose $\delta$ independently of the coefficients of the $A_i$.
In step~1 the support bound, $J$ and $c$ determine $J'$ and $\rho$.
The resulting lower bound $\rho\beta^n$ controls the size of the
fibres in step~2. In step~3 we use the same $\rho$ to obtain $J''$
and $\rho'$ from the support estimate. Thus we can fix
$0<\delta<\min(\rho/2,\rho')$ before testing any identity at large $n$.

\emph{1. Location of the contributors.}
Take $C_1\ge0$ such that $L(\mathbf b)\le \sigma a+C_1$ on the
support, and put $C_2=(J+c)\sum_{j\in P_+}\log j$.
If $Q\mid o(\omega)$, every triple in either candidate set has
$b_j\ge m_j-c$ for every $j\in P_+$, since rotation preserves
the prime-to-$p$ part of the order. The same inequalities hold
for an $\iota$-term of exponent divisible by $Q$. Thus
\[
 n\sigma-C_2\le L(\mathbf b)\le \sigma a+C_1 .
\]
Choose an integer $J'\ge J$ with $\sigma J'\ge C_1+C_2$.
Every such contributor has $a\ge n-J'$ and hence dilation
divisible by
\[
 s_*=p^{n-J'}\prod_{j\in P_+} j^{m_j-c-1}
 \ \ge\ \rho \beta^n,\qquad
 \rho=p^{-J'}\prod_{j\in P_+}j^{-J-c-1}.
\]
For large $n$ all exponents in $s_*$ are nonnegative. We take
$\delta<\rho/2$, with one further restriction in step~3.

\emph{2. Principal parts on a fibre.}
Let $\zeta$ have order divisible by $Q$ and put $w=\zeta^{s_*}$.
The fibre over $w$ consists of $s_*$ distinct points $\zeta\eta$,
$\eta^{s_*}=1$. The loss of one power at each $j\in P_+$ in $s_*$
ensures that the $j$-part of the order of $\eta$ is strictly less
than that of $\zeta$, so all orders on the fibre are divisible
by $Q$. So are the orders of the rotated points $\tau\zeta\eta$,
since $\tau$ has $p$-power order and $p\nmid Q$.
The candidate sets are therefore the same throughout the fibre, for
$\tau=1$ and for $\tau=\xi$. Indeed let $(s,k,\chi)\in\mathcal I_n$ and
$e=s\operatorname{cond}(\chi)$. If $s_*\mid s$ then
$(\tau\zeta\eta)^e=(\tau\zeta)^e$, so the triple belongs to
$\mathcal C_n(\zeta\eta,\tau)$ exactly when it belongs to
$\mathcal C_n(\zeta,\tau)$. If $s_*\nmid s$, step~1, applied at each
point of the fibre, shows that the triple belongs to no candidate set
there. All those summands are
rational functions of $z^{s_*}$, with argument
$\tau^s(z^{s_*})^{s/s_*}$. The other summands are regular throughout.

Use $u=z^{s_*}-w$ as local parameter at each point of the fibre.
The principal parts of the increments have the form
$\sum_{\nu=1}^m c_{i,\nu}u^{-\nu}$ with the same coefficients at
every point. Here $m$ is the maximum actual pole multiplicity after
addition, and we may skip a regular fibre. Put
$D_\nu(z)=\sum_{i>0} c_{i,\nu}A_i(z)$. The identity implies that
$\sum_\nu D_\nu(z)u^{-\nu}$ is regular on the fibre. Multiplying
by $u^m$ and evaluating gives $s_*$ distinct zeros of $D_m$.
Since $\deg D_m<\delta \beta^n<s_*$, we have $D_m=0$ identically.
This removes its entire term, including all lower polar
coefficients arising from variation of $A_i$ on the local branch.
Descending gives $D_\nu=0$ for every $\nu$. To recover the constant
rows, put $F_k=\sum_{i>0}([z^k]A_i)f_{*,i}$ for each $k$. The
coefficient of $u^{-\nu}$ in $\Delta_\xi F_k$ is
$\sum_{i>0}([z^k]A_i)c_{i,\nu}=[z^k]D_\nu=0$. Thus every
$\Delta_\xi F_k$ is regular at every root of unity whose order
is divisible by $Q$.

\emph{3. Exclusion of polynomial terms.}
An $\iota$-term of exponent $s$ divisible by $Q$ has $s\ge s_*$.
To control possible interference, consider all $\iota$-exponents
$s'=p^a\prod_{j\ne p}j^{b_j}\ge s_*/2$ in the truncations.
They satisfy
\[
 (n-a)\log \beta+\sigma a-L(\mathbf b)
     =\log(\beta^n/s')\le\log(2/\rho).
\]
Since $a<n$ and $\sigma a-L(\mathbf b)\ge-C_1$, both $n-a$
and the defect are bounded above. The support
estimate~\eqref{supportest} therefore gives a fixed integer $J''$ such
that $a\ge n-J''$ and $b_j\ge nv_j-J''$ for $j\in P_+$.
All these exponents are multiples of
\[
 p^{n-J''}\prod_{j\in P_+}j^{\lceil nv_j-J''\rceil}
 \ \ge\ \rho' \beta^n,\qquad \rho'=p^{-J''}\prod_{j\in P_+}j^{-J''}.
\]
Take also $\delta<\rho'$. The intervals $[s',s'+\delta \beta^n)$ for
distinct such exponents are disjoint. Exponents below $s_*/2$
cannot reach $s$ after multiplication by any $A_i$.
Dense seeds are bounded at infinity, so their products with $A_i$
have polynomial parts of degree $<\delta \beta^n$, as does $A_0$.
Comparing the polynomial parts at infinity in the interval
$[s,s+\delta \beta^n)$ now shows that each constant row gives an
increment with zero coefficient at $s$ in its polynomial part.

Fix a coefficient vector just obtained and denote the corresponding
constant combination, truncated at $a<n$, by $F$. It has the same
increment as the full combination, since the omitted terms are fixed.
The preceding exclusions concern $\Delta_\xi F$. To transfer them
to the sections of $F$, use the identity
\[
 (1-\pi_n)F=-\frac1{p^n}\sum_{h=1}^{p^n-1}
       \sum_{k=0}^{h-1}g_\xi^k\Delta_\xi F .
\]
Rotating by a $p$-power root preserves the prime-to-$p$ part of
every pole order. As $p\nmid Q$, a pole excluded by the divisibility
test cannot appear in this sum. Rotation also only rescales each
polynomial monomial. Lemma~\ref{polecheck} now excludes all
dilations divisible by $Q$ from $(1-\pi_n)F$. But $\pi_n$ kills
the $\iota$-terms below $n$ and moves any surviving dense terms there
to section $n$. Thus the sections below $n$ agree for $F$ and $(1-\pi_n)F$.
Every index detected in Lemma~\ref{edgedetection} has dilation
divisible by $Q$. This is a contradiction for any nonzero vector.
\end{proof}

\subsection{Elimination on the fixed space}
Call the variables attached to $\mathbf f_*$ \emph{fast}.
Their total degree in a monomial is its fast degree. We eliminate
their leading monomial first, allowing the degrees in the variables
of smaller slope to increase. The number of eliminations must be
bounded independently of $H$.

\begin{principle}[One elimination step]\label{onestepfixed}
Let $X$ denote the fast variables and $Y$ the slow ones. Suppose
$P\in K[z,Y,X]$ has $z$-degree at most $h$, total degree at most $D$
in $(Y,X)$ and positive degree in $X$. There is a nonzero polynomial
$P'$ with strictly smaller leading $X$-monomial in graded lexicographic
order, of $z$-degree at most $C_D(h+1)$ and tuple degree at most $2D$,
such that
\[
 \operatorname{ord}_0 P'(z,\mathbf y,\mathbf f_*)
 \ \ge\ \operatorname{ord}_0 P(z,\mathbf y,\mathbf f_*).
\]
Here $C_D$ depends only on the list and $D$.
\end{principle}
\begin{proof}
Write $a=a(z,Y)$ for the leading coefficient in $X$. Set
$n=\lceil\log_\beta(h+1)\rceil+c_D$, where $c_D$ is a sufficiently large
integer depending only on the list and $D$. For $\xi\in\mu_{p^n}$
let $g$ act by
\[
 gP=P(\xi z,Y+\Delta_\xi\mathbf y,X+\Delta_\xi\mathbf f_*),
 \qquad R_\xi=a\,gP-(ga)P .
\]
This substitution is an automorphism of $K(z,Y)[X]$, with inverse
given by the inverse rotation and its increments. It acts on the
coefficient field by the substitution $g_0$ in $(z,Y)$ alone.
Translation of an $X$-monomial produces only its divisors. Thus
$gP$ has the same leading monomial as $P$, with coefficient $g_0a$.

\emph{Cancellation of the leading monomial.}
If $R_\xi\ne0$, its leading $X$-monomial is strictly smaller.
Take a common denominator $E$ for all increments in $g$
as in Section~\ref{detect}, using~\eqref{supportest}. Then $P'=E^D R_\xi$ is a polynomial
of tuple degree at most $2D$ and $z$-degree at most
$2h+O_D(\beta^n)=O_D(h+1)$. Under evaluation at $\mathbf y,\mathbf f_*$,
$gP$ gives the original series at $\xi z$, of unchanged order.
Both multipliers $a$ and $ga$ evaluate to germs regular at zero,
and $E(0)\ne0$. This gives the required order inequality.

\emph{Excluding invariance.}
Suppose $R_\xi=0$ for every $\xi\in\mu_{p^n}$. Write
$P/a=\Pi_m+\Pi_{m-1}+\cdots$ in homogeneous fast degrees, $m>0$.
Invariance of $P/a$ gives in the two highest degrees
\[
 g_0\Pi_m=\Pi_m,\qquad
 g_0\Pi_{m-1}+\sum_i g_0(\partial_{X_i}\Pi_m)\,\Delta_\xi f_{*,i}
 = \Pi_{m-1}.
\]
Indeed $g$ acts on a form $\Pi$ of fast degree $k$ by applying $g_0$
to its coefficients and substituting $X_i+\Delta_\xi f_{*,i}$ for
$X_i$, where the increments lie in $K(z)$ by~(F2). Since $g_0$ acts on
coefficients only, it commutes with each $\partial_{X_i}$, and
Taylor's formula gives
\[
 g\Pi=g_0\Pi+\sum_i g_0(\partial_{X_i}\Pi)\,\Delta_\xi f_{*,i}
   +(\text{terms of fast degree}<k-1).
\]
Applying this to each $\Pi_k$ and comparing the parts of fast degrees
$m$ and $m-1$ of $g(P/a)=P/a$ gives the two identities. The first identity fixes
the coefficients of all derivatives of $\Pi_m$. In characteristic
zero some derivative is nonzero. Choose one monomial $X^{\mathbf k}$ of
degree $m-1$ occurring in such a derivative and put
\[
 A_i=[X^{\mathbf k}]\partial_{X_i}\Pi_m,\qquad c=[X^{\mathbf k}]\Pi_{m-1}.
\]
This choice is independent of $\xi$. For every rotation under
consideration,
\[
 \sum_i A_i\Delta_\xi f_{*,i}=c-g_0c,\qquad
 g_0A_i=A_i,\qquad (A_i)_i\ne0 .
\]
Write $A_i=a_i/a$ and $c=b/a$, where $a_i,b\in K[z,Y]$ have
$z$-degree at most $h$ and $Y$-degree at most $D$.

For positive slope choose $\xi$ of exact order $p^n$.
Let $E_0$ be a common denominator of the \emph{slow} increments only.
Multiplication by $a(g_0a)E_0^D$ gives
\[
 \sum_i a_i(E_0^Dg_0a)\Delta_\xi f_{*,i}
       =b(E_0^Dg_0a)-a(E_0^Dg_0b).
\]
All displayed polynomial coefficients have $z$-degree at most
$2h+O_D(\beta_0^n)$. Extract the coefficient of a $Y$-monomial
occurring in some nonzero $a_i(E_0^Dg_0a)$. This contradicts
Lemma~\ref{incrementtests}, since
$(h+1)\beta^{-n}\le \beta^{-c_D}$ and $(\beta_0/\beta)^n\le(\beta_0/\beta)^{c_D}$
make every degree strictly below $\delta \beta^n$.

At slope zero there are no slow variables and $\beta=p$. The rational
functions $A_i,c$ have degree at most $h<p^n$. An invariant Laurent
series has only exponents divisible by $p^n$, so no $A_i$ has a pole
at zero. If $A_i-A_i(0)$ were nonzero, its order would exceed its
degree. Thus the $A_i$ are constants. Since the same $c$ works
for every $\xi$,
\[
 U=c+\sum_i A_i f_{*,i}
\]
is also invariant. A pole at zero would have order at most $h$, so
$U$ is regular there. Independence of the classes and
Lemma~\ref{ratcriterion} exclude a constant $U$.
Hence $\operatorname{ord}_0(U-U(0))\ge p^n$.

Fix a common denominator $D_*$ of the symbols of $\mathbf f_*$
with $D_*(0)=1$. The operator $D_*(V)$ preserves the first
term of $U-U(0)$ since every dilation other than the identity raises
its order. The result is rational of degree at most $C(h+1)$
with $C$ depending only on the list. Indeed the $D_*(V)f_{*,i}$
are fixed rational functions and $D_*(V)c$ is a fixed sum of
dilates $V_s c$ of degrees at most $sh$. This gives
$p^{c_D}(h+1)\le p^n\le C(h+1)$, impossible for $p^{c_D}>C$.
\end{proof}

At entry to a slope with $r$ fast variables and tuple degree bound
$d'$, take $N=\binom{r+d'}r$ and apply Lemma~\ref{onestepfixed} at the
$k$th step with $D=2^{k-1}d'$. Replacing $C_D$ by $\max_{D'\le D}C_{D'}$
we may assume $C_D$ nondecreasing, so every step uses $C_{2^Nd'}$; put
$D=2^Nd'$. Graded lexicographic descent
never increases the degree in $X$, even when the degree in $Y$
increases. There are only $N$ possible leading $X$-monomials,
including $1$, so there are at most $N$ drops.
By Lemma~\ref{onestepfixed} the tuple degree is at most $D$ on exit,
and the $z$-degree plus one has increased by a factor at most
$(C_D+1)^N$. Iterating over the finite filtration fixes the final
constant before the height and polynomial are chosen.
The final polynomial in $z$ is nonzero and of degree $O_d(H+1)$.
Its order at zero is at most its degree and, by the order inequality of
Lemma~\ref{onestepfixed} at each step, at least the order of the original
series. This proves Proposition~\ref{fixedspace}.

\paragraph{An example.} Let $S=\{2,3\}$, $p=2$, and let $f(0)=0$ and
$f-V_2f-V_2V_3f=z$. Its symbol is $(1-X_2-X_2X_3)^{-1}$ on $\iota$,
with coefficient $\binom ab$ at $X_2^aX_3^b$, so
$f=\sum_{0\le b\le a}\binom ab z^{2^a3^b}$. The denominator restricts to
$1$ at $X_2=0$, so the class of $f$ lies in $I_2$ by~(F2). The
monomials $X_2$ and $X_2X_3$ have slopes $0$ and $\log3$, so
$\sigma=\log3$, $\beta=6$ and $\mathbf v=(1)$. On the support
$\{0\le b\le a\}$ the distance is $a-b$ and the defect is $(a-b)\log3$,
so the constant in the proof of~\eqref{supportest} is $\kappa=1/\log3$. In
Lemma~\ref{edgedetection} the weight-zero part is $D_e(T)=1-T$ with
$T=X_2X_3$, so $m=v_0=1$. For $\xi$ of order $2^n$,
\[
 \Delta_\xi f=\sum_{0\le b\le a<n}\binom ab\big(\xi^{2^a3^b}-1\big)z^{2^a3^b}
\]
is a polynomial of degree $6^{n-1}$ whose leading coefficient
$\xi^{6^{n-1}}-1$ sits at the index $(n-1,n-1)$ near $(n,n\mathbf v)$, as
in Lemma~\ref{edgedetection}. Since the seed is $\iota$, all increments
are polynomials, and only step~3 of Lemma~\ref{incrementtests} is
needed. Here it is immediate with $\delta=1/6$: if
$A_1\Delta_\xi f=A_0$ and $\deg A_i<6^{n-1}$, then $A_1=0$, since
otherwise the left side has degree at least $6^{n-1}$. For $P=X-c(z)$ with $\deg c\le h$, take the step of
Lemma~\ref{onestepfixed} with $n$ least such that $6^{n-1}>h$. It gives
$R_\xi=\Delta_\xi f-c(\xi z)+c(z)$, a nonzero polynomial of degree
$6^{n-1}$, whose order at zero is at least that of $f-c$. Hence
$\operatorname{ord}_0(f-c)\le6^{n-1}<6(h+1)$.

\subsection{Independence under rotations and descent}

The descent requires rotations fixed independently of the height
parameter $H$. We make this choice before introducing the polynomial.

\begin{lem}[Stabilization of unions of subspaces]\label{stab}
In a fixed finite-dimensional vector space over an infinite
field, a decreasing sequence of finite unions of linear subspaces
stabilizes. Each union has a unique irredundant presentation by
its maximal subspaces.
\end{lem}
\begin{proof}
A subspace contained in a finite union of subspaces lies in one
of them. Otherwise it would be covered by finitely many proper
subspaces, each annihilated there by a nonzero linear form.
The product of these forms cannot vanish everywhere over an
infinite field. This proves the assertion about maximal subspaces.

For stabilization, induct on the dimension of the ambient space.
The assertion is immediate in dimension zero. If any union is
proper, write it as a finite union of proper subspaces and intersect
the subsequent terms of the sequence with each of them. These
finitely many sequences stabilize by induction and recover the
original sequence by taking their union.
\end{proof}

\begin{lem}[Independent rotations]\label{rotcopies}
Let $V$ be a finite-dimensional subspace of $\mathcal Q_T/I_p$. For any
$k\ge1$ there are $g_1=1,g_2,\ldots,g_k\in\Gamma$ for which the
sum of the subspaces $g_i V$ is direct.
\end{lem}
\begin{proof}
\emph{Finite-dimensional invariant subspaces.}
In $\mathcal Q_T$ there is no eigenvector with nontrivial character
$\lambda$ of $\Gamma$. Such a $\lambda$ has infinite image, because
$\Gamma$ is divisible. For an eigenvector $v\ne0$, its
dilates $V_m v$, $m\in\sm$, have characters $\lambda^m$, since
$g_\xi V_m=V_m g_{\xi^m}$. These dilates are nonzero. A reduced
denominator with nonzero constant term is coprime to the monomial
representing $V_m$, so multiplication by it cannot remove that
denominator. Also $\lambda^m=\lambda^{m'}$ for $m\ne m'$ would
force the image into the roots of $t^{|m-m'|}=1$. Eigenvectors
of distinct characters are linearly independent, since any
finite list of distinct characters remains distinct on some
$\mu_{p^n}$, where one may use a generator. Yet if
$D=\sum_m d_m X^{a(m)}$ clears the entries of $v$, with
$s(a(m))=m$ and $d_1\ne0$, then
$\sum_m d_m V_m v=0$ in $\mathcal Q_T$, a contradiction.

In $\mathcal Q_T/I_p$ a fixed vector would lift to a fixed class, since its
displacement under a group element is fixed and the element has
finite order. For an eigenvector with nontrivial character $\lambda$,
take a lift $v$ and choose $g$ with $\lambda(g)\ne1$. Then
$(g-1)v$ is nonzero and is an eigenvector upstairs, since $g-1$
kills $I_p$ and commutes with every rotation. The quotient
therefore has no eigenvectors at all. On a finite-dimensional invariant
subspace the rotations would be commuting diagonalizable maps
by their finite orders. Simultaneous diagonalization therefore
excludes any such nonzero subspace.

\emph{Restriction to a fixed dual space.}
For finite-dimensional $V,W$ in the quotient put $U=V+W$,
$U_n=\langle\Gamma_n U\rangle$.
Choose a generator $g_n$ of $\Gamma_n$. For each eigenvalue $c$
of $g_n$ on $U_n$ set
\[
 L_{n,c}=\{\ell|_U:\ell\in U_n^*,\ \ell\circ g_n=c\ell\},
 \qquad \mathcal L_n=\bigcup_c L_{n,c}\subset U^* .
\]
An eigenform at level $n+1$ restricts to an eigenform or zero on
$U_n$, because $g_n$ is a power of $g_{n+1}$, so the finite
unions $\mathcal L_n$ decrease in the fixed space $U^*$. We can
assume $V\ne0$. By Lemma~\ref{stab}, for some $n_0$ all
$\mathcal L_n$ with $n\ge n_0$ have the same maximal subspaces
$M_1,\ldots,M_h$. At each such level choose $c_j(n)$ with
$M_j=L_{n,c_j(n)}$. The subspaces are now fixed, but $c_j(n)$ may still vary with $n$.

Suppose $v\in V$ satisfies $g_nv\in W$ at such a level.
For every $\ell\in L_{n,c}$ we have $\ell(g_nv)=c\ell(v)$,
since both arguments lie in $U$. Call $c$ active if the projection
of $v$ onto the corresponding eigenspace in $U_n$ is nonzero.
Each active $c$ is detected by some $\ell\in L_{n,c}$ with
$\ell(v)\ne0$, by extending a form on that eigenspace by zero
on the others. Choose $M_j$ containing $L_{n,c}$. The restriction
$\ell$ also extends to an eigenform for $c_j(n)$. Both extensions
agree at $v$ and $g_nv$, giving $c=\ell(g_nv)/\ell(v)=c_j(n)$.
Thus there are at most $h$ active eigenvalues.

\emph{A common level for all vectors.}
In $V$ consider the sets
\[
 Z_n=\{v\in V:\dim\langle \Gamma_n v\rangle\le h\}.
\]
The dimension is the number of active eigenvalues: each
eigenprojection is a polynomial in $g_n$ by interpolation, and
the translates lie in the span of the projected vectors. So
$Z_n$ is the union, over all choices of at most $h$ eigenspaces
in $U_n$, of $V$ intersected with their sum. The sets $Z_n$
decrease by nesting of the groups and stabilize by
Lemma~\ref{stab}, this time in $V$. Their intersection is zero. Otherwise
the nested orbit spans of a nonzero vector would have union of
dimension at most $h$, invariant under all of $\Gamma$.

Choose $n_1\ge n_0$ after this second stabilization. For every
$n\ge n_1$ we have $V\cap g_n^{-1}W\subset Z_n=\{0\}$, so
$g_nV\cap W=0$ uniformly in the vector.
Starting with the identity and taking $W$ to span the previously
chosen copies gives the required direct sum.
\end{proof}

\begin{principle}[Simultaneous elimination]\label{simelim}
Let $Y$ have length $a$ and let $X_1,\ldots,X_k$ be disjoint blocks of
length $r>0$, with $t=a+r$, $k=2t$. Suppose $P_i\in K[z,Y,X_i]$ has
positive degree in $X_i$, degree at most $d$ in $(Y,X_i)$ and degree
at most $h$ in $z$. There exist nonzero polynomials $D(z,Y)$ and
$B(z,Z_2,\ldots,Z_k)$ such that
\[
  D(z,Y)B(z,X_2-X_1,\ldots,X_k-X_1)\in(P_1,\ldots,P_k).
\]
Put $L=r(k-1)$ and $l=2kL^2d^3$. Both degrees in $z$ are at
most $klh$, and both degrees in the remaining variables are at most $kld$.
\end{principle}
\begin{proof}
A common linear change over $K$ makes each $P_i$ of degree
$m_i=\deg_{X_i}P_i$ in the last variable $u_i$ of its block. Indeed
the product of the top forms over $K(z,Y)$ is nonzero and $K$ is
infinite. The leading coefficients $c_i$ lie in $K[z,Y]$.

Expand the monomials of degree at most $l$ in the differences and
reduce each $u_i^{m_i}$ by $P_i$ over $K(z,Y)$. Total block degree
does not increase and the sum of the $u_i$-exponents drops at each
step. Hence $D=(\prod_i c_i)^l$ clears both remainders and quotients.
Padding each reduction path by its unused factors shows that the
degrees in $Y,z$ are at most $kld,klh$.

Put $R=k(r-1)$ and $H=klh$. Expand the cleared remainders in
$Y$ and the block variables. There are $\binom{l+L}L$ columns and
at most $d^k(kld+1)^a\binom{l+R}R$ rows over $K[z]$, since the
$R$ unrestricted block variables have total degree at most $l$.
As $L-R=t+a$, the ratio is at least
\[
  \frac{(l/L)^{t+a}}{d^{2t}(2kld)^a}=(2kLd)^r\ge4 .
\]
Replace each column by its $H+1$ multiples by $1,z,\ldots,z^H$.
Reading coefficients over $K$ costs at most $2H+1$ rows per old
row. Thus a nontrivial dependence remains, even if $h=0$.
Its coefficients give $B\ne0$, since the original difference
monomials with the indicated powers of $z$ are distinct. The cleared
division identities give the ideal membership with the same $D$.
Undoing the linear change preserves the bounds.
\end{proof}

\begin{lem}[Elimination after rotation]\label{rotatedelim}
Keep $a,r,t,k,d,L,l$ as in Lemma~\ref{simelim}. Let $\mathbf y,\mathbf x$
be tuples in $K[[z]]$ of lengths $a,r$ and let $\xi_1=1,\ldots,\xi_k$
be roots of unity. Suppose that for each $i$
\[
 \mathbf y(\xi_i z)-\mathbf y(z)=A_i(z)/Q_i(z),\qquad Q_i(0)\ne0,
\]
where the entries of $A_i$ and the common denominator $Q_i$ have
degree at most $b_0$. Put $\mathbf u_i=\mathbf x(\xi_i z)-\mathbf x(z)$.
For $U\in K[z,Y,X]$ of positive $X$-degree, $z$-degree at most $h$
and tuple degree at most $d$, there are nonzero polynomials $D,B$
of $z$-degree at most $kl(h+db_0)$ and tuple degree at most $kld$
such that
\[
 \ord_0 U(z,\mathbf y,\mathbf x)
 \le \ord_0 D(z,\mathbf y)+\ord_0 B(z,\mathbf u_2,\ldots,\mathbf u_k).
\]
\end{lem}
\begin{proof}
Apply Lemma~\ref{simelim} to the polynomials
\[
 P_i(z,Y,X_i)=Q_i(z)^d U(\xi_i z,Y+A_i(z)/Q_i(z),X_i).
\]
Translation is invertible over $K(z)$, so each $P_i$ retains positive
block degree. Its $z$-degree is at most $h+db_0$. At $Y=\mathbf y(z)$,
$X_i=\mathbf x(\xi_i z)$ each $P_i$ has the order of the original
series, since $Q_i$ is a unit. Every element of their ideal has
at least that order after evaluation. Apply this to the product
$DB$ in Lemma~\ref{simelim}, including the case of infinite order.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{fixedorder}]
Induct on $|T|$. With $T$ empty all classes are zero. Choose a basis
$\mathbf y$ for the intersection of our span with $I_p$, of length
$a$, and complete it by $\mathbf x$ of length $r$. The case of a
polynomial in $\mathbf y$ alone is Proposition~\ref{fixedspace}. Otherwise choose
$2(a+r)$ independent rotated copies of $\mathbf x$ modulo $I_p$,
including the identity, by Lemma~\ref{rotcopies} applied to the span
$V$ of $\mathbf x$ modulo $I_p$ with $k=2(a+r)$. The rotations are
fixed independently of $H$, so the rational increments of $\mathbf y$
have a fixed degree bound after taking common denominators, all units
at zero. Lemma~\ref{rotatedelim} bounds the order by the sum of two
orders. The first factor is a polynomial
in $z$ and $\mathbf y$ of $z$-degree $O_d(H+1)$ and $\mathbf y$-degree
$O_d(1)$, so its order is $O_d(H+1)$ by Proposition~\ref{fixedspace}. The differences in the second have
denominators in $T\setminus\{p\}$ and are independent modulo rational
functions by projection onto each copy other than the first modulo
$I_p$. Induction therefore gives the same bound for the second
factor. The degree bounds are uniform for the fixed list and $d$,
and no evaluated leading coefficient has been divided out.
\end{proof}

\paragraph{The functional rank.}
We can now prove Theorem~\ref{main}(a). A nonzero relation over
$K(z)$ on a basis of classes would, after clearing denominators,
contradict Theorem~\ref{fixedorder} at its own degree. The same is
true over $\C(z)$. For fixed partial degrees the Taylor
equations for the coefficients of a relation have entries in $K$
and finitely many columns. Finitely many rows span the row space.
A nonzero complex solution would therefore give one over $K$.
For the original list the \hyperref[affine]{affine lemma} gives
both the rank and the ideal of relations over either field.
It remains to show that evaluation introduces no further relations
in the cases under consideration.

\section{From a gap to a bound at one place}\label{pointsec}
Lemma~\ref{transfer} bounds a value from below at one scale;
Section~\ref{localpart} then controls how large that scale must be.
The auxiliary is a polynomial in a truncated list, and its first
nonzero Taylor coefficient is unknown when its monomials are chosen.
Theorem~\ref{fixedorder} locates that coefficient in a known range,
and the construction protects every index of the range by a gap.

\subsection{A common set of shifts}\label{shiftsec}
If the class rank is zero, every entry is rational. The values
belong to $K$ and the coordinate equations generate the whole ideal.
Fix a class basis from the list, of length $t>0$, and retain only
its functions $\mathbf f$. For integers $M\to\infty$ put $G=M^2$,
$s_0=|S|+2$. We use scales $H$ with $\log H\asymp M$.
For a fixed $J>1$ write $B=H/M^{s_0}$ and let $\mathcal N$ consist of all positive
integers up to $JH$ divisible by a supported dilation $s\ge B$.
In particular one must keep all eligible multiples for the dense
seeds. Write $\mathcal T_d$ for sums of at most $d$ members of
$\mathcal N$, allowing repetitions and the empty sum.

\smallskip\noindent\emph{Divisibility count.} For $t$ variables
put $D_j=\binom{t+j}{t}$. A multiple of a fixed polynomial of degree
$u$ has $D_{d-u}$ free coefficients in degree at most $d$. Thus the
fraction of conditions left to impose is
\begin{equation*}
 \delta_{t,d,u}=1-\frac{D_{d-u}}{D_d}
 =1-\prod_{j=1}^t\left(1-\frac{u}{d+j}\right)
 \le\frac{tu}{d}\qquad(d\ge u\ge1).
\end{equation*}

\begin{principle}[Short multiples]\label{shortmultiple}
Let $E$ be a number field of degree $e$ and let $R\in E[\mathbf Y]$
have degree $u$, where $\mathbf Y$ has $t$ entries and $1\le u\le d$. Let $P$ range over polynomials with $N$ prescribed
monomials and integer coefficients in $[0,\exp A]$. Let $V$ range
over $E[\mathbf Y]$ of degree at most $d-u$, each coefficient having
integer coordinates in $[0,\exp B']$ in a fixed basis of $E$ over
$\Q$. Let $\Psi$ be a linear map on the coefficient vectors of $P$
with values in $E[\mathbf Y]$ of degree at most $d$.
Suppose $A,B'>0$ and $\eta\ge0$, and write $\#\{\Psi(P)-RV\}$ for the
number of distinct values of $\Psi(P)-RV$ as $P$ and $V$ range as
above. If
\[
 \log\#\{\Psi(P)-RV\}\le e(B'+\eta)D_d,\qquad
 AN>eD_d(B'\delta_{t,d,u}+\eta),
\]
then some nonzero integer polynomial on the same monomials, with
coefficients of absolute value at most $\exp A$, has image divisible
by $R$.
\end{principle}
\begin{proof}
The logarithm of the number of pairs is at least $AN+eB'D_{d-u}$.
The two inequalities give a collision. Subtraction gives the desired
polynomial, since multiplication by $R$ is injective.
\end{proof}

\subsection{The estimate at one scale}
Fix a number field $E$ containing $\alpha\ne0$ and the data of the
list, write $e=[E:\Q]$, and fix an embedding at a place $v$ with
$\lambda=-\log|\alpha|_v>0$. Absolute values are normalized as in
Section~\ref{engine-sec}. Write $\xi=\mathbf f(\alpha)$ in this
embedding. For a polynomial $R$ over the ring of integers of $E$, put
$\ell(R)=\log(2+\max_{\sigma,\nu}|\sigma R_\nu|)$, using its coefficients
and all complex embeddings. Choose $0<e\rho<\lambda/2$.

\begin{lem}[Specialization from separated shifts]\label{transfer}
There is a constant $C$ depending only on the list, field and point,
and in particular not on $\rho$, $d$, $J$ or $c_0$, with the following
property. Fix integers $d\ge u\ge1$, a number
$J>4(C_d+1)$ with $C_d$ from Theorem~\ref{fixedorder}, and $c_0>0$.
Suppose there is a set $\mathcal E\subset[0,H]\cap\Z$ with
\begin{equation}\label{shifts}
 |\mathcal E|\ge c_0H/G,\qquad
 |a-b|>G\quad(a\ne b,\quad a,b\in\mathcal E+\mathcal T_d),
\end{equation}
and suppose that
\begin{equation}\label{margin}
       m=\rho c_0-e(C+2)\delta_{t,d,u}>0 .
\end{equation}
There are $K_1,K_2>0$ such that at every sufficiently large such
scale and for every nonzero $R\in\mathcal O_E[\mathbf Y]$ of degree
at most $u$ with $H\ge K_1 \ell(R)$ one has
\[
                        |R(\xi)|_v\ge\exp(-K_2H).
\]
The threshold and the two constants may depend on $d,J,c_0$ and
the fixed data, but are independent of $R$.
\end{lem}
\begin{proof}
In \eqref{margin} the saving from the permitted shifts is compared
with the proportion of conditions needed for divisibility; with $c_0$
fixed, only the latter tends to zero as $d$ grows. For a constant
polynomial Lemma~\ref{gaplemma}(2) with $\Sigma=\{v\}$ suffices. Otherwise
write $r=\deg R$. We shall use cofactor degree $d-r$, so the fraction
of conditions is $\delta_{t,d,r}\le\delta_{t,d,u}$.

\smallskip\noindent\emph{Truncation and height bounds.}\phantomsection\label{transfertrunc}
Delete all complete terms of dilation $s<B$, writing
$\mathbf f^\circ=\mathbf f-\boldsymbol\tau(z)$.
There are $O(M^{|S|})$ such dilations. A common denominator for this
rational prefix is a unit at zero and is nonzero at $\alpha$.
Its degree and the cleared numerator degrees are $O(H/M^2)$.
The evaluated prefix has a common integral denominator and a bound on the cleared
house, both with logarithms $O(H/M^2)$. Indeed one term at $s$ costs
$O(s+\log(2+s))$ by clearing powers of a fixed denominator of $\alpha$
and inverting each nonzero algebraic integer by its norm. The
geometric expansion in Section~\ref{normal} applies in every embedding, clearing
a fixed integer to power $O(1+\log s)$ for the operator coefficient.

Let $a_\alpha$ be a positive integer with $a_\alpha\alpha$ integral, put
$c_\alpha=\log a_\alpha+\max_\varsigma\log^+|\varsigma\alpha|$, the
maximum over the complex embeddings $\varsigma$ of $E$.
Choose a positive integer $Q_\tau$ clearing the evaluated prefix
as above. Put $h=\lfloor H\rfloor$ and fix an integer $d'\ge1$.
For integers $0\le j\le H$ and $|\nu|\le d'$, the positive integer
$Q=a_\alpha^h Q_\tau^{d'}$ clears every coefficient of
$\alpha^j(\mathbf Y-\boldsymbol\tau(\alpha))^\nu$.
Indeed $a_\alpha^h\alpha^j=a_\alpha^{h-j}(a_\alpha\alpha)^j$ is
an algebraic integer of house at most $\exp(c_\alpha h)\le\exp(c_\alpha H)$.
Let $h_\tau\ge1$ bound the houses of the cleared entries
$Q_\tau\tau_l(\alpha)$. For $\nu'\le\nu$ coordinatewise, the coefficient
of $\mathbf Y^{\nu'}$ in $(\mathbf Y-\boldsymbol\tau(\alpha))^\nu$ is
$\prod_l\binom{\nu_l}{\nu'_l}(-\tau_l(\alpha))^{\nu_l-\nu'_l}$.
After multiplication by $Q_\tau^{d'}$ it is an algebraic integer
of house at most $2^{d'}Q_\tau^{d'}h_\tau^{d'}$.
By the bounds for the prefix just proved,
$\log Q$ and the logarithms of all these cleared houses are at most
$c_\alpha H+O(d'H/M^2)+O(d')$, hence at most $(c_\alpha+1)H$ for fixed
$d'$ and large $H$. Thus $C=c_\alpha+1$ serves as the constant $C$
below; it depends only on $\alpha$ and $E$. This proof uses $d'=d$,
and Section~\ref{thinsec} uses $d'=2d$.

For every nonzero $P(z,\mathbf Y)$ over $K$ of degrees $\le H,d$, substitute
$\mathbf Y-\boldsymbol\tau(z)$ and clear to power $d$. This is an
invertible translation over $K(z)$ followed by a multiplication by a
unit at zero. The $z$-degree becomes at most $H+o_d(H)$. Consequently, by Theorem~\ref{fixedorder},
\begin{equation}\label{actualorder}
 w=\operatorname{ord}_0 P(z,\mathbf f^\circ(z))<(J-1)H.
\end{equation}

\smallskip\noindent\emph{Construction of the auxiliary polynomial.}\phantomsection\label{transferaux}
Restrict $P$ to monomials $z^j\mathbf Y^\nu$ with $j\in\mathcal E$,
$|\nu|\le d$. By the truncation step with $d'=d$, a single positive
integer $Q$ clears all coefficients
of $\alpha^j(\mathbf Y-\boldsymbol\tau(\alpha))^\nu$, and
both $Q$ and their cleared houses are $\le\exp(CH)$ with $C=c_\alpha+1$,
independent of $d$ and $J$, for large enough $H$ at fixed $d,J$.
Apply the \hyperref[shortmultiple]{short multiples lemma} with
\[
 \Psi(P)=QP(\alpha,\mathbf Y-\boldsymbol\tau(\alpha)),\qquad
 N=|\mathcal E|D_d,\quad A=\rho G,\quad B'=(C+2)H.
\]
Use an integral basis of $E$. In the difference $\Psi(P)-RV$ the
first term has coefficient houses at most $N\exp(CH+\rho G)$.
The second term has houses at most $\exp(B'+\ell(R)+O_d(1))$ by
convolution. All these coefficients are integral. The inverse
embedding matrix bounds their basis coordinates, giving the first
count of the lemma with $\eta=\ell(R)+o_{d,J}(H)$, uniformly in $R$.
For the second count divide by $HD_d$. The left side is at least
$\rho c_0$, while the right side is at most
\[
 e(C+2)\delta_{t,d,u}+e \ell(R)/H+o_{d,J}(1).
\]
Take $K_1$ with $e/K_1<m/2$. Subtracting the colliding pairs gives
a nonzero $P$, and a cofactor $V$ of log house $O_{d,J}(H)$, with
\[
 QP(\alpha,\mathbf Y-\boldsymbol\tau(\alpha))=R(\mathbf Y)V(\mathbf Y).
\]
Thus $U(z)=P(z,\mathbf f^\circ(z))$ satisfies
$QU(\alpha)=R(\xi)V(\xi)$.

\smallskip\noindent\emph{The first coefficient and the tail.}\phantomsection\label{transfertail}
Write $U(z)=\sum_{n\ge w}u_nz^n$ with $u_w\ne0$.
Through degree $JH$, the support after collection is contained in
$\mathcal E+\mathcal T_d$. By \eqref{actualorder} and $G<H$,
the next $G$ coefficients after $u_w$ vanish. The ordinary
convolution of at most $d$ factors and the bounds of
Section~\ref{normal} give a common integer denominator of size
$H^{O_{d,J}(1)}$ through degree $JH$ and a cleared log house at
most $\rho G+O_{d,J}(\log H)$. Moreover $|u_n|_v\le B_v(2+n)^{O_{d,J}(1)}$
for all $n$, with $B_v=H^{O_{d,J}(1)}\exp(\rho G)$ at infinite $v$ and
$B_v=H^{O_{d,J}(1)}$ at finite $v$, since the coefficients of $P$ are
integers and each truncated seed sum satisfies the polynomial bounds of
Section~\ref{normal}.

Apply Lemma~\ref{gaplemma} with $\Sigma=\{v\}$, $Z=U$, $k=w$ and gap
$G+1$, so that $\delta=u_w$. Outside $v$ the infinite places cost at
most $\rho G+O_{d,J}(\log H)$ each and the finite places together at
most the logarithm of the denominator. Since $n_v\ge1/e$, and
$\sum_{w'\mid\infty,\,w'\ne v}n_{w'}=1-n_v$ when $v$ is infinite,
\[
 \log |u_w|_v\ge
 \begin{cases}
  -(e-1)\rho G-O_{d,J}(\log H),&v\mid\infty,\\
  -e\rho G-O_{d,J}(\log H),&v\nmid\infty .
 \end{cases}
\]
By the first assertion of the lemma, with $w<JH$,
\[
  \log|\alpha^{-w}U(\alpha)-u_w|_v\le
  -\lambda G+\mathbf1_{v\mid\infty}\rho G+O_{d,J}(\log H).
\]
As $e\rho<\lambda/2$ and $\log H=o(G)$, the first coefficient
dominates. Hence $|U(\alpha)|_v\ge\exp(-O_{d,J}(H))$. Finally
$|Q|_v\ge Q^{-1}$ and $|V(\xi)|_v\le\exp(O_{d,J}(H))$, which proves
the bound.
\end{proof}

\paragraph{How much density is sufficient.}
For each fixed $u$ it suffices to find one pair $d,J$ satisfying
the stated degree restrictions for which \eqref{shifts} holds at
arbitrarily large scales with the margin \eqref{margin}. Indeed,
we can then exceed $K_1\ell(R)$ for every fixed $R$. Any relation
over $K$ would give an integer relation by multiplying the
coefficient conjugates of its polynomial, keeping the variables
fixed, and clearing denominators. Thus the values are algebraically
independent. In particular it suffices that $d\,c_0(d,J)$ be
unbounded among pairs admitting arbitrarily large scales, since
$\delta_{t,d,u}\le tu/d$. Our two constructions give a positive
constant independent of $d,J$.

\subsection{A cover by divisibility conditions}
We begin with a case where one can take $H=\exp M$ for every
sufficiently large integer $M$. The cost of this construction is
read directly from the limiting proportions of the primes in a
dilation.

\begin{thm}[Strict cover criterion]\label{paircones}
For a supported dilation $s>1$ put
$x(s)=(\nu_p(s)\log p/\log s)_{p\in S}$.
Suppose every limit of $x(s)$ as $s\to\infty$ belongs to one of
finitely many regions $x\ge b_i$ (coordinatewise) in the unit
simplex, with $b_i\ge0$, $\|b_i\|_1\le1$ and
\[
                         \sum_{i=1}^k(1-\|b_i\|_1)<1 .
\]
Then \eqref{shifts} holds with $H=\exp M$ for every sufficiently
large integer $M$ after $d,J$ have been fixed. At every algebraic
$0<|\alpha|<1$ in the given complex embedding, the transcendence
degree is the class rank and the relation ideal is generated by
\eqref{ideal} evaluated at $\alpha$.
\end{thm}
The threshold in this construction is ineffective, through
Lemma~\ref{ev}.
\begin{proof}
We may assume positive class rank, so the support is infinite and $k\ge1$.
Shrink each $b_i$ by a factor $1-\kappa$ to $b_i'$ so that
$\delta=1-\sum_i(1-\beta_i)>0$, where $\beta_i=\|b_i'\|_1$.
Put
\[
 D_i=\prod_{p\in S}p^{\lfloor b'_{ip}\log H/\log p\rfloor}
 \asymp H^{\beta_i},\quad
 N_i=\lfloor dJH/D_i\rfloor,
\]
\[
 A=\left\{\sum_i n_iD_i:0\le n_i\le N_i,\ n_i\in\Z\right\}.
\]
By compactness all sufficiently large supported $s$ satisfy
$x(s)\ge(1-\kappa/2)b_i$ for some $i$. Thus for $s\ge B$
some $D_i$ divides $s$, since $\log B/\log H\to1$.
In particular $\mathcal T_d\subset A$.

There is no $r\in A+A-A-A$ with $0<|r|\le G$. Otherwise extract a
minimal relation $\sum_{i\in I}a_iD_i=r$ containing $r$, where
$0<|a_i|\le2N_i$. Put $Y=\max |a_iD_i|=|a_{i_0}D_{i_0}|$. Then
$H^{\min\beta_i}\ll Y\ll_{d,J} H$. Using the notation of
Lemma~\ref{ev} gives
\[
 b(r)\prod_{i\in I}b(a_iD_i)
 \le G\frac{Y}{D_{i_0}}\prod_{i\in I\setminus\{i_0\}}\frac{2dJH}{D_i}
 \ll GY H^{-\delta}\le Y^{1-\delta/2}.
\]
Here $\beta_i\ge\delta>0$, so $H^\delta\ll Y\le 2dJH$.
In particular $GY^{\delta/2}H^{-\delta}=o(1)$ and
$G=o(Y^{\delta/4})$. But $\htq(a_{i_0}D_{i_0}/r)\ge Y/G>Y^{1-\delta/4}$, contradicting that
lemma at scale $Y$ with length bound $k+1$,
$\gamma=1-\delta/2$ and $\eps=\delta/4$.

Now $A+\mathcal T_d-\mathcal T_d$ has size at most $3^k|A|$,
since the coefficient intervals $[-N_i,2N_i]$ can each be covered
by three translates of $[0,N_i]$. Give all integers used below
independent uniform labels in $[0,1]$. Keep $j\in[0,H]\cap\Z$ when
the maximum label on $j+A$ exceeds the maximum on
\[
              \bigcup_{1\le|h|\le G}
                 (j+h+A+\mathcal T_d-\mathcal T_d).
\]
These two sets are disjoint by the separation just proved. The
probability of retention is at least $(1+2G\,3^k)^{-1}$. If
$j+\tau-j'-\tau'=h$ with $0<|h|\le G$ and $\tau,\tau'\in\mathcal T_d$, each
of $j+A,j'+A$ is in the comparison set of the other, precluding
retention of both. For the same retained $j$, two elements
$j+\tau\ne j+\tau'$ differ by $\tau-\tau'\in A-A$, hence by more than $G$. Expectation gives \eqref{shifts} with
$c_0=(1+2\cdot3^k)^{-1}$. The density just proved gives \eqref{margin} on choosing $d$
large and then $J>4(C_d+1)$. Apply Lemma~\ref{transfer} and
\hyperref[affine]{affine elimination}.
\end{proof}

For $b_i=\beta_i e_{p_i}$ the test allows a choice between two
prime shares with $\beta_1+\beta_2>1$. A finite union of rays
$s=ug^j$, with fixed integers $u\ge1$ and $g\ge2$, also qualifies.
Each ray has just one limiting direction,
$(\nu_p(g)\log p/\log g)_{p\in S}$, which can itself serve as an
anchor of cost zero. Hence Theorem~\ref{paircones} alone gives
specialization on any finite union of these rays.

A full two-prime face has no strict cover, since intersecting
each region with that edge gives an interval of length at most
$1-\|b_i\|_1$ in a single coordinate. Theorem~\ref{face} treats
that case by a different argument.

\subsection{Reading a cover from the operators}
Write all nonzero operator entries, across all functions and seeds,
over their least common denominator
$D=\prod_{\ell} f_\ell^{m_\ell}$ in $A=K[X_p:p\in S]$, with numerators
$N_j$ and distinct irreducibles normalized at zero. Assume $D\ne1$.
For a block $B$ of factors put $D_B=\prod_{\ell\in B}f_\ell^{m_\ell}$ and
\[
 b_p(B)=\min_{\ell\in B,\ 0\ne a\in\operatorname{supp} f_\ell}
 \frac{a_p\log p}{\sum_{q\in S}a_q\log q},
 \qquad w(B)=1-\sum_{p\in S}b_p(B).
\]
It suffices to take the nonzero vertices of each Newton polytope,
since normalizing a convex combination gives an average of the
normalized vertices.

\begin{rem}[Covers from partitions]\label{covercost}
Let $\mathcal P$ be a partition of the factors with
$N_j\in(D/D_B:B\in\mathcal P)$ for every $j$. Then each entry is a sum
of fractions with denominators $D_B$, $B\in\mathcal P$. Every monomial
in the expansion of $1/D_B$ is a product of nonzero monomials of the
$f_\ell$ with $\ell\in B$, and its normalized vector of logarithmic
prime shares is a convex combination of theirs. Since the numerators
add only finitely many shifts, all limiting directions of the support
lie in the regions $x\ge b(B)$, $B\in\mathcal P$, and
Theorem~\ref{paircones} applies when $\sum_{B\in\mathcal P}w(B)<1$.
This reduces the test to finitely many partitions, ideal memberships
and real inequalities.
\end{rem}

For distinct primes $p,q,r$ with $r<\min(p,q)$ put $X=X_p,Y=X_q,Z=X_r$
and take $U=1-X(1+Z)$, $V=1-Y(1+Z)$. The two widths $w(\{U\})$ and
$w(\{V\})$ are below $1/2$, so $1/U,1/V$ pass jointly. The fraction
$1/(UV)$ has no strict cover at all, since setting $Z=0$ shows that
its support contains the whole face of $p$ and $q$. Multiplicity
matters in the ideal test. For denominator $U^2V^2$ the numerator
$U+V$ vanishes on the common zero set but does not belong to
$(U^2,V^2)$, as its $X$-derivative at $(1,1,0)$ is $-1$; the numerator
$U^2+V^2$ does belong to that ideal.

\section{Separation for two coprime bases}\label{phasepart}
We use a pair of coprime integers $p,q>1$ to separate shifts even
when the strict cover of Theorem~\ref{paircones} fails. Each summand
may spoil one test. A sum of at most $d$ summands still leaves enough
tests to separate two shifted sums. For Theorem~\ref{face} the two
integers are primes. The greater generality will give
Corollary~\ref{twodirections}. Throughout this section $d$ and $J$
are fixed before $M$ tends to infinity.

The finite trace argument also proves rank preservation on these
supports. Separating individual shifts improves the quantitative
bound available without the subspace theorem. For integer polynomials
of fixed degree the exponent in Theorem~\ref{localbound} grows like
$h^{1+o(1)}$, improving on $h^{1+\eps}$ for each fixed $\eps>0$ in
Theorem~\ref{thin}(c).

Lemma~\ref{score} reduces \eqref{shifts} to the construction of
suitable phases. Lemma~\ref{anglestage} constructs them at one scale,
using the packing estimate of Lemma~\ref{area}.
Section~\ref{twoprimeproof} treats dilations with bounded cofactor,
and Section~\ref{rayscale} adds the rays allowed in
Theorem~\ref{face}(iii). The inequalities between the exponents are
collected at the \hyperref[exponents]{end of the section}.

\subsection{Phase separation with one exception per summand}\label{scoresec}
For a real $x$ write $\|x\|$ for distance to the nearest integer.
A single phase need not be nearly invariant under every shift in
$\mathcal N$. We shall use several phases and allow one exception
for each shift. The exceptional index may vary with the shift.

\begin{lem}[Separation by phases]\label{score}
Let $N=\lceil 10^{10}d^2\log G\rceil$. Suppose phases $\phi_i$,
$1\le i\le N$, satisfy
\[
 \|h\phi_i\|>M^{-40}\ (1\le h\le M^3),\qquad
 \|n\phi_i\|\le JM^{-52}\quad(n\in\mathcal N)
\]
where the second test may fail at one index $i$ for each $n$.
Then \eqref{shifts} holds with $c_0=1/16$ for large $M$.
\end{lem}
\begin{proof}
Averaging a multiplier up to $M^{44}$ against a frequency at
distance greater than $M^{-40}$ from the integers gives an error
$O(M^{-4})$, while the same multiplier enlarges the permitted drift
$JM^{-52}$ to at most $JM^{-8}$. The factor $10^{10}$ in $N$ leaves
room in the binomial tail comparison below.

Choose independently $u_i$ uniform on $\{1,\ldots,M^{44}\}$ and
$v_i$ uniform on $\mathbb R/\Z$. Score $j\in\Z$ by the sum of the
signs of $\cos(2\pi(v_i+ju_i\phi_i))$. At a displacement
$0<|h|\le G$ each pair of signs has correlation $O(M^{-1})$.
Indeed, writing $g(x)=\operatorname{sgn}\cos(2\pi x)$, the average of
their product over $v_i$ is
$\sum_{k\ne0}|\widehat g(k)|^2\exp(2\pi i k h u_i\phi_i)$,
where $|\widehat g(k)|\ll 1/|k|$. For $1\le |k|\le M$ we have
$1\le |kh|\le M^3$, so the normalized geometric sum in $u_i$ is
$O(M^{-4})$ by the first test. The remaining Fourier mass is
$O(M^{-1})$. Since each sign is equally likely to be positive or negative,
each of the four joint probabilities is $(1+O(1/M))/4$, uniformly in $j$ and in $0<|h|\le G$. The
$N$ pairs of signs at $j$ and $j+h$ are independent, since the
$(u_i,v_i)$ are. Hence the joint law of the two sign vectors has
density $(1+O(1/M))^N=1+O(d^2\log M/M)$ with respect to the law of two
independent vectors of fair signs, uniformly in $j$ and $h$. Every
event on the two sign vectors therefore has at most $1+o(1)$ times its
independent probability.

For the sum of $N$ fair signs take the first threshold $z$ on its
parity lattice with upper tail at most $1/(8G)$. Exponential Markov
applied using $\cosh x\le\exp(x^2/2)$ gives
$z\le\sqrt{2N\log(8G)}+2$. Between $z-2d-2$ and $z+500d$ successive
masses have ratio $(N-k)/(N+k+2)\ge1-1/(1000d)$ for large $M$.
Thus for $z-2d-2\le k\le z+2d$ the next $200d$ masses are each
at least half the mass at $k$. The latter is at most $1/(100d)$
of its own tail. At each step of size two the tail therefore retains
a fraction at least $1-1/(100d)$. Starting at $z$ for the upper
bound and at $z-2$ for the lower bound shows that the tails at
$z\pm2d$ lie between $0.9/(8G)$ and $1.1/(8G)$.

Require every angle at a centre and at its neighbours through $G$
to have distance greater than $dJM^{-8}$ from either sign discontinuity.
The probability of failure is $O(NGdJM^{-8})=o(1/G)$. Select a centre if it has this
margin, score at least $z+2d$, and all its nonzero neighbours have
score below $z-2d$. By the two-point estimate and the union bound
the probability is at least
\[
 G^{-1}\left(\frac{0.9}{8}-2(1+o(1))\frac{1.1^2}{64}-o(1)\right)
 >\frac1{16G}.
\]
Translation by any member of $\mathcal T_d$ can change at most $d$
signs at each tested position. Outside the union of the exceptional
indices the angular displacement is at most $dJM^{-8}$, so a
translated centre scores at least $z$ and all its nonzero neighbours
through $G$ score less. Any two distinct translated centres are more
than $G$ apart, including translates of the same centre. Take
expectations on $[0,H]\cap\Z$.
\end{proof}

\subsection{A quantitative triangle-packing estimate}\label{packsec}

To make $\|n\vartheta\|$ small whenever $p^a$ or $q^v$ divides $n$,
we shall take $\vartheta=A_1/p^a=A_2/q^v+1/(p^a q^v)$. The error is
zero in the first case and at most $n/(p^a q^v)$ in the second.
We keep $p^a q^v$ at a common scale while varying $a$.
We need enough well-separated choices of $a$ for which the small
multiples of $\vartheta$ stay away from integers.
In the plane $(a\log p,v\log q)$ each failed test produces a
rational number. We shall enclose all pairs producing the same
rational in one triangle. Distinct rationals give disjoint triangles
of the same orientation. We first bound the area left by their large
members. Averaging over diagonal levels will then supply many
choices at one scale.

Put $\sigma=\log_2 3$, $\beta=\sigma-1$ and $\gamma=2-\sigma$.
A positive triangle has $x\le a,y\le b,w=x+y\ge c$, with leg
$\ell=a+b-c$. A negative triangle reverses these inequalities.
An affine change of coordinates takes the two orientations to the
equilateral triangles of the packing problem studied by Eggleston
\cite{Egg}. For the dimension of the residual set see also
\cite[\S8.4, Fig.~8.4]{Fal}.

The midpoint dissection in Figure~\ref{fig:triangles} explains the
exponent. A negative triangle of leg $R$ splits into a central
positive triangle and three negative triangles of leg $R/2$, and
$3(R/2)^\sigma=R^\sigma$. Split a square of side $R$ along its
falling diagonal and iterate this dissection in the negative half.
If only the positive triangles of leg at least $t=2^{-k}R$ are
retained, the uncovered area is $R^2(3/4)^k/2=R^2(t/R)^\gamma/2$.
Stack $\lceil K_0\rceil$ such squares with $R=W$ to cover the
rectangle in Lemma~\ref{area}. All triangles lie in the prescribed
vertical strip, and the uncovered area in the rectangle is at most
$\lceil K_0\rceil W^2(t/W)^\gamma/2$. Thus $\gamma$ in the lower
bound cannot be decreased.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line join=round]
\begin{scope}[shift={(0,0)}]
\filldraw[draw=ink,fill=ink!9] (0,0)--(3.2,0)--(0,3.2)--cycle;
\filldraw[draw=ink,fill=ink!33] (0,1.6)--(1.6,1.6)--(1.6,0)--cycle;
\node at (.49,.51) {$-$};
\node at (2.12,.51) {$-$};
\node at (.49,2.1) {$-$};
\node at (1.09,1.1) {$+$};
\node[left] at (0,1.6) {$R/2$};
\node[below] at (1.6,0) {$R/2$};
\node[left] at (0,3.2) {$R$};
\node[below] at (3.2,0) {$R$};
\end{scope}
\begin{scope}[shift={(8,1.6)}]
\draw[ink,thin] (-2.45,0)--(2.45,0) node[right] {$w=c$};
\draw[ink] (-2,0)--(0,1.46)--(2,0);
\filldraw[fill=ink!12,draw=ink] (-2,0)--(-1.1,.657)--(1.1,.657)--(2,0)--cycle;
\filldraw[fill=ink!25,draw=ink] (-2,0)--(-1.1,-.657)--(1.1,-.657)--(2,0)--cycle;
\draw[densely dashed] (-1.1,-.657)--(0,-1.46)--(1.1,-.657);
\draw[ink,thick] (-1.46,.394)--(1.46,.394) node[right=7mm] {$w=c+u$};
\draw[ink,thick] (-1.46,-.394)--(1.46,-.394) node[right=7mm] {$w=c-u$};
\draw[->,thick] (0,.34)--(0,-.34);
\draw[densely dotted] (0,-1.6)--(0,1.6) node[above right] {$v=a-b$};
\node[above left] at (0,1.46) {$w=c+\ell$};
\node[below] at (0,-1.46) {$w=c-\ell$};
\end{scope}
\end{tikzpicture}
\caption{Left, the midpoint dissection in $(x,y)$ coordinates.
Right, a positive triangle in $(v,w)=(x-y,x+y)$ coordinates.
For $0<u<\ell$ the upper strip $0<h<u$ reflects to the lower one.
Each pair of horizontal slices has the same radius $\ell-h$.}
\label{fig:triangles}
\end{figure}

\begin{lem}[Uncovered area for disjoint triangles]\label{area}
There are absolute constants $K_0>1$ and $0<\lambda_0<1$ with the
following property. Let $W>0$, $D_0=K_0W$ and $0<t\le W$. Let finitely
many positive triangles with disjoint interiors lie in
$-\lambda_0W\le x\le W$, and retain only those of leg at least $t$.
Then the area $A(t)$ of $[0,W]\times[0,D_0]$ not covered by the
retained triangles satisfies $A(t)\gg WD_0(t/W)^\gamma$, with an
absolute implied constant.
\end{lem}
\begin{proof}
Write $\mathcal R=[0,W]\times[0,D_0]$ and $A=A(t)$. Discard the
retained triangles that meet $\mathcal R$ in area zero. Each remaining
triangle $T_i$ has data $a_i,b_i,c_i$ and leg $\ell_i$, with
$t\le\ell_i\le(1+\lambda_0)W<2W$ because its projection to the
$x$-axis is $[a_i-\ell_i,a_i]$. In the coordinates $(v,w)=(x-y,x+y)$,
where $\dd x\,\dd y=\dd v\,\dd w/2$, the slice of $T_i$ at
$w=c_i+h$ is the interval of centre $a_i-b_i$ and radius $\ell_i-h$.

Fix $u>0$. Reflect the slices of $T_i$ with
$\max(0,u-\ell_i)<h<\min(u,\ell_i)$ from $w=c_i+h$ to $w=c_i-h$,
keeping $v$; call the image $S_i$. Slice by slice this is the
translation by $(-h,-h)$, so $S_i$ lies in the box
$[a_i-\ell_i,a_i]\times[b_i-\ell_i,b_i]$ and in the band
$c_i-u<w<c_i$. Its area is $\ell_iu-u^2/2$ if $u\le\ell_i$,
$(2\ell_i-u)^2/2$ if $\ell_i<u<2\ell_i$, and zero otherwise.

\smallskip\noindent\emph{Disjointness after reflection.}
The sets $S_i$ have disjoint interiors. Suppose that a point $(v,w)$
belongs to the interiors of both $S_i$ and $S_j$, with $i\ne j$.
Write $w=c_i-h_i=c_j-h_j$ and take $c_i\le c_j$. Then $0\le c_j-c_i=h_j-h_i<u-(u-\ell_i)=\ell_i$,
and the two reflected slices overlap. At $w=c_j$ the slices of $T_i$
and $T_j$ have the same centres and radii $\ell_i-h_j+h_i$ and
$\ell_j$, whose sum exceeds that of the reflected radii by $2h_i\ge0$.
So they overlap in an open interval, and since $c_j<c_i+\ell_i$ the
triangle $T_i$ extends above $w=c_j$, so the slices just above $w=c_j$
overlap as well. This contradicts the disjointness of $T_i$ and $T_j$.

\smallskip\noindent\emph{Intersection with an original triangle.}
An interior point of a triangle $T_k$ lying in the interior of $S_i$
is within $u$ of the top $w=a_k+b_k$ of $T_k$. Indeed, let it lie on
$w=c_i-h$ with $0<h<u$, so that $c_k<c_i$. If $a_k+b_k>c_i$, then at
$w=c_i$ the slice of $T_k$ is shorter by $h$ in radius, while the
slice of $T_i$ is longer by $h$ than that of $S_i$. More explicitly,
put $v_j=a_j-b_j$ and $w_j=a_j+b_j$. At the point in question
\[
 |v_i-v_k|<(\ell_i-h)+(w_k-w)=\ell_i+(w_k-c_i).
\]
The right side is the sum of the two radii at $c_i$, both positive
under our supposition. The inequality persists just above $c_i$,
so the interiors of $T_i$ and $T_k$ would meet. Thus
$a_k+b_k\le c_i<w+u$, and the point lies in the tip of $T_k$ above
$w=a_k+b_k-u$, of area at most $\min(u,\ell_k)^2/2$.

Let $E(u)$ be the area of $\bigcup_iS_i$ outside $\mathcal R$.
Inside $\mathcal R$ the union is contained, up to boundaries, in
the uncovered set and the indicated tips. Each tip is counted once
even if several reflected sets meet it. Disjointness therefore gives
$\sum_i|S_i|\le A+E(u)+\sum_k\min(u,\ell_k)^2/2$, that is,
\begin{equation}\label{areareflect}
 \sum_i\ell_i^2\varphi(u/\ell_i)\le A+E(u),\qquad
 \varphi(x)=
 \begin{cases}
 x-x^2 &0<x\le1,\\
 ((2-x)^2-1)/2&1<x<2,\\
 -1/2 & x\ge2 .
 \end{cases}
\end{equation}

Next we bound $E(u)$. Since $S_i$ lies in $x\le a_i\le W$, it can
leave $\mathcal R$ only across the lines $x=0$, $y=0$ or $y=D_0$, and
then $T_i$ crosses the same line: it contains the vertices
$(a_i-\ell_i,b_i)$ and $(a_i,b_i-\ell_i)$ and interior points of
$\mathcal R$. For $r=2W,W,W/2,\dots$ the triangles with
$r/2<\ell_i\le r$ crossing $x=0$ lie in $[-r,r]\times[-r,D_0+r]$ and
have area greater than $r^2/8$. As $r\le2W\le2D_0$, there are
$O(D_0/r)$ of them, and likewise $O(W/r)$ crossing $y=0$ or $y=D_0$.
By the band condition every horizontal or vertical section of $S_i$
has length at most $u$. The part of $S_i$ in $x<0$ projects to an
interval of length at most $\min(r,\lambda_0W)$ on the $x$-axis, and
the parts in $y<0$ or $y>D_0$ project to intervals of length at most
$r$ on the $y$-axis. Since $S_i$ is empty for $u\ge2\ell_i$, only
$r>u/2$ contribute, and
\[
 E(u)\ll u\sum_{r>u/2}\bigl(W+D_0\min(1,\lambda_0W/r)\bigr).
\]
With $\int_0^{2r}u^{-\gamma}\,\dd u=(2r)^\beta/\beta$, and summing
the geometric series on both sides of $r=\lambda_0W$, we get
\begin{equation}\label{areaescape}
 \int_0^{4W}E(u)u^{-1-\gamma}\,\dd u+t^{-\gamma}E(t/2)
 \ll W^{1+\beta}+D_0(\lambda_0W)^\beta .
\end{equation}
For the second term only $r>t/4$ contribute, and $t^\beta\le(4r)^\beta$.

Finally, $\varphi'$ is continuous and $\varphi''$ equals $-2,1,0$ on
$(0,1),(1,2),(2,\infty)$. Two integrations by parts give
\[
 \int_0^\infty \varphi(x)x^{-1-\gamma}\,\dd x
 =\frac{3-2^{2-\gamma}}{\gamma(1-\gamma)(2-\gamma)}=0,
\]
because $2^{2-\gamma}=2^\sigma=3$. Since $\ell_i<2W$ we have $4W/\ell_i>2$, and $\varphi=-1/2$ on
$[2,\infty)$. Hence
\[
 \int_0^{4W}\ell_i^2\varphi(u/\ell_i)u^{-1-\gamma}\,\dd u
 =-\ell_i^{\sigma}\int_{4W/\ell_i}^\infty \varphi(x)x^{-1-\gamma}\,\dd x
 =\frac{\ell_i^2}{2\gamma(4W)^{\gamma}} .
\]
On $[t/2,4W]$ integrate \eqref{areareflect} against $u^{-1-\gamma}$.
On $(0,t/2)$ we have $u/\ell_i<1/2$, so the left side of
\eqref{areareflect} is at most $u\sum_i\ell_i$, while at $u=t/2$ it is
at least $(t/4)\sum_i\ell_i$, since $\varphi(x)\ge x/2$ for $x\le1/2$. Its
integral over $(0,t/2)$ is therefore $\ll t^{-\gamma}(A+E(t/2))$. By
\eqref{areaescape},
\[
 W^{-\gamma}\sum_i\ell_i^2\ll At^{-\gamma}+W^{1+\beta}+D_0(\lambda_0W)^\beta .
\]
If $A\ge WD_0/2$ the lemma holds since $t\le W$. Otherwise the
retained triangles cover area at least $WD_0/2$ in $\mathcal R$, so
$\sum_i\ell_i^2\ge WD_0$. Dividing by $D_0W^\beta$ gives
\[
 1\le C\Bigl(\frac{A}{WD_0(t/W)^\gamma}+\frac1{K_0}+\lambda_0^\beta\Bigr)
\]
with an absolute constant $C$. Taking $K_0\ge4C$ and
$\lambda_0^\beta\le1/(4C)$ we obtain $A\ge WD_0(t/W)^\gamma/(2C)$.
\end{proof}

\subsection{A common denominator scale}\label{angleconstruction}

The following order keeps the density independent of the degree and
allows us to fix the cost of the additional rays before choosing angles.
\begin{center}\small
\begin{tabular}{@{}lp{.79\linewidth}@{}}
\toprule
Stage & Choices made before passing to the next stage\\
\midrule
Transfer & Fix the list, field, $u,e,\lambda,\rho$ and $s_0=|S|+2$.
Use $c_0=1/16$ from Lemma~\ref{score}. Choose $d$ for \eqref{margin},
then $J>4(C_d+1)$.\\
Geometry & $\sigma=\log_2 3$, $\beta=\sigma-1$, $\gamma=1-\beta$.
Fix $K_0$ and $\lambda_0$ by Lemma~\ref{area}.\\
Rays & $C_*=1$, $P_*=100$ without extra rays. Otherwise fix
$f,D,A,n_*,\omega$, then the $F_j$, then $U,C_*,B_*,E_*,P_*$
as in Section~\ref{rayscale}.\\
Angles & Choose $\kappa>P_*+s_0+5$, then $\delta$ small enough for
the band count, using $(f+1)d$ in place of $d$ for extra rays.\\
Scales & For each large $M$ put $G=M^2$,
$N=\lceil10^{10}d^2\log G\rceil$. Choose $m$, hence $H_0=q^m M^{-P_*}$,
then $H$ and the cutoff $B=H/M^{s_0}$.\\
\bottomrule
\end{tabular}
\end{center}
The first test in Lemma~\ref{score} controls small multiples of the
angle. With additional rays, Section~\ref{rayscale} replaces each
selected $\vartheta$ by $l\vartheta$ with $1\le l\le M^{E_*}$.
We choose $C_*$ so that each angle has at least one scale free of
the resonances considered there. The choice of $P_*$ leaves room for
both the multiplier and the change of scale in the second test.
Without extra rays we use $\vartheta$ itself. We keep the products
$p^a q^v$ comparable while spacing the abscissae $a\log p$ far
enough apart for each summand to have at most one exceptional angle.
The inequalities that these choices satisfy are listed, with the
places where they are used, at the \hyperref[exponents]{end of the
section}.

For the chosen $C_*\ge1$ and $P_*\ge100$, call $\vartheta$ admissible if
\begin{equation}\label{initial}
 \|h\vartheta\|>M^{-40C_*}\qquad(1\le h\le M^{3C_*}).
\end{equation}
\begin{principle}[Angles at a common scale]\label{anglestage}
Fix coprime integers $p,q>1$ and constants $d,s_0,C_*,P_*$ as above.
For every sufficiently large integer $M$ put $G=M^2$ and
$N=\lceil10^{10}d^2\log G\rceil$. There is an integer $m$ with
\[
 0\le m\log q-P_*\log M-M\ll(\log M)^{1+1/\beta}
\]
and $2N$ pairs of positive integers $(a,v)$ with
$v=m-\lfloor a\log_q p\rfloor$ such that the inverse of $q^v$
modulo $p^a$, divided by $p^a$, satisfies \eqref{initial}.
The numbers $a\log p$ are $o(M)$ and mutually separated by at least
$10(P_*+s_0+2)\log M$.
\end{principle}
\begin{proof}
Put $Z=\log M$, $t=\kappa Z$ with $\kappa>P_*+s_0+5$.
For positive integers $a,m$ in the ranges below put
$v=m-\lfloor a\log_q p\rfloor$. By coprimality we can take
$A_1,A_2\in\Z$ with
\[
 A_1q^v-A_2p^a=1,\quad 0\le A_1<p^a,\quad
 \vartheta=\frac{A_1}{p^a}=\frac{A_2}{q^v}+\frac1{p^a q^v}.
\]
Write $X=a\log p$, $Y=v\log q$ and $H_0=q^m M^{-P_*}$. Set
\[
 \eps_1=\delta Z^{-1/\beta},\quad W=t/\eps_1,\quad
 D_0=K_0W,\quad Y_0=M+P_* Z
\]
with $\delta>0$ sufficiently small after fixing $d$.
Use $X\in[\lambda_0W,(1+\lambda_0)W]$ and
$Y_0\le m\log q\le Y_0+D_0+(1+\lambda_0)W+\log q$.
Then $m\log q\le X+Y<m\log q+\log q$. Since $W/Z\to\infty$ and
$W=o(M)$, both $X,Y$ exceed $60C_*Z$ eventually.

\smallskip\noindent\emph{One triangle for each rational.}
For each pair in these ranges consider all integers
$1\le h\le M^{3C_*}$ and $k\in\Z$ with
$|h\vartheta-k|\le M^{-40C_*}$. For each such failure put
\[
 c=1-(hA_1-kp^a)q^v/h=p^a(kq^v-hA_2)/h .
\]
The two expressions show that $c=1$ would force $p^a\mid h$,
and $c=0$ would force $q^v\mid h$. Both powers exceed $h$. We have
\[
 hc\in p^a\Z,\qquad h(c-1)\in q^v\Z,\qquad
 |c|\le 1+M^{-40C_*}e^{X+Y}\le 2M^{-40C_*}e^{X+Y}.
\]
There are only finitely many choices of $a,m,h$, and at most one
$k$ for each. Among all failures giving $c$, let $X_c=a_c\log p$
and $Y_c=v_c\log q$ be the respective maxima of $X$ and $Y$.
Keep a multiplier $h_x(c)$ attaining the first and a multiplier
$h_y(c)$ attaining the second. They may come from different pairs.

Put $P_1=10(1+\log p+\log q)$. The closed triangle
\[
 x\le X_c+P_1,\qquad y\le Y_c+P_1,\qquad
 x+y\ge\log|c|+40C_*Z-\log2-2P_1
\]
contains the square of radius $P_1$ about every failed pair $(X,Y)$
giving $c$. Since $h_y(c)(c-1)$ is a nonzero multiple of $q^{v_c}$,
we have $|c-1|\ge e^{Y_c}M^{-3C_*}$, hence
$|c|\ge e^{Y_c}M^{-3C_*}/2$ for large $M$. Subtracting the upper
bound for $y$ from the lower bound for $x+y$ gives
$x\ge 37C_*Z-\log4-3P_1>0$.

Suppose two such triangles for $c\ne c'$ meet at $(x,y)$. Put
$h_*=h_x(c)h_y(c)h_x(c')h_y(c')\le M^{12C_*}$.
By the horizontal choices the nonzero integer $h_*(c-c')$ is divisible
by $p^{\min(a_c,a_{c'})}$. Writing it as $h_*(c-1)-h_*(c'-1)$ and using
the vertical choices gives divisibility by $q^{\min(v_c,v_{c'})}$.
These powers are coprime, so their product divides the same integer.
Only the coprimality of $p$ and $q$ is used, not their primality.
At a shared point the two powers have product at least $e^{x+y-2P_1}$,
whereas the diagonal inequalities bound both $|c|$ and $|c'|$ from
above. Thus
\[
 e^{x+y-2P_1}M^{-12C_*}\le |c-c'|
 \le 4e^{x+y+2P_1}M^{-40C_*}.
\]
This is impossible for large $M$.

\smallskip\noindent\emph{From free area to lattice points.}
Clip the triangles by the two upper sides of the rectangle
with lower corner $(\lambda_0W,Y_0)$ and sides $W,D_0$.
Each surviving piece is a positive triangle, up to degenerate sets.
After translation its horizontal projection lies in $[-\lambda_0W,W]$
since the full triangle lies in $x>0$. Test the leg against $t$ after
the two upper cuts and before cutting along either lower edge.
Lemma~\ref{area} gives free area $\gg WD_0\eps_1^\gamma$ upon retaining
the clipped triangles of leg at least $t$.
Discard strips of width $2t$ at both ends of the $y$-interval and
any incomplete final band of width $t$ in $x$. Their cost
$O((W+D_0)t)$ is negligible, since its ratio to the lower bound is
$O(\eps_1^{1-\gamma})=o(1)$. Assign each remaining free point to its
band and to the nearest multiple $m\log q$ to its coordinate sum.
The discarded strips ensure that $m$ lies in the prescribed range
and that the segment $x+y=m\log q$ across the full band stays in the
rectangle, since the change in $y$ is at most $t+(\log q)/2<2t$.
For each point of the segment choose $X=a\log p$ in the band
within $\log p$ of its abscissa, rounding inward at the endpoints.
Then $Y=v\log q$ differs from $m\log q-X$ by less than $\log q$.
The resulting allowed pair is within $\log p+\log q$ of the
segment point in maximum norm.
If every candidate in this band at level $m$ failed, the squares
about the failed pairs would cover the segment. Since the full
triangles are disjoint, closed and finite in number, one of them
would contain the whole connected segment. At the abscissa of the
original free point the ordinate changes by at most $(\log q)/2$.
Thus the square about the candidate chosen there contains the free
point as well, since $P_1>\log p+3(\log q)/2$. The upper cuts preserve
both the point and the segment, so the clipped triangle has leg at
least $t$ by the horizontal span. This contradicts the choice of the
free point. Each occupied band and level therefore supplies an
admissible angle.

For each band and each $m$ the assigned points belong to
a strip of width $\log q$ in the sum coordinate. The change
$(x,y)\mapsto(x,x+y)$ preserves area, so the pair accounts for at most
$t\log q$. Consequently the number of occupied pairs is
$\gg WD_0\eps_1^\gamma/(t\log q)$. There are $O_q(D_0)$ choices of
$m$, so one works in $\gg_{p,q}\eps_1^{-\beta}$ bands, since
$W/t=\eps_1^{-1}$ and $1-\gamma=\beta$. Retain the most frequent
band index modulo 20 and take one good pair per band. The spacing
is at least $19t>10(P_*+s_0+2)Z$. We obtain at least
$c_{p,q}\delta^{-\beta}\log M$ angles with $c_{p,q}>0$ independent
of $\delta$. Choose
$c_{p,q}\delta^{-\beta}>4\cdot10^{10}d^2$ to obtain $2N$ angles
at the same $m$. The interval for $m\log q$ now gives
\[
 0\le \log H_0-M\le (K_0+1+\lambda_0)W+\log q,\qquad
 W=\frac{\kappa}{\delta}(\log M)^{1+1/\beta}.
\]
\end{proof}
The interval just proved controls the height dependence in
Theorem~\ref{localbound}. The extra rays in Section~\ref{rayscale}
increase $\log H_0$ by at most $F_{n_*}\log M$.

\subsection{Bounded cofactors}\label{twoprimeproof}

Suppose that every supported dilation has a representation
\[
 s=w p^r q^k,\qquad 1\le w\le C,\quad w\in\Z,\quad r,k\in\N,
\]
for fixed coprime integers $p,q>1$ and a fixed $C$. Take $C_*=1$,
$P_*=100$ and $H=H_0=q^m M^{-P_*}$. Use any $N$ angles from
Lemma~\ref{anglestage} as $\phi_i=\vartheta_i$. Their admissibility
is the first test of Lemma~\ref{score}.

For each $n\in\mathcal N$ fix a supported divisor $s\ge H/M^{s_0}$
and one such representation for all the angles. No coprimality
condition on $w$ is needed. If $r\ge a_i$ then $n\vartheta_i$ is
integral. If $k\ge v_i$, then
\[
 \|n\vartheta_i\|\le JH/(p^{a_i}q^{v_i})\le JM^{-100},
\]
since $p^{a_i}q^{v_i}\ge q^m$. If $r<a_i$ and $k<v_i$, use
$v_i\log q<m\log q-X_i+\log q$ with $X_i=a_i\log p$ and
\[
 m\log q-(P_*+s_0)\log M\le\log s\le\log C+r\log p+k\log q.
\]
It follows that
\begin{equation}\label{onebad}
 X_i-\log q<m\log q-k\log q
 <X_i+(P_*+s_0)\log M+\log C.
\end{equation}
The middle term is fixed. The spacing of the $X_i$ exceeds the
interval length $(P_*+s_0)\log M+\log C+\log q$, so at most one
index is exceptional for $s$ and all its multiples through $JH$.
Lemma~\ref{score} gives \eqref{shifts}
with $c_0=1/16$ for every sufficiently large $M$ at the scale of
Lemma~\ref{anglestage}.

Now take the primes $p,q$ of Theorem~\ref{face}. Condition (i)
gives the representation above with $r=\nu_p(s)$ and $k=\nu_q(s)$.
For a retained $s\ge H/M^{s_0}$ satisfying (ii) we have
$\nu_p(s)\log p\ge c\log s-C\gg M$ whereas every $X_i=o(M)$.
Thus all its phases are exact. This proves \eqref{shifts} whenever
each $s$ satisfies (i) or (ii).
With $d,J$ chosen as in Section~\ref{angleconstruction},
Lemma~\ref{transfer} gives independence for the chosen basis.
Affine elimination gives the ideal for the list. This proves
Theorem~\ref{face} when no additional rays are needed.

\subsection{A common scale for the additional rays}\label{rayscale}

Here $p,q$ are again the distinct primes of Theorem~\ref{face}.
In (iii) a base with a prime factor outside $S$ can occur only
to exponent zero, giving $s\le C$, already covered by (i).
Merge proportional ray directions by taking a common primitive
base. Bases divisible by $p$ satisfy (ii) and powers of $q$ satisfy
(i), after adjusting $c,C$. If no bases remain,
Section~\ref{twoprimeproof} applies. Otherwise let $b_1,\ldots,b_f$
be the remaining bases.
Put $D=2(s_0+100)$, $A=D+3$ and $n_*=f+1$. For each prime
$\ell\in S$ set
\[
 w_{i\ell}=\nu_\ell(b_i)\log\ell/\log b_i,\qquad w_{0\ell}=0.
\]
At a fixed prime all positive entries are distinct, since equality
would make the logarithms of two bases rationally proportional.
Let $\omega$ be the smallest nonzero absolute difference within
a coordinate, including comparisons with zero. Choose integers
\[
 F_1=0,\qquad \omega F_j>10(f+2)^3(F_{j-1}+A+2)
 \quad(2\le j\le n_*).
\]
For a reference scale with $\log H_0\asymp M$ put
\[
 H_j=H_0M^{F_{n_*}-F_j},\qquad
 R_{ij}=b_i^{\lfloor\log_{b_i}(H_j/M^{s_0+1})\rfloor},\qquad R_{0j}=1.
\]
Every supported ray dilation $ub_i^k\ge H_j/M^{s_0}$ is divisible
by $R_{ij}$ for large $M$, since $u$ is bounded independently of $M$.

\begin{lem}[Minors for the additional rays]\label{rayminors}
For arbitrary integers $|c_{ji}|\le M^A$, form the integer matrix
\[
 C_{ji}=c_{ji}R_{ij}/R_{i n_*},\qquad
 1\le j\le n_*,\quad 0\le i\le f.
\]
Put $U=(f+2)^2(F_{n_*}+A+5)$. For all sufficiently large $M$,
uniformly in the integers $c_{ji}$ above, every minor has absolute
value at most $M^U$. A minor is nonzero whenever
at least one product in its determinant expansion is nonzero.
\end{lem}
\begin{proof}
The ratios $R_{ij}/R_{i n_*}$ are integers bounded by
$O(M^{F_{n_*}-F_j})$ for $i>0$ and equal to one for $i=0$.
The upper bound follows by expanding the determinant.
Write $d_{ij}=R_{i1}/R_{ij}$. These are integers $\ll M^{F_j}$ with
$\nu_\ell(d_{ij})\log\ell=F_j w_{i\ell}\log M+O(1)$. Divide column $i$
by $d_{i n_*}$, so its entries become $c_{ji}/d_{ij}$.
The column scaling preserves the zero pattern, and multiplies
each minor by a nonzero scalar. Induct on the size of the minor,
expanding along the row of largest index $j$ in that minor.
Retain the nonzero entries whose cofactors admit a nonzero permutation
product. Their cofactors are nonzero by induction. One term suffices,
including in size one. Otherwise choose a prime $\ell$ of one of
the retained nontrivial bases. Among the retained columns there is a
unique maximum of $w_{i\ell}$ and it is positive. Each retained
cofactor $L_i$ satisfies
\[
 |\nu_\ell(L_i)|\log\ell\le 2(f+2)^2(F_{j-1}+A+2)\log M .
\]
Indeed clear the product of at most $f^2$ earlier denominators.
The absolute numerator is at most that product times $f!M^{fA}$.
For each retained contribution we now have
\[
 \left|\nu_\ell(c_{ji}L_i/d_{ij})\log\ell+
         F_j w_{i\ell}\log M\right|
 \le 3(f+2)^2(F_{j-1}+A+2)\log M,
\]
using $0\le\nu_\ell(c_{ji})\log\ell\le A\log M$ and absorbing the
bounded rounding error in $d_{ij}$. The gap $\omega F_j\log M$
exceeds twice this error bound. The column of largest weight gives
the unique term of minimum valuation, so the sum cannot vanish.
\end{proof}

\smallskip\noindent\emph{One good scale per angle.}
Choose an integer $C_*>U+A+10$, set $B_*=40C_*+U+10$,
$E_*=B_*+Df+40$ and $P_*=E_*+F_{n_*}+100$.
Apply Lemma~\ref{anglestage} with $(f+1)d$ in place of $d$ solely
to obtain at least $(f+1)N$ angles at one $m$. Keep the original
$d,N$ for the transfer. For each such $\vartheta$ we claim that
there is an index $j$ for which no integers $h,c_i$ satisfy
\[
 \left\|\vartheta\left(h+\sum_i c_iR_{ij}\right)\right\|\le M^{-B_*},
 \quad 0<|h|\le M^A,\quad |c_i|\le M^A.
\]
If the claim fails, fix the angle and choose one witness per row
of $C$, with $c_{j0}=h_j\ne0$. Take a nonzero
minor of maximal rank in the ray columns, possibly empty. Adjoin
column zero and a spare row.
The enlarged minor has a nonzero permutation product, pairing the
spare row with column zero. Its determinant is nonzero by
Lemma~\ref{rayminors}. The signed cofactors of column zero, extended
by zeros on unused rows, annihilate each selected ray column by
expansion of a determinant with a repeated column. The selected
columns span all ray columns by maximality of rank, and restoring
the factors $R_{i n_*}$ preserves this annihilation. Combining the
resonances with these integers gives, for the absolute determinant $g$,
\[
 1\le g\le M^U<M^{3C_*},\qquad
 \|g\vartheta\|\le (f+1)M^{U-B_*}<M^{-40C_*},
\]
contrary to \eqref{initial}. Assign each angle one such $j$.
Since there are $f+1$ scales, one of them works for at least $N$
angles.

At this scale each retained $\vartheta$ admits an integer $1\le l\le M^{E_*}$
such that
\begin{equation}\label{multiplier}
 \|l\vartheta R_{ij}\|\le M^{-D/2}\ (1\le i\le f),\qquad
 \|hl\vartheta\|>M^{-40}\ (1\le h\le M^3).
\end{equation}
To see this use $K_n(x)=|n^{-1}\sum_{a=0}^{n-1}\exp(2\pi iax)|^2$.
Its Fourier coefficients are nonnegative and sum to one, with constant
term $1/n$, and $K_n(x)\le\min(1,(2n\|x\|)^{-2})$.
Write $\overline W$ for the mean of
$W_l=\prod_i K_{M^D}(l\vartheta R_{ij})^{f+2}$ over $1\le l\le n=M^{E_*}$.
Since $K_m(x)\ge 1/4$ for $\|x\|\le1/(2m)$, the constant term of
$K_{M^D}^{f+2}$ is at least $4^{-f-2}M^{-D}$. Expand the product
and average each Fourier mode with the weights defining $K_n$.
All contributions are nonnegative, even at homogeneous resonances.
Keeping just the product of constant terms and using evenness gives
\[
 4^{-f(f+2)}M^{-Df}
 \le \frac1n\sum_{|l|<n}(1-|l|/n)W_l
 \le \frac1n+2\overline W .
\]
Thus $\overline W\gg_f M^{-Df}$ since $E_*>Df$.

Violation of the first test in \eqref{multiplier} contributes
$O_f(M^{-D(f+2)})$ to the mean. For $1\le |h|\le M^{11}$ the mean of
$W_l\exp(2\pi i h l\vartheta)$ is $O(M^{B_*-E_*})$ by the
nonresonance just established, since $M^{11}\le M^A$ and the ray
frequencies are at most $(f+2)M^D\le M^A$. The failure indicator
of the second test for
any given $h$ is bounded by $4K_{M^8}(hl\vartheta)$. Summing these
weighted bounds over $1\le h\le M^3$ gives at most
$4M^{-5}\overline W+O(M^{3+B_*-E_*})$, since the nonconstant
modes have frequencies at most $M^{11}$. As $E_*=B_*+Df+40$,
the fraction of weight lost to either test is
$O_f(M^{-2D}+M^{-5}+M^{-37})$. This proves \eqref{multiplier}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{face}]
At the common scale $H=H_j$ use \eqref{multiplier} for $N$ retained
angles and put $\phi_i=l_i\vartheta_i$. The second inequality there
gives the first test of Lemma~\ref{score}. For each $n\in\mathcal N$
choose a supported divisor $s\ge H/M^{s_0}$. If $s$ lies on the
additional ray of base $b_k$, then $R_{kj}\mid n$ and
\[
 \|n\phi_i\|\le (JH/R_{kj})M^{-D/2}
 \le Jb_k M^{s_0+1-D/2}=Jb_k M^{-99}.
\]
For the remaining choices of $s$ repeat Section~\ref{twoprimeproof}.
The exact phases remain exact. The error when $q^{v_i}\mid s$
is now at most $JM^{E_*+F_{n_*}-F_j-P_*}\le JM^{-100}$.
Since $H\ge H_0$, the same intervals \eqref{onebad} still contain
all exceptions. Thus Lemmas~\ref{score} and~\ref{transfer} apply
with the same constant $c_0$ and the same basis argument finishes
the proof.
\end{proof}

\paragraph{Exponent inequalities.}\phantomsection\label{exponents}
The proofs of this section use the following inequalities between
the exponents, each at the place indicated. Here $Z=\log M$. The rows
below the middle rule concern only the additional rays. In each row
the conclusion holds for all sufficiently large $M$.
\begingroup\small\renewcommand{\arraystretch}{1.18}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.31\linewidth}>{\raggedright\arraybackslash}p{.45\linewidth}>{\raggedright\arraybackslash}p{.16\linewidth}@{}}
\toprule
Inequality & Consequence & Used in\\
\midrule
\endfirsthead
\toprule
Inequality & Consequence & Used in\\
\midrule
\endhead
\bottomrule
\endfoot
$44>40$, $MG=M^3$ &
averaging over $u_i\le M^{44}$ costs $O(M^{-4})$ at the frequencies
$kh\phi_i$, $1\le|k|\le M$, $0<|h|\le G$ &
Lemma~\ref{score}, correlations\\
$52-44=8>4$ &
drift $M^{44}JM^{-52}=JM^{-8}$; with $G=M^2$ the margin fails with
probability $O(NGdJM^{-8})=o(1/G)$ &
Lemma~\ref{score}, margins\\
$N\ge10^{10}d^2\log G$ &
successive masses up to $z+500d$ have ratio at least $1-1/(1000d)$, so
each step of two keeps at least a fraction $1-1/(100d)$ of the tail &
Lemma~\ref{score}, tails\\
$0.9/8-2\cdot1.1^2/64>1/16$ &
density $c_0=1/16$ &
Lemma~\ref{score}\\
$X,Y>60C_*Z$ &
$p^a,q^v>M^{3C_*}\ge h$, so $c\ne0,1$; and $|c|\le2M^{-40C_*}e^{X+Y}$ &
Lemma~\ref{anglestage}\\
$40C_*-3C_*=37C_*>0$ &
every triangle lies in $x>0$ &
Lemma~\ref{anglestage}\\
$40C_*>12C_*$ &
with $h_*\le M^{12C_*}$, triangles of distinct rationals are disjoint &
Lemma~\ref{anglestage}\\
$P_1>\log p+\frac32\log q$ &
the square about the candidate chosen at a free point contains that
point &
Lemma~\ref{anglestage}\\
$c_{p,q}\delta^{-\beta}>4\cdot10^{10}d^2$ &
$2N$ angles at one $m$ &
Lemma~\ref{anglestage}\\
$\kappa>P_*+s_0+5$, so $19\kappa>10(P_*+s_0+2)$ &
the spacing $19t$ exceeds the length $(P_*+s_0)Z+\log C+\log q$ of the
intervals \eqref{onebad} &
Lemma~\ref{anglestage}, Section~\ref{twoprimeproof}\\
$C_*=1$, $P_*=100>52$ &
\eqref{initial} is the first test, and $\|n\vartheta_i\|\le JM^{-100}$
if $q^{v_i}\mid n$ &
Section~\ref{twoprimeproof}\\
\midrule
$\omega F_j>10(f+2)^3(F_{j-1}+A+2)$ &
the gap $\omega F_jZ$ exceeds twice the valuation error
$3(f+2)^2(F_{j-1}+A+2)Z$ &
Lemma~\ref{rayminors}\\
$U=(f+2)^2(F_{n_*}+A+5)$, so $U>(f+1)(F_{n_*}+A)$ &
every minor in Lemma~\ref{rayminors} is at most $M^U$ &
Lemma~\ref{rayminors}\\
$C_*>U+A+10$, $B_*=40C_*+U+10$ &
$1\le g\le M^U<M^{3C_*}$ and $\|g\vartheta\|\le(f+1)M^{U-B_*}<M^{-40C_*}$ &
Section~\ref{rayscale}\\
$A=D+3$ &
the ray frequencies $(f+2)M^D$ and all $|h|\le M^{11}$ are at most $M^A$ &
Section~\ref{rayscale}\\
$8+3=11$, $M^{-40}\le1/(2M^8)$ &
$4K_{M^8}(hl\vartheta)$ bounds the failure of the second test in
\eqref{multiplier}, with frequencies at most $M^{11}$ &
Section~\ref{rayscale}\\
$E_*=B_*+Df+40$ &
$\overline W\gg M^{-Df}$, and the weight lost to either test in
\eqref{multiplier} is $O(M^{-2D}+M^{-5}+M^{-37})\overline W$ &
Section~\ref{rayscale}\\
$D=2(s_0+100)$ &
$\|n\phi_i\|\le Jb_kM^{s_0+1-D/2}=Jb_kM^{-99}$ on an additional ray &
proof of Theorem~\ref{face}\\
$P_*=E_*+F_{n_*}+100$ &
$\|n\phi_i\|\le JM^{E_*+F_{n_*}-F_j-P_*}\le JM^{-100}$ if
$q^{v_i}\mid n$ &
proof of Theorem~\ref{face}\\
\end{longtable}
\endgroup

\section{Bounds at a prescribed contracting place}\label{localpart}\label{local}
We now use the scales constructed in Sections~\ref{pointsec}
and~\ref{phasepart}. For $M_q$-functions in one base evaluated at a common nonzero
algebraic point in the complex disc where they are defined,
\cite[Theorem~2.3]{AFliouville} gives, at fixed degree $u$,
\[
 |R(\mathbf y)|\ge c_u H(R)^{-C_u}\qquad
 \bigl(R\in\Z[\mathbf Y],\ \deg R\le u,\ R(\mathbf y)\ne0\bigr),
\]
where $H(R)$ is the largest modulus of a coefficient and $c_u,C_u>0$
may depend on the functions and the point. For related measures of
algebraic independence see \cite{AFmeasure}.
Theorem~\ref{localbound} applies to supports that are not products of
one-base supports, and at finite places. Under Theorem~\ref{paircones} it has the same shape at fixed
degree, and under Theorem~\ref{face} it loses the factor
$\exp(C_2(\log\log h)^a)$ in the exponent. The power $a$ comes
from the triangle packing estimate of Lemma~\ref{area} through the
choice of scale in Lemma~\ref{anglestage}. We make no claim of
optimality for $a$ in the value bound (see Remark~\ref{thinscope}(1)).

\begin{thm}[Lower bounds at a prescribed place]\label{localbound}
Assume the support condition of Theorem~\ref{face} or of
Theorem~\ref{paircones}. Let $\alpha\ne0$ be algebraic, let $v$
be any place of $\Q(\alpha)$ with $|\alpha|_v<1$, and fix an embedding
of $K$ extending this realization in a completed algebraic closure.
Write $y$ for the list evaluated in that embedding. The rank and
affine ideal conclusions hold at $v$. Moreover for fixed $u\ge1$
and $R\in\Z[\mathbf Y]$ of degree at most $u$ outside the ideal
generated by the specialized affine relations, set
$h=\log(2+\|R\|_\infty)$ and $a=1+1/(\log_2 3-1)$. For large $h$,
\[
 |R(y)|_v\ \ge\
 \begin{cases}
  \exp(-C_1h) & \text{under Theorem~\ref{paircones}},\\
  \exp\{-C_1h\exp(C_2(\log\log h)^a)\} & \text{under Theorem~\ref{face}}.
 \end{cases}
\]
The constants and threshold may depend on the list, point, place
and $u$.
\end{thm}
\begin{proof}
Take a basis of $t$ classes from the list with values $y_0$. Write
$y=b+A_0y_0$ by the affine relations. Substitution in $R$ gives a
nonzero polynomial by the condition on the ideal. Fix a number field
$E$ containing the data and $\alpha$. A fixed positive integer $c$
depending on the data and $u$ clears denominators, giving
\[
 R_0(\mathbf Y)=cR(b+A_0\mathbf Y)\in\mathcal O_E[\mathbf Y],
 \qquad \ell(R_0)\le h+O(1).
\]
For a nonzero constant $R_0$, including the case $t=0$, the first
bound follows by Lemma~\ref{gaplemma}(2) at the single place $v$.
Otherwise put $e=[E:\Q]$, $\lambda=-\log|\alpha|_v$ and choose
$0<e\rho<\lambda/2$ as in Lemma~\ref{transfer}. The two
constructions of \eqref{shifts} give a density $c_0$ independent of
$d,J$. Since $\delta_{t,d,u}\le tu/d$, we may choose $d\ge u$ so that
\eqref{margin} holds and then $J>4(C_d+1)$. Applying
Lemma~\ref{transfer} to $R_0$ and dividing by $c$ gives
$|R(y)|_v\ge\exp(-O(H))$ at every sufficiently large available scale
$H\ge K'_1 h$, with a fixed $K'_1$ independent of $R$.

Under Theorem~\ref{face}, for every sufficiently large integer $M$,
Lemma~\ref{anglestage} gives $M\le\log H_0\le M+O((\log M)^a)$.
We take $H=H_0$ in Section~\ref{twoprimeproof}, and with additional
rays Section~\ref{rayscale} adds only $O(\log M)$ to $\log H_0$.
With $M=\lceil\log(K'_1 h)\rceil$ we therefore have
\[
 K'_1 h\le H\ll h\exp\bigl(O((\log\log h)^a)\bigr).
\]
Under Theorem~\ref{paircones}, \eqref{shifts} holds with $H=\exp M$ for
every sufficiently large $M$, by the statement of that theorem, so the
same choice gives $K'_1h\le H\le\exp(1)K'_1h$.
For any fixed polynomial on the basis one may simply take arbitrarily
large scales. Thus the basis admits no nonzero integer polynomial
relation, and none over $K$ by taking the product of coefficient
conjugates and clearing denominators. Lemma~\ref{affine} now gives
the rank and ideal assertions for the list.
\end{proof}
\begin{rem}[Dependence on the subspace theorem]\label{eff:remark}
For a general strict cover the proof of Theorem~\ref{paircones}
gives an ineffective threshold through Lemma~\ref{ev}. The
proof under Theorem~\ref{face} avoids that lemma, even with
additional rays. Here the prime pair, the bounds and the finite
list of rays are part of the support hypothesis. In particular,
the choice of rotations in Lemma~\ref{rotcopies} can be made by
enumerating finite tuples and testing directness modulo $I_p$.
This is a linear test on the filtered symbols, and the lemma
guarantees termination. No estimate for the stabilization of a
sequence of subspaces is needed. The constants $C_d$ of
Theorem~\ref{fixedorder} also enter. Once the rotations are fixed, the
thresholds of Lemmas~\ref{edgedetection}--\ref{onestepfixed} and the
degree bounds of Lemmas~\ref{simelim} and~\ref{rotatedelim} are
explicit in the degrees of the given symbols, their resultants and the
constant of~\eqref{supportest}. We have not established the
computability of $C_d$ in Theorem~\ref{fixedorder}.
\end{rem}

\begin{cor}[A common denominator in two directions]\label{twodirections}
For a finite list in normal form let $\Delta$, normalized by
$\Delta(0)=1$, be the least common multiple of the reduced
denominators of all entries of all the symbols. Suppose that
\[
 \dim_{\Q}\operatorname{span}_{\Q}(\operatorname{supp}\Delta)\le 2 .
\]
Then the rank and affine ideal assertions of Theorem~\ref{localbound}
hold at every contracting place of every nonzero algebraic $\alpha$.
The second lower bound of that theorem holds with the
same exponent $a=1+1/(\log_2 3-1)$.
\end{cor}
\begin{proof}
Write all entries over $\Delta$. If $\Delta=1$ every entry is a
polynomial, every class vanishes and the values lie in $K$; this is
the constant case of the preceding proof. Otherwise the
expansion $\sum_{k\ge0}(1-\Delta)^k$ of $1/\Delta$ has support in
the cone generated by $\operatorname{supp}\Delta$.

The cone generated by $\operatorname{supp}\Delta\setminus\{0\}$ is
pointed, since it lies in the nonnegative orthant. In dimension two
let $a_1,a_2$ be the primitive lattice generators of its two extreme
rays; they need not lie in $\operatorname{supp}\Delta$. From any
lattice point $t_1a_1+t_2a_2$ in the cone subtract
$\lfloor t_1\rfloor a_1+\lfloor t_2\rfloor a_2$. The remainder is
a nonnegative lattice point in a bounded parallelogram. The
numerators add only finitely many translations. Thus with
$p=s(a_1)$ and $q=s(a_2)$ every supported dilation has the form
\[
 s=w p^r q^k,\qquad 1\le w\le C,\quad w\in\Z,\quad r,k\in\N
\]
for a constant $C$ common to the list. In dimension one the same
argument uses just one generator.

If a prime $\ell$ divides both bases, put
$\eta=\min_{b\in\{p,q\}}\nu_\ell(b)\log\ell/\log b>0$.
Then $\nu_\ell(s)\log\ell\ge\eta(\log s-\log C)$. The same
inequality holds in dimension one for any prime divisor of the
single base. In either case the \hyperref[commonprime]{common prime argument}
below gives the rank and ideal assertions and the first lower bound.

For coprime $p,q$, Remark~\ref{coprimei} applies to the bases
$s(a_1)$ and $s(a_2)$, which need not be primes: Section~\ref{twoprimeproof}
gives \eqref{shifts} with $c_0=1/16$ and $H=H_0$ for every sufficiently
large $M$.
The alphabet $S$ in Lemma~\ref{transfer} still consists of primes.
Fixing $d,J$ as in the proof of Theorem~\ref{localbound} gives
the same estimate at each such scale. By Lemma~\ref{anglestage},
$M\le\log H\le M+O((\log M)^a)$, so the same choice of $M$ and
affine elimination give all three conclusions.
\end{proof}
When $\operatorname{supp}\Delta$ spans one dimension, or the two bases
$s(a_1)$, $s(a_2)$ share a prime factor, the proof gives the linear
lower bound $|R(y)|_v\ge\exp(-C_1h)$ of the
\hyperref[commonprime]{common-prime paragraph}.

Section~\ref{diffsec} deduces the hypothesis of
Corollary~\ref{twodirections} from condition~(1) of Theorem~A and
gives equivalent forms of it.

\paragraph{One common prime.}\phantomsection\label{commonprime}
Suppose that every supported dilation satisfies (ii) of
Theorem~\ref{face} for the same $p$. We show that the conclusions of
Theorem~\ref{localbound} then hold with the linear bound
$|R(y)|_v\ge\exp(-C_1h)$ at every contracting place, and give the
form of this bound for algebraic coefficients below. The proof avoids
both Lemma~\ref{ev} and the phase construction. In the notation of
Lemma~\ref{transfer} take
$G=M^2$, $H=2^M$ and let $P_M$ be the least power of $p$ strictly
larger than $G$. Then $P_M\le pG$. For each retained dilation
$s\ge H/M^{s_0}$ we have
\[
 \nu_p(s)\log p\ge c(M\log 2-s_0\log M)-C>\log(pG)
\]
for all sufficiently large $M$. Consequently $P_M$ divides every
member of $\mathcal N$ and every sum in $\mathcal T_d$.
Take $\mathcal E=P_M\Z\cap[0,H]$. Its cardinality is at least
$H/P_M\ge H/(pG)$, and distinct elements of $\mathcal E+\mathcal T_d$
differ by at least $P_M>G$. This gives \eqref{shifts} with
$c_0=1/p$ independently of $d,J$. Choose $d$ and then $J$ as in
the proof of Theorem~\ref{localbound}. The available scales now
have successive ratio two, so the least available $H\ge K'_1h$
satisfies $H<2K'_1h$, and the proof of Theorem~\ref{localbound} gives
the rank, the ideal and the linear bound.

The retained exponents thus lie in a single progression. The same
separation occurs in \cite[Section~4]{II} after the substitution
$x=z^{q^k}$. There the order estimate ensures that the leading
coefficient dominates the normalized tail. Here we also bound the
position of that coefficient to obtain a lower bound linear in
the logarithmic height.

In particular, for coefficients in a fixed number field $E_0$ and
degree at most $u$, outside the specialized ideal this gives
\[
 \log^+ |R(y)|_v^{-1}\ll 1+h_{\rm aff}(R),
\]
where $h_{\rm aff}$ is the absolute logarithmic height of the
coefficient vector augmented by $1$. Indeed, let $\mathfrak N$ be the
absolute norm of the common denominator ideal of the coefficients in
$E_0$. Then $\mathfrak NR$ is integral, and $\log\mathfrak N$ and the
log house of $\mathfrak NR$ are $O_{E_0}(1+h_{\rm aff}(R))$ by the
local formula for height. Enlarge the fixed field to contain $E_0$ and
apply the same affine substitution and the same estimate at the first
admissible scale. Division by $\mathfrak N$ costs at most
$\log\mathfrak N$ in the lower bound.

\paragraph{Approximation at fixed degree.}
For a single transcendental value in the complex embedding,
the strict cover bounds the polynomial approximation
exponent at each fixed degree. Indeed for any nonzero integer
polynomial of degree at most $u$ the bound is a fixed negative power
of $2+\|R\|_\infty$, after absorbing the finitely many small cases.
The general estimate with exponent $h^{1+o(1)}$ alone gives no such
fixed power.

\subsection{Exponent differences}\label{diffsec}
For $0\ne P\in A$ let $\operatorname{supp}P\subset\N^S$ be the set of
exponents of its monomials and let
$L(P)=\operatorname{span}_\Q\{a-b:a,b\in\operatorname{supp}P\}$, as
in Theorem~A. For a linear form $\lambda$ on $\Q^S$ the \emph{width}
of $P$ in the direction $\lambda$ is
\[
 w_\lambda(P)=\max_{a\in\operatorname{supp}P}\lambda(a)
             -\min_{a\in\operatorname{supp}P}\lambda(a).
\]

\begin{lem}[Width]\label{width}
For nonzero $f,g\in A$ and every linear form $\lambda$ on $\Q^S$,
$w_\lambda(fg)=w_\lambda(f)+w_\lambda(g)$. Consequently, if $D$
divides a nonzero $P\in A$ and $D(0)\ne0$, then
$\operatorname{supp}D\subset L(P)$.
\end{lem}
\begin{proof}
The terms of $f$ on which $\lambda$ is maximal form a nonzero
polynomial $f^+$, and similarly for $g$. Every monomial of $fg$ has
$\lambda$-value at most the sum of the maxima of $\lambda$ on
$\operatorname{supp}f$ and on $\operatorname{supp}g$, and the terms
attaining this value add up to $f^+g^+$, which is nonzero since $A$
is a domain. The same holds for the minima.

For the second assertion write $P=DE$ and let $\lambda$ vanish on
$L(P)$. Then $\lambda$ is constant on $\operatorname{supp}P$, so
$0=w_\lambda(P)=w_\lambda(D)+w_\lambda(E)$ and $w_\lambda(D)=0$.
Since $0\in\operatorname{supp}D$, the form $\lambda$ vanishes on
$\operatorname{supp}D$. A subspace of $\Q^S$ is the common kernel of
the linear forms vanishing on it, so
$\operatorname{supp}D\subset L(P)$.
\end{proof}
The first assertion is the one-dimensional form of Ostrowski's theorem
that the Newton polytope of a product is the Minkowski sum of the
Newton polytopes of the factors~\cite{Ostrowski}; see also~\cite{GaoLauder}.

\begin{prop}[Exponent differences]\label{diffspan}
Let $f_1,\ldots,f_t\in\mathcal F$ satisfy equations
$P_i(V)f_i=R_i$ as in Theorem~A, and write their normal forms in a
common alphabet $S$. Let $\Delta$ be the least common multiple,
normalized by $\Delta(0)=1$, of the reduced denominators of all
entries of their symbols. Then
\[
 \operatorname{supp}\Delta\subset L(P_1)+\cdots+L(P_t).
\]
In particular, condition~\textup{(1)} of Theorem~A implies the
hypothesis of Corollary~\ref{twodirections}.
\end{prop}
\begin{proof}
By Corollary~\ref{scalar} the entries of the symbol of $f_i$ are the
reduced fractions $A_{i\Theta}/P_i$. Each reduced denominator divides
$P_i$, and its constant term is nonzero by Lemma~\ref{seed}. Hence
$\Delta$ divides the least common multiple of the $P_i$, and therefore
the product $P=P_1\cdots P_t$. Every exponent of $P$ is a sum $a_1+\cdots+a_t$
with $a_i\in\operatorname{supp}P_i$, so every difference of two
exponents of $P$ lies in $L(P_1)+\cdots+L(P_t)$.
Lemma~\ref{width} gives
$\operatorname{supp}\Delta\subset L(P)\subset L(P_1)+\cdots+L(P_t)$.
\end{proof}

By Lemma~\ref{ratcriterion}, a polynomial operator takes the list
to rational functions precisely when it annihilates each class.
By unique factorization this means divisibility by every reduced
denominator. The common annihilator is therefore $(\Delta)$, unchanged
by adding polynomial vectors or by passing to any basis of the same
space of classes. In particular the proof of
Corollary~\ref{twodirections} works with any common denominator $D$
with $D(0)=1$ whose support spans at most two dimensions. Indeed
$\Delta$ divides $D$, and Lemma~\ref{width} gives
$\operatorname{supp}\Delta\subset L(D)
=\operatorname{span}_\Q\operatorname{supp}D$.

\begin{prop}[Equivalent forms]\label{twoforms}
For a finite list $B_1,\ldots,B_t$ in normal form, with $\Delta$ as in
Corollary~\ref{twodirections}, the following are equivalent.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $\dim_\Q\operatorname{span}_\Q\operatorname{supp}\Delta\le2$.
\item The reduced denominators $D$ of all entries satisfy
$\dim_\Q\sum_D\operatorname{span}_\Q\operatorname{supp}D\le2$.
\item There are integers $b,b'\ge2$ and $Q\in K[Y,Y']$ such that the
operator $Q(V_b,V_{b'})$ is nonzero and $Q(V_b,V_{b'})F_{B_i}\in K(z)$
for every $i$.
\item The series $F_{B_i}$ satisfy equations $P_i(V)F_{B_i}=R_i$ as
in Theorem~A that fulfil its condition~\textup{(1)}.
\end{enumerate}
\end{prop}
\begin{proof}
(i)$\Leftrightarrow$(ii). Normalize each $D$ by $D(0)=1$. Then
$L(D)=\operatorname{span}_\Q\operatorname{supp}D$, and likewise for
$\Delta$. Each $D$ divides $\Delta$, so
Lemma~\ref{width} gives
$\operatorname{supp}D\subset\operatorname{span}_\Q\operatorname{supp}\Delta$.
Conversely $\Delta$ divides the product $\prod_DD$, whose exponent
differences lie in $\sum_DL(D)$, as in the proof of
Proposition~\ref{diffspan}. Hence
$\operatorname{span}_\Q\operatorname{supp}\Delta=
\sum_D\operatorname{span}_\Q\operatorname{supp}D$.

(i)$\Rightarrow$(iii). If $\Delta=1$ take $Q=1$ and $b=b'=2$. Otherwise choose
$a_1,a_2\in\operatorname{supp}\Delta$ spanning
$\operatorname{span}_\Q\operatorname{supp}\Delta$, with $a_2=a_1$ in
dimension one. Every $a\in\operatorname{supp}\Delta$ has a positive
multiple in $\Z a_1+\Z a_2$. Hence $X^a$ is algebraic over the field
$k=K(X^{a_1},X^{a_2})$, and so is $\Delta$. Since $\Delta\ne0$, its
minimal polynomial over $k$ has a nonzero constant term. Clearing
denominators gives
\[
 R_0+R_1\Delta+\cdots+R_n\Delta^n=0,\qquad
 R_j\in K[X^{a_1},X^{a_2}],\quad R_0\ne0 .
\]
Thus $\Delta$ divides $R_0$ in $A$. Write $R_0=Q(X^{a_1},X^{a_2})$
and put $b=s(a_1)$, $b'=s(a_2)$. The operator $Q(V_b,V_{b'})$ acts by
the nonzero polynomial $R_0$. It does not vanish on $z$, since
distinct exponents $a$ give distinct dilations $s(a)$. Each $R_0B_i$
is a polynomial vector, so $Q(V_b,V_{b'})F_{B_i}=F_{R_0B_i}$ is a
finite sum of dilated seeds.

(iii)$\Rightarrow$(i). Enlarge $S$ by the prime factors of $bb'$ and
let $\nu(b),\nu(b')\in\N^S$ be the exponent vectors of $b$ and $b'$.
The operator $Q(V_b,V_{b'})$ acts by
$R=Q(X^{\nu(b)},X^{\nu(b')})$, which is nonzero because the operator
is. By Lemma~\ref{ratcriterion} each $RB_i$ is a polynomial vector.
Adjoining the extra variables preserves reduced fractions and least
common multiples, by unique factorization. Hence every reduced
denominator divides $R$, and so does $\Delta$.
The support of $R$ lies in $\N\nu(b)+\N\nu(b')$, so
$L(R)\subset\operatorname{span}_\Q\{\nu(b),\nu(b')\}$, and
Lemma~\ref{width} gives (i).

(i)$\Leftrightarrow$(iv). Proposition~\ref{diffspan} gives
(iv)$\Rightarrow$(i). Conversely, under (i) take $P_i=\Delta$ for every
$i$. Then $\Delta(V)F_{B_i}=F_{\Delta B_i}$ is a finite sum of dilated
seeds, hence an admissible right-hand side, and
$L(\Delta)=\operatorname{span}_\Q\operatorname{supp}\Delta$ since
$0\in\operatorname{supp}\Delta$.
\end{proof}

\begin{rem}[Four conditions]\label{fourconditions}
Consider the conditions
\textup{(a)} the $P_i$ together involve at most two primes;
\textup{(b)} $\dim_\Q\operatorname{span}_\Q\bigcup_i\operatorname{supp}P_i\le2$;
\textup{(c)} condition~\textup{(1)} of Theorem~A;
\textup{(d)} the hypothesis of Corollary~\ref{twodirections}.
Then (a)$\Rightarrow$(b)$\Rightarrow$(c)$\Rightarrow$(d), and none of
these implications can be reversed. With right-hand side
$\Theta_{0,1}$, the operator $1-X_2-X_3X_5$ satisfies (b) but not (a).
The operator $X_7(1-X_2-X_3)$ with right-hand side $V_7\Theta_{0,1}$
satisfies (c) but not (b). The operator $(1-X_2-X_3)(1-X_5-X_7)$ with
right-hand side $(1-V_5-V_7)\Theta_{0,1}$ satisfies (d), with
$\Delta=1-X_2-X_3$, but not (c), since its exponent differences span
four dimensions. If every $P_i(0)\ne0$, then $0$ lies in each support
and (b) and (c) coincide. Condition (c) does not change when an
equation is multiplied by a monomial or when the alphabet is enlarged.
Condition (d) depends only on the space spanned by the classes, and
it is insensitive to common factors and to cancellation in the normal
form. By Proposition~\ref{twoforms}, (d) holds exactly when (c) holds
for some system of equations satisfied by the list.
\end{rem}

\begin{rem}[One equation in two bases]\label{twobases}
Condition (iii) of Proposition~\ref{twoforms} asks for one linear
equation in which both substitutions may occur. It should not be
confused with two separate Mahler equations in $V_b$ and in $V_{b'}$,
which force rationality when $b$ and $b'$ are multiplicatively
independent~\cite{AB}. The operator in (iii), and not merely the
polynomial $Q$, must be nonzero: for $b=2$, $b'=4$ and $Q=Y^2-Y'$ the
operator vanishes, and (iii) would hold for every list. The operator in
(iii) may have to differ from the given ones. For instance
$P=1-V_{20}-V_{30}-V_{45}$ has the exponent vectors $(2,0,1)$,
$(1,1,1)$ and $(0,2,1)$ in the primes $2,3,5$. They span a plane,
since $30^2=20\cdot45$, and they are the three indecomposable elements
of the monoid of lattice points of that plane in $\N^3$. Suppose $P$
were a polynomial in $V_b$ and $V_{b'}$. Then $\operatorname{supp}P$
lies in $\N\nu(b)+\N\nu(b')$, where $\nu(b)$ is the exponent vector of
$b$. As $\operatorname{supp}P$ spans a plane, $\nu(b)$ and $\nu(b')$
are independent and span the same plane, so they are lattice points
of the monoid. Each indecomposable element of $\operatorname{supp}P$
would then be $\nu(b)$ or $\nu(b')$, which is impossible for three
elements. Hence $P$ is not a polynomial in two dilations. Multiplication
by $1-V_{20}-V_{45}+V_{30}$ gives $(1-V_{20}-V_{45})^2-V_{20}V_{45}$,
a polynomial in $V_{20}$ and $V_{45}$.

This is an instance of an explicit choice in (i)$\Rightarrow$(iii) in
dimension two. Let $a_1,a_2$ be the primitive generators of the extreme
rays of the cone generated by $\operatorname{supp}\Delta\setminus\{0\}$,
as in the proof of Corollary~\ref{twodirections}, let $\Lambda_W$ be
the group of lattice points of the plane spanned by
$\operatorname{supp}\Delta$, and let $m$ be the index of
$\Lambda'=\Z a_1+\Z a_2$ in $\Lambda_W$. For a character $\chi$ of
$\Lambda_W/\Lambda'$, the twist $X^a\mapsto\chi(a)X^a$ is a ring
automorphism of the polynomials supported in $\Lambda_W$. The product
$N$ of the $m$ twists of $\Delta$ is invariant under every twist, so
its support lies in $\Lambda'$, and also in the cone, hence in
$\N a_1+\N a_2$. Thus $N=Q(X^{a_1},X^{a_2})$ with $Q(0,0)=1$, and
$\Delta$ divides $N$ through the trivial twist. Hence (iii) holds with
$b=s(a_1)$ and $b'=s(a_2)$, the bases of the proof of
Corollary~\ref{twodirections}. For $P$ above, $a_1=(2,0,1)$,
$a_2=(0,2,1)$, $m=2$, and $N$ is the product just computed.
\end{rem}

\paragraph{Two bases involving three primes.}
Let $F_{2,15}(0)=0$ and
\[
 F_{2,15}(z)-F_{2,15}(z^2)-F_{2,15}(z^{15})=\frac z{1-z}.
\]
Here $L(1-X_2-X_3X_5)$ is spanned by $(1,0,0)$ and $(0,1,1)$, so
Theorem~A(1) applies. The only nonzero entry is $1/(1-X_2-X_3X_5)$ on
$\Theta_{0,1}$, and its class is nonzero. Hence $F_{2,15}(2/3)$ is
transcendental at the real and, separately, at the $2$-adic
place. Here \eqref{mark} fails since $(3/2)^e\notin\Z$ for
$e\ge1$. Any nonzero operator taking $F_{2,15}$ to a rational function is
divisible by $1-X_2-X_3X_5$, so involves all three primes. Its product
with the entry on $\Theta_{0,1}$ is nonzero, which also rules out a
polynomial right-hand side by Lemma~\ref{seed}.

The supported dilations are all $2^i15^j$, with coefficients
$\binom{i+j}{i}$. For $S=\{2,3,5\}$ their limiting prime shares
fill the segment
\[
 x_2=t,\qquad (x_3,x_5)=(1-t)(\log 3,\log 5)/\log 15,\qquad
 0\le t\le1 .
\]
Indeed take $i=\lfloor nt/\log 2\rfloor$ and
$j=\lfloor n(1-t)/\log 15\rfloor$ as $n\to\infty$.
Each region $x\ge b$ of Theorem~\ref{paircones} requires
$t\in[b_2,1-b_3-b_5]$, so the admissible $t$ form an interval of length
at most $1-\|b\|_1$.
Thus covering the segment costs at least one.
For any choice of distinguished prime and any fixed $c>0$ in
Theorem~\ref{face}(ii), its share is less than $c$ on some open
subinterval of $(0,1)$. Every direction there uses three primes,
excluding (i), and (iii) contributes only finitely many directions.
Thus Theorem~\ref{face} also fails to apply.

\section{Specialization under a finite coordinate trace}\label{thinsec}
Fix a prime $p$. We now allow the limiting directions to fill regions
of the simplex, provided that only finitely many of them have $x_p=0$.
Instead of separating all the shifts in \eqref{shifts}, we group nearby
shifts into short packets. Several families of divisibility regions
give simultaneous phases, and each summand of a shift can violate
the condition for at most one family. This separates the packets
(Lemma~\ref{thinpack}).

The difficulty is cancellation within a packet. We keep only one
weighted sum per packet, so we must show that these sums still
distinguish enough auxiliary polynomials. Rotations of $p$-power
order act diagonally on the sums. A linear Pl\"unnecke inequality
then gives the required rank (Proposition~\ref{thinrank}), and we
use the gap after the first packet with nonzero sum
(Lemma~\ref{thintransfer}). A comparison of determinants at nested
scales lets us dispense with Lemma~\ref{ev} at the cost of a weaker
lower bound.

\subsection{Limiting support and traces}\label{thindef}
Let $\Delta_S=\{x\in[0,1]^S:\sum_\ell x_\ell=1\}$. For a dilation
$s>1$ in $\sm$ put, as in Theorem~\ref{paircones},
\[
 x(s)=\Big(\frac{\nu_\ell(s)\log\ell}{\log s}\Big)_{\ell\in S}\in\Delta_S .
\]
For a vector $u=(u_\Theta)_\Theta$ of fractions in $\R$ let
$\operatorname{supp}u\subset\sm$ be the set of dilations $s(a)$ with
$[X^a]u_\Theta\ne0$ for some $\Theta$; as in
Section~\ref{operatorspace}, the seeds are not expanded. For a
finite-dimensional subspace $U$ of $\bigoplus_\Theta\R$ let
$\mathcal S(U)$ be the union of the supports of its elements, and let
$\Lambda(U)\subset\Delta_S$ be the set of limit points of $x(s)$ as
$s\to\infty$ in $\mathcal S(U)$. Since
$\operatorname{supp}\sum_ic_iu_i\subset\bigcup_i\operatorname{supp}u_i$,
the set $\mathcal S(U)$ is the union of the supports of any spanning
set of $U$.

\begin{lem}[Invariance of the limiting support]\label{thininv}
Let $U$ be a finite-dimensional subspace of $\bigoplus_\Theta\R$ with
image $W$ in $\mathcal Q_S$.
\begin{enumerate}\renewcommand{\theenumi}{\alph{enumi}}\renewcommand{\labelenumi}{(\theenumi)}
\item $\Lambda(U)$ is closed and depends only on $W$. It is empty if
and only if $W=0$.
\item For a second such subspace $U'$,
$\Lambda(U+U')=\Lambda(U)\cup\Lambda(U')$. For $0\ne P\in A$,
$\Lambda(PU)\subset\Lambda(U)$, with equality if $P$ is a monomial.
\item If $S\subset S'$, then the elements of $U$ are also symbols over
$S'$, and $\Lambda_{S'}(U)$ is the image of $\Lambda_S(U)$ under the
inclusion $\Delta_S\subset\Delta_{S'}$ that sets the new coordinates to
zero.
\end{enumerate}
\end{lem}
\begin{proof}
(a) Let $u_1,\ldots,u_h$ be a basis of $U$. The limit set of
the finite union $\bigcup_i\operatorname{supp}u_i$ is the union of the
limit sets, and each is closed. If $U'$ has the same image, write
$u_i=u'_i+w_i$ with $u'_i\in U'$ and polynomial vectors $w_i$. Then
$\operatorname{supp}u_i\subset\operatorname{supp}u'_i\cup
\operatorname{supp}w_i$ with $\operatorname{supp}w_i$ finite, so
$\Lambda(U)\subset\Lambda(U')$, and the converse holds by symmetry. If
$W=0$ we may take $U=0$. If $W\ne0$, some $u\in U$ has an entry in
$\R\setminus A$, which has infinitely many monomials; since $s$ is
injective on $\N^S$ and $\Delta_S$ is compact, $\Lambda(U)\ne\emptyset$.

(b) The first assertion holds because $\mathcal S(U+U')=\mathcal S(U)\cup
\mathcal S(U')$. Since $s(a+e)=s(a)s(e)$, every dilation in
$\operatorname{supp}Pu$ has the form $ss'$ with
$s\in\operatorname{supp}u$ and $s'$ in the finite set
$\operatorname{supp}P$. For $s>1$ and fixed $s'\ge1$ the vector
\[
 x(ss')=\frac{x(s)\log s+(\nu_\ell(s')\log\ell)_{\ell\in S}}{\log(ss')}
\]
differs from $x(s)$ by $O(1/\log s)$. For $P=X^e$ the support is
multiplied exactly by $s(e)$.

(c) A symbol over $S$ is a symbol over $S'$ with the same function and
the same coefficients, by Lemma~\ref{seed}, and $\nu_q(s)=0$ for
$s\in\sm$ and $q\in S'\setminus S$.
\end{proof}

We write $\Lambda(W)$ for $\Lambda(U)$. The \emph{limiting support}
of a list $B_1,\ldots,B_t$ in normal form is $\Lambda=\Lambda(W)$ for
the span $W$ of its classes. By the lemma it is the set of limit
points of $x(s)$ along the support of the list in the sense of
Section~\ref{operatorspace}. The \emph{trace} of the list at a prime
$p$ is
\[
 \Lambda_p=\Lambda\cap\{x\in\Delta_S:x_p=0\},
\]
where for $p\notin S$ we read $x_p=0$, so that $\Lambda_p=\Lambda$, in
accordance with Lemma~\ref{thininv}(c). For functions in $\mathcal F$
we use their symbols in a common alphabet (Lemma~\ref{seed}).
Thus $\Lambda$ and its traces depend only on the span of the classes.
They do not depend on the representatives, on the choice of a class
basis or on the alphabet, and they do not involve the point or the
place. A dilation $V_n$ multiplies a symbol by $X^{\nu(n)}$ and does
not change $\Lambda$. Nor does the passage from $B$ to $B^{[s]}$ in
Corollary~\ref{jetcor}, which multiplies each coefficient
$[X^a]B_\Theta$ by $s(a)^s$ and reindexes the seed as in
Corollary~\ref{jetcor}, fixing $\iota$.

For a polynomial $R$ with coefficients in a number field let
$h_{\rm aff}(R)$ be the absolute logarithmic height of the vector of
its coefficients augmented by the coordinate $1$, as in the
\hyperref[commonprime]{common-prime paragraph}.

\begin{thm}[Finite trace of the limiting support]\label{thin}
Let $B_1,\ldots,B_t$ be a list in normal form whose trace at some
prime $p$ is finite. Let $\alpha\ne0$ be algebraic, let $v$ be a place
of $\Q(\alpha)$ with $|\alpha|_v<1$, and fix an embedding of $K$
extending this realization in a completed algebraic closure. Write
$y$ for the values $F_{B_i}(\alpha)$ in that embedding.
\begin{enumerate}\renewcommand{\theenumi}{\alph{enumi}}\renewcommand{\labelenumi}{(\theenumi)}
\item The transcendence degree of $K(y)$ over $K$ is the class rank of
the list, and the ideal of relations over $K$ among the $y_i$ is
generated by the affine forms \eqref{ideal} evaluated at $\alpha$.
\item Fix $u\ge1$ and a number field $E_0$. There is $C$ such that
every $R\in E_0[Y_1,\ldots,Y_t]$ of degree at most $u$ outside this
ideal satisfies
\[
 \log^+|R(y)|_v^{-1}\le C\big(1+h_{\rm aff}(R)\big).
\]
\item For every $\eps>0$ there is $C_\eps$ such that the same
polynomials satisfy
$\log^+|R(y)|_v^{-1}\le C_\eps(1+h_{\rm aff}(R))^{1+\eps}$.
\end{enumerate}
The constants depend on the list, $p$, $\alpha$, $v$, the embedding,
$u$, $E_0$ and, in~(c), $\eps$. Assertions (a) and (c) are proved
without Lemma~\ref{ev}.
\end{thm}

Only (b) uses Lemma~\ref{ev}. Our proof gives no effective
constant in (b) or (c). The proof of (c)
avoids the subspace theorem, but its thresholds come from compactness
and from Theorem~\ref{fixedorder} (Remark~\ref{thineff}). For $R\in\Z[\mathbf Y]$ we have
$h_{\rm aff}(R)\le\log(2+\|R\|_\infty)$, so (b) has the shape of the
first bound in Theorem~\ref{localbound}. The hypothesis concerns the
whole list and one prime: in the proof, the same $p$ determines the
rotations, the fixed space $I_p$ of Section~\ref{rotinv} and the
condition of cleanness below.

For any finite list $(\theta^jF_{B_i})(z^n)$, $n\ge1$, the limiting
support is the union of the limiting supports of the $F_{B_i}$
used in that list (Lemma~\ref{thininv} and Corollary~\ref{jetcor}).
Thus the theorem applies under the same trace hypothesis.
Suppose the orders for each pair $(i,n)$ form an initial interval
starting at zero. At $\beta=\alpha^n$ the change from ordinary to Euler
derivative values is triangular over $K$, since
\[
 (\theta^j F)(\beta)=\sum_{a=0}^j S(j,a)\beta^a F^{(a)}(\beta),
\]
where $S(j,a)$ are Stirling numbers of the second kind. Its diagonal
entries $\beta^j$ are nonzero. Hence the transcendence degree of the
ordinary derivative values is the class rank of the \emph{Euler}
list. Substituting these linear forms for the Euler coordinates in
the affine generators of (a) gives generators of the entire ideal of
relations among the ordinary derivative values.

The following test is proved in Section~\ref{thintestproof}. For a
supported exponent $a\in\N^S$, that is, $[X^a]B_\Theta\ne0$ for some
entry, write $a=a_pe_p+a'$ and let $|a'|$ be the sum of the entries
of $a'$.

\begin{prop}[Recognizing a finite trace]\label{thintest}
Let $Q$, normalized by $Q(0)=1$, be the least common multiple of the
reduced denominators of all entries of a list, let $p\in S$, and let
$D\in K[X_\ell:\ell\ne p]$ be the restriction of $Q$ to $X_p=0$.
\begin{enumerate}\renewcommand{\theenumi}{\alph{enumi}}\renewcommand{\labelenumi}{(\theenumi)}
\item The trace at $p$ has at most as many connected components as
$D$ has distinct irreducible factors.
\item The following conditions are equivalent.
 \begin{enumerate}\renewcommand{\labelenumii}{(\roman{enumii})}
 \item The trace at $p$ is finite.
 \item The trace at $p$ is totally disconnected.
 \item There are $h\ge0$ nonzero vectors $v_1,\ldots,v_h\in\N^S$ with
 vanishing $p$-entry, and $C\ge1$, such that every supported exponent
 satisfies $|a'|\le C(1+a_p)$ or $a'=jv_i+w$ for some $1\le i\le h$,
 $j\in\N$ and $w\in\N^S$ with $|w|\le C(1+a_p)$. If $h=0$, only the
 first alternative is available.
 \end{enumerate}
\item If the trace at $p$ is finite, each of its points is $x(s(v))$
for a primitive $v\in\N^S$ with vanishing $p$-entry such that
$1-\lambda X^v$ divides $D$ for some $\lambda\in K^\times$.
\end{enumerate}
\end{prop}

In particular the trace at $p$ is finite when each reduced
denominator, restricted to $X_p=0$, is a polynomial in a single
monomial, which may depend on the entry. Indeed, if the restriction
of the denominator of an entry is a polynomial in $Y^v$, the expansion
at the beginning of Section~\ref{thintestproof} writes the coefficient
of $X_p^k$ as a polynomial of degree $O(1+k)$ times a power series in
$Y^v$, which gives (iii). This sufficient
condition is not necessary. For $S=\{2,3,5\}$, $p=2$, $Y=X_3$ and
$Z=X_5$,
\[
 \frac{1-YZ}{(1-Y)(1-Z)}=\frac1{1-Y}+\frac1{1-Z}-1
\]
has its support on the two axes, so its trace at $2$ consists of the
two vertices $e_3$ and $e_5$, while its reduced denominator is
$(1-Y)(1-Z)$. The finite set of candidate directions in (c)
depends on $D$ alone, but finiteness of the trace does not.
The symbol $1/((1-Y)(1-Z))$ has the same denominator, and
its trace at $2$ is the whole edge from $e_3$ to $e_5$.

\subsection{Scope}\label{thinscopesec}
The following table compares Theorem~\ref{thin} with the earlier
criteria for prescribed places. The entries are justified in
Remark~\ref{thinscope} and in the example that follows it.
\begin{center}\small
\begin{tabular}{@{}p{.3\linewidth}p{.27\linewidth}p{.36\linewidth}@{}}
\toprule
Criterion & Trace & Relation to Theorem~\ref{thin}\\
\midrule
Theorem~\ref{face}, Theorem~\ref{localbound} under its face condition
& at the distinguished prime, at most $1+\#\{i:p\nmid b_i\}$ points
& qualitative conclusions contained; better bound without
Lemma~\ref{ev}\\
Corollary~\ref{twodirections}, Theorem~A(1)
& at a prime of one base, at most one point
& contained; Corollary~\ref{twodirections} gives its bound without Lemma~\ref{ev}\\
\hyperref[commonprime]{One common prime}
& empty at that prime
& contained; shorter proof of the linear bound\\
Theorem~\ref{paircones}
& may be infinite at every prime
& neither contains the other\\
Theorems~A(2), A(3) and~B
& often the whole simplex
& not contained\\
\bottomrule
\end{tabular}
\end{center}

\begin{rem}[Scope of the finite-trace condition]\label{thinscope}
(1) Let the support satisfy the hypothesis of Theorem~\ref{face} with
primes $p,q$ and bases $b_i$. If supported dilations $s\to\infty$ have
$x(s)\to x$ with $x_p=0$, pass to a subsequence satisfying a single
condition of that theorem. Condition (ii) would give $x_p\ge c$,
condition (i) gives $x=e_q$ and condition (iii), with a fixed $b_i$,
gives $x=x(b_i)$, which has $x_p=0$ only if $p\nmid b_i$. Hence the
trace at $p$ is finite, and Theorem~\ref{thin} contains the rank and
ideal conclusions of Theorems~\ref{face} and~\ref{localbound} on these
supports. Assertion (b) improves the exponent of
Theorem~\ref{localbound} on them to $O(h)$, at the cost of
Lemma~\ref{ev}. Without that lemma the bound
$\exp\{-C_1h\exp(C_2(\log\log h)^a)\}$ of Theorem~\ref{localbound}
is better than (c), since $h\exp(C_2(\log\log h)^a)=o(h^{1+\eps})$
for each fixed $\eps>0$.

(2) Under the hypothesis of Corollary~\ref{twodirections}, its proof
writes every supported dilation as $s=wb^rb'^k$ with $1\le w\le C$,
$r,k\in\N$ and two bases $b,b'\ge2$ (called $p$ and $q$ there, where
they need not be prime), or with a single base. By the
formula for $x(ss')$ in the proof of Lemma~\ref{thininv}, $\Lambda$ is
contained in the segment from $x(b)$ to $x(b')$. For a prime $\ell\mid b$
the coordinate $x_\ell$ is positive at $x(b)$, so the trace at $\ell$
is contained in $\{x(b')\}$, and it is empty if $\ell\mid b'$ or if there
is a single base. By Proposition~\ref{diffspan} the hypothesis of
Theorem~A(1) implies that of Corollary~\ref{twodirections}, so
Theorem~\ref{thin} contains the qualitative conclusions of both.
Corollary~\ref{twodirections} gives its bound without Lemma~\ref{ev};
for a common prime that bound is linear.

(3) In the \hyperref[commonprime]{common-prime paragraph} every
supported dilation satisfies $\nu_p(s)\log p\ge c\log s-C$. Then
$\Lambda\subset\{x_p\ge c\}$ and the trace at $p$ is empty. That
paragraph proves the linear bound directly, without packets.

(4) Theorem~\ref{thin} does not contain Theorem~\ref{paircones}. On
$S=\{2,3,5\}$ take the symbol
\[
 \sum_{i\ne j}\frac1{(1-X_i)(1-X_i^5X_j)}
\]
at the seed $\Theta_{0,1}$, the sum over ordered pairs of distinct
primes. The summand for $(i,j)$ has support $\{i^aj^b:a\ge5b\ge0\}$
with all coefficients equal to $1$, so the coefficients of the sum are
positive on the union of these supports. Hence $\Lambda$ is the union
of the six segments from $e_i$ to
\[
 P_{ij}=\frac{5\log i\,e_i+\log j\,e_j}{5\log i+\log j}.
\]
The trace at $2$ contains the segments from $e_3$ to $P_{35}$ and from
$e_5$ to $P_{53}$, and similarly at $3$ and $5$; at any other prime
the trace is $\Lambda$. No trace is finite. On the segment from $e_i$
to $P_{ij}$ the coordinate $x_i$ is at least
$\lambda_i=\min_{j\ne i}5\log i/(5\log i+\log j)$. The regions
$\{x_i\ge\lambda_i\}$ cover $\Lambda$, with total cost
$\sum_i(1-\lambda_i)=0.317\ldots+0.226\ldots+0.120\ldots<0.67$, so
Theorem~\ref{paircones} applies. Conversely the example below
satisfies the hypothesis of Theorem~\ref{thin} and admits no strict
cover.

(5) One prime must serve for the whole list. Let $F_{23}$ and $F_{57}$
be the solutions of $f-V_2f-V_3f=z/(1-z)$ and
$f-V_5f-V_7f=z/(1-z)$. Each satisfies the hypothesis, with trace
$\{e_3\}$ at $2$ and $\{e_7\}$ at $5$ respectively. The limiting
support of the pair is the union of the edges $[e_2,e_3]$ and
$[e_5,e_7]$, and every trace of the pair contains an edge. In the
real embedding no result of this article decides whether
$F_{23}(2/3)$ and $F_{57}(2/3)$ are algebraically independent:
Theorem~\ref{main}(c) gives the rank formula at the real or at the
$2$-adic place, and the proof does not identify which
(Section~\ref{opencases}).

(6) A finite trace is not necessary for the conclusions of Theorem~A.
For the solutions of $(1-V_2-V_3-V_5)f=\Theta$ with
$\Theta=\iota$ or $\Theta_{0,1}$, the support
consists of all dilations $2^a3^b5^c$, the limiting support is
$\Delta_{\{2,3,5\}}$, and every trace is an edge or the whole simplex.
The weight $\nu_2\nu_3\nu_5$ of Theorem~B has the symbol
$\prod_{q\in\{2,3,5\}}X_q/(1-X_q)$ at $\Theta_{0,1}$, since the
coefficient of $z^n$ in $F_B$ counts the $a\le\nu(n)$ with all
$a_q\ge1$; its limiting support is again the whole simplex.
Theorem~\ref{thin} does not apply to these functions and says nothing
about their values. Theorem~A(3) gives the rank for the seed $\iota$,
and Theorem~B for the weight $\nu_2\nu_3\nu_5$. For the seed
$\Theta_{0,1}$ the value at $2/3$ in the real embedding is not decided
by this article (Section~\ref{opencases}).
\end{rem}

\paragraph{Three bases.} Let $F_{6,10,15}(0)=0$ and
\[
 F_{6,10,15}(z)=\frac z{1-z}+F_{6,10,15}(z^6)+F_{6,10,15}(z^{10})+F_{6,10,15}(z^{15}).
\]
Its symbol is $1/\Delta$ at $\Theta_{0,1}$, with
$\Delta=1-X_2X_3-X_2X_5-X_3X_5$. The exponent vectors $(1,1,0)$,
$(1,0,1)$ and $(0,1,1)$ have determinant $-2$, so each product
$6^i10^j15^l$ has a unique such representation, and its coefficient in
$1/\Delta$ is the multinomial coefficient of $(i,j,l)$. Hence the
support is the set of these products, and $\Lambda$ is the triangle
with vertices $x(6)$, $x(10)$ and $x(15)$. Its traces at $2$, $3$ and
$5$ are $\{x(15)\}$, $\{x(10)\}$ and $\{x(6)\}$. None of the earlier
support criteria for specialization at every contracting place applies.
\begin{itemize}
\item The support of $\Delta$ spans $\Q^3$, so neither
Corollary~\ref{twodirections} nor Theorem~A(1) applies, and the powers
of $15$ have no share of $2$, those of $10$ none of $3$ and those of $6$
none of $5$, so there is no common prime.
\item Theorem~\ref{face} does not apply, for any choice of the primes
$p,q$ and of the bases $b_i$. Let $b\in\{6,10,15\}$ be prime to $p$
and let $b',b''$ be the other two bases. The dilations
$s_j=b^{j^2}(b'b'')^j$ are supported, their share of $p$ tends to zero,
and they are divisible by $30^j$, so for large $j$ they satisfy
neither (i) nor (ii). If infinitely many of them satisfied (iii) with
the same base $b_i$, comparing directions would give that $\nu(b_i)$ is
parallel to $\nu(b)$. A linear form vanishing on $\nu(b)$ but not on
$\nu(b')+\nu(b'')$ would then be bounded on these $\nu(s_j)$, whereas
its value at $\nu(s_j)$ is $j$ times a nonzero constant.
\item There is no strict cover. Discard the regions that miss $\Lambda$.
If two regions $\{x\ge b\}$ and
$\{x\ge b'\}$ meet, then $\|\max(b,b')\|_1\le1$, and the region of
$\min(b,b')$ contains both, with cost
$1-\|b\|_1-\|b'\|_1+\|\max(b,b')\|_1$ at most the sum of the two costs.
Since $\Lambda$ is connected, merging regions that meet $\Lambda$
reduces any finite cover to a single region of no greater total cost.
That region contains $\Lambda$, on which every coordinate has minimum
zero, so its anchor is zero and its cost is one.
\end{itemize}
The same arguments apply to $m\ge3$ distinct primes and the $m$
products of all but one of them. The exponent matrix has zeros on the
diagonal and ones elsewhere, so its determinant is $(-1)^{m-1}(m-1)$;
the limiting support is the simplex
spanned by the points $x(b)$ of the bases, and the trace at each of
these primes is the single point $x(b)$ for the base $b$ prime to it.

\begin{cor}[Several bases]\label{steps}
Let $b_1,\ldots,b_m\ge2$ be integers and $p$ a prime. If any $b_i$
are prime to $p$, assume that all such $b_i$ are powers of a single
integer $b\ge2$. For
$1\le l\le h$ let $\Theta_l$ be a seed, $a_{l,1},\ldots,a_{l,m}\in K$,
and let $F_l\in zK[[z]]$ be the solution of
\[
 F_l(z)=\Theta_l(z)+\sum_{i=1}^ma_{l,i}F_l(z^{b_i}).
\]
Every finite list of functions $(\theta^jF_l)(z^n)$, with $j\ge0$ and
$n\ge1$, has empty trace at $p$ if $p$ divides every $b_i$, and trace
contained in $\{x(b)\}$ otherwise. Hence, for every nonzero algebraic
$\alpha$, every
place $v$ of $\Q(\alpha)$ with $|\alpha|_v<1$ and every embedding as in
Theorem~\ref{thin}, the values $(\theta^jF_l)(\alpha^n)$ satisfy (a),
(b) and (c) of that theorem.
\end{cor}
\begin{proof}
Enlarge $S$ by $p$, the prime factors of the $b_i$ and of the indices
$n$, and the conductors of the seeds. Put
$P_l=1-\sum_ia_{l,i}X^{\nu(b_i)}$, so that $P_l(0)=1$. By
Corollary~\ref{scalar}, $F_l=F_{B_l}$ for the symbol with the single
entry $1/P_l$ at $\Theta_l$. By the proof of Corollary~\ref{jetcor},
$\theta^jF_l$ has the single entry $1/P_l^{(j)}$, with
$P_l^{(j)}=1-\sum_ia_{l,i}b_i^jX^{\nu(b_i)}$, at the seed
$\theta^j\Theta_l$, and $V_n$ multiplies a symbol by $X^{\nu(n)}$.
Expanding the reciprocal geometrically, every supported dilation of
$(\theta^jF_l)(z^n)$ has the form $n\prod_ib_i^{k_i}$ with
$k_i\in\N$. By the formula for $x(ss')$ in the proof of
Lemma~\ref{thininv}, its limit points lie in the convex hull of the
$x(b_i)$. A convex combination has vanishing $p$-coordinate only if
its weights are carried by the $b_i$ prime to $p$. If there are none,
the trace is empty. Otherwise all such $b_i$ have $x(b_i)=x(b)$.
By Lemma~\ref{thininv}(b) the same holds for any finite
list. Theorem~\ref{thin} now applies.
\end{proof}

For the bases $6$, $10$ and $15$ take $p=2$ and $b=15$.
Corollary~\ref{firstpowers} then computes the rank: for the function
$F_{6,10,15}$ above, the values $F_{6,10,15}(\alpha^n)$ with $1\le n\le N$ have
transcendence degree $N-\lfloor N/15\rfloor$ at every contracting
place of every nonzero algebraic $\alpha$, for instance $94$ for
$N=100$.

\subsection{An adapted basis and the order of choices}\label{thinplan}
We now prove Theorem~\ref{thin}. Until the end of
Section~\ref{thintr} we assume that the list is a class basis of
$t\ge1$ functions; the reduction is made there. Enlarge $S$ to contain
$p$, and let $I_p\subset\mathcal Q_S$ be the space of classes fixed by
all rotations of $p$-power order (Section~\ref{rotinv}).

\paragraph{The adapted basis.} Let $W$ be the span of the classes.
Choose functions $\mathbf y=(y_1,\ldots,y_{t-r})$ in the $K$-span of the
list whose classes form a basis of $W\cap I_p$, and complete them by
$\mathbf f=(f_1,\ldots,f_r)$ to a basis of $W$. Their symbols are linear
combinations of the given ones, so by Lemma~\ref{thininv} they have
the same limiting support. Let $\mathcal S$ be the union of their
supports. Write $\xi=(\mathbf y,\mathbf f)(\alpha)$ in the fixed
embedding.

\paragraph{Rotations.} The classes of $\mathbf f$ are independent
modulo $I_p$. Put $k=r+1$. By Lemma~\ref{rotcopies}, applied to the
span of these classes in $\mathcal Q_S/I_p$, there are roots of unity
$\zeta_1=1,\zeta_2,\ldots,\zeta_k$ of $p$-power order whose rotated
copies of that span are in direct sum. Fix a power $q\ge p$ of $p$
with $\zeta_i^q=1$ for all $i$. The functions
\begin{equation}\label{thintuple}
 \mathbf y,\qquad \mathbf f(\zeta_iz)-\mathbf f(z)\quad(2\le i\le k)
\end{equation}
have the form $F_B$ by (F1) of Section~\ref{rotinv}, and their classes are
independent. Indeed, reducing a linear relation modulo $I_p$ removes
$\mathbf y$ and leaves $\sum_{i\ge2}(g_i-1)w_i\equiv0$, where
$g_i$ is the rotation by $\zeta_i$ and $w_i$ is a combination of the
classes of $\mathbf f$; since $g_1=1$, directness gives $g_iw_i\equiv0$,
hence $w_i\equiv0$ and $w_i=0$, and then the relation among the
classes of $\mathbf y$ is trivial. If $r=0$ then $k=1$ and
\eqref{thintuple} is $\mathbf y$.

\paragraph{The share of $p$ in $\mathbf y$.} By (F2) of Section~\ref{rotinv},
each reduced denominator of an entry of a symbol of $\mathbf y$,
normalized at the origin, has the form $1-X_pQ'$ with $Q'\in A$. In
the geometric expansion each monomial of $X_pQ'$ contributes at least
one to the exponent of $p$ and a bounded amount to the logarithm of the dilation,
and the numerators add finitely many translations. Hence there are
$c_y>0$ and $C_y$ with $\nu_p(s)\log p\ge c_y\log s-C_y$ on the
supports of the symbols of $\mathbf y$. Put $c=\min(1/2,c_y/2)$, and
$c=1/2$ if $r=t$.

\paragraph{Scales, witnesses and clean indices.} For a real $H\ge3$
put $M=\log H$, $G=\lfloor M^2\rfloor$, $s_0=|S|+2$ and $B=H/M^{s_0}$.
Fix $J\ge2$. The sets $\mathcal N$ and $\mathcal T_L$ below differ from
those of Section~\ref{shiftsec} by the range $2JH$. A \emph{witness} of a
positive integer $n$ is an $s\in\mathcal S$ with $s\ge B$ and $s\mid n$.
Let $\mathcal N$ be the set of $n\le2JH$ having a witness. We call $n$
\emph{clean} if it has a witness $s$ with $p^{\nu_p(s)}\le q$ or
$\nu_p(s)\log p\ge cM$. For $L\ge1$ let $\mathcal T_L$ be the set of
sums of at most $L$ members of $\mathcal N$, allowing repetitions and
the empty sum, and $\mathcal T_L^{\rm cl}$ the subset of sums of clean
members.

\paragraph{Tails.} Split each function of the adapted basis into the
prefix of complete terms of dilation $s<B$ and its tail, writing
$\mathbf y=\boldsymbol\tau_y+\mathbf y^\circ$,
$\mathbf f=\boldsymbol\tau_f+\mathbf f^\circ$, and put
$\mathbf F_i=\mathbf f^\circ(\zeta_iz)$, so that $\mathbf F_1=\mathbf f^\circ$.
Through degree $2JH$ every tail has its coefficients on $\mathcal N$.
For large $M$ two further facts hold. If $\coef n y_l^\circ\ne0$, then
$n$ has a witness from the support of $y_l$, with
$\nu_p(s)\log p\ge c_y(M-s_0\log M)-C_y\ge cM>\log q$; thus $n$ is
clean and divisible by $q$, and $\mathbf y^\circ(\zeta_iz)=\mathbf y^\circ(z)$.
Moreover, if $\coef n(\mathbf F_i-\mathbf F_1)=(\zeta_i^n-1)\coef n\mathbf f^\circ$
is nonzero, then $q\nmid n$ and $\coef n\mathbf f^\circ\ne0$. Hence $n$
has a witness and every such witness satisfies $p^{\nu_p(s)}<q$,
so $n$ is clean. Through degree $2JH$ the tails
of \eqref{thintuple} have their coefficients on clean indices.

\paragraph{Order of choices.} The constants are chosen in the order
of the following table; each depends only on those in earlier rows.
Here $e=[E:\Q]$, $\lambda=-\log|\alpha|_v$, and $C=c_\alpha+1$, with
$c_\alpha=\log a_\alpha+\max_\varsigma\log^+|\varsigma\alpha|$ for a
positive integer $a_\alpha$ with $a_\alpha\alpha$ integral, the maximum
over the complex embeddings $\varsigma$ of $E$. By the
\hyperref[transfertrunc]{truncation step} of the proof of
Lemma~\ref{transfer}, applied with $d'=2d$, the integer
$Q=a_\alpha^{\lfloor H\rfloor}Q_\tau^{2d}$ and the cleared houses of the coefficients of
$\alpha^j(\mathbf Y-\boldsymbol\tau(\alpha))^\nu$ for $j\le H$ and
$|\nu|\le2d$ are at most $\exp(CH)$, for fixed $d$ and $J$ and all
large $H$; $C$ does not depend on $d$ or $J$. Put
$C_\alpha=(e+1)c_\alpha/50$. The number $C_{2d}$ is the constant of
Theorem~\ref{fixedorder} for the functions \eqref{thintuple} and
degree $2d$.
\begin{center}\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{.79\linewidth}@{}}
\toprule
Stage & Choices\\
\midrule
List & $\mathbf y$, $\mathbf f$, $r$, $k=r+1$; $\zeta_1,\ldots,\zeta_k$
and $q$; $c_y$, $C_y$, $c$; the trace points $x^{(1)},\ldots,x^{(g)}$
and $m=g+1$.\\
Point & A number field $E$ containing $E_0$, $\alpha$ and the data;
$e$, $\lambda$, $C$, $C_\alpha$; $\rho,\eta>0$ with
$(e+1)\rho+C_\alpha\eta<\lambda/2$ and $\eta<1/10$;
$c_0=9/(672q\lceil200\pi q/\eta\rceil)$ and
$c_1=c_0/(k\,(t-r)!\,((k-1)r)!^{1/k})$.\\
Degree & $u$; $d\ge\max(u,t)$ with
$\rho c_1d^{\,t-r/k}\ge4e(C+2)u(3d)^{t-1}$;
$K_d=8e\binom{t+2d}{t}/(\rho c_1d^{\,t-r/k})$; $L=(k+1)d$;
$J>2C_{2d}+2$; $N\ge(400(4L+1)q/\eta)^2$.\\
Families & $\tau_j,\nu_j,\kappa_j$ for $j\le N$ (Lemma~\ref{thinfam});
$\sigma\le\min_j\Delta_j^2/(100(m+1))$ for (b), or $\omega_j$ and
$\sigma$ as in Section~\ref{thinnest} for (c).\\
Scale & $H\ge\max(H_0,K_d\ell(R_0))$ for (b); a selected scale for (c).\\
\bottomrule
\end{tabular}
\end{center}
The choice of $d$ is possible because $k>r$, so that
$t-r/k>t-1$. The density $c_0$ depends only on $q$ and $\eta$, and
$c_1$ only on $q$, $\eta$, $t$ and $r$; neither depends on $d$, $J$,
$N$ or the families.

\subsection{Families of regions}\label{thinfamsec}
For $b\in[0,1]^S$ with $\|b\|_1\le1$ the region $\{x\ge b\}$ is taken
in $\Delta_S$, coordinatewise, and has cost $1-\|b\|_1$, as in
Theorem~\ref{paircones}. For $b$ as above put
\[
 D(b)=\prod_{\ell\in S}\ell^{\lfloor b_\ell M/\log\ell\rfloor},\qquad
 c_S=\prod_{\ell\in S}\ell,
\]
so that $H^{\|b\|_1}/c_S\le D(b)\le H^{\|b\|_1}$.

\begin{lem}[Families of regions]\label{thinfam}
Suppose that $\Lambda_p=\{x^{(1)},\ldots,x^{(g)}\}$ is finite, $g\ge0$,
put $m=g+1$, and fix $N\ge1$. Choose $0<\tau_1<c$ and recursively, for
$j=1,\ldots,N$, numbers $\nu_j,\kappa_j\in(0,\tau_j/(4m)]$ and
$\tau_{j+1}$ as follows. The family $\mathfrak F_j$ consists of the
anchors $b_{j,l}=(1-\nu_j)x^{(l)}$ for $l\le g$ and $b_{j,m}=\tau_je_p$.
Let $O_j$ be the union of the interiors, relative to $\Delta_S$, of
their regions. Then $\Lambda\setminus O_j$ is compact and disjoint from
$\{x_p=0\}$. If it is empty, take $\tau_{j+1}=\tau_j/2$.
Otherwise take $\tau_{j+1}$ to be half the smaller of $\tau_j$ and
the minimum of $x_p$ on it. Put $b'_{j,i}=(1-\kappa_j)b_{j,i}$,
$\beta_{j,i}=\|b'_{j,i}\|_1$ and $D_{j,i}=D(b'_{j,i})$.
\begin{enumerate}\renewcommand{\theenumi}{\roman{enumi}}\renewcommand{\labelenumi}{(\theenumi)}
\item The margin $\Delta_j=1-\sum_i(1-\beta_{j,i})$ is at least
$\tau_j/2$. Moreover $\beta_{j,m}\ge\tau_j/2$, $\beta_{j,i}\ge\Delta_j$
for all $i$, and $\beta_{j,l}\ge1-\nu_j-\kappa_j$ for $l\le g$.
\item Every point of $\Lambda$ lies in $O_j$ for all $j$ except at most
one, and every point of $\Lambda$ with $x_p=0$ or $x_p\ge c$ lies in
every $O_j$.
\item For all sufficiently large $H$, every $s\in\mathcal S$ with
$B\le s\le2JH$ is divisible by some $D_{j,i}$ for all $j$ except at
most one, and for all $j$ if $p^{\nu_p(s)}\le q$ or $\nu_p(s)\log p\ge cM$.
\end{enumerate}
\end{lem}
\begin{proof}
(i) Since $\|x^{(l)}\|_1=1$, the total cost is
\[
 1-(1-\kappa_j)\tau_j+g\big(1-(1-\kappa_j)(1-\nu_j)\big)
 \le1-\tau_j+\kappa_j\tau_j+g(\kappa_j+\nu_j)\le1-\frac{\tau_j}2 .
\]
A single cost is at most the total, which gives $\beta_{j,i}\ge\Delta_j$.
The other inequalities are immediate.

(ii) Points with $x_p>\tau_j$ lie in the relative interior of the broad
region. Each $x^{(l)}$ lies in the relative interior of
$\{x\ge(1-\nu_j)x^{(l)}\}$, because $x^{(l)}_\ell>(1-\nu_j)x^{(l)}_\ell$
whenever $x^{(l)}_\ell>0$. Hence $\Lambda\setminus O_j$ is a compact
subset of $\{0<x_p\le\tau_j\}$, and by the choice of $\tau_{j+1}$ it
lies in $\{x_p>\tau_{j+1}\}$. For $j<j'$ we have
$\Lambda\setminus O_j\subset\{x_p>\tau_{j'}\}$ and
$\Lambda\setminus O_{j'}\subset\{x_p\le\tau_{j'}\}$, so no point lies
outside two of the $O_j$.
Points with $x_p\ge c>\tau_1$ and the trace points lie in every $O_j$.

(iii) If $x(s)\ge(1-\kappa_j/2)b_{j,i}$ and $s\ge B$, then
$\nu_\ell(s)\log\ell\ge(1-\kappa_j/2)b_{j,i,\ell}(M-s_0\log M)\ge
b'_{j,i,\ell}M$ as soon as $\kappa_jM\ge2s_0\log M$, so
$D_{j,i}\mid s$. Suppose that along a sequence $H\to\infty$ there are
$s_H\in\mathcal S$, $B\le s_H\le2JH$, with
$x(s_H)\not\ge(1-\kappa_j/2)b_{j,i}$ for all $i$, for two fixed indices
$j$. Since $s_H\to\infty$, a subsequence has $x(s_H)\to x\in\Lambda$.
By (ii), $x\in O_j$ for one of the two indices, so $x\ge b_{j,i}$ for
some $i$. Then $x_\ell>(1-\kappa_j/2)b_{j,i,\ell}$ whenever
$b_{j,i,\ell}>0$, and the same holds for $x(s_H)$ when $H$ is large, a
contradiction. If $p^{\nu_p(s_H)}\le q$, then $x_p(s_H)\le\log q/\log B\to0$.
If $\nu_p(s_H)\log p\ge cM$, then $x_p(s_H)\ge cM/\log(2JH)\to c$. In
both cases the limit lies in every $O_j$, and the same argument
excludes a single failing index.
\end{proof}

\subsection{Simultaneous phases}\label{thinphasesec}
In this subsection and the next, $\|\cdot\|$ denotes the distance from
a real number to the nearest integer, and
$\mathbf e(x)=\exp(2\pi ix)$ for real $x$. For a family $\mathfrak F_j$ and a scale
$H$ consider the condition
\begin{equation}\tag{NR}\label{thinNR}
 \text{no }x\in\Z^m\text{ has }D_{j,i}\mid x_i,\ |x_i|\le H^{1+3\sigma}
 \ (1\le i\le m)\text{ and }0<|x_1+\cdots+x_m|\le H^{3\sigma}.
\end{equation}

\begin{lem}[No short relations]\label{thinnr}
If $0<\sigma\le\Delta_j^2/(100(m+1))$, then \eqref{thinNR} holds for
$\mathfrak F_j$ at every sufficiently large $H$. This proof gives
no effective threshold.
\end{lem}
\begin{proof}
Suppose that $x$ violates \eqref{thinNR} at arbitrarily large $H$, and
put $x_0=-(x_1+\cdots+x_m)$, so that $0<|x_0|\le H^{3\sigma}$. Among
the subsets $I\subset\{1,\ldots,m\}$ with $x_0+\sum_{i\in I}x_i=0$
choose one of least cardinality. The terms $x_0$ and $x_i$, $i\in I$,
are nonzero, sum to zero and have no nonempty proper zero subsum: such
a subsum containing $x_0$ would contradict minimality, and its
complement would contain $x_0$. Let $Y=\max_{i\in I}|x_i|=|x_l|$. Then
$H^{\Delta_j}/c_S\le D_{j,l}\le Y\le H^{1+3\sigma}\le H^2$, since
$\sigma<1/3$. With $b(\cdot)$ as in Lemma~\ref{ev}, $b(D_{j,i})=1$,
so $b(x_i)\le|x_i|/D_{j,i}\le c_SH^{1-\beta_{j,i}+3\sigma}$, and
$b(x_l)\le c_SYH^{-\beta_{j,l}}$. Since
$\sum_{i\ne l}(1-\beta_{j,i})=\beta_{j,l}-\Delta_j$,
\[
 b(x_0)\prod_{i\in I}b(x_i)\le c_S^m\,Y H^{3m\sigma-\Delta_j}
 \le c_S^mYH^{-\Delta_j/2}\le c_S^mY^{1-\Delta_j/4}\le Y^{1-\Delta_j/8}
\]
for large $H$, using $3m\sigma\le\Delta_j/2$ and $H\ge Y^{1/2}$. Apply
Lemma~\ref{ev} with $L=Y$, $\gamma=1-\Delta_j/8$, $\eps=\Delta_j/16$
and length bound $m+1$. It gives
$\htq(x_l/x_0)\le Y^{1-\Delta_j/16}$. But
$\htq(x_l/x_0)\ge Y/|x_0|\ge YH^{-3\sigma}\ge Y(c_SY)^{-3\sigma/\Delta_j}$,
and $3\sigma/\Delta_j<\Delta_j/16$. This is a contradiction for
large $H$.
\end{proof}

\begin{lem}[Simultaneous phases]\label{thinphase}
Let $\sigma>0$. For all sufficiently large $H$ the following holds
whenever every family satisfies \eqref{thinNR} at $H$. For every
$\theta_0\in\mathbb R/\Z$ there are $\theta_1,\ldots,\theta_N$ with
$\|\theta_j-\theta_0\|\le H^{-\sigma}$ such that for every
$n\in\mathcal N$
\[
 \|n\theta_j\|\le H^{-\sigma/2}\qquad(j\notin E(n)),
\]
where $E(n)$ has at most one element and is empty if $n$ is clean.
\end{lem}
\begin{proof}
For each family the lemma is a quantitative form of Kronecker's
theorem on inhomogeneous approximation (compare \cite{Cassels}): the
absence of short relations \eqref{thinNR} takes the place of
Kronecker's condition on integer relations, and the Fej\'er kernels give
the exponents needed here. For an integer $Q\ge1$ let
$F_Q(t)=\sum_{|h|<Q}(1-|h|/Q)\mathbf e(ht)=\sin^2(\pi Qt)/(Q\sin^2\pi t)$
be the Fej\'er kernel. Put $w=\lceil1/\sigma\rceil+m+2$ and
$\Phi_Q=F_Q^w/\int_0^1F_Q^w$. Its Fourier coefficients are
nonnegative, vanish at frequencies $|h|\ge wQ$, and equal $1$ at
$h=0$. From $|\sin\pi t|\ge2\|t\|$ we get
$F_Q(t)\le\min(Q,(4Q\|t\|^2)^{-1})$, and on $\|t\|\le1/(2Q)$ we have
$F_Q(t)\ge4Q/\pi^2$. Hence
\[
 \Phi_Q(t)\le Q(\pi^2/4)^w\min\big(1,(2Q\|t\|)^{-2w}\big).
\]
Fix a family $j$ and put $Q_0=\lceil H^{2\sigma}\rceil$ and
$Q_i=\lceil H^{1-\beta_{j,i}+2\sigma}\rceil$. Expanding in Fourier series,
\[
 I=\int_0^1\Phi_{Q_0}(t-\theta_0)\prod_{i=1}^m\Phi_{Q_i}(D_{j,i}t)\,\dd t
\]
is a sum over the integer solutions of $h+\sum_ih_iD_{j,i}=0$ with
$|h|<wQ_0$ and $|h_i|<wQ_i$. For large $H$ the vector
$x_i=h_iD_{j,i}$ satisfies $|x_i|\le H^{1+3\sigma}$, and
$|h|\le H^{3\sigma}$, so \eqref{thinNR} leaves only solutions with
$h=0$. Their terms are nonnegative, and the term with all $h_i=0$
equals $1$, so $I\ge1$. Outside the box
\[
 \|t-\theta_0\|\le H^{-\sigma},\qquad
 \|D_{j,i}t\|\le H^{\beta_{j,i}-1-\sigma}\quad(1\le i\le m),
\]
one factor has $2Q\|\cdot\|\ge2H^\sigma$, and since
$Q_0\prod_iQ_i\le2^{m+1}H^{1+2(m+1)\sigma}$ the integrand is at most
$(\pi^2/4)^{w(m+1)}2^{m+1}H^{1+2(m+1)\sigma-2w\sigma}\ll H^{-1}$. For
large $H$ the box therefore has positive measure; let $\theta_j$ be a
point of it.

Let $E(n)$ be the set of $j$ such that no witness of $n$ is divisible
by any $D_{j,i}$. By Lemma~\ref{thinfam}(iii), applied to one witness,
$|E(n)|\le1$, and $E(n)=\emptyset$ if $n$ is clean. For $j\notin E(n)$
write $n=n'D_{j,i}$ with $n'\le2JH/D_{j,i}\le2Jc_SH^{1-\beta_{j,i}}$.
Then $\|n\theta_j\|\le n'\|D_{j,i}\theta_j\|\le2Jc_SH^{-\sigma}\le
H^{-\sigma/2}$ for large $H$.
\end{proof}

\subsection{Packets of shifts}\label{thinpacksec}
\begin{lem}[Packets]\label{thinpack}
Let $0<\eta<1/10$, $L\ge1$ and $N\ge(400(4L+1)q/\eta)^2$, and put
$N_1=\lceil200\pi q/\eta\rceil$ and $c_0=9/(672qN_1)$. Let $\sigma>0$ and
suppose that $\theta_1,\ldots,\theta_N$ satisfy the conclusion of
Lemma~\ref{thinphase} with this $\sigma$ and $\theta_0=1/(3qG)-1/q$. For
all $H$ larger than a threshold depending on $\sigma$ and on the data
above, there is $\mathcal E\subset[0,H]\cap\Z$ with
$|\mathcal E|\ge c_0H/G$ such that the following holds. Call
\emph{packets} the classes of the equivalence relation on
$\mathcal P=(\mathcal E+\mathcal T_L)\cap[0,2JH]$ generated by
$|a-a'|\le G$.
\begin{enumerate}\renewcommand{\theenumi}{\roman{enumi}}\renewcommand{\labelenumi}{(\theenumi)}
\item Every packet has diameter less than $\eta G/50$, and distinct
packets are at distance greater than $G$.
\item If $j+n$ and $j'+n'$ lie in one packet, with $j,j'\in\mathcal E$
and $n,n'\in\mathcal T_L$, then $n\equiv n'\pmod q$.
\item Each packet contains at most one element of
$\mathcal E+\mathcal T_L^{\rm cl}$.
\end{enumerate}
\end{lem}
\begin{proof}
Put $\varphi_0=1/(3qG)$ and $\varphi_i=\theta_i+1/q$, so that
$\|\varphi_i-\varphi_0\|\le H^{-\sigma}$. Take $t_1,\ldots,t_N$ independently and uniformly in
$\{0,1/3,2/3\}$. For an integer $j$ put
$Z_j=\sum_i\mathbf e(t_i+j\varphi_i)$. In the second and fourth
moments each $t_i$ has frequency between $-2$ and $2$. Averaging
kills every nonzero frequency in this range. Matching indices gives
$\mathbb E|Z_j|^2=N$ and $\mathbb E|Z_j|^4=2N^2-N$, so the
Paley--Zygmund inequality gives $|Z_j|\ge\sqrt N/2$ with probability at
least $(9/16)N^2/(2N^2-N)\ge9/32$. Since $[0,H]$ contains
$\lfloor H\rfloor+1\ge H$ integers, the expected number of
$j\in[0,H]$ with $|Z_j|\ge\sqrt N/2$ is at least $9H/32$. Fix $t$ for
which at least $9H/32$ integers $j\in[0,H]$ have $|Z_j|\ge\sqrt N/2$.
Among them
keep those with $\arg Z_j$ in a common sector of angle
$2\pi/N_1\le\eta/(100q)$, and then those with $j\varphi_1$ in a common
arc of $\mathbb R/\Z$ of length $1/N_2$, where $N_2=\lceil20qG\rceil\le21qG$.
The retained set $\mathcal E$ has at least
$9H/(32N_1N_2)\ge c_0H/G$ elements. A direct pigeonhole on the $N$
phases $j\varphi_i$ would cost a factor $N_2^{-N}$ in the density and
make $c_0$ depend on $d$; the random sums $Z_j$ cost only $N_1^{-1}$,
independently of $N$.

Let $a=j+n$ and $a'=j'+n'$ with $j,j'\in\mathcal E$, $n,n'\in\mathcal T_L$
and $|a-a'|\le G$, and put $h=a-a'$. Write $n$ and $n'$ as sums of
members of $\mathcal N$, and exclude the at most $2L$ indices $i$ lying
in some $E(\cdot)$ of a summand. For the other indices
$\|(n-n')\theta_i\|\le2LH^{-\sigma/2}$, and since
$(j-j')\varphi_i=h\varphi_i-(n-n')\theta_i-(n-n')/q$,
\[
 (j-j')\varphi_i\equiv\psi+\eps_i\pmod1,\qquad
 \psi=h\varphi_0-(n-n')/q,\qquad
 |\eps_i|\le2LH^{-\sigma/2}+GH^{-\sigma}.
\]
Hence $|Z_j-\mathbf e(\psi)Z_{j'}|\le4L+1$ for large $H$. For nonzero
complex numbers the distance between their unit directions is at most
twice their distance divided by the smaller modulus. Together with the
common sector this gives
\[
 |\mathbf e(\psi)-1|\le\frac{4(4L+1)}{\sqrt N}+\frac\eta{100q}\le
 \frac\eta{50q},
\]
and since $|1-\mathbf e(\psi)|\ge4\|\psi\|$, $\|\psi\|\le\eta/(200q)$. If
$q\nmid n-n'$, the residue $\nu\in(-q/2,q/2]$ of $n-n'$ modulo $q$ is
nonzero, $|h\varphi_0|\le1/(3q)$, and then $\|h\varphi_0-\nu/q\|\ge2/(3q)$,
which is impossible. Thus $q\mid n-n'$, $\psi\equiv h\varphi_0$, and
$|h|=3qG\|h\varphi_0\|<\eta G/50$. If all summands are clean, no index
is excluded, and the common arc gives
$\|h\varphi_0\|\le\|(j-j')\varphi_1\|+|\eps_1|\le1/(20qG)+|\eps_1|$, so
$|h|\le3/20+3qG|\eps_1|<1$ and $h=0$.

We have shown that two elements of $\mathcal P$ at distance at most $G$
are at distance less than $\eta G/50$. Consecutive elements of a packet
differ by at most $G$, since a larger gap would split it. If a packet
had diameter at least $\eta G/50$, let $a_*$ be its least element and
$a$ the first element at distance at least $\eta G/50$ from $a_*$. Its
predecessor in the packet is at distance less than $\eta G/50$ from
both, so
$a-a_*<2\eta G/50<G$, a contradiction. This proves (i), and (ii)
and (iii) follow from what was shown.
\end{proof}

\subsection{Rank after compression}\label{thinranksec}
Fix the choices of the first four stages and let $H$ be large with
\eqref{thinNR} for every family. Take $\theta_1,\ldots,\theta_N$ from
Lemma~\ref{thinphase} with $\theta_0=1/(3qG)-1/q$, and $\mathcal E$ and
the packets of Lemma~\ref{thinpack}, with $L=(k+1)d$, and let $\mathfrak C$ be the set
of packets $\mathcal C$ with $\min\mathcal C\le JH$. For a power series
$A$ put
\[
 \langle A\rangle_{\mathcal C}=\sum_{n\in\mathcal C}\coef nA\,\alpha^n,
 \qquad
 \operatorname{ob}(A)=\big(\langle A\rangle_{\mathcal C}\big)_{\mathcal C\in\mathfrak C}
 \in K^{\mathfrak C}.
\]
Write $\mu,\mu_i\in\N^r$ and $\nu\in\N^{t-r}$ for exponents, with
$|\cdot|$ the sum of the entries. Let $R_d$ be the dimension of the
span of the observations of the \emph{columns}
\[
 z^j(\mathbf y^\circ)^\nu(\mathbf f^\circ)^\mu,\qquad
 j\in\mathcal E,\quad|\nu|\le d,\quad|\mu|\le d .
\]
For $0\le l\le k$ let $V_l$ be the span of the series
$z^j(\mathbf y^\circ)^\nu\prod_{i=1}^k\mathbf F_i^{\mu_i}$ with
$j\in\mathcal E$, $|\nu|\le d$ and $\sum_i|\mu_i|\le ld$, and put
$X_l=\operatorname{ob}(V_l)$. Through degree $2JH$ the series in $V_l$
have their coefficients on $\mathcal P_l=(\mathcal E+\mathcal T_{(l+1)d})
\cap[0,2JH]\subset\mathcal P$. The observations read only coefficients
of index below $JH+G<2JH$.

\begin{lem}[Compressed multiplication]\label{thincomp}
\leavevmode
\begin{enumerate}\renewcommand{\theenumi}{\roman{enumi}}\renewcommand{\labelenumi}{(\theenumi)}
\item For $l<k$, $A\in V_l$, $1\le i\le k$ and $|\mu|\le d$, the
observation $\operatorname{ob}(\mathbf F_i^\mu A)$ depends only on
$\operatorname{ob}(A)$. The induced maps $T_{i,\mu}:X_l\to X_{l+1}$,
extended by zero on $X_k$, are pairwise commuting endomorphisms of the
external direct sum $\mathcal W=X_0\oplus\cdots\oplus X_k$.
\item Let $\mathcal O$ be the set of the $T_{i,\mu}$, put
$\mathcal OX=\sum_{T\in\mathcal O}TX$ for a subspace $X$, and define
$\mathcal O^lX$ by iteration. Then $\dim\mathcal OX_0\le kR_d$.
\item $\dim X_0=|\mathcal E|\binom{t-r+d}{d}$. If $X\subset X_0$, then
$\dim\mathcal O^kX\ge\dim X\cdot\binom{(k-1)r+d}{d}$.
\end{enumerate}
\end{lem}
\begin{proof}
(i) Fix a shift and a target packet. All contributing source indices
must lie in a single observed packet. Conversely, the shift must
carry every index of that packet in $\mathcal P_l$ into the target.
Otherwise the weighted sum over the source packet need not determine
its contribution to the product.

The series $\mathbf F_i^\mu$ has its coefficients through degree
$2JH$ on $\mathcal T_d$, and on positive integers $e\ge B$ if $\mu\ne0$.
Fix such an exponent $e$ and a packet $\mathcal C'\in\mathfrak C$. If
some $n\in\mathcal P$ has $n+e\in\mathcal C'$, let
$\mathcal C(e,\mathcal C')$ be the packet of $n$. It does not depend on
the choice of $n$: two such elements $n,n'$ satisfy
$|n-n'|=|(n+e)-(n'+e)|<\eta G/50<G$, so they lie in one packet. If
$e>0$ then $\min\mathcal C(e,\mathcal C')\le\max\mathcal C'-e<\min\mathcal C'\le JH$,
since $e\ge B>\eta G/50$; if $e=0$ then $\mathcal C(e,\mathcal C')=\mathcal C'$.
In either case $\mathcal C(e,\mathcal C')\in\mathfrak C$. Define a linear
map $\widetilde T_{i,\mu}$ of $K^{\mathfrak C}$, independent of any level, by
\[
 (\widetilde T_{i,\mu}\xi)_{\mathcal C'}
 =\sum_e\coef e\mathbf F_i^\mu\,\alpha^e\,\xi_{\mathcal C(e,\mathcal C')},
\]
where the sum runs over the exponents $e$ for which
$\mathcal C(e,\mathcal C')$ exists.

Now let $l<k$ and $A\in V_l$. We claim that, for $e$ and $\mathcal C'$
as above, the $n\in\mathcal P_l$ with $n+e\in\mathcal C'$ are exactly
the elements of $\mathcal C(e,\mathcal C')\cap\mathcal P_l$; when
$\mathcal C(e,\mathcal C')$ does not exist there are none. The first
set is contained in the second by definition. Conversely, let
$n'\in\mathcal C(e,\mathcal C')\cap\mathcal P_l$ and let
$n\in\mathcal C(e,\mathcal C')$ with $n+e\in\mathcal C'$. Since
$n'\in\mathcal E+\mathcal T_{(l+1)d}$ and $e\in\mathcal T_d$, we have
$n'+e\in\mathcal E+\mathcal T_{(l+2)d}\subset\mathcal E+\mathcal T_L$,
because $l+2\le k+1$ and $L=(k+1)d$. Moreover
$n'+e<n+e+\eta G/50<JH+2G<2JH$. Hence $n'+e\in\mathcal P$, and it lies
at distance less than $\eta G/50\le G$ from $n+e\in\mathcal C'$, so
$n'+e\in\mathcal C'$. This proves the claim.

All indices in the claim are below $2JH$, where $A$ has its coefficients
on $\mathcal P_l$ and $\mathbf F_i^\mu$ on $\mathcal T_d$. For
$\mathcal C'\in\mathfrak C$, collecting the products of coefficients
by the exponent $e$ and using the claim gives
\[
 \langle\mathbf F_i^\mu A\rangle_{\mathcal C'}
 =\sum_e\coef e\mathbf F_i^\mu\,\alpha^e
 \sum_{\substack{n\in\mathcal P_l\\ n+e\in\mathcal C'}}\coef nA\,\alpha^n
 =\sum_e\coef e\mathbf F_i^\mu\,\alpha^e\langle A\rangle_{\mathcal C(e,\mathcal C')},
\]
that is, $\operatorname{ob}(\mathbf F_i^\mu A)=\widetilde T_{i,\mu}\operatorname{ob}(A)$.
Since $\mathbf F_i^\mu A\in V_{l+1}$, the map $\widetilde T_{i,\mu}$ sends $X_l$
into $X_{l+1}$ for every $l<k$, and $T_{i,\mu}$ is its restriction
$X_l\to X_{l+1}$. For $x=\operatorname{ob}(A)\in X_l$ with $l+2\le k$,
both $T_{i,\mu}T_{i',\mu'}x$ and $T_{i',\mu'}T_{i,\mu}x$ equal
$\operatorname{ob}(\mathbf F_i^\mu\mathbf F_{i'}^{\mu'}A)$; for $l\ge k-1$
both vanish.

(ii) Since $\mathbf y^\circ$ is invariant under $z\mapsto\zeta_iz$,
\[
 \coef n\big(z^j(\mathbf y^\circ)^\nu\mathbf F_i^\mu\big)
 =\zeta_i^{\,n-j}\coef n\big(z^j(\mathbf y^\circ)^\nu(\mathbf f^\circ)^\mu\big).
\]
When the right side is nonzero and $n$ lies in a packet $\mathcal C$,
$n=j+(n-j)$ is a representation with $n-j\in\mathcal T_{2d}$, so by
Lemma~\ref{thinpack}(ii) $\zeta_i^{n-j}=\zeta_i^{\varrho(\mathcal C)}$
for a residue $\varrho(\mathcal C)$ modulo $q$ depending only on
$\mathcal C$. With the diagonal map
$\Omega_i=\operatorname{diag}(\zeta_i^{\varrho(\mathcal C)})$ on
$K^{\mathfrak C}$ we get $T_{i,\mu}X_0\subset\Omega_iY_d$, where $Y_d$
is the span of the observations of the columns. Hence
$\mathcal OX_0\subset\sum_i\Omega_iY_d$ has dimension at most $kR_d$.

(iii) Let $x_1,\ldots,x_h$ be a basis of $X$, $x_\gamma=\operatorname{ob}(A_\gamma)$
with $A_\gamma\in V_0$, and consider the series
$A_\gamma\prod_{i=2}^k(\mathbf F_i-\mathbf F_1)^{\lambda_i}$ with
$\lambda_i\in\N^r$ and $\sum_i|\lambda_i|\le d$. Expanding the product
into monomials $\prod_i\mathbf F_i^{\mu_i}$, each with $|\mu_i|\le d$,
and applying (i) $k$ times, their observations lie in $\mathcal O^kX$.
There are $h\binom{(k-1)r+d}d$ of them, and we show that they are
independent. Suppose a nontrivial combination $\Phi$ of these series
has $\operatorname{ob}(\Phi)=0$. Writing $A_\gamma$ as a polynomial in
$z$ and $\mathbf y^\circ$, we get
$\Phi=P_\Phi(z,\mathbf y^\circ,\mathbf F_2-\mathbf F_1,\ldots,\mathbf F_k-\mathbf F_1)$
with $P_\Phi$ of degree at most $H$ in $z$ and at most $2d$ in the
other variables. The polynomial $P_\Phi$ is nonzero: the coefficient of
a monomial in the difference variables is $\sum_\gamma c_\gamma A_\gamma$,
which is nonzero as a series when some $c_\gamma\ne0$, since its
observation $\sum_\gamma c_\gamma x_\gamma$ is nonzero. Now substitute the
functions \eqref{thintuple} minus their prefixes and clear the common
denominator of the prefixes, a unit at zero of degree $O(H/M^2)$
(\hyperref[transfertrunc]{truncation step} of the proof of
Lemma~\ref{transfer}). By Theorem~\ref{fixedorder},
$w=\operatorname{ord}_0\Phi\le C_{2d}(H+O_d(H/M^2)+1)<JH$. Let
$\mathcal C$ be the packet of $w$; then $\mathcal C\in\mathfrak C$.
Through degree $2JH$ the coefficients of $\Phi$ lie on
$\mathcal E+\mathcal T^{\rm cl}_{2d}$, by the paragraph on tails, so by
Lemma~\ref{thinpack}(iii) $w$ is the only index in $\mathcal C$ with a
nonzero coefficient. Thus
$\langle\Phi\rangle_{\mathcal C}=\coef w\Phi\,\alpha^w\ne0$, a
contradiction. Taking only $\lambda=0$ and the series
$z^j(\mathbf y^\circ)^\nu$ themselves, the same argument shows that their
observations are independent, which gives $\dim X_0$.
\end{proof}

\begin{lem}[A linear Pl\"unnecke inequality]\label{thinpet}
Let $\mathcal O$ be a finite set of pairwise commuting endomorphisms of
a finite-dimensional vector space $\mathcal W$ over a field, and let
$X_0\ne0$ be a subspace. Let $X\subset X_0$ be a nonzero subspace
minimizing $K_*=\dim\mathcal OX/\dim X$. Then
$\dim\mathcal O^lX\le K_*^l\dim X$ for every $l\ge0$.
\end{lem}
\begin{proof}
We adapt Petridis's minimal-growth argument
\cite[Proposition~2.1]{Petridis}. For linear versions see Lecouvey
\cite[Proposition~3.1 and Theorems~3.3 and~4.2]{Lecouvey}.
Theorem~4.2 there assumes that the multipliers are units.
For the corresponding bounds in representations of abelian groups
see Beck and Lecouvey \cite[Theorem~8 and Corollary~4]{BeckLecouvey}.
The maps in Lemma~\ref{thincomp} raise the summand index and vanish on
the last summand, so they are nilpotent.
We first show that
$\dim\mathcal OZ\le K_*\dim Z$ for
$Z=\sum_{i=1}^hc_iX$, where the $c_i$ commute with every element of
$\mathcal O$. Put $Z_0=0$, $Z_i=Z_{i-1}+c_iX$ and
$X'_i=\{x\in X:c_ix\in Z_{i-1}\}$. Then $c_iX\cap Z_{i-1}=c_iX'_i$ and
$\ker c_i\cap X\subset X'_i$, so
$\dim Z_i-\dim Z_{i-1}=\dim c_iX-\dim c_iX'_i=\dim X-\dim X'_i$. By commutation
$\mathcal OZ_i=\mathcal OZ_{i-1}+c_i\mathcal OX$ and
$c_i\mathcal OX'_i=\mathcal Oc_iX'_i\subset\mathcal OZ_{i-1}$. Since $c_i$
maps $\mathcal OX$ onto $c_i\mathcal OX$ and $\mathcal OX'_i$ onto
$c_i\mathcal OX'_i$,
\[
 \begin{aligned}
 \dim\mathcal OZ_i-\dim\mathcal OZ_{i-1}
 &\le\dim c_i\mathcal OX-\dim c_i\mathcal OX'_i\\
 &\le\dim\mathcal OX-\dim\mathcal OX'_i
 \le K_*(\dim X-\dim X'_i).
 \end{aligned}
\]
The second inequality holds because, for any linear map $c$ and
subspaces $Y'\subset Y$,
$\dim cY-\dim cY'=\dim Y-\dim Y'-\dim(\ker c\cap Y)+\dim(\ker c\cap Y')$,
and the last inequality by the minimality of $X$ when $X'_i\ne0$, and
trivially otherwise.
Summing over $i$ proves the claim. Now $\mathcal O^lX$ is the sum of
the spaces $cX$ over the products $c$ of $l$ elements of $\mathcal O$,
which commute with $\mathcal O$. The claim gives
$\dim\mathcal O^{l+1}X\le K_*\dim\mathcal O^lX$, and the assertion
follows by induction.
\end{proof}

\begin{prop}[Rank after compression]\label{thinrank}
For every $H\ge H_0$ at which every family satisfies \eqref{thinNR},
with $H_0$ depending only on the choices of the first four stages of
the table,
\[
 R_d\ge\frac1k\,|\mathcal E|\binom{t-r+d}{d}\binom{(k-1)r+d}{d}^{1/k}
 \ge c_1\frac HG\,d^{\,t-r/k}.
\]
\end{prop}
\begin{proof}
Apply Lemma~\ref{thinpet} to $\mathcal O$ on $\mathcal W$ and choose
$X$. By Lemma~\ref{thincomp}(iii) and the lemma,
$\binom{(k-1)r+d}d\dim X\le\dim\mathcal O^kX\le K_*^k\dim X$. Since
$X_0$ is a candidate in the minimization, Lemma~\ref{thincomp}(ii)
and (iii) give
$K_*\le kR_d/(|\mathcal E|\binom{t-r+d}d)$. This proves the first
inequality. The second follows from $\binom{a+d}d\ge d^a/a!$ and
$|\mathcal E|\ge c_0H/G$.
\end{proof}

Since $X_0\subset Y_d$, trivially $R_d\ge|\mathcal E|\binom{t-r+d}d$,
which is of order $(H/G)d^{\,t-r}$. The rotations raise the exponent
of $d$ to $t-r/k$, which exceeds $t-1$ because $k>r$; this is the
reason for taking $k=r+1$ rotations.

\subsection{Arithmetic transfer}\label{thintr}
For a polynomial $R_0$ over $\OF$ let $\ell(R_0)$ be as in
Lemma~\ref{transfer}.

\begin{lem}[Specialization from packets]\label{thintransfer}
Make the choices of the first four stages. There are $H_0$ and $C_2$
such that for every $H\ge H_0$ at which every family satisfies
\eqref{thinNR}, and every nonconstant $R_0\in\OF[\mathbf Y]$ of degree
at most $u$ with $H\ge K_d\ell(R_0)$,
\[
 |R_0(\xi)|_v\ge\exp(-C_2H).
\]
\end{lem}
\begin{proof}
\emph{The auxiliary polynomial.} Let $u'=\deg R_0$. Choose $R_d$
columns whose observations are independent, and let $P(z,\mathbf Y)$
range over the polynomials supported on the corresponding monomials
$z^j\mathbf Y^{(\nu,\mu)}$, with integer coefficients in
$[0,\exp(\rho G)]$. We apply Lemma~\ref{shortmultiple} in degree $2d$,
with $R_d$ prescribed monomials, coefficient bound $\exp(\rho G)$,
$B'=(C+2)H$, $\Psi(P)=QP(\alpha,\mathbf Y-\boldsymbol\tau(\alpha))$ for
the integer $Q\le \exp(CH)$ clearing the translated monomials, and with
$\ell(R_0)+o_{d,J}(H)$ as the term added to $B'$ in its first
condition. The first
condition of that lemma holds as in the
\hyperref[transferaux]{construction step} of the proof of
Lemma~\ref{transfer}. For the second, the number of conditions is
\[
 \binom{t+2d}t\delta_{t,2d,u'}=\binom{t+2d}t-\binom{t+2d-u'}t
 \le u\binom{t-1+2d}{t-1}\le u(3d)^{t-1},
\]
since $d\ge t$. By Proposition~\ref{thinrank} we must compare
\[
 \rho GR_d\ge\rho c_1Hd^{\,t-r/k}
 \quad\text{with}\quad
 e(C+2)H\Big(\binom{t+2d}t-\binom{t+2d-u'}t\Big)\le e(C+2)u(3d)^{t-1}H .
\]
The factor $G$ in $\rho GR_d$ cancels the loss $1/G$ in the density of
$\mathcal E$. By the choice of $d$ the right side is at most a quarter
of the left. By the choice of $K_d$ and $H\ge K_d\ell(R_0)$,
$e\binom{t+2d}t\ell(R_0)$ is at most an eighth of the left side, and
so is $e\binom{t+2d}t\,o_{d,J}(H)$ for $H\ge H_0$. Lemma~\ref{shortmultiple}
gives a nonzero $P$ with coefficients of absolute value at most
$\exp(\rho G)$ and a polynomial $V$ with log house $O_{d,J}(H)$ such that
\[
 QP(\alpha,\mathbf Y-\boldsymbol\tau(\alpha))=R_0(\mathbf Y)V(\mathbf Y).
\]

\emph{The first packet.} Put
$U(z)=P(z,\mathbf y^\circ,\mathbf f^\circ)=\sum_nu_nz^n$, a combination of
the chosen columns. Their observations are independent and $P\ne0$, so
$\operatorname{ob}(U)\ne0$. Let $\mathcal C_*$ be the first packet in
$\mathfrak C$ with $\langle U\rangle_{\mathcal C_*}\ne0$, and put
$n_0=\min\mathcal C_*$ and $k_*=\max\mathcal C_*<JH+G$. Through degree
$2JH$ the coefficients of $U$ lie on $\mathcal P$. Every index below
$k_*$ with $u_n\ne0$ therefore lies in $\mathcal C_*$ or in an earlier
packet, whose observation vanishes, and $u_n=0$ for $k_*<n\le k_*+G$
by Lemma~\ref{thinpack}(i). Hence Lemma~\ref{gaplemma} applies at the
index $k_*$ with gap $G+1$, and the number $\delta$ of that lemma is
\[
 \delta_U=\sum_{n\le k_*}u_n\alpha^{n-k_*}=\alpha^{-k_*}\langle U\rangle_{\mathcal C_*}
 =\alpha^{n_0-k_*}\beta,\qquad
 \beta=\sum_{n\in\mathcal C_*}u_n\alpha^{n-n_0}\ne0 .
\]
As in the \hyperref[transfertail]{last step} of the proof of
Lemma~\ref{transfer}, through degree $2JH$ the $u_n$
have a common integer denominator $Q_U$ with $\log Q_U=O_{d,J}(M)$ and
cleared log houses at most $\rho G+O_{d,J}(M)$, and
$|u_n|_v\le B_v(2+n)^{O_{d,J}(1)}$ for all $n$, with
$B_v=H^{O_{d,J}(1)}\exp(\rho G)$ at infinite $v$ and
$B_v=H^{O_{d,J}(1)}$ at finite $v$.

\emph{Lower bound for $\beta$.} Put $g'=\lceil\eta G/50\rceil\ge
k_*-n_0$. Then $\beta_*=Q_Ua_\alpha^{g'}\beta$ is a nonzero algebraic
integer with $\log^+$ of its house at most
$\rho G+g'c_\alpha+O_{d,J}(M)$. By the product formula
\eqref{productformula}, since $\beta_*$ is a nonzero algebraic integer and
$n_v\ge1/e$, $\log|\beta_*|_v$ is at least $-e$ times this. Since $|Q_Ua_\alpha^{g'}|_v\le Q_Ua_\alpha^{g'}$ and
$|\alpha|_v<1$,
\[
 \log|\delta_U|_v\ge\log|\beta|_v\ge-(e\rho+C_\alpha\eta)G-O_{d,J}(M).
\]

\emph{The tail and the conclusion.} Lemma~\ref{gaplemma}(1) gives
$\log|\alpha^{-k_*}U(\alpha)-\delta_U|_v\le-\lambda G+\mathbf1_{v\mid\infty}\rho G
+O_{d,J}(M)$. Since $(e+1)\rho+C_\alpha\eta<\lambda/2$, this is less than
$\log|\delta_U|_v-\log2$ for large $H$, and
$|U(\alpha)|_v\ge|\alpha|_v^{k_*}|\delta_U|_v/2\ge\exp(-O_{d,J}(H))$.
Finally $U(\alpha)=P(\alpha,\xi-\boldsymbol\tau(\alpha))$, so
$QU(\alpha)=R_0(\xi)V(\xi)$, and $|Q|_v\ge \exp(-CH)$ and
$|V(\xi)|_v\le\exp(O_{d,J}(H))$ give the bound.
\end{proof}

\paragraph{Proof of Theorem~\ref{thin}(a) and (b).} Let $R$ be as in
(b). Choose a sublist whose classes form a basis, with values $y_0$,
and write $y=b+A_0y_0$ by the affine relations. The substitution
$\mathbf Y\mapsto b+A_0\mathbf Y_0$ annihilates every affine form of~(a):
for $\sum_ic_iF_{B_i}=F_C$, comparing classes shows that the
coefficients of $\mathbf Y_0$ vanish, and evaluation at $\alpha$ shows
that the constant vanishes. Conversely the forms
$\mathbf Y-b-A_0\mathbf Y_0$ belong to the ideal of~(a). Hence
$R_1(\mathbf Y_0)=R(b+A_0\mathbf Y_0)$ is nonzero. Form the adapted
basis of Section~\ref{thinplan} from the sublist, so that its values are
$\xi=Ty_0$ for an invertible matrix $T$ over $K$, and put
$R_2(\mathbf Y)=R_1(T^{-1}\mathbf Y)$. Take $E$ to contain the entries
of $b$, $A_0$ and $T$. The coefficients of $R_2$ are fixed linear
combinations of those of $R$, so the triangle inequality at each place
gives $h_{\rm aff}(R_2)\le h_{\rm aff}(R)+O(1)$. Let $a$ be the absolute
norm of the denominator ideal of the coefficients of $R_2$ in $E$.
Then $R_0=aR_2$ has integral coefficients,
$\log a\le eh_{\rm aff}(R_2)$ and $\ell(R_0)\le2eh_{\rm aff}(R_2)+2$,
by the local formula for the height. Moreover
$|R(y)|_v=|R_0(\xi)|_v/|a|_v\ge|R_0(\xi)|_v/a$.

If $R_0$ is a nonzero constant, in particular if the rank is zero, the
product formula gives $\log|R_0|_v\ge-e\ell(R_0)$, as in
Lemma~\ref{gaplemma}(2). Otherwise take
$\sigma\le\min_j\Delta_j^2/(100(m+1))$. By Lemma~\ref{thinnr}, after
enlarging $H_0$, every $H\ge H_0$ satisfies \eqref{thinNR} for every
family. Lemma~\ref{thintransfer} at
$H=\max(H_0,\lceil K_d\ell(R_0)\rceil)$ gives
$\log^+|R_0(\xi)|_v^{-1}\le C_2(H_0+K_d\ell(R_0)+1)$. Adding $\log a$
proves (b), with $C$ independent of $R$.

A polynomial over $K$ has coefficients in a number field, so (b)
shows that no polynomial outside the ideal of~(a) vanishes at $y$. The
affine forms vanish at $y$, by evaluating the identities
$\sum_ic_iF_{B_i}=F_C$ at $\alpha$ in the completion. Hence the ideal
of relations is the ideal of~(a). A nonzero polynomial in $\mathbf Y_0$
alone is fixed by the substitution above, so it does not lie in that
ideal and does not vanish at $y_0$. Thus $y_0$ is algebraically
independent and the transcendence degree is the rank. This proves (a)
with Lemma~\ref{ev}; the proof of (c) below gives (a) without it.\qed

\subsection{Nested scales without the subspace theorem}\label{thinnest}
Lemma~\ref{ev} entered only through Lemma~\ref{thinnr}. We now obtain
\eqref{thinNR} at selected scales by comparing determinants, using
that the narrow anchors have mass close to one. A \emph{bad row} at
time $t$ for positive integers $D_1(t),\ldots,D_m(t)$ and a parameter
$\gamma>0$ is an $x\in\Z^m$ with
\[
 D_i(t)\mid x_i,\qquad |x_i|\le e^{(1+\gamma)t}\quad(1\le i\le m),
 \qquad 0<|x_1+\cdots+x_m|\le e^{\gamma t}.
\]

\begin{lem}[Nested scales]\label{thintiming}
Let $m\ge1$, $0<\tau\le1$ and $0<\omega\le1$. Put
$\ell_0=\min(\omega/2,\tau/(8m),1/4)$, $\vartheta=1/(8m)$, and
$\gamma=\ell_0\vartheta^{m-2}/(64m)$ if $m\ge2$, $\gamma=\tau/2$ if
$m=1$. Let $D_i(t)$, for real $t\ge1$, be positive integers with
$D_i(t)\mid D_i(t')$ for $t\le t'$ and $|\log D_i(t)-\beta_it|\le C_0$,
where $1-\gamma\le\beta_i\le1$ for $i<m$ and $\tau\le\beta_m\le1$.
\begin{enumerate}\renewcommand{\theenumi}{\roman{enumi}}\renewcommand{\labelenumi}{(\theenumi)}
\item For every $T\ge T_0(m,\tau,\omega,C_0)$ some integer
$t\in[T,(1+\omega)T]$ admits no bad row with parameter $\gamma$. The
threshold $T_0$ is effective.
\item If $t$ admits no bad row with parameter $\gamma$, then no real
$t'\in[t,(1+\gamma/3)t]$ admits a bad row with parameter $\gamma/3$.
\end{enumerate}
\end{lem}
\begin{proof}
(ii) A bad row at $t'$ with parameter $\gamma/3$ has $D_i(t)\mid x_i$,
$|x_i|\le e^{(1+\gamma/3)^2t}\le e^{(1+\gamma)t}$ and
$0<|\sum_ix_i|\le e^{\gamma(1+\gamma/3)t/3}\le e^{\gamma t}$.

(i) For $m=1$ a bad row has $e^{\tau t-C_0}\le D_1(t)\le|x_1|\le
e^{\tau t/2}$, which fails for large $t$. Let $m\ge2$ and suppose that
every integer $t$ in $[T,(1+\ell_0)T]$ has a bad row $x(t)$. Build a
binary tree of intervals of depth $m-1$: the root is
$[T,(1+\ell_0)T]$, and an interval $[a,a+zT]$ has the children
$[a,a+wT]$ and $[b,b+wT]$ with $w=\vartheta z$ and $b=a+(z-w)T$. The
rank of an interval is the dimension of the $\Q$-span of the rows
$x(t)$ at the integers $t$ it contains. The leaves have length
$\ell_0\vartheta^{m-1}T\ge1$ for large $T$ and therefore rank at least
one.

Suppose both children of $[a,a+zT]$ have rank at least $\varrho$ and
the parent has rank at most $\varrho$. Then all three spans equal one
space $V$ of dimension $\varrho$. Write $\Sigma(x)=\sum_ix_i$. Choose a
set $I$ of $\varrho$ coordinates on which the projection of $V$ is
injective, and write $\Sigma|_V=\sum_{i\in I}\varkappa_ix_i|_V$. For
$\varrho$ independent rows from one child, Cramer's rule expresses
$\varkappa_i$ as a quotient of two determinants: in the numerator the
column $i$ is replaced by the values of $\Sigma$. The unreplaced
columns of a determinant formed from a child with left end $a'$ are
divisible by the $D_{i'}(\lceil a'\rceil)$, since the divisors are
nested.

If $e_m\in V$, choose $I$ to contain $m$; then $\varkappa_m=1$ by
evaluation at $e_m$. Using rows from $[b,b+wT]$, the denominator has
modulus at least $\exp(((\varrho-1)(1-\gamma)+\tau)b-O(1))$ and the
numerator at most $\exp((\varrho-1+\varrho\gamma)(b+wT)+O(1))$. Since
$b\ge T$ and $w\le\ell_0$, equality of the two moduli requires
\[
 \tau\le(2m-1)\gamma+(m-1+m\gamma)\ell_0+O(1/T),
\]
which fails for large $T$ because the right side is below $\tau/4+O(1/T)$.
If $e_m\notin V$, take $I\subset\{1,\ldots,m-1\}$ and some
$\varkappa=\varkappa_{i_0}\ne0$, which exists because $\Sigma$ does not
vanish on the rows. The numerator is then a nonzero integer divisible
by the $D_i(\lceil a\rceil)$, $i\in I\setminus\{i_0\}$. Rows from
$[a,a+wT]$ and from $[b,b+wT]$ give respectively
\[
 \begin{aligned}
 \log|\varkappa|&\ge(\varrho-1)(1-\gamma)a-\varrho(1+\gamma)(a+wT)-O(1),\\
 \log|\varkappa|&\le(\varrho-1+\varrho\gamma)(b+wT)-\varrho(1-\gamma)b+O(1).
 \end{aligned}
\]
Since $a,b\le2T$, the difference gives
$(z-w)T\le8m\gamma T+2mwT+O(1)$, that is
$z(1-(2m+1)\vartheta)\le8m\gamma+O(1/T)$. But
$1-(2m+1)\vartheta\ge1/2$ and $z\ge\ell_0\vartheta^{m-2}=64m\gamma$ for
every parent, so this fails for large $T$.

Hence the rank of each parent is at least one plus the smaller of
its two child ranks. The root therefore has rank $m$. Then $V=\Q^m$, and
the first case with $I=\{1,\ldots,m\}$, rows from the root, $b=T$ and
$w=\ell_0$ gives the same contradiction. Thus some integer in
$[T,(1+\ell_0)T]\subset[T,(1+\omega)T]$ admits no bad row. All
thresholds are explicit in $m,\tau,\omega$ and $C_0$.
\end{proof}

For the family $\mathfrak F_j$ and real $M\ge1$ let $D_i(M)=D(b'_{j,i})$,
computed with this value of $M$, with the broad anchor last. We apply
Lemma~\ref{thintiming} to these integers, with the time equal to $M$.
They are nested in $M$ and satisfy
$|\log D_i(M)-\beta_{j,i}M|\le\log c_S$. A violation of
\eqref{thinNR} at a scale $H$ is a bad row at the time $M=\log H$ with
parameter $3\sigma$. By Lemma~\ref{thintiming}(ii), if the time $M$
admits no bad row with parameter $\gamma$, then \eqref{thinNR} holds
with any $\sigma\le\gamma/9$ at every $H$ with
$\log H\in[M,(1+\gamma/3)M]$.

\paragraph{Proof of Theorem~\ref{thin}(c).} Let $0<\eps\le1$ and
$\omega_0=\eps$. Construct the families of Lemma~\ref{thinfam} with the
following additional choices, made for $j=1,\ldots,N$ after $\tau_j$:
let $\gamma_j$ be the constant of Lemma~\ref{thintiming} for $m$,
$\tau=\tau_j/2$ and $\omega=\omega_{j-1}/4$; require
$\nu_j,\kappa_j\le\gamma_j/2$; and choose
$0<\omega_j\le\min(\gamma_j/3,\omega_{j-1}/4)$. Then the narrow masses
are at least $1-\gamma_j$ and the broad mass lies in $[\tau_j/2,1]$ by
Lemma~\ref{thinfam}(i). Put $\sigma=\min_j\gamma_j/9$.

Let $R$ be as in (b) and define $R_0$ as in the proof of (a) and (b).
Constants are treated as there, so let $R_0$ be nonconstant. Let $M_0$
be the least integer with $\exp(M_0)\ge\max(H_0,K_d\ell(R_0))$ and $M_0$
beyond the thresholds of Lemma~\ref{thintiming} for all families. For
$j=1,\ldots,N$ in turn, Lemma~\ref{thintiming}(i) applied to the family
$j$ with $T=M_{j-1}$ gives an integer
$M_j\in[M_{j-1},(1+\omega_{j-1}/4)M_{j-1}]$ without bad rows. The
intervals $I_j=[M_j,(1+\omega_j)M_j]$ are nested, since
$(1+\omega_{j-1}/4)^2\le1+\omega_{j-1}$, and $I_1\subset[M_0,(1+\omega_0)M_0]$.
Put $H=\lceil \exp(M_N)\rceil$. For large $M_0$, $\log H\in I_N\subset I_j$
for every $j$, and $\omega_j\le\gamma_j/3$, so every family satisfies
\eqref{thinNR} at $H$. Lemma~\ref{thintransfer} applies, because
$H\ge\max(H_0,K_d\ell(R_0))$, and gives
$\log^+|R_0(\xi)|_v^{-1}\le C_2H$. Since
$\log H\le(1+\eps)M_0+1$, we have
$H\ll(1+\ell(R_0))^{1+\eps}$, and the passage from $R_0$ to $R$ is as
in the proof of (b). No step uses Lemma~\ref{ev}. As in the proof of
(a), the bound shows that no polynomial outside the ideal vanishes at
$y$, which proves (a) without Lemma~\ref{ev}.\qed

\begin{rem}[Where the subspace theorem enters]\label{thineff}
Lemma~\ref{ev} rests on Evertse's theorem \cite[Corollary~1]{Ev} and hence
on the subspace theorem. In the proof of Theorem~\ref{thin} it enters
only through Lemma~\ref{thinnr}. We separate four aspects.
\begin{enumerate}\renewcommand{\theenumi}{\arabic{enumi}}\renewcommand{\labelenumi}{(\theenumi)}
\item The qualitative specialization (a) follows from (c), and so does
not use Lemma~\ref{ev}.
\item Of the fixed-degree bounds, (b) uses Lemma~\ref{ev}; (c) uses
Lemma~\ref{thintiming} instead, at the cost of the exponent $1+\eps$.
Both rest on Theorem~\ref{fixedorder}, the facts (F1)--(F3) of
Section~\ref{rotinv}, Lemmas~\ref{rotcopies}, \ref{shortmultiple}
and~\ref{gaplemma}, and the lemmas of this section.
\item Thresholds. Our proof gives an effective threshold for
Lemma~\ref{thintiming} but not for Lemma~\ref{thinnr}. The remaining thresholds, in
Lemmas~\ref{thinfam}(iii), \ref{thinphase}, \ref{thinpack}
and~\ref{thintransfer}, depend on the compactness argument of
Lemma~\ref{thinfam} and on the constants of Theorem~\ref{fixedorder}.
\item Constants. We do not claim effective constants in (b) or (c). In
(b) the constant inherits the threshold of Lemma~\ref{thinnr}. In (c)
it depends on the thresholds chosen by compactness in Lemma~\ref{thinfam}
and on the constants of Theorem~\ref{fixedorder}, which are not made
explicit here. The rotations can be found by the finite search of
Remark~\ref{eff:remark}.
\end{enumerate}
Lemma~\ref{thintiming} needs narrow anchors of mass close to one, so
this route uses the finite trace and does not extend to a general
strict cover.
\end{rem}

\subsection{Proof of Proposition~\ref{thintest}}\label{thintestproof}
Write $Y=(X_\ell)_{\ell\ne p}$ and work in exponent coordinates. For
nonzero $a\in\N^S$ put $\dot a=a/|a|\in\Delta_S$. The map
$y\mapsto(y_\ell\log\ell)_\ell/\sum_\ell y_\ell\log\ell$ is a
homeomorphism of $\Delta_S$ onto itself that preserves each coordinate
face and sends $\dot a$ to $x(s(a))$. Hence it maps the set of limits
of $\dot a$ along supported exponents with $|a|\to\infty$ and
$a_p/|a|\to0$ onto the trace at $p$. These two conditions together
are equivalent to $|a'|/(1+a_p)\to\infty$, in which case $\dot a$
and $\dot a'$ have the same limits. We call this set of limits the
trace in this proof.

If the trace is empty, $|a'|/(1+a_p)$ is bounded on the support by
compactness. Thus (iii) holds with $h=0$, and (a) and (c) are
immediate. We may now assume that the trace is nonempty.

For an entry $F=N/Q$ and $k\ge0$ let $F_k=[X_p^k]F\in K[[Y]]$, and put
$n_k=1+k$. Writing $Q=D+X_pQ_1$ and expanding $1/Q$ in powers of
$X_pQ_1/D$ shows that $D^{n_k}F_k$ is a polynomial of degree at most
$C_0n_k$, with $C_0\ge\deg D$ independent of the entry and of $k$.

\emph{Splitting by pieces.} Let the trace be the disjoint union of
nonempty closed subsets $\Pi_1,\ldots,\Pi_\varkappa$, and choose closed
neighbourhoods $\mathcal U_i$ of the $\Pi_i$ in the face, at positive mutual
distances. There is $A_1$ such that every supported exponent with
$|a'|>A_1n_{a_p}$ has $\dot a'$ in $\bigcup_i\mathcal U_i$; otherwise a limit
point outside the interiors of the $\mathcal U_i$ would belong to the trace.
For $A\ge A_1$ split $F_k=P_k+\sum_iG_{k,i}$, where $P_k$ collects the
monomials of degree at most $An_k$ and $G_{k,i}$ those of larger degree
with direction in $\mathcal U_i$. Multiplication by $D^{n_k}$ moves a direction
by at most $2C_0/A$. Choosing $A$ so large that the
$(2C_0/A)$-neighbourhoods of the $\mathcal U_i$ are disjoint, the monomials of
degree above $(A+C_0)n_k$ in the different $D^{n_k}G_{k,i}$ cannot
cancel against each other or against $D^{n_k}P_k$, while their sum
$D^{n_k}F_k$ has degree at most $C_0n_k$. Hence
\[
 D^{n_k}G_{k,i}\in K[Y],\qquad \deg D^{n_k}G_{k,i}\le(A+C_0)n_k .
\]

\emph{Each piece carries a denominator.} For each $i$ some $G_{k,i}$,
for some entry and some $k$, is not a polynomial. Otherwise each
$G_{k,i}$ has degree at most $(A+C_0)n_k$, since degrees add, and no
supported exponents can approach a point of $\Pi_i$ with
$|a'|/n_{a_p}\to\infty$. Write a nonpolynomial $G_{k,i}$ in lowest
terms as $U/V$ with $V(0)=1$; then $V$ divides $D^{n_k}$. Suppose an
irreducible $\varpi$ divides such denominators $V_1$ and $V_2$ for two
different pieces $i\ne i'$. Then $U_1U_2/\varpi$ is not a polynomial, and it
is a polynomial multiple of both $G_{k,i}$ and $G_{k',i'}$. For a fixed
index, the limit directions of the support of $G_{k,i}$ lie in $\mathcal U_i$,
and multiplication by a polynomial does not create new limit
directions. A series with infinite support has a limit direction, so
$U_1U_2/\varpi$ would have one in $\mathcal U_i\cap\mathcal U_{i'}=\emptyset$, a
contradiction. Thus distinct pieces have distinct irreducible factors
of $D$.

\emph{Proof of (a) and of (i)$\Leftrightarrow$(ii).} The trace is
compact. If it had more connected components than $D$ has irreducible
factors, repeated splitting of a piece containing two components,
which are separated by a clopen set in a compact Hausdorff space, would
give a partition into more pieces, contrary to the preceding
paragraph. This proves (a). A totally disconnected compact space with
finitely many components is finite, and finite sets are totally
disconnected.

\emph{Proof of (i)$\Rightarrow$(iii) and of (c).} Let the pieces be the
trace points $x_1,\ldots,x_\varkappa$, with small neighbourhoods, and
let $G_{k,i}=U/V$, in lowest terms with $V(0)=1$, be one that is not a
polynomial. Since $k$ is fixed, the limit directions of its support lie
in the trace and in $\mathcal U_i$, hence equal $x_i$. Let $\phi$ be a
real linear form with $\phi(x_i)>0$. Then only finitely many monomials
of $G_{k,i}$ have weight $\phi$ below any bound, so the
\hyperref[minweight]{minimum-weight argument} shows that the
lowest-weight part of $V$ is its constant term, that is, $\phi(e)>0$
for every exponent $e\ne0$ of $V$. If such an $e$ were not on the ray
through $x_i$, the form
$\phi(y)=\langle y,x_i\rangle|e|_2^2-\langle y,e\rangle\langle e,x_i\rangle$
would have $\phi(x_i)>0$ and $\phi(e)=0$, which is impossible. Since
$V$ is not constant, the ray through $x_i$ contains a nonzero lattice
point; let $v_i$ be the primitive one. It depends only on $i$, and
$V\in K[Y^{v_i}]$ and $x_i=\dot v_i$, which corresponds to $x(s(v_i))$.
Moreover $\deg U\le\deg D^{n_k}G_{k,i}\le(A+C_0)n_k$, because
$D^{n_k}/V$ is a polynomial. Expanding $1/V$ in powers of $Y^{v_i}$,
every monomial of $G_{k,i}$ is $jv_i+w$ with $|w|\le(A+C_0)n_k$. The
monomials of $P_k$ and of the polynomial $G_{k,i}$ have degree at most
$(A+C_0)n_k$. This is (iii) with $C=A+C_0$. Over
$K$ we have $V=\prod_\mu(1-\lambda_\mu Y^{v_i})$. Each factor is
irreducible: after a change of basis of $\Z^{S\setminus\{p\}}$ sending
$v_i$ to a basis vector it becomes linear in one variable of the
Laurent ring, and a factor that is a unit there is a monomial dividing
a polynomial with constant term one, hence constant. Each factor
divides $D^{n_k}$, hence $D$. This proves (c).

\emph{Proof of (iii)$\Rightarrow$(i).} Fix a trace point and take
supported exponents with $\dot a'$ tending to it and
$|a'|/(1+a_p)\to\infty$. By (iii), after passing to a subsequence
we have $a'=jv_i+w$ for a fixed $i$, with $|w|=o(|a'|)$. Hence the
point is $\dot v_i$, and the trace is contained in the finite set
$\{\dot v_1,\ldots,\dot v_h\}$.\qed

The bound in (a) is attained. For distinct primitive
$v_1,\ldots,v_\varkappa\in\N^S$ with vanishing $p$-entry, the sum of the
$(1-X^{v_i})^{-1}$ has support on the rays through the $v_i$, its trace
at $p$ consists of the $\varkappa$ points $x(s(v_i))$, and its reduced
denominator $\prod_i(1-X^{v_i})$ has $\varkappa$ irreducible factors.

\part{Degree descent over all contracting places}\label{parttwo}
\section{Descent in the degree of a relation}\label{bandsec}
Part~\ref{partone} arranges gaps at one place for all candidate
indices or, in Section~\ref{thinsec}, packets of indices at once.
Here we make one gap at a time and require smallness at \emph{all}
contracting places of the same point. This allows an arbitrary prime
set. The prefix estimate below then
forces a single algebraic number to vanish (Lemma~\ref{gaplemma}(2)
with $\Sigma$ the set of contracting places). Sections~\ref{filters}
and~\ref{window} construct a filter that lowers the degree of the
resulting relation, and Section~\ref{proof} returns to the original
embedding.

\subsection{The coefficient condition}

Use the integral bases of Section~\ref{normal}. A type is either $\iota$
or a pair $(k,\psi)$ of order and basis function, the latter with
its specified conductor $f$. Call the latter types regular. As in Section~\ref{operatorspace},
include in $S$ all prime divisors of the conductors, extending the
weights by zero if necessary. Fix
a finite list
\[
 F_i(z)=\sum_{s\in\sm} c_i(s) \Theta_i(z^s),\qquad 1\le i\le t,
\]
with one seed $\Theta_i$ of a specified type per coordinate and with
$c_i(s)\in\Q$. Assume that for $s\le X$ the absolute values and a
common integer denominator of all weights are bounded by a fixed
power of $2+X$. At each $v\in\V$ let $y_v$ denote the vector
of values at $\alpha$ in that completion. The coefficient bounds
ensure convergence there, since each coefficient uses only divisors
of its index and the seed coefficients have polynomial growth.

For each type with index set $I$, require that the rows
\begin{equation}\label{bandcondition}
 (c_i(s))_{i\in I},\qquad T\le \log s\le T^B
\end{equation}
span $\Q^I$ for every sufficiently large $T$, for a fixed $B>1$.
We also consider the stronger condition with upper endpoint $T+C_0$
for some fixed $C_0>0$.

\begin{thm}[Degree descent under the band condition]\label{descent}
Under \eqref{bandcondition} the entries of $y_v$ are algebraically
independent over the embedded $K$ at some $v\in\V$. With upper
endpoint $T+C_0$, for each fixed $D\ge1$ there is $C_D>0$ such that
for every sufficiently large $h$ and every nonzero
$P\in\Z[\mathbf Y]$ of degree at most $D$ and coefficient maximum
at most $\exp h$,
\begin{equation}\label{descentmeasure}
       \max_{v\in\V}|P(y_v)|_v \ \ge\ \exp(-h^{C_D}).
\end{equation}
The place in this estimate can depend on $P$.
\end{thm}

With the parameters of \eqref{parameters} and $\eta=\kappa/(8|S|)$
one may take
\[
 C_D=1+\frac{2(1+\rho)}{\eta}\left(\frac4\eta\right)^{D-1}.
\]
The threshold in $h$ is ineffective, since the argument uses
Lemma~\ref{ev}.

For a single sum of distinct types the band condition can be
dispensed with (Theorem~\ref{scalarcells}). For lists it cannot be
replaced by linear independence (Proposition~\ref{bandfailure}).

\begin{lem}[Rational operators]\label{rationalband}
For a fixed type, suppose the weights are coefficients of fractions
over $\Q$ regular at the origin and independent modulo polynomials
over $\Q$. Then the stronger condition holds.
\end{lem}
\begin{proof}
Use a common denominator $D_0$ with constant term one and take $C_0$
larger than $\log s(a)$ for every monomial $X^a$ occurring in $D_0$.
Take $T$ above the corresponding bound for all numerators.
If a linear combination vanishes throughout the band, consider its
first nonzero coefficient strictly beyond the band. Its product
with $D_0$ has the same coefficient there, since every contributing
predecessor has log index at least $T$ and has coefficient zero.
This contradicts the numerator bound. Hence the combination has
finite support and the independence hypothesis applies.
\end{proof}

\subsection{How to lower the degree}
For $P$ of degree $d>0$ and top homogeneous part $P_d$, we shall
choose a scale $Q\in\sm$ and a positive multiple $x$ of $Q$.
Split $F=F_-+F_+$ and a polynomial filter $\mathcal J=\mathcal J_-\mathcal J_+$ so that
\[
 T_xP(\mathbf Y)=\coef{x}\mathcal J_+(z)P(\mathbf Y+F_+(z))
\]
has degree $d-1$. In fact $\coef{x}\mathcal J_+=0$ and the new top part is
\begin{equation}\label{gradient}
 \sum_i(\partial_i P_d)(\mathbf Y)\,\coef{x}\mathcal J_+(z)F_{i,+}(z).
\end{equation}
Here the coefficient operator applies to the whole product following
it. A window of coefficients will carry the smallness of $P(y_v)$
to $T_xP(y_v)$ at each contracting place, while nonvanishing of
\eqref{gradient} is a question about rational coefficients, settled
before any evaluation.

\subsection{One prefix for all contracting places}\label{prefixsection}

A filter will leave a gap just before an index $x$ and reproduce
a second series starting at $x$. The following consequence of
Lemma~\ref{gaplemma} allows a small error, so that it can be iterated.

\begin{principle}[Prefix estimate]\label{prefixlemma}
Let $\V$ be as in Theorem~\ref{main}. For each $C\ge0$ there
exist $\eps_0>0$ and $C_1>0$, depending only on $\alpha$ and $C$,
with the following property. Let $x>w>0$ be integers and let
$Z=\sum_{n\ge0}z_n z^n$ and $A=\sum_{h\ge0}a_h z^h$ be rational-coefficient
series, allowed to vary. Assume
\[
  z_{x+h}=0\quad(-w\le h<0),\qquad
  z_{x+h}=a_h\quad(0\le h\le w).
\]
Suppose $Mz_n\in\Z$ for $n<x-w$ with $M$ a positive integer,
and $|z_n|_v+|a_n|_v\le B(1+n)^C$ for all $n\ge0$ at the
infinite places and at $v\in\V$, with $B\ge1$. If
$\Lambda=\max\{1,\log x,\log M,\log B\}\le\eps_0 w$, then
\[
  |Z(\alpha)|_v\le|\alpha|_v^{x+w}\quad(v\in\V)
  \quad\Longrightarrow\quad
  |A(\alpha)|_v\le \exp(C_1\Lambda)|\alpha|_v^w\quad(v\in\V).
\]
\end{principle}
\begin{proof}
Work in $E=\Q(\alpha)$ and put $k=x-w-1$. Then $z_n=0$ for
$k<n<k+(w+1)$, and Lemma~\ref{gaplemma} applies with $\Sigma=\V$ and
gap $w+1$ to
\[
 \delta=\sum_{0\le n<x-w}z_n\alpha^{n-k}.
\]
Below, $O(\cdot)$ depends only on $\alpha$ and $C$. Since
$(2+k)(2+w)\le(2+x)^2$, the first assertion of the lemma gives
$|\alpha^{-k}Z(\alpha)-\delta|_v\le\exp(O(\Lambda))|\alpha|_v^{w+1}$
for $v\in\V$. The hypothesis gives
$|\alpha^{-k}Z(\alpha)|_v\le|\alpha|_v^{2w+1}$. Hence
$|\delta|_v\le\exp(O(\Lambda))|\alpha|_v^{w+1}$ on $\V$.

Outside $\V$ we have $|\alpha|_v\ge1$, and $\delta$ involves only
nonnegative powers of $\alpha^{-1}$. At finite places this gives
$|\delta|_v\le|M|_v^{-1}$, and at infinite places
$|\delta|_v\le xB(1+x)^C$. Hence
$\sum_{v\notin\V}n_v\log^+|\delta|_v\le\log M+O(\Lambda)$. With
$\lambda=\sum_{v\in\V}n_v\log|\alpha|_v^{-1}>0$, if $\delta\ne0$ then
$\sum_{v\in\V}n_v\log|\delta|_v^{-1}\ge(w+1)\lambda-O(\Lambda)$. For
$\eps_0$ small enough in terms of $\lambda$ and the implied constants,
$\Lambda\le\eps_0w$ makes the second sum larger than the first, and
Lemma~\ref{gaplemma}(2) gives $\delta=0$.

Now $\alpha^{-x}Z(\alpha)=A(\alpha)+E_v$ with
$E_v=\sum_{h>w}(z_{x+h}-a_h)\alpha^h$, since the prefix vanishes.
The coefficients of this difference vanish for $h\le w$ and are
bounded by $2B(1+x)^C(1+h)^C$, so the first assertion of
Lemma~\ref{gaplemma}, with $k=0$ and gap $w+1$, gives
$|E_v|_v\le\exp(O(\Lambda))|\alpha|_v^{w+1}$. Together with
$|\alpha^{-x}Z(\alpha)|_v\le|\alpha|_v^w$ this proves the assertion,
with a common $C_1$ for the finitely many places of $\V$.
For $\alpha=1/b$, $b\in\Z$, $|b|\ge2$, the argument says that an
integer of modulus less than one vanishes.
\end{proof}

If \eqref{mark} holds with $e=1$, the initial place is the whole
of $\V$. Indeed $1/\alpha$ is integral, and a complex embedding and its
conjugate define the same place.

\section{Isolating a Taylor coefficient}\label{filters}
To lower the degree we need a gap just before a chosen index $x$,
followed by coefficients that we can identify. We construct a
polynomial filter that produces both features at once. We group the indices by
divisibility so that one factor clears several denominators at once.
None of the integers defining the groups is a multiple of the
target $Q$.

Fix the degree bound $D\ge1$. Enlarge $S$ if needed so that
$|S|\ge2$, extending the weights by zero. For any large target
$Q\in\sm$ put
\begin{equation}\label{parameters}
 0<\rho<\frac{1}{100(|S|+1)(D+1)},\qquad
 \kappa=\frac{\rho}{100(|S|+1)(D+1)},\quad
 U=Q^\rho,\quad w=\lfloor Q^{\kappa/(8|S|)}\rfloor .
\end{equation}
Here $\rho$ limits the search for a suitable multiple of $Q$,
$\kappa$ determines the mesh of the divisibility cover, and $w$
must be smaller than its least positive shift. All parameters apart
from $Q,U,w$ in this display are fixed. In this section $\mathfrak b$ denotes
an integer in that cover and $\mathcal J$ a polynomial filter.
The filter will work for $x=uQ$, where $u$ is an integer with $u=1$ or $U\le u\le 2U$.

\subsection{Divisibility cover}
Construct the following list of integers $\mathfrak b\in\sm$, called boxes.
For each prime $p\mid Q$ include the near box
\[
 \mathfrak b_p=(Q/p)\prod_{p'\in S,\ p'\ne p} {p'}^{\lceil\kappa\log_{p'} Q\rceil}.
\]
It has size $\asymp Q^{1+(|S|-1)\kappa}$ and is missing one factor
of $p$ compared with $Q$.

For small boxes use coordinates $\nu_p(s)\log p/\log Q$ and mesh
$\kappa/(4|S|)$ starting at zero. For each cell touching the nonnegative
simplex of sum at most $1-\kappa$, round the exponents of its upper
corner upwards. The resulting integer $\mathfrak b$ satisfies
\[
 Q^{\kappa/(4|S|)}\ll \mathfrak b\ll Q^{1-3\kappa/4},\qquad \mathfrak b/s\ll Q^{\kappa/4}
\]
for points $s$ in the cell. The list has bounded length, say at most
$N$, with repetitions counted.

Call $r\in\sm$ interior if it divides some box. Assign it once, to
its small cell if $r\le Q^{1-\kappa}$ and otherwise to any covering
box. Then $\mathfrak b/r\ll Q^{|S|\kappa}$. Every exterior $r$ satisfies
\begin{equation}\label{cover}
 r>Q^{1-\kappa},\qquad
 Q\mid r\quad\text{or}\quad r/\gcd(r,Q)>Q^\kappa.
\end{equation}
For if $r$ lacks a power of $p$ in $Q$ and the quotient is small,
then $\mathfrak b_p$ covers it. No box is a multiple of $Q$.

\subsection{The filter and carries}
Put $B_0=D\max(\{1\}\cup\{k+1\})$, using all regular types.
For each box require every positive degree $e$ used in $W_{\mathfrak b}$ to satisfy
\begin{equation}\label{crt}
 e\mathfrak b/p^{\nu_p(\mathfrak b)}\equiv1\pmod {p^{N+1}}\quad(p\in S).
\end{equation}
Take the first $B_0$ positive solutions of these simultaneous congruences.
Together with degree zero they support an integer polynomial $W_{\mathfrak b}$
with $W_{\mathfrak b}(0)>0$ vanishing to order at least $B_0$ at $1$,
because the $B_0$ moment equations of orders $0,\ldots,B_0-1$ have all
maximal minors nonzero by Vandermonde. Use the primitive solution
of the specified sign. There are finitely many choices by the Chinese
remainder theorem. Hence
\[
 \mathcal J(z)=\prod_{\mathfrak b} W_{\mathfrak b}(z^{\mathfrak b})
\]
has uniformly bounded sum of absolute coefficients and $\mathcal J(0)\ge1$.

\begin{lem}[Tied valuations]\label{carry}
Fix $p\in S$. In a nonempty set of active boxes, choose one
positive degree $e_{\mathfrak b}$ in the support of $W_{\mathfrak b}$ for each box. Put
$A_*=\sum e_{\mathfrak b}\mathfrak b$, let $v_0$ be the minimum of $\nu_p(\mathfrak b)$ over
these boxes and let $a$ be the
number of active boxes. Then
\[
 0\le \nu_p(A_*)-v_0\le (a-1)/(p-1).
\]
If $Q\mid fA_*$ for a fixed positive integer $f$, the only possible
active boxes are $\mathfrak b_p$ with $p\mid f$. In particular no such sum is
a multiple of $Q$.
\end{lem}
\begin{proof}
After division by $p^{v_0}$ the sum is congruent modulo $p^{N+1}$
to a sum of $a$ powers of $p$ with at least one $1$.
If divisible by $p$, its units must occur in groups of $p$.
Replace each group by $p$ and divide the whole list by $p$. At least
one unit remains and the length decreases by at least $p-1$.
Iteration proves the bound for the sum of powers. Since it is below
$N+1$, it passes through the congruence. Now $Q\mid fA_*$ forces
$Q/\gcd(Q,\mathfrak b)$ bounded for each active $\mathfrak b$. Size excludes small
boxes. An active $\mathfrak b_p$ gives a unique minimum $\nu_p(Q)-1$ at $p$,
so $p\mid f$ by \eqref{crt}.
\end{proof}

\subsection{Separation in the convolution}
Give a box the sign $+$ if $\mathfrak b\ge Q^{1/2}$ and $-$ otherwise.
Give a regular summand at $s$ the sign of the box assigned to
$r=fs$, where $f$ is its conductor, and sign $+$ if $r$ is exterior.
Give a summand of type $\iota$ sign $+$ if $s\ge Q^{1/2}$ and $-$ otherwise.
Use these signs to split $\mathcal J=\mathcal J_+\mathcal J_-$ and $F_i=F_{i,+}+F_{i,-}$.
Every positive filter shift exceeds $w$. All plus summands have
initial order greater than $w$, since in an assigned box
$\mathfrak b/(fs)\ll Q^{|S|\kappa}$ and exterior indices satisfy \eqref{cover}.
Hence $F_-\equiv F$ and $\mathcal J_-\equiv \mathcal J_-(0)$ modulo $z^{w+1}$.

\begin{lem}[Coefficient window]\label{signedlemma}
For every polynomial $P$ of degree at most $D$, and every allowed $x$,
\begin{equation}\label{identity}
 \coef{x+h}\mathcal J(z)P(F(z))=
 \begin{cases}
 0&-w\le h<0,\\
 \mathcal J_-(0)\coef{h}(T_xP)(F(z))&0\le h\le w .
 \end{cases}
\end{equation}
\end{lem}
\begin{proof}
Expand $P(F_++F_-)$. For each term, suppose $i+j=x+h$, $|h|\le w$,
and both coefficients in
\[
    \big(\coef{i}\mathcal J_+F_+^\mu\big)
    \big(\coef{j}\mathcal J_-F_-^\nu\big),\qquad |\mu|+|\nu|\le D,
\]
are nonzero. We show that $i=x$ and $j=h$.

On each side choose operator indices for the copies of the seeds
giving a nonzero contribution. For each box $\mathfrak b$ let $\mathcal I_{\mathfrak b}$
index its assigned interior regular copies, with repetitions kept
distinct. Writing $i_a,s_a$ for their columns and indices, group them as
\[
 G_{\mathfrak b}(z)=W_{\mathfrak b}(z^{\mathfrak b})\prod_{a\in\mathcal I_{\mathfrak b}}
       c_{i_a}(s_a)\Theta_{i_a}(z^{s_a})\in\Q[z],
 \qquad \deg G_{\mathfrak b}\le \mathfrak b\deg W_{\mathfrak b} .
\]
Each such copy has denominator dividing $(1-z^{\mathfrak b})^{k+1}$
and is bounded at infinity: a full period divides $\mathfrak b/s$,
and one applies $(s^{-1}z\,d/dz)^k$ to the series of order zero.
The sum of these pole bounds is at most $B_0$. The prescribed zero
of $W_{\mathfrak b}$ at one thus clears all denominators, and boundedness of
the copies at infinity gives the displayed degree bound.
This grouping takes place entirely within one sign.

Choose subtotals with nonzero coefficients in these grouped
polynomials, then choose one expansion term attaining each subtotal
to test its support. This gives
\[
 x+h=\sum_{\mathfrak b} e_{\mathfrak b} \mathfrak b+\sum ts.
\]
There are at most $D$ seed terms $ts$. For interior copies,
$t\le \mathfrak b\deg W_{\mathfrak b}/s\ll Q^{|S|\kappa}$. For exterior regular copies,
$t\le (x+w)/s\ll Q^{\rho+\kappa}$, and for $\iota$ one has $t=1$.
The product of the parts outside $S$ of the nonzero terms on both
sides, including $x$ and any nonzero $h$, is at most
$Q^{(2D+3)\rho}$ for large $Q$.

Take a minimal vanishing subsum containing $x$. In Lemma~\ref{ev}
take $L=Q$, $\gamma=\eps=(2D+3)\rho$. The bound on
the product of the parts outside $S$ permits this choice even when
$x>Q$. Comparing each term with $x$ shows that its
modulus is at least $xQ^{-(4D+6)\rho}\gg Q^{1/2+\rho}$ by \eqref{parameters}.
This excludes $h$ and every minus term, the latter bounded by
$O(Q^{1/2})$. Thus some plus terms sum to $x$. The remaining
nonnegative terms sum to $h$, which is impossible if $h<0$.
Every remaining positive term is on the minus side because
all positive plus degrees exceed $w$. This proves the claim.

The actual convolution therefore retains just the pair of degrees
$(x,h)$, with all cancellations within each coefficient retained.
Summing gives $\coef{h}\mathcal J_-(z)(T_xP)(F_-(z))$ when $h\ge0$.
The initial congruences give \eqref{identity}.
\end{proof}

\section{Detecting the leading term}\label{window}
By Lemma~\ref{signedlemma}, the coefficients from $x$ to $x+w$
agree up to the factor $\mathcal J_-(0)$ with the first $w+1$
coefficients of $(T_xP)(F(z))$. We must choose $x$ so that the
degree drops by exactly one.

We take $x=Q$ or $x=uQ$
with $u$ selected below. In both cases $\coef{x}\mathcal J_+=0$.
For $x=Q$ this follows from Lemma~\ref{carry} with $f=1$, even
though the degree of the filter may exceed $Q$. For $u\ge U$
it follows from $\deg \mathcal J\ll Q^{1+(|S|-1)\kappa}=o(UQ)$.
Thus $T_xP$ has degree at most $d-1$, with part of that degree
given by \eqref{gradient}. In particular the degree $d-1$ part
of $P$ itself makes no contribution there.

\begin{lem}[Nonvanishing of the leading term]\label{detectrow}
Fix a polynomial $P\in\Q[\mathbf Y]$ of degree $1\le d\le D$.
Call a type active if some derivative $\partial_i P_d$ in that
type is nonzero. Among active regular types choose one of largest
conductor, or choose $\iota$ if there is none. Write $I$ for the
indices of this type. If $Q$ is sufficiently large and
\begin{equation}\label{activerow}
             \sum_{i\in I}c_i(Q)\partial_iP_d\ne0,
\end{equation}
then some allowed $x$ gives $\deg T_xP=d-1$. The threshold for
$Q$ is uniform in $P$.
\end{lem}
\begin{proof}
\emph{The polynomial seed.}
If the chosen type is $\iota$, use $x=Q$. For $i\in I$ a contribution
to $\coef{Q}\mathcal J_+ F_{i,+}$ requires $Q=A_*+s$, with $A_*$ a filter
shift. Near boxes exceed $Q$. If any small box contributes, its
term $e_{\mathfrak b} \mathfrak b$ is $O(Q^{1-3\kappa/4})$. But $Q-A_*-s=0$, with
$A_*$ expanded, is minimal by positivity. All parts outside $S$
are bounded. Taking $L=Q$, $\gamma=\eps=\kappa/4$ in Lemma~\ref{ev}
gives $Q/(e_{\mathfrak b}\mathfrak b)\le Q^{\kappa/2}$, a contradiction for large $Q$.
Only $s=Q$, $A_*=0$ remains, with weight $\mathcal J_+(0)c_i(Q)$.
Equation \eqref{activerow} proves this case.

\emph{The regular seeds.}
Let $\mathcal D$ be the set of all displacements $A_*=\sum e_{\mathfrak b}\mathfrak b$
in $\mathcal J_+$, including zero, before collecting terms of the same degree.
It has bounded size. Let $f_*$ be the largest conductor in the list.
Take $u\in[U,2U]$ prime to $S$ and discard it if, for some
$A_*\in\mathcal D$, $s\in\sm$, $s\le Q^2$, either
\begin{align*}
 uQ&=A_*+s,\\
 \text{or}\quad uQ&\equiv A_*\pmod{s},\qquad
 s/\gcd(s,Q)> Q^\kappa/f_* .
\end{align*}
For each pair $(A_*,s)$ the first test removes at most one integer,
the second at most one class modulo $s/\gcd(s,Q)$. In total at most
\[
 O\big((1+\log Q)^{|S|}(1+UQ^{-\kappa})\big)=o(U)
\]
integers are lost. Each fixed progression compatible with the
coprimality condition retains a positive proportion of the interval.

Put $x=uQ$. The first test kills the contributions of $\iota$ in
\eqref{gradient}, since this seed uses only $t=1$.
Each regular interior summand on the plus side,
multiplied by $\mathcal J_+$, is a polynomial of degree at most $\deg \mathcal J_+$
by the same cancellation as in Lemma~\ref{signedlemma}. It cannot
contribute at $x$.

For a regular column $i$ of type $(k_i,\psi_i)$ and conductor $f$,
an exterior contribution requires $uQ=A_*+ts$ with $(t,f)=1$.
The second test gives $fs/\gcd(fs,Q)\le Q^\kappa$. As $fs$ is
exterior, \eqref{cover} gives $Q\mid fs$, hence $Q\mid fA_*$.
By Lemma~\ref{carry}, only near boxes $\mathfrak b_p$ with $p\mid(Q,f)$
can contribute. Let $R$ be the subset used and $b=\prod_{p\in R}p$.
At $p\in R$ the unique minimum valuation of the shifts is
$\nu_p(Q)-1$. At every other prime of $S$ each shift has valuation
strictly above that of $Q$. Since $u$ is prime to $S$,
\[
       \nu_p(ts)=\nu_p(Q)-{\bf1}_{p\in R}\qquad(p\in S).
\]
At primes of $f$ the factor $t$ is a unit. At all remaining
primes of $S$ the divisibility $Q\mid fs$ puts the full required
power in $s$. Thus
\[
          s=Q/b,\qquad t=bu-bA_*/Q.
\]
Conversely, every such choice of $R$ and positive supported degrees
$e_p$ on its boxes gives an integer $t$, positive for large $Q$
since $A_*/Q=O(Q^{(|S|-1)\kappa})=o(U)$. Also $Q\mid fs$ makes
$fs$ exterior because no box is divisible by $Q$. Terms with
$(t,f)>1$ have zero seed coefficient. Writing $w_{p,e}$ for
the coefficients of $W_{\mathfrak b_p}$, we have the exact signed sum
\[
 \frac{\coef{x}\mathcal J_+F_{i,+}}{\mathcal J_+(0)}
 =\sum_{R,(e_p)}c_i(Q/b)t^{k_i}\psi_i(t)
                     \prod_{p\in R}\frac{w_{p,e_p}}{w_{p,0}} .
\]

\emph{Removing the displaced terms.}
Suppose \eqref{gradient} vanishes as a polynomial for all surviving
$u$. Divide by $\mathcal J_+(0)$. On each unit class modulo the least common
multiple of the conductors the right sides above are polynomials
in $u$ of bounded degree, since $t=bu-bA_*/Q$ and $\psi_i(t)$ is
fixed. Every such class can be lifted to a progression prime to
$S$, and the sieve leaves enough points for interpolation. Hence
every coefficient in $u$ of the resulting sum of derivatives
vanishes on all unit classes.

Take the coefficient of $u^k$ for the selected type $(k,\psi)$ of
conductor $f_0$ and project to its $\psi$ coordinate in the direct
sum of Section~\ref{normal}. For a nonempty $R$, choose $p\in R$.
The function of the unit class factors through the units modulo
$f/p$, since $p\mid b$. This also holds where $\psi_i$ vanishes.
Every character in this term therefore has conductor dividing
$f/p$, even after inflation to the common modulus.
The conductor of an active regular column satisfies $f\le f_0$,
so this term projects to zero. For $R=\varnothing$ the term is
$c_i(Q)u^{k_i}\psi_i(u)$. The projected identity contradicts
\eqref{activerow}. Thus some original choice of $u$ works.
\end{proof}

\section{Iteration and the rank theorem}\label{proof}

We can now iterate the degree drop. Each step must leave a
polynomial small enough at all contracting places for the next step
to apply. We first keep track of the height and the smallness in a
single step.

\subsection{Propagation of small values}
Write $H(P)=\log\max(2,\|P\|_\infty)$ for the logarithmic size
of an integer polynomial, using the coefficient maximum. All
constants below may depend on the fixed list, point and degree
bound. Put $\eta=\kappa/(8|S|)$, so $w=\lfloor Q^\eta\rfloor$.

\begin{lem}[Lowering the degree of a relation]\label{onestep}
Given $P\in\Z[\mathbf Y]$ with $1\le\deg P\le D$, choose $Q$
satisfying \eqref{activerow} and $x$ giving the degree drop in
Lemma~\ref{detectrow}. A positive integral multiple $P'$ of $T_xP$
has integer coefficients and satisfies
\[
  \deg P'=\deg P-1,\qquad H(P')\le H(P)+O(\log Q).
\]
There are constants $\eps_1>0$ and $Q_0$, independent of $P$,
such that whenever $Q\ge Q_0$ and $H(P)\le\eps_1w$,
\[
  |P(y_v)|_v\le |\alpha|_v^{2x}\quad(v\in\V)
   \quad\Longrightarrow\quad
  |P'(y_v)|_v\le |\alpha|_v^{w/2}\quad(v\in\V).
\]
\end{lem}
\begin{proof}
The coefficients through $x+w\le Q^2$ of the input series and of
either sign have polynomial size and a common integer denominator
of polynomial size in $Q$. This follows by summing over divisors
of the index. Products of at most $D$ such series use at most
the $D$-th power of that denominator, with polynomially many
convolution terms. Filter coefficient sums are bounded. Hence
$T_xP$ can be cleared by an integer $m\le Q^{O(1)}$, with
$P'=mT_xP$ of the asserted size. Lemma~\ref{detectrow} gives the degree.

Use Lemma~\ref{prefixlemma} with the window of Lemma~\ref{signedlemma},
\[
          Z=\mathcal JP(F),\qquad A=\mathcal J_-(0)(T_xP)(F).
\]
The same common denominator estimate clears the prefix of $Z$.
For all $n$, at every required place the coefficients of both
series are bounded by
$\exp(H(P))Q^{O(1)}(2+n)^{O(1)}$.
Indeed the analogous denominator estimate through $n$ bounds the
finite absolute values, and the factor $Q^{O(1)}$ also covers the
coefficients of $T_xP$. Thus the parameter of
Lemma~\ref{prefixlemma} satisfies
$\Lambda\le H(P)+C_3\log Q$ for a fixed $C_3$. Since $\mathcal J(\alpha)$
is bounded at each contracting place and $w=o(x)$, the smallness
assumption gives $|Z(\alpha)|_v\le|\alpha|_v^{x+w}$ for large $Q$.
Choose $2\eps_1\le\eps_0$ and
$4C_1\eps_1<\min_{v\in\V}(-\log|\alpha|_v)$, using the constants
of that lemma. For large $Q$ we have $\Lambda\le2\eps_1w$.
The lemma bounds $|A(\alpha)|_v$ by
$\exp(2C_1\eps_1w)|\alpha|_v^w$. Multiplication by $m/\mathcal J_-(0)$
costs at most $\exp(O(\log Q))$ at each place, since $\mathcal J_-(0)$
ranges over finitely many positive integers. As $\log Q=o(w)$,
the strict inequality in the choice of $\eps_1$ gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{descent}]
At each step choose an active type as in Lemma~\ref{detectrow}.
For any sufficiently large $T$ some $Q$ in its prescribed band
satisfies \eqref{activerow}. Otherwise the full column rank would
annihilate all the derivatives of that type, coefficient by
coefficient. The threshold is independent of the current polynomial.

Let $T_D\to\infty$. Denote the upper log endpoint in
\eqref{bandcondition} by $b(T)$, equal to $T^B$ or $T+C_0$.
Choose $T_j=R b(T_{j+1})$ for $j=D-1,\ldots,1$, with $R=4/\eta$.
At step $j$ choose $Q_j$ in the band beginning at $T_j$ and use
the corresponding $x_j,w_j$. Uniformly in these choices,
\[
 w_j/2>2x_{j+1}\quad(j<D),\qquad
 b(T_1)=o(\exp(\eta T_D)).
\]
Indeed $x_j\le 2\exp((1+\rho)b(T_j))$ and
$w_j\ge\lfloor\exp(\eta T_j)\rfloor$, while $b(T_1)$ is at most
a fixed power of $T_D$.

Start with any nonzero integer polynomial of degree at most $D$
and size $H(P)\le(\eps_1/2)\exp(\eta T_D)$. All subsequent sizes are
bounded by $H(P)+O_D(b(T_1))$, hence by $\eps_1 w_j$ at each step
once $T_D$ is sufficiently large, uniformly in $P$.
If the initial values are at most $|\alpha|_v^{2x_1}$ for every
$v\in\V$, the implication of Lemma~\ref{onestep} applies repeatedly.
After $\deg P$ steps a nonzero integer has modulus less than one at
the original complex place, an impossibility. For a constant
polynomial the contradiction is immediate.

In particular no fixed nonzero integer polynomial can vanish at
all the tuples $y_v$. If every tuple were dependent over its
embedded $K$, take one relation at each place. Pull its coefficients
back to $K$, multiply the conjugate \emph{polynomials} with variables
fixed and clear denominators. The product over the finite set $\V$
would be such an integer polynomial.

For the short bands take $T_D=2\eta^{-1}\log h$. Then
$H(P)\le h=o(\exp(\eta T_D))$ and
\[
 b(T_1)=R^{D-1}T_D+O_D(1),\qquad
 x_1\le 2\exp((1+\rho)b(T_1))\ll h^{C_D-1},
\]
with $C_D$ as given after Theorem~\ref{descent}. Since $\V$ is
finite, $2x_1\max_{v\in\V}(-\log|\alpha|_v)<h^{C_D}$ for large
$h$. Violation of \eqref{descentmeasure} would therefore start
the same descent.
\end{proof}

\paragraph{What happens to a quadratic relation.}
After the first step the new polynomial is a nonconstant affine form
$R=c+\sum_i a_iY_i$. Its values may even vanish. Its coefficients
have logarithmic size at most $H(P)+O(\log Q_1)\le\eps_1w_2$,
and $w_1/2>2x_2$ supplies exactly the required smallness at all places.
Now choose an active type for the vector $(a_i)$ and a second target.
Writing $\mathcal J_{2,+},F_{i,2,+}$ for the new positive factors and series,
we have
\[
 T_{x_2}R=\sum_i a_i\,\coef{x_2}\big(\mathcal J_{2,+}F_{i,2,+}\big)
       \in\Q^\times
\]
by Lemma~\ref{detectrow}. Lemma~\ref{onestep} makes an integer
multiple of this number nonzero and of modulus less than one.
The argument needs no lower bound for $R(y_v)$.

\subsection{Return to the original coordinates}
Expand each operator vector over $\Q$ as in Section~\ref{normal},
using the integral seed bases there. Separate the types and retain
all components. Within each type choose a basis of the resulting
fractions over $\Q$ modulo polynomials. This remains a basis of their
span over $K$ modulo polynomials, by expanding a putative dependence
in a number field basis. Distinct types are separate summands of the
class space. The resulting auxiliary list satisfies the short band
condition by Lemma~\ref{rationalband}, and the size condition by
Section~\ref{normal}. Theorem~\ref{descent} gives independence at
some contracting place. For the empty list any such place works.

The auxiliary classes span a space containing the original classes.
In this basis the original functions have a coefficient matrix of
rank $r$, up to rational functions regular in the disc. At the selected
place these rational functions contribute a translation over the
embedded $K$. Thus \hyperref[affine]{affine elimination} gives the
degree and \eqref{ideal}.

Fix the embeddings at all contracting places of $\Q(\alpha)$.
There are only finitely many such places. If none worked for every
list, choose a failing finite list at each place and take their union
over a common finite alphabet. Apply the preceding argument anew to
this union. At the resulting place the values of any basis of its
classes are algebraically independent, by affine elimination.
A basis of any chosen sublist extends to such a basis. Thus every
chosen sublist has the required rank there, contradicting the choice
made for that place. This proves part~(c).

\begin{principle}[Rotation of classes]\label{rotclasses}
On the union of the spaces of series over all finite prime sets,
$g_\zeta F(z)=F(\zeta z)$ for a root of unity $\zeta$ induces a
$K$-linear automorphism modulo rational functions. In passing to
operators one may enlarge the finite prime set.
\end{principle}
\begin{proof}
Write $e$ for the order of $\zeta$. Since
$g_\zeta V_d=V_d g_{\zeta^d}$, at index $a$ the seed $\Theta$ is replaced
by $\Theta(\zeta^{s(a)}z)$ before applying $V_{s(a)}$.
Each $p^{a_p}\bmod e$ is eventually periodic. Split the coefficient
array by products of one-coordinate residue conditions and finitely
many exceptional slices. A periodic mask is a linear combination of
$X_p\mapsto\omega X_p$ for roots of unity $\omega$ by finite Fourier
inversion. A slice gives $X_p^j[X_p^j]B$, rational and regular by
differentiation and evaluation at $X_p=0$. Both operations preserve
polynomials. The finitely many rotated seeds reduce by
Lemma~\ref{seed}. Rational functions remain rational, and the same
construction with $\zeta^{-1}$ supplies the inverse.
\end{proof}

\paragraph{Returning to the given embedding.}
Under \eqref{mark} the number $\beta=1/\alpha$ is integral by transitivity
of integrality. Thus all contracting places for $\alpha$ are infinite.
Every contracting image is $\zeta\alpha$ or $\zeta\overline\alpha$
with $\zeta^e=1$. Fix the common place from part~(c). Its embedding of
$K$ permutes the algebraic coefficients bijectively and preserves
class rank. By Lemma~\ref{rotclasses} the rotated list also ranges over
all lists. In the conjugate case apply complex conjugation to the
convergent series and their coefficients. This gives part~(b) in the
original embedding.

This proves parts~(b) and~(c) of Theorem~\ref{main}. Part~(a) was
proved in Section~\ref{ordersec}. Lemma~\ref{seed} and the one-element
case now prove Corollary~\ref{scalar}.

\paragraph{Independence of the two arguments.}
Part~(b) also recovers the qualitative functional rank without the
contact estimate. For a class basis, clear the denominators of a
putative relation over $K(z)$ and specialize at $1/b$ for all large
integers $b$. Independence forces each polynomial coefficient to
vanish at infinitely many points. A relation over $\C(z)$ would
already give one over $K(z)$ by taking a kernel of the Taylor
coefficient matrix on its finite monomial support. This argument
gives no uniform bound on the order of contact.

\subsection{The bound in the original coordinates}
The maximum in \eqref{descentmeasure} can be used after rotations,
even though the place attaining it can vary. This gives a counterpart
to Theorem~\ref{localbound} for arbitrary finite prime sets.

\begin{cor}[Bound at a point satisfying \eqref{mark}]\label{markedbound}
Assume \eqref{mark} and fix an operator list as in Theorem~\ref{main}
with value tuple $y$ in the given complex embedding. Fix an integer $u\ge1$.
For every $R\in\Z[\mathbf Y]$ of degree at most $u$ outside the
specialized affine ideal, put $h=\log(2+\|R\|_\infty)$. For all
sufficiently large $h$,
\[
                 |R(y)|\ge\exp(-h^{C})
\]
with $C$ depending on the point, list and $u$. The threshold in
$h$ obtained by descent is ineffective.
\end{cor}
\begin{proof}
Write $F$ for the original list. For each $v\in\V$, let $\sigma_v$
be the fixed embedding of $K$ into $\C$. We have
$\sigma_v\alpha=\zeta_v\alpha$ or $\zeta_v\overline\alpha$
with $\zeta_v^e=1$. In the first case choose $G_v$ so that
$\sigma_v G_v(z)=F(\zeta_v^{-1}z)$, applying $\sigma_v$ coefficientwise.
In the second use the same formula with the coefficients of $F$
conjugated. These lists exist by the rotation argument and the
fact that $\sigma_v$ acts bijectively on the algebraic numbers.
At its own place the list $G_v$ therefore gives $y$ or $\overline y$.

Apply the rational coordinate construction to the union of all
$G_v$. With a single auxiliary list $X$, write
$G_v(z)=b_v(z)+A_vX(z)$ with algebraic matrices and rational
functions over $K$ regular in the disc. Each polynomial
$R(b_v(\alpha)+A_v\mathbf X)$ is nonzero, since at its own place
its value has modulus $|R(y)|>0$ by Theorem~\ref{main}(b).
Clear each by a fixed positive integer depending on the data
and $u$. Multiply all the resulting polynomials and take the product
of the conjugates of this formal product in a fixed normal number
field containing its coefficients. The resulting integer polynomial
$P$ is nonzero, of bounded degree and logarithmic size $O(h)$.

Let $E$ be the normal field just used. At $X_v$ take the factor
indexed by $v$ and by $\sigma_v|_E$. Its modulus is the fixed
clearing multiplier times $|R(y)|$, since $R$ has integer coefficients.
The automorphism acts only on polynomial coefficients. All other factors are
bounded by $\exp(O(h))$ at the fixed local auxiliary tuple $X_v$.
Consequently
\[
  \max_{v\in\V}|P(X_v)|_v \le \exp(O(h))\,|R(y)|.
\]
The degree of $P$ is at most $D=u\,|\V|\,[E:\Q]$.
Apply \eqref{descentmeasure} to the auxiliary list with this $D$
and height parameter a fixed multiple of $h$. One may take
$C=C_D+1$, absorbing the constants and the factor $\exp(O(h))$.
If the auxiliary list is empty, the product
is a nonzero integer and the same conclusion is immediate.
\end{proof}

\subsection{Scalar sums without a recurrence}

For one sum the descent preserves the polynomial ring in that sum.
One can therefore choose targets on any unbounded subsequence of a
single type, even if the other types never meet that subsequence.

\begin{thm}[Descent for a single series]\label{scalarcells}
Use the types and rational coefficient bounds of Section~\ref{bandsec}
without imposing \eqref{bandcondition}. Take one column per distinct
type and put
\[
 F(z)=\sum_{i=1}^t F_i(z),\qquad
 F_i(z)=\sum_{s\in M_S}c_i(s)\Theta_i(z^s).
\]
Suppose at least one $c_i$ has infinite support.
For every nonzero algebraic $\alpha$ in the complex open unit disc,
$F(\alpha)$ is transcendental in at least one of the completions
indexed by $\V$. If \eqref{mark} holds with $e=1$, the assertion holds
in the prescribed complex embedding. In particular
\[
             \sum_{s\in M_S}\frac{\omega(s)}{b^s-1}
       \quad\text{is transcendental for }b\in\Z,\quad |b|\ge2 ,
\]
for every integer weight $\omega$ of polynomial growth with infinite
support on $M_S$.
\end{thm}
\begin{proof}
Delete the finitely supported columns. Their evaluations are algebraic
at every contracting place. Suppose each remaining sum
$y_v=\sum_i F_i(\alpha)$ is algebraic. Take a nonzero $p\in\Z[Y]$ of
least degree vanishing at all $y_v$, by multiplying the distinct
monic minimal polynomials over $\Q$ and clearing denominators.
Write $\Sigma=\sum_i Y_i$ and put
$P(\mathbf Y)=p(\Sigma)$. Every type is active. Choose a regular type
of largest conductor, or $\iota$ if none is regular. Its only column $i$
has $c_i(Q)\ne0$ for arbitrarily large $Q$. This gives
\eqref{activerow}, since $\partial_iP_d$ is a nonzero multiple of
$\Sigma^{d-1}$, $d=\deg p$. Neither detection nor the single step
requires a band once this row has been found.

For the resulting $x$ the identity
\[
 T_xP(\mathbf Y)=\coef{x}\mathcal J_+(z)\,
          p\Big(\Sigma+\sum_i F_{i,+}(z)\Big)
\]
shows that the integer multiple of Lemma~\ref{onestep} has the form
$q_Q(\Sigma)$. Setting $Y_1=Y$ and the other variables to zero
shows that $q_Q\in\Z[Y]$ has degree $d-1$ and logarithmic size
$O(\log Q)$. Thus
$|q_Q(y_v)|_v\le|\alpha|_v^{w/2}$ at every $v\in\V$.
The threshold for $Q$ is ineffective through Lemma~\ref{ev}.

By minimality one of these values is nonzero, and hence at least
$Q^{-O(1)}$ in local absolute value by Lemma~\ref{gaplemma}(2) in the
number field of the fixed algebraic value, after clearing a fixed
denominator to power $d$. The constants can be chosen uniformly over
the finitely many places. This contradicts
$\log Q=o(w)$. Under \eqref{mark} with $e=1$ the initial place is
the only one in $\V$, as observed in Section~\ref{prefixsection}.
\end{proof}

At $1/b$, $b\ge2$ an integer, the dimension over $\Q$ spanned by $1$ and a finite list
of such sums is one plus the rank of their weight vectors over $\Q$
modulo finitely supported vectors. Indeed, collect each type in a
rational linear combination before testing its support. A finitely
supported vector gives a rational value, and otherwise
Theorem~\ref{scalarcells} applies. This is a linear rank assertion.

For comparison, when the dilations are confined to finitely many
rays with a common base, one can group terms by the level on the
rays and compare with the one-base criterion of \cite[p.~306]{DN}.
Proposition~\ref{bandfailure} in Section~\ref{question} shows that
scalar descent alone does not give the assertion for lists.

\part{Polynomial right-hand sides}\label{partthree}
\section{Sparse specialization at a prescribed algebraic point}\label{sparsesec}

For the seed $\iota(z)=z$, one dilation contributes just one Taylor
index. We can group the terms by their residues modulo a carefully
chosen integer $m$. A congruence then forces all powers in the auxiliary
series to be multiples of $m$. Since the number of sections varies
with $m$, Theorem~\ref{fixedorder} alone gives no uniform control.
The proof below supplies the required order bound by reduction to a
finite field.

Fix a finite set $S=\{p_1,\ldots,p_{|S|}\}$ of primes
and $\alpha\in K$ with $0<|\alpha|<1$. We keep the notation $\R$,
$s(a)$ and $M_S$ of Section~\ref{operatorspace} and write
$X_i=X_{p_i}$ and $X=(X_1,\ldots,X_{|S|})$. Identify $B\in\R$ with the vector
having only its $\iota$-entry, so that
\[
 F_B(z)=\sum_{a\in\N^S}[X^a]B\,z^{s(a)}.
\]
It is the result of applying $B$ to $\iota(z)=z$, with $X_i$ acting by
$z\mapsto z^{p_i}$. A polynomial symbol gives a polynomial in $z$.
By the normal form of Corollary~\ref{scalar}, a polynomial right-hand side
uses just this seed after adjoining the prime factors of the finitely
many exponents on the right.

\begin{thm}[Values for polynomial right-hand sides]\label{sp:t}
Let $B_1,\ldots,B_t\in\mathcal R$, $\beta_i\in K$ and
$\xi_i=\beta_i+F_{B_i}(\alpha)$. Then
\[
 \tr_K K(\xi_1,\ldots,\xi_t)
 =\dim_K\langle[B_1],\ldots,[B_t]\rangle_{\mathcal R/K[X]}.
\]
All relations are generated by the affine equations
$\sum_i c_i(Y_i-\beta_i)=F_{\sum_i c_i B_i}(\alpha)$
for $c_i\in K$ with $\sum_i c_i B_i\in K[X]$.

Suppose the classes are independent. Fix a number field $E$ containing the data.
Write $\house{A}$ for the largest modulus of any coefficient under any
embedding of $E$ into $\C$. There are $C_*,\delta>0$ such that,
for every fixed integer $u\ge1$ and every nonzero $A\in\OF[Y_1,\ldots,Y_t]$
of degree at most $u$, with $h=\log\max(1,\house A)$ sufficiently
large in terms of $u$ and the data,
\begin{equation}\label{sp:measure}
 \log |A(\xi)|\ge -C_*h\exp\big(C_*(\log h)^{1-\delta}\big).
\end{equation}
\end{thm}

For example, $B=(1-\sum_i X_i)^{-1}$ has nonzero class when $S\ne\varnothing$.
Its series $G_S$ satisfies $G_S(z)=z+\sum_i G_S(z^{p_i})$.
Thus the theorem gives the transcendence of
\[
 G_{\{2,3,5\}}(2/3)=
 \sum_{a,b,c\ge0}\frac{(a+b+c)!}{a!\,b!\,c!}(2/3)^{2^a3^b5^c}.
\]
It also applies to the joint list of any number of rational symbols on $\iota$.
Each symbol $X^c/(1-X^a)$ with $a\ne0$ on $\iota$ gives the dilate
$V_{s(c)}f_{s(a)}$ of the Fredholm series $f_b=\sum_{n\ge0}z^{b^n}$.
Finite linear combinations give the corresponding combinations of
dilates. For relations among values of these dilates and their
Euler derivatives at nonzero algebraic points of the disc, see
\cite[Theorem~5.1]{Dis}. Theorem~\ref{sp:t} applies to arbitrary
rational symbols regular at the origin, including $1/(1-2X_1)$
in one variable and $1/(1-\sum_i X_i)$ in several variables.
For lists with independent classes it also gives \eqref{sp:measure}.
Polynomial operators on rational seeds regular at the required points can
be absorbed into the $\beta_i$. A general operator on $z/(1-z)$ produces
multiples of each $s(a)$, outside the support used below.

Choose a basis among the classes. All remaining coordinates are expressed
by affine equations over $K$, leaving a polynomial ring on the basis.
It suffices to prove independence there. Empty $S$ or rank zero is immediate.
Henceforth the list is independent and nonempty. We first separate sections by
residues. A second sectioning, over a finite field, bounds the order of every
auxiliary in the required degrees. We then construct one whose value is
divisible by $A(\xi)$ up to a known factor. Its first nonzero coefficient
controls its value at the chosen embedding.

\subsection{Two estimates on the exponents}

For a constant $C\ge1$ depending only on $S$, distinct
$x,y\in M_S$ with $x,y\le\exp T$ satisfy, for large $T$,
\begin{equation}\label{sp:gap}
 |\log(x/y)|\ge T^{-C},\qquad |x-y|\ge\max(x,y)T^{-C}.
\end{equation}
Indeed, $\log(x/y)$ is a nonzero integral linear form in the fixed real
logarithms $\log p_i$ with coefficients $O_S(T)$, so input~(b) of
Section~\ref{normal} applies with $B=O_S(T)$.
Exponentiation gives the second inequality after increasing $C$.
For one prime the logarithmic gap is already bounded below by a constant.

The exponent of $(\Z/m\Z)^\times$ is Carmichael's function
$\lambda(m)$. Erd\H{o}s, Pomerance and Schmutz \cite{EPS} studied
its small values. Hajdu and Tijdeman \cite{HTpowers,HTproducts}
used such moduli to bound the number of residues occupied by sums
of powers and of power products. Here we can afford the weaker bound
$\lambda(m)=m^{o(1)}$, but we need $m$ coprime to the primes in $S$
and in a prescribed interval of bounded ratio.

\begin{lem}[Moduli with small group exponent]\label{sp:mod}
Fix a prime $p_0\notin S$. For all sufficiently large real $M$ there is
an integer $M\le m<p_0M$, coprime to every prime in $S$, such that
the exponent $b$ of $(\Z/m\Z)^\times$ satisfies $b=m^{o(1)}$
as $M\to\infty$. The elements of $M_S$ occupy at most $b^{|S|}$ residues modulo $m$.
\end{lem}

\begin{proof}
We recall Chebyshev's estimate \cite[Chapter~XXII]{HW} and the
Selberg upper bound for prime pairs (see \cite[Chapter~3]{HR}). We give
the arguments to keep track of the interval in which the modulus is
required.
Write $\vartheta(x)=\sum_{p\le x}\log p$ and
$\psi(x)=\sum_{p^j\le x,\ j\ge1}\log p$.
The central binomial coefficient gives
$\vartheta(2n)-\vartheta(n)\le 2n\log2$, hence $\vartheta(x)\ll x$.
The exponent of $p$ in $\binom{2n}n$ is at most $\lfloor\log_p(2n)\rfloor$
by the factorial formula. Thus
$4^n/(2n+1)\le\binom{2n}n\le\exp\psi(2n)$.
Since $\psi(x)-\vartheta(x)=O(\sqrt x\log x)$, we have
$\vartheta(x)\asymp x$.

We use the following elementary Selberg upper bound. For each fixed positive integer $k$, the number of primes $q\le x$
with $kq+1$ prime is $O_k(x/\log^2x)$.
Set $z=x^{1/10}$ and use a star for squarefree indices at most $z$
coprime to $2k$. Define multiplicative weights
$g(p)=2/p$, $h_1(p)=2/(p-2)$ for $p\nmid 2k$. Put
\[
 G=\sum_r^*h_1(r),\qquad
 t_dg(d)=G^{-1}\sum_{d\mid r}^*\mu(r/d)\mu(r)h_1(r).
\]
Then $t_1=1$ and $|t_d|\le1\le1/g(d)\le d$. Indeed, writing $r=dr'$
gives $t_dg(d)=\mu(d)h_1(d)G_d(z/d)/G$, where $G_d(y)$ is the sum of
$h_1(r')$ over the starred $r'\le y$ prime to $d$. The products $lr'$
with $l\mid d$ and such $r'\le z/d$ are distinct starred indices, so
$G\ge\prod_{p\mid d}(1+h_1(p))\,G_d(z/d)=h_1(d)G_d(z/d)/g(d)$, since
$1+h_1(p)=p/(p-2)=h_1(p)/g(p)$. Each prime pair with
$q>z$ contributes one to
$\sum_{n\le x}(\sum_{d\mid n(kn+1)}^*t_d)^2$.
There are two roots modulo each permitted prime. Counting modulo $[d,e]$
therefore gives that sum as
\[
 x\sum_{d,e}^*t_dt_e g([d,e])+O(z^6)
 = x\sum_r^*\frac{1}{h_1(r)}
       \left(\sum_{r\mid d}^*t_d g(d)\right)^2+O(z^6)
 = \frac{x}{G}+O(z^6).
\]
There are at most $[d,e]\le de$ permitted residue classes per
pair, each with counting error at most one. After multiplying by
$|t_dt_e|\le de$, summation costs $O((\sum_{d\le z}d^2)^2)=O(z^6)$.
Pairs with $q\le z$ cost another $O(z)$.
The first equality uses $\sum_{r\mid n}1/h_1(r)=1/g(n)$
on squarefree $n$, and the second uses M\"obius inversion.

In $\prod_{p\le y,\,p\nmid 2k}(1+h_1(p))$ the weighted mean of
$\log d$ is bounded by
$\sum_{p\le y}2\log p/p=O(\log y)$ by partial summation.
For $y=z^\rho$ and sufficiently small fixed $\rho>0$, at least half the
weight has $d\le z$. The product is
$\gg_k(\sum_{j\le y}1/j)^2$ by comparison with the squared Euler
product for the harmonic sum. Hence $G\gg_k\log^2 x$, proving the estimate.

Let $P(x)=\prod_{p\le x,\,p\notin S}p$. Its logarithm is comparable to
$x$, and the exponent modulo $P(x)$ is the lcm of the $p-1$.
In its logarithm, powers beyond the first contribute $o(x)$. Primes
up to $x/A_1$ contribute $O(x/A_1)$ for fixed $A_1>1$.
A larger prime $q$ occurs only when $kq+1$ is prime for some
$k<A_1$. Their contribution is $O_{A_1}(x/\log x)$ by the sieve.
Sending $A_1$ to infinity gives logarithmic cost $o(x)$.

Take the last such primorial below $M$. The next prime is $O(\log M)$
by $\vartheta(x)\asymp x$. Multiply by the smallest power of $p_0$
reaching $M$. This multiplier is $O(\log M)$, and reduction on units
has kernel of size at most the multiplier. This proves the claimed bound
on $b$. Each exponent of $p_i$ can be reduced modulo $b$.
\end{proof}

\subsection{Residue classes and a basis over the fixed field}

Let $H$ be a large integer. Apply Lemma~\ref{sp:mod} with
$M=(\log H)^2$. Fix $0<\delta<1/(5(C+1))$, and set
\begin{equation}\label{sp:parameters}
 U=\log H-m^{1/10},\qquad L=\log H+m^{1/2-\delta/2},
 \qquad N=\lfloor\exp L\rfloor.
\end{equation}
In particular $L\asymp\sqrt m$. All limits are for $H\to\infty$
with the initial list, field, point and degree bound $u$ fixed.

Take a common presentation $B_i=N_i/D$ over $E$ with $D(0)=1$.
There is a fixed integer $a_0\ge1$ such that all coefficients up to
total degree $l$ have common denominator $a_0^{l+1}$ and house
$\exp(O(1+l))$. Indeed, clear $N_i,D$ by $a_0$ and expand
$N_i\sum_{j=0}^l(1-D)^j$ through degree $l$, bounding the sum
of absolute coefficients in each embedding. Since $s(a)\ge2^{|a|_1}$,
this also gives absolute convergence at $\alpha$.

For each occupied residue $r\bmod m$, retain the terms of $B_i$
with $s(a)\equiv r\bmod m$ to form $B_{i,r}$.
They have a common denominator
\[
 D'=\prod_{\zeta\in\mu_b^S}D(\zeta_1X_1,\ldots,\zeta_{|S|}X_{|S|}),
\]
where $\mu_b$ denotes the group of $b$-th roots of unity.
The product is invariant under Galois over $E$ and under these rotations,
so $D'\in E[X_1^b,\ldots,X_{|S|}^b]$. Multiplication by $D'$ preserves
each residue. Thus $D'B_{i,r}$ is the corresponding part of the polynomial
$N_iD'/D$. All degrees are bounded by some $D_0=m^{o(1)}$, $D_0\ge1$,
since there are $b^{|S|}$ factors. The coefficients are integral at primes
away from $a_0$, since the coefficients of the rotated factors are integral there
in a cyclotomic extension and the products descend to $E$.

The classes of these sections modulo polynomials can be tested on just
the rows
\begin{equation}\label{sp:rows}
                  D_0<|a|_1\le 2D_0 .
\end{equation}
For a combination $M'/D'$, vanishing there implies that the truncation
through $D_0$ times $D'$ agrees with $M'$ through $2D_0$, hence
identically. Conversely a polynomial quotient has degree at most $D_0$.
This reasoning works over any field with the same degree bounds and
denominator constant term one.

Choose actual columns $C_1,\ldots,C_R$ forming a basis in this test,
with residues $r_1,\ldots,r_R$, so $R\le tb^{|S|}=m^{o(1)}$.
A nonsingular minor gives a matrix $J\in E^{t\times R}$ with
\[
 B_i=\sum_{j=1}^R J_{ij}C_j+P_i,\qquad P_i\in E[X],\quad \deg P_i\le D_0 .
\]
Independence gives $J$ full row rank. Clearing the test matrix by
$a_0^{2D_0+1}$, each entry has log house $O(1+D_0)$, and its
$R$-rowed determinants have log house $O(R(1+D_0+\log R))=m^{o(1)}$.
The norm to $\Q$ of the chosen cleared determinant is a nonzero integer.
Its absolute value clears division by that determinant. Cramer's rule,
using the sums of section columns for the original symbols, gives a common
denominator and houses for $J$ of logarithmic size $m^{o(1)}$.

For any specified $d=m^{o(1)}$ choose a prime $\ell>d$ dividing
neither this norm nor $a_0$. There are at most $m^{o(1)}$ excluded primes,
so $\vartheta(x)\asymp x$ allows $\ell=m^{o(1)}$.
At any prime over $\ell$, the same minor proves independence of the
reduced classes over the residue field $k$ by \eqref{sp:rows}.

Now put
\[
 g_j(z)=\sum_{\log s(a)\ge U}[X^a]C_j\, z^{s(a)},\qquad
 \tau_i=\beta_i+\sum_{\log s(a)<U}[X^a]B_i\,\alpha^{s(a)}.
\]
The polynomial errors $P_i$ have $\log s(a)=O(D_0)<U$.
Consequently $\xi=\tau+Jg(\alpha)$. The truncation is made
after choosing the basis. In particular the matrix $J$ and its
rank were obtained from the full rational symbols. The numbers $g_j(\alpha)$
are uniformly bounded by absolute convergence of the original series.
The common denominator and houses of $\tau$ have logarithms
$O(1+\exp U+U)=o(H)$, by the coefficient bound and a common power of
an integer clearing $\alpha$. No roots of unity have been adjoined to
the field used for these estimates.

\subsection{An order bound for all the auxiliaries}

The modulus $m$, the sections $C_j$, their number $R$ and the
truncation defining $g$ can all vary with $H$. An unspecified
constant depending on the list would give no control in terms of $H$.
We use \eqref{sp:rows} before truncation and count the terms that
survive in the interval $U\le\log n\le L$.

\begin{lem}[Contact for sections of a sparse series]\label{sp:contact}
Let $d=m^{o(1)}$ be a positive integer. For all sufficiently large $H$,
every nonzero $P\in\C[z,Y_1,\ldots,Y_R]$ with $\deg_z P\le H$
and total $Y$-degree at most $d$ satisfies
\[
                   \ord_0 P(z,g(z))\le N/2 .
\]
\end{lem}

\begin{proof}
Choose $\ell>d$ and $k$ as above, so $\ell=m^{o(1)}$ and the
chosen minor stays nonzero. Write $v_n\in k^R$ for the reduced coefficient
vector of $g$ at each $n\in M_S$ with $U\le\log n\le L$.
For a nonzero linear form $\lambda$ on $k^R$ let
$\Omega_\lambda=\{n:\lambda(v_n)\ne0\}$ within this range.
We first show that this set is nonempty and that for every interval $I$
of length at most $m^{1/5}$,
\begin{equation}\label{sp:ratio}
 \#\{n\in\Omega_\lambda:\log n\in I\}/\#\Omega_\lambda
            \le\varpi,\qquad \varpi=m^{-\delta/2+o(1)}
\end{equation}
uniformly in $\lambda$.

\smallskip\noindent\emph{Proof of the concentration bound \eqref{sp:ratio}.}
Apply $\lambda$ to the reduced, \emph{uncut} symbols $C_j$.
This gives a nonpolynomial fraction $M'/D_1$ of degrees at most $D_0$,
where $D_1$ is the reduction of $D'$.
Let $q$ be the largest power of $\ell$ at most $L/m^\delta$
and set $T=L/q$. Then
\[
 q=m^{1/2-\delta+o(1)},\qquad T=m^{\delta+o(1)},\qquad
 qT^{-C}=m^{1/2-(C+1)\delta+o(1)}>m^{1/5}.
\]
For $0\le r_i<q$, let
$\Lambda_r(\sum_a u_aX^a)=\sum_a u_{r+qa}X^a$.
If $D_q$ is obtained from $D_1$ by raising its coefficients to power $q$,
Frobenius gives $D_1(X)^q=D_q(X^q)$. Since
$\Lambda_r(A(X)B(X^q))=\Lambda_r(A)B(X)$ by coefficient extraction,
we obtain
\[
 \Lambda_r(M'/D_1)=\Lambda_r(M'D_1^{q-1})/D_q .
\]
The degrees are still at most $D_0$. In its numerator each monomial
$X^a$ satisfies $qa_i+r_i\le D_0+(q-1)\deg_i D_1$. Since $q>D_0$,
we have $a_i\le\deg_i D_q$, strictly if $r_i>D_0$.
A nonzero polynomial quotient must therefore be constant, since
in each variable the degree of the numerator equals the degree of
the denominator plus the degree of the quotient. Strict inequality
in even one variable would be impossible, so $r_i\le D_0$ for all $i$.
Such a section contributes only the original index $s(r)$, with
$\log s(r)\le D_0\sum_i\log p_i<U$. Thus no polynomial section
contributes to $\Omega_\lambda$.

Since $M'/D_1=\sum_r X^r(\Lambda_r(M'/D_1))(X^q)$, some section is nonpolynomial.
The numerator and denominator have degree at most $D_0$ in
each variable, so both have logarithmic weight at most
$|S|D_0\max_i\log p_i$. For a nonpolynomial section, every interval
$(y,y+|S|D_0\max_i\log p_i]$, $y\ge0$, contains a weight $\log s(a)$
with nonzero coefficient. Otherwise its truncation at weight $y$ times
$D_q$ agrees with the numerator through the interval's upper endpoint.
Both sides have no higher weight, forcing polynomiality.

A nonzero coefficient at $a$ in section $r$ gives the index
$n=s(r+qa)$, with $\log n=\log s(r)+q\log s(a)$. Distinct pairs
$(r,a)$ give distinct indices by unique factorization. Since
$\log s(r)\le q\sum_i\log p_i=o(U)$, the condition $U\le\log n\le L$
cuts out an interval in $\log s(a)$ of length
$(L-U)/q\ge m^{\delta/2-o(1)}$. It contains at least
$m^{\delta/2-o(1)}$ disjoint intervals of the preceding length,
since $D_0=m^{o(1)}$. Each nonpolynomial section therefore supplies
at least this many indices to $\Omega_\lambda$. Yet at most one
of them has $\log n\in I$, since $\log s(a)\le T$ and
\eqref{sp:gap} separates the original logarithms in this section by
at least $qT^{-C}>m^{1/5}$. Summing over the sections proves
\eqref{sp:ratio}. Nonemptiness for every $\lambda\ne0$ also shows
that the $v_n$ span $k^R$.

\smallskip\noindent\emph{From linear forms to ordinary products.}
Work first with a nonzero polynomial over $k$. For each shift $t$
and homogeneous degree $j$ with nonzero part, write it as
$z^t\mathcal B(Y,\ldots,Y)$ by symmetric polarization, valid since
$j\le d<\ell$. Retain the multisets of $j$ indices for which
$\mathcal B(v_{n_1},\ldots,v_{n_j})\ne0$. Such multisets exist by
spanning. If $n$ occurs $b_n$ times, the contribution at $t+\sum_i n_i$
is
\[
 \frac{j!}{\prod_n b_n!}\,\mathcal B(v_{n_1},\ldots,v_{n_j}) .
\]
This is nonzero since $\ell>j$. For $j=0$ use the empty multiset.

Put $D_*=(C+6)\log L$. Call a multiset good when all its logarithms
lie in $[\log H+D_*,L-D_*]$ and are pairwise more than $D_*$ apart.
For $j\ge1$, fix the multiset remaining after deleting one index.
If the remaining indices are $n_2,\ldots,n_j$, define
$\lambda(v)=\mathcal B(v,v_{n_2},\ldots,v_{n_j})$.
The admissible reinsertions, if any, form exactly $\Omega_\lambda$.
At most $(j+1)\varpi$ of them in proportion violate an
end condition or a distance condition at the inserted index. Indeed the
two end bands and the $j-1$ bands about the other indices have length
at most $m^{1/5}$ after intersection with $[U,L]$, since their
lengths are bounded by $m^{1/10}+2D_*$.
Let $A$ count the retained multisets for this $(t,j)$, $A_-$ the
bad ones and $I$ all pairs of a remaining multiset and a reinsertion.
Each bad multiset has at least one offending index that can be removed,
and each retained multiset has at most $j$ distinct choices of an
index to remove, even with repetitions. Hence
\[
 A_-\le (j+1)\varpi I\le j(j+1)\varpi A=o(A).
\]
The bound is uniform since $d=m^{o(1)}$ and $\delta$ is fixed.
It persists on pooling the pairs $(t,j)$, including degree zero
where every contribution is good.

Good contributions have distinct exponents even across different pieces.
Cancel common indices in two such sums. If any remain let $x$ be the
largest, $y$ the largest on the other side or zero. Then
$x-y\ge xL^{-C}$ by \eqref{sp:gap} if $y>0$, and trivially if $y=0$.
Every remaining term apart from $x,y$ is at most $x\exp(-D_*)$
by separation on its own side. The difference of shifts is at most
$H\le x\exp(-D_*)$. Together they cost at most
$(2d+1)x\exp(-D_*)<xL^{-C}$.
If all indices cancel, equality requires equal shifts too.
At a given shift and degree we used just one multilinear form, so
the two contributions would then be identical.
Every good exponent is at most $H+d\exp(L-D_*)<N/2$.
A bad contribution can cancel at most one good contribution, and terms
involving $n>N$ cannot reach this range. At least one coefficient survives.

The matrix of coefficients through $\lfloor N/2\rfloor$ of all the
monomials $z^t g^\nu$ in the stated bounds thus has full column rank
over $k$. Its entries before reduction are integral at the chosen prime.
A nonzero maximal minor lifts to $E$ and hence to $\C$.
This proves the lemma without reducing any complex coefficients of $P$.
\end{proof}

\subsection{Divisibility and nonvanishing at the same point}

Write $e=[E:\Q]$ and $\kappa=-\log|\alpha|>0$. Fix
$0<\eps<\kappa/(3e)$. Choose a positive integer $a_1$ with
$a_1\alpha\in\OF$, put $Q=a_1^H$, and fix
$C_1>1+\log(a_1\max(1,\house\alpha))$, $C_2=C_1+2$.
Choose once and for all $A_0>4e(C_2+1)/\eps$ and set
\[
 d=\lceil A_0uR\rceil,\qquad M_i=\binom{i+R}R .
\]
Then $d+R+\log M_d=m^{o(1)}$. Take a polynomial $A$ as in
Theorem~\ref{sp:t} of actual degree $1\le u'\le u$ with $h\le H/A_0$.
The full row rank of $J$ gives
\[
 W(Y)=q_0 A(\tau+JY)\in\OF[Y_1,\ldots,Y_R],\qquad \deg W=u',
 \qquad\log\house W\le h+o(H).
\]
Here one can take for $q_0$ the $u$-th power of a common positive
integer denominator of $\tau,J$, so $\log q_0=o(H)$. Expansion
costs $O_u(1+\log(R+1))$ besides the coefficient and denominator bounds.

\paragraph{Counting exact identities.}
Vary
\[
 P(z,Y)=\sum_{t,\nu} a_{t,\nu} z^tY^\nu,\qquad
 0\le t\le H,\quad |\nu|_1\le d,\quad
 t+\sum_j r_j\nu_j\equiv0\pmod m,
\]
with integer coefficients $0\le a_{t,\nu}\le\exp(\eps m)$.
Each $\nu$ allows at least
$H/(2m)$ shifts. The coefficients of $QP(\alpha,Y)$ are integral
and have log house at most $C_1H$ since $\eps m+\log(H+1)=o(H)$.
Vary also $V\in\OF[Y]$ of degree at most $d-u'$, allowing each of
the $e$ coordinates of every coefficient in a fixed integral basis
to range independently over integers in $[0,\exp(C_2H-h)]$.

Count the outputs $QP(\alpha,Y)-W(Y)V(Y)$. Each coefficient has
log house at most $C_2H+o(H)$, since $\log M_d=o(H)$.
The inverse of the fixed matrix of embeddings bounds all integral
coordinates by a fixed multiple of this house. Thus
\[
\begin{aligned}
 \log\#\{\text{inputs}\}
    &\ge \eps HM_d/2+e(C_2H-h)M_{d-u'},\\
 \log\#\{\text{outputs}\}
    &\le eM_d(C_2H+o(H)).
\end{aligned}
\]
As
\[
 1-\frac{M_{d-u'}}{M_d}
 =1-\prod_{i=1}^R\left(1-\frac{u'}{d+i}\right)
 \le\frac{uR}{d}\le\frac1{A_0},
\]
the first count is strictly larger for large $H$.
Subtracting two inputs with equal output gives
\begin{equation}\label{sp:identity}
 QP(\alpha,Y)=W(Y)V(Y),\qquad P\ne0,\qquad
 |a_{t,\nu}|\le\exp(\eps m).
\end{equation}
Indeed, multiplication by $W\ne0$ is injective, so the two inputs
must differ in $P$. The coefficients of the difference $V$
still have house $O_E(\exp(C_2H-h))$. Since $g_j(\alpha)$
are uniformly bounded and $d+\log M_d=o(H)$,
$\log^+|V(g(\alpha))|\le C_2H+o(H)$.

\paragraph{The first coefficient.}
For this particular $P$ write
$Z(z)=P(z,g(z))=\sum_{i\ge0}z_i z^i$.
Lemma~\ref{sp:contact} gives $w=\ord_0 Z\le N/2$.
The congruence in the construction puts every exponent of $Z$
in $m\Z$. Through $N$, coefficients of the sections have a common
denominator and houses bounded by $\exp(O(1+L))$ by their construction
as original columns. For the coefficients of $Z$, raise that denominator
to power $d$ and count at most
$(H+1)M_d(O_S((1+L)^{|S|}))^d$ summands per index. Since
$d(1+L)+\log H+\log M_d=o(m)$, this gives
\[
 \log\house{z_i}\le\eps m+o(m)\quad (i\le N,\ z_i\ne0),
 \qquad \log D_Z=o(m),\qquad D_Z z_i\in\OF\quad(i\le N)
\]
for a positive integer $D_Z$. For $i>N$ the same count with
$\log(i+2)$ in place of $L$ applies. Hence, for every $i$ and
some $C_Z=O(d)$,
\[
 \log^+|z_i|\le\eps m+o(m)+C_Z\log(2+i).
\]

Apply Lemma~\ref{gaplemma} with $\Sigma$ the given complex place,
$k=w$ and gap $m$, so that $\delta=z_w$. Outside this place the
other infinite places cost at most $\eps m+o(m)$ each and the
finite places at most $\log D_Z=o(m)$. As the local degree of the
complex place is at least $1/e$, the second assertion gives
$|z_w|\ge\exp(-(e-1)\eps m-o(m))$. In the first assertion
$C_Z\log((2+w)(1+m))=O(dL)=o(m)$, and the constant $c_v$ is
$\exp(o(m))$ by the bound after the lemma. Thus
\[
 |\alpha^{-w}Z(\alpha)-z_w|\le\exp(-(\kappa-\eps)m+o(m))=o(|z_w|),
\]
since $e\eps<\kappa/3$. Consequently
\[
 |Z(\alpha)|\ge\tfrac12|\alpha|^w|z_w|\ge\exp(-O_\alpha(N)).
\]
Evaluating \eqref{sp:identity} at $g(\alpha)$ gives
$QZ(\alpha)=q_0 A(\xi)V(g(\alpha))$. Thus the cofactor is nonzero
at these values, and $\log |A(\xi)|\ge-O(N)$ since $H=o(N)$.

For fixed $A$ we may let $H\to\infty$, excluding every relation
over $E$ after clearing denominators. A putative relation over $K$
uses only a finite extension of $E$, which we may fix from the start.
For the measure take $H=\lceil A_0 h\rceil$ when $h$ is large.
By \eqref{sp:parameters}, $N\le H\exp(O((\log H)^{1-\delta}))$.
The constants here and in the bound for $\log|A(\xi)|$ can be fixed
before $u$, allowing the threshold to depend on $u$.
Nonzero constants satisfy the bound directly by the norm.
This proves Theorem~\ref{sp:t}.\hfill$\square$

\begin{cor}[Polynomial right-hand sides at contracting places]\label{sp:finite}
Theorem~\ref{sp:t}, including \eqref{sp:measure}, holds for any
algebraic $\alpha\ne0$ and any contracting place $v$ with a fixed
embedding of $K$ into the completed algebraic closure. Use
$|\cdot|_v$ on the left of \eqref{sp:measure}. The constants may
depend on the place.
\end{cor}
\begin{proof}
Only finite places require an argument. Keep the house and the
number field $E$, and put $\kappa=-\log|\alpha|_v$.
The common denominator bound at index $n$ gives a local bound
$(2+n)^{O(1)}$ for each original coefficient. Sections only delete
terms, so the evaluations converge and are bounded uniformly in
$m$. The contact estimate is formal. The auxiliary reduction prime
need not be the prime below $v$. The affine change, the count and
\eqref{sp:identity} are unchanged.

Use $0<\eps<\kappa/(3e)$ in that count, and apply
Lemma~\ref{gaplemma} with $\Sigma=\{v\}$, $k=w$ and gap $m$. All
infinite places together cost at most $\eps m+o(m)$ and the other
finite places at most $\log D_Z=o(m)$, so the second assertion gives
$|z_w|_v\ge\exp(-e\eps m-o(m))$. For $i\le N$ the common
denominator gives $|z_i|_v\le\exp(o(m))$, and for $i>N$ the integer
auxiliary coefficients give $\log^+|z_i|_v=O(d\log(i+2))$. The first
assertion, with $\log c_v=m^{o(1)}$, therefore bounds
$|\alpha^{-w}Z(\alpha)-z_w|_v$ by $\exp(-\kappa m+o(m))<|z_w|_v$, and the leading term determines the
local absolute value.

Finally $|Q|_v\ge Q^{-1}$, $|q_0|_v\le1$ and the cofactor $V$ is
integral, so $\log^+|V(g(\alpha))|_v=O(d)$. Equation
\eqref{sp:identity} now gives the same lower bound $-O(N)$ for
$\log|A(\xi)|_v$. Enlargement of $E$ for a fixed relation and the
choice of $H$ for the measure proceed as before.
\end{proof}

\part{Polynomial weights on valuations}\label{partfour}
\section{Uniform contact and the proof of Theorem B}\label{valpart}

The order estimate of Theorem~\ref{fixedorder} allows the constant
to depend on the list. To count preimages of $\alpha$ we need a
bound that remains useful as both the list and its periods grow.
We prove \hyperref[valrank]{Theorem~B} and the following extension
together.

\begin{cor}[Pairwise coprime bases]\label{coprimebases}
For a finite set of pairwise coprime integers $g>1$, all conclusions
of \hyperref[valrank]{Theorem~B} hold with the exponents
$\nu_g(n)=\max\{j:g^j\mid n\}$ in place of prime valuations.
\end{cor}

\subsection{Periods and free exponents}\label{valcontactsec}
Throughout this section $S$ denotes a finite set of pairwise coprime
integers $g>1$, and $M_S$ their multiplicative monoid.
Use \eqref{valform} with $\nu(n)=(\nu_g(n))_{g\in S}$.
For $j\in M_S$ we have $\nu_g(jn)=\nu_g(j)+\nu_g(n)$, since the
other bases are units modulo $g$. We never require additivity for
arbitrary multipliers. In particular every $j\in M_S$ has a unique
exponent vector.

Normalize the modulus of the index by replacing $M$ by
\[
  M_0\prod_{g\in S}g^{e_g},\qquad
  e_g=\max_{p\mid g}\left\lceil\frac{\nu_p(M)}{\nu_p(g)}\right\rceil,
\]
where $p$ runs over primes and $M_0$ is the largest divisor of $M$
coprime to every base. The new modulus is a multiple of the old one.
This refines the residue classes without increasing $b$ or $D$ and
costs $O_S(\log(2M))$ in logarithmic size. Denote the new modulus
again by $M$, so that $e_g=\nu_g(M)$ and $M/g^{e_g}$ is coprime to $g$.
Normalize any additional period in the same way.

\begin{principle}[Periodicity test]\label{valperiod}
With $M$ normalized as above, on $n\equiv c\bmod M$ the free exponents are those with
$g^{\nu_g(M)}\mid c$. A weight is periodic precisely when on each
such class it is constant in all the free exponents, including their
residues. Its period then divides $M$.
\end{principle}
\begin{proof}
The other exponents are forced. For each free exponent prescribe
$n\equiv g^s\bmod g^{s+1}$ with $s\ge e_g$. These conditions are
compatible with the original residue and independent across bases
by the Chinese remainder theorem. Given an
additional period, lift $c$ to the least common multiple of the
periods, choosing zero modulo the enlarged power of each free base. All sufficiently
large free exponents are still attainable there. Interpolation on
each progression forces the same constant throughout the original
class. The converse is immediate. More explicitly, on each residue
take the first $b(D+1)$ levels of each free exponent. Subtract the
value at the lower corner from every value on this grid. Vanishing
of this linear test suffices by the same interpolation.
\end{proof}

\subsection{Uniform contact by residue extraction}
\begin{principle}[Uniform contact for valuation weights]\label{valcontact}
Let $\mathbf f$ consist of $t$ series \eqref{valform} independent
modulo periodic coefficients, with common parameters $M,b,D$.
If $0\ne U\in K[z,\mathbf Y]$ has degree at most $h$ in $z$ and
total degree at most $d$ in $\mathbf Y$, then
\[
 1+\operatorname{ord}_0 U(z,\mathbf f(z))
 \le (h+1)\exp\big(\operatorname{poly}_S(t+d+b(D+1)+\log(2M))\big).
\]
Here the polynomial bound depends only on the fixed set of bases.
\end{principle}
\begin{proof}
Put $B=b(D+1)$. First take $S=\{g\}$ and $d=\deg_{\mathbf Y} U>0$.
Choose $s_0$ minimal with $s_0\ge\nu_g(M)$ and $g^{s_0}>h$.
Put $Q=g^{s_0+B}$.
Split the coefficients at multiples of $Q$ as follows.
\[
 \mathbf f(z)=\mathbf R(z)+\mathbf g(z^Q),\qquad
 [z^n]\mathbf g=[z^{Qn}]\mathbf f\quad(n\ge1).
\]
Here $\mathbf g(0)=0$. Off the multiples of $Q$ the valuation is
determined by the residue modulo $Q$, so $\mathbf R$ has period
$QM$ on positive indices. The new list has the same parameters by translation of the
exponent and is still independent, since a periodic combination
would lift to a periodic combination of $\mathbf f$.

Write $U_j$ for the part of degree $j$ in $\mathbf Y$. In
$U(z,\mathbf Z+\mathbf R)$ the two highest parts are $U_d(z,\mathbf Z)$
and $U_{d-1}(z,\mathbf Z)+\nabla U_d(z,\mathbf Z)\cdot\mathbf R$.
Choose a monomial $z^i\mathbf Z^\gamma$ with nonzero vector
coefficient in the gradient. By the periodicity test its combination
of the original weights is nonconstant in $\nu_g$ on some residue $c$
modulo $M$ divisible by $g^{\nu_g(M)}$. For $s_0\le s<s_0+B$ choose
$u_s>0$ with $g\nmid u_s$ and $g^su_s\equiv c\bmod M$.
Indeed, solve for $u_s$ modulo $M/g^{e_g}$ and take $u_s\equiv1\bmod g$.
Put $n_s=i+g^su_s$ and $j_s=n_s\bmod Q$ in $[0,Q)$. The residue of
$g^su_s$ lies between $g^s$ and $Q-g^s$, so $h<j_s<Q$.
In the coefficient of $z^{n_s}\mathbf Z^\gamma$ every gradient shift
$i'\ne i$ contributes a constant in $s$, since
$\nu_g(n_s-i')=\nu_g(|i-i'|)$ and the residue modulo $M$ is fixed.
Here $\nu_g(x+y)=\nu_g(x)$ whenever $\nu_g(x)<\nu_g(y)$, directly
by divisibility. All these indices avoid multiples of $Q$. The $i$-term cannot be
constant on these $B$ consecutive levels,
since each residue modulo $b$ occurs $D+1$ times. As $n_s>h$,
$U_{d-1}$ contributes nothing. Thus some such coefficient is nonzero.

Take the whole section $j_s\bmod Q$ for this choice. Its top degree
$d$ vanishes since $j_s>h$. Its degree $d-1$ remains nonzero after
clearing by $(1-z^{QM})^d$, a unit in $K[[z^Q]]$. Replacing
$z^{j_s+Qj}$ by $w^j$ gives a polynomial of degrees at most $dM,d-1$
in $w,\mathbf Z$, since the cleared $z$-degree is at most $h+dQM$.
Substitution of $\mathbf g(w)$ gives the same section of the cleared
series. Thus one plus the old order is at most $Q$ times one plus
the new order, also for infinite order. The first step has
$Q\le g^B\max(M,gh)$. In each subsequent step the $z$-degree is
at most $dM$, so $Q\le g^{B+1}dM$. The final polynomial in $z$
has order at most $dM$, giving
\[
 1+\ord_0 U(z,\mathbf f(z))
 \le g^B\max(M,gh)(g^{B+1}dM)^{d-1}(dM+1).
\]
Degree zero in $\mathbf Y$ is immediate.

The empty set of bases allows only the empty independent list.
Now induct on $|S|$, fixing $g\in S$. In the span take a basis
$\mathbf y$ of the weights which, on each residue modulo $M$, depend
only on $\nu_g$. On each residue the admissible exponents form a
product, so we may fix the others independently of $\nu_g$,
preserving $b,D$. Complete the basis by $\mathbf x$ with $r$ entries
and make the corresponding linear change of variables in $U$.
If the polynomial uses only $\mathbf y$, the single-base bound applies.
Otherwise let $k=2t$, $e=\nu_g(M)$, $l=\lceil\log_g k\rceil$,
$M'=Mg^{B+l}$ and take $\zeta$ of order $g^{e+B+l}$.
The differences $f(\zeta^jz)-f(z)$ use only $S\setminus\{g\}$ with
period $M'$ in the index, since the multiplier vanishes at high
$g$-valuation and elsewhere that valuation is forced. The new modulus is normalized for the remaining bases.
For $\mathbf y$ the differences are periodic.

The $(k-1)r$ differences of $\mathbf x$ for $1\le j<k$ are
independent modulo periodic coefficients. Indeed write a putative
periodic combination as $\sum_{j=0}^{k-1}\zeta^{jn}a_j(n)$ with
$a_j$ in the span of the complementary weights and
$a_0=-\sum_{j=1}^{k-1}a_j$. Fix a residue modulo
$M$ and an attainable $g$-valuation $s$, testing just $e\le s<e+B$
if it is free. Choose one such representative $n_0$. On each class
\[
             n\equiv n_0+Mg^B u\pmod{M'},\qquad 0\le u<k,
\]
the $g$-valuation stays at $s<e+B$ because $g^{e+B}\mid Mg^B$.
The other free valuations still range independently, since the
extra modulus is prime to each remaining base. Fix two tuples of
these valuations, the same for every $u$, and denote the resulting
differences of the $a_j$ by $\Delta a_j$. They are independent of
$u$ because the original residue and $s$ are fixed.
By Lemma~\ref{valperiod} applied at modulus $M'$ to the periodic
combination with the remaining bases,
\[
   \sum_{j=0}^{k-1}\zeta^{j(n_0+Mg^B u)}\Delta a_j=0
   \qquad(0\le u<k).
\]
The matrix $(\zeta^{j(n_0+Mg^B u)})_{u,j}$
is invertible since $\zeta^{Mg^B}$ has order $g^l\ge k$ by
$\gcd(M/g^e,g)=1$. Thus each $\Delta a_j$ vanishes on all tested
levels. For a free $\nu_g$, this difference is a polynomial in $s$
of degree at most $D$ on each residue modulo $b$, with $D+1$ tested
zeros there. Hence each $a_j$ depends only on $\nu_g$ on each
residue modulo $M$, and vanishes by the choice of complement.

Apply Lemma~\ref{rotatedelim} with $\xi_i=\zeta^{i-1}$.
The increments of $\mathbf y$ have period $M'$ on positive indices,
so we may take $Q_i=1-z^{M'}$ and $b_0=M'$. Translation by these
increments preserves positive degree in the $\mathbf x$ variables.
The lemma bounds the order of $U(z,\mathbf f(z))$ by the sum of
the orders of two factors. With $L=r(k-1)$ and $l_0=2kL^2d^3$,
both have degrees bounded by
\[
 h'=kl_0(h+dM'),\qquad d'=kl_0d
\]
in $z$ and the tuples, respectively. The first factor uses only
$\mathbf y$, so the single-base bound applies. The second uses the
$L$ independent differences over $S\setminus\{g\}$, so induction
applies with modulus $M'$. Put $T=t+d+B+\log(2M)$. We have
$L\le2t^2$, $d'\le32t^6d^4$ and $\log(2M')=O_S(T)$, independently
of $h$. Only $h'$ depends on $h$, with
$h'+1\le(h+1)\exp(\operatorname{poly}_S(T))$. Adding the two orders
therefore preserves the claimed bound, since the depth is at most $|S|$.
\end{proof}

\subsection{Specialization by counting preimages}\label{valvalues}

\begin{proof}[Proof of Theorem~B and Corollary~\ref{coprimebases}]
Expand the weights in monomials times indicators of the two residues.
On these integral sequences the \hyperref[valperiod]{periodicity test}
has rational entries. Choose a basis of their classes over $\Q$
among these sequences. It remains independent over $\C$. Write
$\mathbf F=(F_i)_{i=1}^t$ for the resulting series, which may
outnumber the original ones. The latter are affine combinations of
$\mathbf F$ with linear part over $K$ and translations of denominator
$1-z^M$. By \hyperref[affine]{affine elimination} it suffices to prove
independence for $\mathbf F$ (the empty case is immediate).
For functions this follows from the
\hyperref[valcontact]{uniform order estimate} over $K(z)$ and the
finite row-space argument at the end of Section~\ref{ordersec} over
$\C(z)$. If $|S|=1$, adjoin a prime coprime to both the base and $M$,
ignoring its exponent in every weight. We may therefore assume $|S|\ge2$.
Let $D$ bound the polynomial degrees.

\smallskip\noindent\emph{Expressing the small dilations.}
Because $M/g^{\nu_g(M)}$ is coprime to $g$, we may choose $\ell\ge1$ divisible by $b$ with $g^\ell\equiv1\pmod{M/g^{\nu_g(M)}}$
for every $g\in S$. Put $c=\prod_{g\in S}g^{\ell(D+1)}$.
Then $\prod_{g\in S}(1-V_{g^\ell})^{D+1}F_i$ has periodic coefficients.
Indeed, for $\nu_g(n)\ge\nu_g(M)+\ell(D+1)$ the corresponding factor
takes a difference of order $D+1$ in the $g$-exponent alone.
Division by $g^{j\ell}$ for $0\le j\le D+1$ keeps the index
zero modulo $g^{e_g}$ and unchanged modulo $M/g^{e_g}$. It also
preserves the exponent residues modulo $b$. The other
factors preserve this vanishing. Below all thresholds the valuations,
divisibilities and residues needed in the expansion are read modulo $Mc$.

For integers $N\to\infty$ put $x=\log N$,
$\mathcal I=M_S\cap[1,N)$ and $\mathcal B=M_S\cap[N,cN)$.
The first range contains the box $0\le \nu_g(j)<x/(|S|\log g)$, $g\in S$, in the monoid.
Counting exponent vectors gives $J=|\mathcal I|\asymp x^{|S|}$ and
$|\mathcal B|\ll x^{|S|-1}$, since fixing all but one exponent leaves
boundedly many choices in the latter interval. Choose a class basis
$\mathbf g$ among the $V_j F_i$ with $j\in\mathcal B$, of length
$k\le K_0x^{|S|-1}$. Modulo periodic sequences the difference equation
replaces each index below $N$ by larger ones below $cN$. Thus
\[
 \mathbf F(z^m)=A_m\mathbf g(z)+\mathbf b_m(z)/q(z)
 \quad(m\in\mathcal I),\qquad q=1-z^{M_*},
\]
where $M_*=M\prod_{g\in S}g^{\lfloor\log_g(cN)\rfloor}\ll N^{|S|}$.
Each $A_m$ has row rank $t$, since extracting coefficients at multiples
of $m$ preserves periodicity.

To check the denominator, $Mj\mid M_*$ for $j\in M_S$, $j<cN$.
On $j\mid n$ we have $\nu(n/j)=\nu(n)-\nu(j)$ and $n/j\bmod M$
is determined by $n\bmod M_*$. Thus $b,D$ stay fixed.
The periodicity test gives period $M_*$ for each discarded difference.
The grid in the test uses exponents $O(x)$, so the matrix on
the dilations has integral entries $O((1+x)^D)$.
Fix $k$ rows on which the basis columns have determinant of absolute
value $a_0>0$. Cramer's rule on the same rows for every $m$ gives
$a_0A_m$ integral. Hadamard's inequality bounds the log sizes of
$a_0$ and the cleared entries by $O(k\log(2+x))$.
Taking the first period as numerator gives integral $a_0\mathbf b_m$
of degree at most $M_*$ and coefficient $\ell^1$-norm $\le\exp(O(x^{|S|}))$, since each
original coefficient up to $M_*$ is $O((1+x)^D)$.

\smallskip\noindent\emph{One multiple for all preimages.}
Suppose $P(\mathbf F(\alpha))=0$ for a nonzero polynomial of degree
$u\ge1$ over the integers of a number field $E$ containing $\alpha$.
Put $e=[E:\Q]$, $\lambda=-\log|\alpha|$ and fix $0<\eta<\lambda$.
Choose an integer $b_0\ge1$ with $b_0\alpha$ integral. With $K_0$
fixed by the boundary count, choose first
$C>\log(b_0\max(1,\house\alpha))$, then $C_0>2eCuK_0/\eta$,
and finally take $N$ sufficiently large.
The polynomials
\[
 W_m=(a_0q)^u P(A_m\mathbf Y+\mathbf b_m/q)
 \in\mathcal O_E[z,\mathbf Y]
\]
have $z$-degree at most $uM_*$ and coefficient $\ell^1$-norm $\le\exp(O(x^{|S|}))$
in every embedding, by the preceding bounds and fixed $u$.
Multiplication by $W_m$ is injective modulo $z^m-\alpha$. Indeed,
at each simple root $\rho$ we have $q(\rho)\ne0$ since $\alpha$ is
not a root of unity. The top form of $P$ survives composition with
$A_m$ by its row rank. This proves
injectivity in each factor after extending scalars to $K$.
For the count we work over $E$ throughout, representing remainders
by polynomials of $z$-degree less than $m$.

We use the count of Lemma~\ref{shortmultiple} simultaneously in
the quotient rings, with one integer polynomial $U$ for all $m$
and a separate cofactor $V_m^*$ for each $m$.
Set $H=N^{|S|+4}$, $d=\lceil C_0x^{|S|-1}\rceil$, $D_i=\binom{k+i}{k}$.
Count the joint remainders
\[
 b_0^{\lceil H/m\rceil}U-W_m V_m^*
       \pmod{z^m-\alpha}\qquad(m\in\mathcal I).
\]
Use degrees in $(z,\mathbf Y)$ at most $(H,d)$ for $U$ and
$(m-1,d-u)$ for $V_m^*$. Vary the coefficients of $U$ over integers in
$[0,\exp(\eta J)]$ and the coordinates of the cofactor coefficients
in an integral basis of $E$ over integers in $[0,\exp(CH/m)]$.

Reduction replaces $z^{am+j}$ by $\alpha^az^j$ for $0\le j<m$.
Thus the reduced first term is integral with log house at most
\[
 \lceil H/m\rceil\log(b_0\max(1,\house\alpha))+\eta J+\log(H+1)
 \le CH/m .
\]
The product $W_mV_m^*$ has $z$-degree at most $uM_*+m-1$, so multiplying
the remainder by $b_0^{1+\lceil uM_*/m\rceil}$ clears the second term
as well. Before reduction, each product coefficient is bounded in
every embedding by the $\ell^1$-norm of $W_m$ times the largest
modulus of a cofactor coefficient. Reduction sums at most $uM_*+m$
terms. The cleared outputs therefore have log house at most
$CH/m+O(x^{|S|}+M_*/m)$. The error is uniformly $o(H/m)$ since
$H/m\ge N^{|S|+3}$. The inverse embedding matrix gives at most
$\exp(e(CH/m+o(H/m)))$ possibilities per coefficient.

There are $mD_d$ output coefficients for each $m$. The loss of the
top $u$ homogeneous degrees in a cofactor satisfies
\[
 D_d-D_{d-u}=\sum_{j=d-u+1}^d\binom{k+j-1}{k-1}
 \le u\binom{k+d-1}{k-1}=\frac{uk}{k+d}D_d.
\]
The log count of inputs is at least $\eta J(H+1)D_d+eCHJD_{d-u}$.
Subtracting the log
count of outputs and dividing by $HJD_d$ leaves at least
\[
 \eta-eC(1-D_{d-u}/D_d)-o(1)\ge\eta-eCuk/d-o(1)>0
\]
by the choice of $C_0$. Subtract two inputs with identical
outputs. If the two choices of $U$ agreed, injectivity and the
cofactor $z$-degrees would force all cofactors to agree. Writing $U,V_m^*$
for the differences, we have $0\ne U\in\Z[z,\mathbf Y]$ with
coefficients of modulus at most $\exp(\eta J)$ and
\[
 b_0^{\lceil H/m\rceil}U\equiv W_mV_m^*\pmod{z^m-\alpha}
 \qquad(m\in\mathcal I).
\]
Thus $G(z)=U(z,\mathbf g(z))$ vanishes at every $\rho^m=\alpha$ with
$m\in\mathcal I$, since $W_m(\rho,\mathbf g(\rho))=0$.

\smallskip\noindent\emph{The circular mean.}
To use Jensen's formula we must control the zero at the origin.
We can move the circle close enough to the unit circle to make
the contribution of this zero negligible. The cost in the upper
bound for the mean depends on how close we have to go.

The \hyperref[valcontact]{order estimate} gives
$w=\operatorname{ord}_0G\le\exp(x^A)$ for some fixed $A\ge1$, since
$k+d+\log M_*+b(D+1)+\log(H+1)=O(x^{|S|-1})$. Choose
$\delta\in[1,2]/(N+w+1)^2$ so that $G$ has no zero on
$|z|=\exp(-\delta)$. Then $w\delta=o(1)$ and $\log(1/\delta)=O(x^A)$. The latter
quantity enters the estimate for the mean through one more logarithm,
which is why an exponential bound for $w$ suffices. Write $\mathbb E$
for normalized angular mean.

Write $n=hv$ with $h\in M_S$ and $v$ satisfying $g\nmid v$ for every $g\in S$. This condition is periodic modulo $\prod_{g\in S}g$.
For fixed $h$ the weights depend only on $v\bmod M_1$, $M_1=M\prod_{g\in S}g$.
Thus each $F_i$ is a sum of $z^{jh}/(1-z^{M_1h})$, $1\le j\le M_1$,
with coefficients $O((1+\log h)^D)$. Uniformly for $0\le r<1$,
$\mathbb E|1-re^{i\theta}|^{-1/2}\ll1$ by comparison with
$|\theta|^{-1/2}$ on $[-\pi,\pi]$. Subadditivity and invariance under
integer angle multiplication give, for every dilation in the basis,
\[
 \mathbb E|g_i|^{1/2}
 \ll\sum_{h\in M_S}(1+\log h)^{D/2}\exp(-\delta h/2)
 \ll(1+\log(1/\delta))^{|S|+D/2}.
\]
The last bound follows by counting up to $1/\delta$ and then on
successive doubled intervals with exponentially decaying weights.
By concavity $\mathbb E\log\max(1,\max_i|g_i|)$ is at most
$2\log(1+\sum_i\mathbb E|g_i|^{1/2})=O(\log x)$. Hence
\[
 \mathbb E\log|G|\le\eta J+\log((H+1)D_d)+O(d\log x)=\eta J+o(J)
\]
since $\log D_d\le(k+d)\log2$ and $|S|\ge2$. The first nonzero
coefficient of $G$ is an integer. The prescribed root sets have
distinct radii and lie inside the circle since $(N+w)\delta=o(1)$.
Jensen's formula now gives the contradiction
\[
 \mathbb E\log|G|\ge-w\delta+\sum_{m\in\mathcal I}(\lambda-m\delta)
 =(\lambda-o(1))J .\qedhere
\]
\end{proof}

\begin{cor}[Valuation weights at a finite place]\label{valfinite}
Let $\alpha\in K^\times$ and let $v\mid p$ be a finite place of
$\Q(\alpha)$ with $|\alpha|_v<1$. Identify $K$ with its image under
a fixed embedding into $\C_p$ inducing $v$. For any list of weights
as in \hyperref[valrank]{Theorem~B} or Corollary~\ref{coprimebases},
\[
 \tr_K K\big(f_{a_i}(\alpha):i\le t\big)
 =\dim_K\langle[a_i]:i\le t\rangle .
\]
The affine relations of Theorem~B generate the ideal of relations
among these values over this copy of $K$.
\end{cor}
\begin{proof}
Normalize $|p|_v=p^{-1}$. The weights \eqref{valform} are bounded at
$v$ since the arguments of the finitely many polynomials are integers.
Thus the series converge, and periodic weights give values in $K$
since $1-\alpha^M$ is a unit. As above it suffices to prove independence
for the integral class basis $\mathbf F$.

Choose a number field $E$ containing $\alpha$ and the coefficients
of a putative relation. Clearing denominators gives
$P(\mathbf F(\alpha))=0$ in $\C_p$ with $0\ne P\in\OF[\mathbf Y]$.
Take $\lambda=-\log|\alpha|_v$ and $0<\eta<\lambda$. The count
uses houses over all complex embeddings of $E$ and requires no
complex contraction. Injectivity still holds since $\alpha$ is not
a root of unity. We obtain the same congruences for a single $U$.
At every $\rho^m=\alpha$ with $m\in\mathcal I$ we have $|q(\rho)|_v=1$,
so the expansion of $\mathbf F(z^m)$ gives
\[
 W_m(\rho,\mathbf g(\rho))=(a_0q(\rho))^uP(\mathbf F(\alpha))=0 .
\]
The congruence gives $b_0^{\lceil H/m\rceil}G(\rho)=0$, hence
$G(\rho)=0$ in $\C_p$, even if $p$ divides $a_0$ or $b_0$.

By Lemma~\ref{valcontact}, $w=\ord_0 G\le\exp(x^A)$ as before.
Both $\mathbf g$ and $U$ have rational integer coefficients, so
$G\in\Z[[z]]$ and $c_w=[z^w]G\in\Z\setminus\{0\}$.
For each $m\in\mathcal I$ the $m$ roots of $z^m=\alpha$ are simple
in characteristic zero even when $p\mid m$. Their common radius
$|\alpha|_v^{1/m}<1$ distinguishes different $m$. We can divide
$G/z^w$ successively by all these factors $z-\rho$ while keeping
the coefficients in the valuation ring.
Indeed, if $\sum_{i\ge0}a_i z^i$ vanishes at $\rho$ and $|a_i|_v\le1$,
the quotient has coefficients $\sum_{j\ge0}a_{i+1+j}\rho^j$,
still of absolute value at most one. All other roots remain zeros.
Evaluating the factorization at zero gives
\[
 |c_w|_v\le\prod_{m\in\mathcal I}\prod_{\rho^m=\alpha}|\rho|_v
 =|\alpha|_v^J,\qquad |c_w|_\infty\ge |c_w|_v^{-1}.
\]
Here $J=|\mathcal I|$: each $m\in\mathcal I$ contributes $m$ roots
$\rho$, each of absolute value $|\alpha|_v^{1/m}$. The last inequality
uses $c_w\in\Z\setminus\{0\}$.

On the complex circle chosen above, the upper bound for the mean
uses only $U$ and $\mathbf g$. Jensen's formula for $G/z^w$, dropping
all contributions from complex zeros, gives
\[
 \lambda J\le\log|c_w|_\infty
 \le w\delta+\mathbb E\log|G|\le\eta J+o(J),
\]
a contradiction.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{valuation}]
With $M=b=1$ all exponents are free, so the periodicity test
reduces to constancy. To identify the corresponding operators, sum
over divisors:
\[
  \sum_{n\ge1}\prod_{p\in S}\binom{\nu_p(n)}{i_p} z^n
    =\prod_{p\in S}\left(\frac{V_p}{1-V_p}\right)^{i_p}\frac z{1-z}.
\]
Indeed, for $i>0$ the sum of $\binom{j-1}{i-1}$ over $1\le j\le v$
is $\binom vi$. These binomial products form a polynomial basis.
\end{proof}

\paragraph{A composite base.} The bases $6,5,7$ give the weight
$\min(\nu_2,\nu_3)\nu_5\nu_7$. This is outside the prime version
of \eqref{valform}. On the zero residue, fix the other exponents
sufficiently high and restrict $\nu_2,\nu_3$ to fixed progressions
modulo $b$. A polynomial agreeing with $CX$ for $X<Y$ on this grid
agrees everywhere by interpolation, so cannot equal $CY$ for $X>Y$
when $C\ne0$. Overlapping bases such as $2,3,6$ are excluded.

\part{Applications and limits}
\section{Iterates and valuation weights}\label{applications}
We first ask which dilates of one series can satisfy a relation.
On the symbol side each dilation is multiplication by a monomial,
so the answer depends on the common denominator. For arguments
related by a local automorphism, differences of values give a joint
lower bound for the transcendence degree even when the rank formula
is unknown (Corollary~\ref{movedjoint}). We then vary the weights
and the seeds, obtaining in particular a family of parameter derivatives
for two seeds at once (Corollary~\ref{jointseeds}).

\subsection{Translates: convex regions, initial powers and rectangles}

Let $\Delta$ be the least common multiple of the reduced denominators
of one vector $B$, normalized by $\Delta(0)=1$ (so $\Delta=1$ for
a polynomial vector). Then
\begin{equation}\label{kernel}
 \ker(A\longrightarrow\bigoplus_\Theta(\R/A),\ Q\longmapsto[QB])=(\Delta).
\end{equation}
This follows componentwise by unique factorization. Unless otherwise
specified we work with germs or at points of \eqref{mark}.

\paragraph{Finite regions of a lattice.}
The denominator in \eqref{kernel} also determines which equations
can survive after some translates have been omitted. Put
$s(a)=\prod_{p\in S}p^{a_p}$, let $E_\Delta$ be the exponent support of
$\Delta$, and write $\Delta=\sum_{e\in E_\Delta}\delta_e X^e$. Its constant
term is nonzero. Put $R_\Delta=F_{\Delta B}\in K(z)$. A row at $a$
is the affine equation
\[
  \sum_{e\in E_\Delta}\delta_e Y_{a+e}=R_\Delta(\alpha^{s(a)}),
  \qquad Y_v=F_B(\alpha^{s(v)}).
\]
For a finite set $C\subset\N^S$ write
$C\ominus E_\Delta=\{a\in\N^S:a+E_\Delta\subset C\}$.

\begin{prop}[Convex regions and omitted columns]\label{grid:convex}
Let $C$ contain every lattice point of its
convex hull. Under \eqref{mark}, the rows at $C\ominus E_\Delta$ generate the entire relation
ideal on $C$. The transcendence degree is $|C|-|C\ominus E_\Delta|$.
For any $U\subset C$, let $H$ be the coefficient matrix of these rows
restricted to columns in $C\setminus U$. Then
\[
  \tr_K K(Y_v:v\in U)=|U|-|C\ominus E_\Delta|+\operatorname{rank} H .
\]
The assertions hold also for functions. For values they hold at every
contracting place of every nonzero algebraic $\alpha$ in each of
the following cases: the support of $\Delta$ spans at most two
dimensions, as when $F_B$ satisfies an equation as in Theorem~A(1);
only the $\iota$-entry of $B$ is nonzero; $B$ satisfies the hypothesis
of Theorem~\ref{thin}.
\end{prop}
\begin{proof}
In the three cases for values the specialization theorems apply to
the translates $X^vB$, $v\in C$. Their reduced denominators are those
of $B$, so Corollary~\ref{twodirections} applies in the first case;
by Proposition~\ref{diffspan} this case contains Theorem~A(1).
In the second case the translates have polynomial right-hand sides,
and Theorem~A(3) applies. In the third, finitely many translations do
not change the limiting directions of the support, on which the
hypothesis of Theorem~\ref{thin} depends.

For germs take the scalar extension of the row space from $K$ to
$K(z)$, using Theorem~\ref{main}(a). By \eqref{kernel} and the rank formula in the stated range, the coefficient polynomial
of any affine relation is $Q\Delta$. If $Q\ne0$, its product with
$\Delta$ has support with convex hull
\[
 \operatorname{conv}(\operatorname{supp} Q)+\operatorname{conv}(E_\Delta).
\]
Indeed a generic real linear functional has a unique largest term
in each factor, so the coefficient at the sum of those two indices
cannot cancel. The maxima add in every direction by continuity.
If the product is supported in $C$, every translate $a+E_\Delta$ for
$a\in\operatorname{supp} Q$ therefore lies in $C$. The converse
is immediate. Multiplication by $\Delta$ is injective, so these rows
are independent, and their constants are fixed by evaluation. To keep
only $U$, the allowed row combinations are the left kernel of $H$.
The affine ideal assertion of the rank theorem finishes the proof.
\end{proof}

For a box of positive side lengths $N_p$ this gives
\[
 \prod_p N_p-\prod_p\max(0,N_p-\deg_{X_p}\Delta).
\]
In particular a two by two box has rank three both for $1-X-Y$
and for $(1-X)(1-Y)$, although only the second equation uses the
opposite corner.

\begin{cor}[The first $N$ powers]\label{firstpowers}
Let $D=\max_{e\in E_\Delta}s(e)$ and $N\ge1$. In each case of
Proposition~\ref{grid:convex}, the values $F_B(\alpha^n)$ with
$1\le n\le N$ have transcendence degree
\[
                    N-\lfloor N/D\rfloor
\]
over $K$, and those with $D\nmid n$ form a transcendence basis. The
equations
\[
 \sum_{e\in E_\Delta}\delta_eF_B\big(\alpha^{ns(e)}\big)=R_\Delta(\alpha^n),
 \qquad 1\le n\le N/D,
\]
generate the ideal of relations among them. The same holds for the
functions $F_B(z^n)$ over $\C(z)$. If $B$ has a single nonzero entry,
at a seed $\Theta_{k,\chi}$, then adjoining the Euler or the ordinary
derivatives through order $J$ at the same arguments multiplies the
transcendence degree by $J+1$, and the entries with $D\nmid n$ still
form a transcendence basis.
\end{cor}
\begin{proof}
Enlarge $S$ by the primes up to $N$. This changes neither $B$ nor
$\Delta$, and $n\mapsto\nu(n)$ identifies $\{1,\ldots,N\}$ with
$C=\{a\in\N^S:s(a)\le N\}$, the set of lattice points of the region
$\sum_pa_p\log p\le\log N$ in the nonnegative orthant. Since
$s(a+e)=s(a)s(e)$, a point $a$ lies in $C\ominus E_\Delta$ exactly when
$s(a)\le N/D$. Proposition~\ref{grid:convex} gives the transcendence
degree and the ideal. Order the entries by their labels $n$. The row
at $n\le N/D$ has its largest label at $Dn$, since $s$ is injective,
and these labels are distinct. Solving the rows in increasing order of
$n$ expresses each entry with $D\mid n$ affinely in entries with smaller
labels, hence by induction in the entries with $D\nmid n$. There are
$N-\lfloor N/D\rfloor$ of them, so they form a transcendence basis.
For $\Delta=1$ we have $D=1$ and every value is algebraic.

For derivatives, $\theta^jF_B$ has the symbol $B^{[j]}$ of
Corollary~\ref{jetcor}. Its only entry lies at $\Theta_{k+j,\chi}$, and
its reduced denominator $\tau^j\Delta$, where $\tau(X_p)=pX_p$, has the
same support as $\Delta$. Apply Proposition~\ref{grid:convex} at each
order. Distinct orders occupy distinct components of $\mathcal Q_S$,
so the class ranks add. For the joint list, use Theorem~\ref{main}(a)
for functions and, for values, Theorem~\ref{main}(b) under \eqref{mark},
Corollary~\ref{twodirections} or Theorem~\ref{thin}, as appropriate.
Indeed the least common multiple of the $\tau^j\Delta$ has support in
the span of $E_\Delta$ by Lemma~\ref{width}, and the limiting support
is unchanged by Euler differentiation and dilation. Hence the bases
combine to give a transcendence basis. At each
$n$ the change from ordinary to Euler derivatives through order $J$ is
triangular with diagonal entries $\alpha^{nj}\ne0$ (or $z^{nj}$ for
functions), so both lists generate the same field over any set of
indices $n$.
\end{proof}

For example, let $F_{2,15}(0)=0$ and
\[
 F_{2,15}(z)=\frac z{1-z}+F_{2,15}(z^2)+F_{2,15}(z^{15}).
\]
Here $\Delta=1-X_2-X_3X_5$ and $D=15$. The exponent vectors $(1,0,0)$
and $(0,1,1)$ span a plane, and Theorem~A(1) applies. Thus at every
contracting place of every nonzero algebraic $\alpha$ the first
hundred values $F_{2,15}(\alpha^n)$ have transcendence degree $94$, and with
the derivatives through order $J$ the degree is $94(J+1)$. Taking
finite initial segments, the values and all derivatives at the powers
$\alpha^n$ with $15\nmid n$ are jointly algebraically independent.

The bases $6$, $10$ and $15$ give the same count by a different
criterion. Let $F_{6,10,15}(0)=0$ and
\[
 F_{6,10,15}(z)=\frac z{1-z}+F_{6,10,15}(z^6)+F_{6,10,15}(z^{10})+F_{6,10,15}(z^{15}).
\]
Now $\Delta=1-X_2X_3-X_2X_5-X_3X_5$, again $D=15$, and the first hundred
values again have transcendence degree $94$ at every contracting place.
The exponent vectors $(1,1,0)$, $(1,0,1)$ and $(0,1,1)$ span $\Q^3$, so
neither Theorem~A(1) nor Corollary~\ref{twodirections} applies, and by
Proposition~\ref{orbitcriterion} no monoid of multiplicative rank two
makes the dilates of $F_{6,10,15}$ algebraically dependent. The supported
dilations are $6^a10^b15^c=2^{a+b}3^{a+c}5^{b+c}$. Their limiting prime
shares with vanishing share of $2$ reduce to the single direction of
$15$, so the support has a finite trace at $2$, and the specialization
comes from Corollary~\ref{steps}.

\begin{lem}[Coprime groups of denominators]\label{privfactors}
Let $B_1,\ldots,B_t\in\R$. Partition the indices into groups such that
no irreducible factor of a reduced denominator in one group divides a
reduced denominator in another. Then the rank of the classes $[B_i]$ in
$\R/A$ is the sum of the ranks of the groups. In particular fractions
with nonconstant, pairwise coprime reduced denominators have
independent classes.
\end{lem}
\begin{proof}
Let $C_k$ be the part of a combination $\sum_i c_iB_i\in A$ with $c_i\in K$
coming from the $k$th group. An irreducible factor $\varpi$ of a
denominator in that group has $v_\varpi(C_{k'})\ge0$ for $k'\ne k$,
hence $v_\varpi(C_k)\ge0$. Every irreducible factor of the reduced
denominator of $C_k$ is of this kind, so $C_k\in A$ for every $k$.
\end{proof}

\begin{cor}[Boundary of a rectangle of iterates]\label{rectangle}
Fix a nonempty finite set $T$ of primes and a seed $\Theta$. Let
$F(0)=0$ and $F-\sum_{p\in T}V_p F=\Theta$. Take the translates
$V_{s(a)}F$ with $0\le a_p<N_p$ for $p\in T$, where $N_p\ge1$.
For functions, and for values at points satisfying \eqref{mark},
the transcendence degree is
\[
           \prod_{p\in T} N_p-\prod_{p\in T}(N_p-1).
\]
The translates with at least one $a_p=N_p-1$ form a transcendence
basis. The equations at all other indices generate the relation ideal.
Adjoining derivatives through order $l$ multiplies the degree of
transcendence by $l+1$. If $|T|\le2$ or $\Theta=\iota$, all these
statements for values hold at every contracting place of every nonzero
algebraic $\alpha$.
\end{cor}
\begin{proof}
Here $\Delta=1-\sum_{p\in T}X_p$. If a seed needs additional primes,
give the extra coordinates length one. Proposition~\ref{grid:convex}
gives the rank and the local equations. Solving in decreasing order
of $\sum a_p$ expresses all entries in terms of the indicated
boundary, whose size equals the rank. For $|T|\le2$ all translates
have the same left-hand operator and rational right-hand sides, so
Theorem~A(1) applies at every contracting place. For $\Theta=\iota$ the
translated right-hand sides are monomials, and Theorem~A(3) applies
for every $T$.

Since $\theta^k(V_sF)(\alpha)=s^k(\theta^kF)(\alpha^s)$,
Euler differentiation of order $k$ gives the translate at $a$ the symbol
$s(a)^kX^a/\Delta^{[k]}$ with $\Delta^{[k]}=1-\sum_{p\in T}p^kX_p$, so
the boundary rank is unchanged. If $\Theta=\Theta_{j,\chi}$, distinct
Euler orders $k$ lie in distinct components $\Theta_{j+k,\chi}$. If
$\Theta=\iota$ they share the $\iota$-component; the denominators
$\Delta^{[k]}$ are irreducible, have constant term one and are pairwise
distinct, so Lemma~\ref{privfactors} separates the orders. For
values use the identities in the proof of Corollary~\ref{jetcor}
and, under \eqref{mark}, Theorem~\ref{main}(b). The derivative
$\theta^kV_{s(a)}F$ satisfies the equation with operator $\Delta^{[k]}$
and right-hand side $s(a)^kV_{s(a)}\theta^k\Theta$. When $|T|\le2$
these operators have the exponent differences of $\Delta$, so
Theorem~A(1) applies to the resulting lists. When $\Theta=\iota$ the
right-hand sides are monomials and Theorem~A(3) applies. For functions
apply Theorem~\ref{main}(a) to the lists $B^{[k]}$ (see the proof of
Corollary~\ref{jetcor}). Ordinary derivatives through order $l$ form
initial intervals.
\end{proof}

For $T=\{2,3\}$ the last row and column of an $m$ by $n$ rectangle
thus give rank $m+n-1$. On the two seeds $\iota$ and $\Theta_{0,1}$ together
the rank doubles, since they belong to distinct summands of the class
space. The two sets of local affine equations generate the joint ideal.

For $\Theta=\iota$, a cube of side ten for $\{2,3,5\}$ gives rank
$10^3-9^3=271$ at every nonzero algebraic point in the disc.
\paragraph{Dependence on the coefficients.}
A single variable coefficient can already introduce an exceptional point. For
$g=\sum_{j\ge0}z^{2^j}$ Theorem~\ref{main}(a) gives functional transcendence,
yet $f=(1-2z)g$ vanishes at $1/2$ and satisfies
\[
 (1-2z^2)f(z)-(1-2z)f(z^2)=z(1-2z)(1-2z^2).
\]

\subsection{Orbits of one function}

Let $\mathcal M$ be a multiplicative submonoid of $\sm$ containing $1$.
Write $\nu(m)=(\nu_p(m))_{p\in S}$ and put
\[
 W=\operatorname{span}_{\Q}\{\nu(m):m\in\mathcal M\}.
\]
As above, $E_\Delta$ is the exponent support of the least common
denominator of $B$. Independence of an infinite family means
independence on every finite set of distinct indices.

\begin{prop}[Orbit criterion]\label{orbitcriterion}
Let $F=F_B$. If $E_\Delta\subseteq W$, there is a nontrivial finite
relation $\sum_{m\in\mathcal M}c_m F(z^m)\in K(z)$ with $c_m\in K$.
Otherwise the entire family
\[
 \big((\theta^k F)(z^m)\big)_{m\in\mathcal M,\ k\in\N}
\]
is algebraically independent over $\C(z)$. The same alternative
holds with $F^{(k)}(z^m)$ in place of $(\theta^k F)(z^m)$.
\end{prop}
\begin{proof}
Put $A_{\mathcal M}=K[X^{\nu(m)}:m\in\mathcal M]$. By
Theorem~\ref{main}(a) and \eqref{kernel}, algebraic dependence of
the translates alone is equivalent to
$(\Delta)\cap A_{\mathcal M}\ne(0)$. Indeed the monomials indexed by
$\mathcal M$ form a basis of this algebra, and each nonzero element
of the intersection gives the stated relation.

Suppose $E_\Delta\subseteq W$. For each $a\in E_\Delta$ some positive
multiple of $a$ is an integral linear combination of the $\nu(m)$.
Thus some power of $X^a$ is a quotient of two monomials in
$A_{\mathcal M}$. The finitely many $X^a$ therefore generate a finite
extension of its fraction field. Since $\Delta\ne0$, its minimal
polynomial over that field has nonzero constant term. Clearing
denominators gives
\[
 R_0+R_1\Delta+\cdots+R_t\Delta^t=0,\qquad
 R_i\in A_{\mathcal M},\quad R_0\ne0 .
\]
Hence $\Delta\mid R_0$ in $A$. This also covers $\Delta=1$.

Conversely, if $D(0)=1$ and $D$ divides a nonzero $P\in A_{\mathcal M}$
in $A$, then $\operatorname{supp}D\subseteq L(P)\subseteq W$ by
Lemma~\ref{width}, since the support of $P$ lies in $W$.

Suppose now that $E_\Delta\not\subseteq W$. Put $\tau(X_p)=pX_p$.
The least common denominator of $B^{[k]}$ is $\tau^k\Delta$ by the
formula in Corollary~\ref{jetcor}. The shift of seed indices is
injective for each $k$, and the automorphism $\tau$ preserves
coprimality and multiplicities. Normalize irreducible factors to
have constant term one. Some such factor $D$ of $\Delta$ satisfies
$\operatorname{supp}D\not\subseteq W$, since $W$ is closed under
addition. The images $\tau^jD$ are distinct, since $\tau$ scales
each nonconstant monomial $X^a$ by $s(a)>1$. Replace $D$ by the
last of these images dividing $\Delta$. It has the same support
and now $\tau^jD\nmid\Delta$ for every $j>0$.

Since $(\theta^k F)(z^m)$ has symbol $X^{\nu(m)}B^{[k]}$,
Theorem~\ref{main}(a) would turn any algebraic dependence into
\[
 \sum_{k=0}^n P_k B^{[k]}\in\bigoplus_\Theta A,\qquad
 P_k\in A_{\mathcal M},\quad P_n\ne0 .
\]
If $D$ has multiplicity $e$ in $\Delta$, some reduced denominator
of $B^{[n]}$ contains $\tau^nD$ with multiplicity $e$. For $k<n$,
$\tau^nD\mid\tau^k\Delta$ would imply $\tau^{n-k}D\mid\Delta$.
Also $\tau^nD\nmid P_n$ by Lemma~\ref{width}, since $\tau^nD$ has
the support of $D$. Hence the pole of
order $e$ in that component cannot cancel.

Finally, at each $m$ the change from ordinary to
Euler derivatives through order $l$ is triangular with diagonal
$z^{mk}$ for $0\le k\le l$. Complete each finite list to such
intervals and then restrict back to the given orders.
\end{proof}

Consequently $\dim_{\Q}\langle E_\Delta\rangle$ is the least
multiplicative rank $\dim_{\Q} W$ of a monoid giving dependence,
even with derivatives. The monoid generated by the $s(a)$ for
$a\in E_\Delta$ attains it.

\begin{rem}[One base]\label{one}
Let $b\ge2$ be an integer, enlarge $S$ to contain its primes and put
$Z=X^{\nu(b)}$. For $\mathcal M=\{b^j:j\in\N\}$ we have
$A_{\mathcal M}=K[Z]$. A linear $b$-Mahler equation over $\C(z)$
for $F_B$, even inhomogeneous, implies $\Delta\mid D(Z)$ for some
$0\ne D\in K[T]$ by Proposition~\ref{orbitcriterion} and its proof.
Conversely such a $D$ makes $D(V_b)F_B$ rational. For instance,
$b=4$ and $\Delta=(1-X_2)^2$ give the multiple $(1-X_2^2)^2$.
For $G$ in \eqref{pas} the support of $1-X_2-X_3$ spans a plane,
so $G$ satisfies no such equation in any base.
\end{rem}

The affine relation in Proposition~\ref{orbitcriterion} specializes
at every contracting place, since its right-hand side is a finite
sum of dilated seeds. Independence requires a specialization theorem.
For example, let $L(0)=0$ and $L-V_2L-V_3L=z/(1-z)$. For each
fixed integer $b\ge2$ and each nonzero algebraic $\alpha$, the numbers
\[
 G^{(k)}(\alpha^{b^j}),\qquad L^{(k)}(\alpha^{b^j})
 \qquad (j,k\in\N)
\]
are jointly algebraically independent over $K$ at any prescribed
contracting place. Indeed both symbols have denominator $1-X_2-X_3$.
For Euler derivatives Proposition~\ref{orbitcriterion} gives
independence in each family. Their classes are jointly independent
since the first uses only $\iota$ and the second only $\Theta_{k,1}$.
On each finite list the dilations $b^j2^a3^c$ have bounded cofactor
outside $2,3$. Apply Theorem~\ref{localbound} under condition~(i)
of Theorem~\ref{face}, then change derivatives on initial intervals
as above, using $\alpha^{b^j}\ne0$.

\subsection{Arguments moved by a local automorphism}\label{app:moved}
Rotating the argument by a root of unity of order $p^e$ does not change
the terms whose dilation is divisible by $p^e$. If a continuous
automorphism of the completion moves an algebraic point by such a root
of unity, the difference of the two values therefore comes from an
equation with one prime fewer. We carry this out for the series $F_{2,3,5}$ of
Section~\ref{opening}, whose operator involves three primes. Put
$S=\{2,3,5\}$ and, for integers $a\ge1$, let $F_a(0)=0$ and
\[
 (1-V_2-V_3-V_5)^aF_a=\frac z{1-z}.
\]
Thus $F_1=F_{2,3,5}$. The symbol of $\theta^kF_a$ is
$(1-2^kX_2-3^kX_3-5^kX_5)^{-a}$ on $\Theta_{k,1}$. With
$\nu(n)=(\nu_p(n))_{p\in S}$ this gives
\[
 [z^n]\,\theta^kF_a=n^kW_a(\nu(n)),\qquad
 W_a(x)=\sum_{0\le y\le x}\frac{(a)_{y_2+y_3+y_5}}{y_2!\,y_3!\,y_5!},
\]
where $y\le x$ is meant coordinatewise and $(a)_m=a(a+1)\cdots(a+m-1)$.
These coefficients are integers.

\begin{lem}[Rotated differences]\label{rotdiff}
Let $p\in S$ and $\{q,r\}=S\setminus\{p\}$. For a root of unity $\eta$
whose order is a power of $p$ put
\[
 D_{a,k,\eta}(z)=(\theta^kF_a)(\eta z)-(\theta^kF_a)(z).
\]
\begin{enumerate}
\item Each $D_{a,k,\eta}$ lies in $\mathcal F$ and satisfies an
equation whose operator is a polynomial in $V_q$ and $V_r$.
\item For finitely many distinct pairs $(a,k)$ and finitely many
distinct roots of unity $\eta\ne1$ of $p$-power order, the series
$D_{a,k,\eta}$ are linearly independent modulo $K(z)$.
\end{enumerate}
\end{lem}
\begin{proof}
(1) Let $p^e$ be the order of $\eta$. The symbol of $\theta^kF_a$ is
$\sum_{i\ge0}X_p^i\beta_i$ with
\[
 \beta_i=\binom{a+i-1}{i}\,p^{ki}\,(1-q^kX_q-r^kX_r)^{-a-i}.
\]
Rotation by $\eta$ replaces the seed at a dilation $s$ by
$\Theta_{k,1}(\eta^sz)$, which is unchanged when $p^e\mid s$. Hence only
the slices $i<e$ contribute to $D_{a,k,\eta}$. In the slice $i$ the root
$\eta^s$ depends only on the exponents of $q$ and $r$ modulo
$\varphi(p^e)$. Finite Fourier inversion in these two exponents writes
$D_{a,k,\eta}$ as a finite $K$-linear combination of the series
$\sum_y\big([X^y]X_p^i\beta_i(\omega X_q,\omega'X_r)\big)R(z^{s(y)})$, where
$\omega^{\varphi(p^e)}=\omega'^{\varphi(p^e)}=1$ and
$R(z)=\Theta_{k,1}(\eta'z)-\Theta_{k,1}(z)$ with $\eta'^{p^e}=1$. The
coefficients of $R$ are $n^k(\eta'^n-1)$, so the existence part of the
proof of Lemma~\ref{seed}, with modulus $p^e$, writes each such $R$ as
a finite sum of seeds of conductor dividing $p^e$, dilated by powers
of $p$. Thus $D_{a,k,\eta}=F_{B'}$,
where every reduced denominator of $B'$ divides a power of
\[
 P=\prod_{\omega,\omega'}(1-\omega q^kX_q-\omega'r^kX_r).
\]
For a suitable $m$ the vector $P^mB'$ is polynomial, so
$P(V)^mD_{a,k,\eta}$ is a finite sum of dilated seeds.

(2) Let $p^e$ be a common multiple of the orders, and suppose that a
combination $\sum c_{a,k,\eta}D_{a,k,\eta}$ is rational. By part~(1)
and Lemma~\ref{ratcriterion} it is a finite sum of dilated seeds, so
for large $n$ its coefficient of index $n$ is $\sum_jn^j\pi_j(n)$ with
finitely many periodic $\pi_j$. It is also
$\sum_{a,k}n^kW_a(\nu(n))h_{a,k}(n)$, where
$h_{a,k}(n)=\sum_\eta c_{a,k,\eta}(\eta^n-1)$ depends only on $n$
modulo $p^e$. Fix $n_0\ge1$ and put $n=n_0q^{uh}$, where $u$ is a
common multiple of the orders of $q$ modulo $p^e$ and modulo the
largest divisor of the periods prime to $q$. For large $h$ these $n$
lie in one class modulo the periods, and $h_{a,k}(n)=h_{a,k}(n_0)$.
Both expressions are then exponential polynomials in $h$ with bases
$q^{uj}$. By uniqueness of such expansions, for each $k$ the
polynomial $\sum_ah_{a,k}(n_0)W_a(\nu(n_0)+uh\,\epsilon_q)$ is constant
in $h$, where $\epsilon_q$ is the unit vector at $q$. Summing first
over the coordinate at $q$, by
$\sum_{j\le x}\binom{c+j-1}{j}=\binom{c+x}{x}$, shows that
$W_a(x+h\epsilon_q)$ is a polynomial in $h$ of degree
$a+\sum_{\ell\ne q}x_\ell\ge1$ with positive leading coefficient. These
degrees are distinct for distinct $a$, so $h_{a,k}(n_0)=0$. Thus every
$h_{a,k}$ vanishes, and the independence of the characters
$n\mapsto\eta^n$ modulo $p^e$, including the trivial one, gives
$c_{a,k,\eta}=0$.
\end{proof}

For $\eta=-1$ the difference is explicit. The coefficients of
$\theta^kF_a$ at odd indices do not depend on $\nu_2$, so
\[
 (\theta^kF_a)(-z)-(\theta^kF_a)(z)
 =-2\big((\theta^kH_a)(z)-2^k(\theta^kH_a)(z^2)\big)
 =-2\,\theta^k(H_a-V_2H_a),
\]
where $H_a(0)=0$ and $(1-V_3-V_5)^aH_a=z/(1-z)$. Here
$(\theta^kH_a)(z^2)$ is the series $\theta^kH_a$ evaluated at $z^2$;
the second form uses $\theta V_2=2V_2\theta$.

\begin{cor}[Points moved by a local automorphism]\label{movedpoints}
Let $f\ne0$ be a linear combination with rational coefficients of the
series $\theta^kF_a$ with $a\ge1$ and $k\ge0$. For instance $f=F_a$, or
$f=z^kF_a^{(k)}$, a combination of the $\theta^iF_a$ with $i\le k$ and
Stirling coefficients.
\begin{enumerate}
\item Let $\beta\in K^\times$, let $v$ be a place of $\Q(\beta)$ with
$|\beta|_v<1$, and let $\C_v$ be the completed algebraic closure in which
$K$ is embedded at $v$ (Section~\ref{opening}). If a continuous
automorphism $\sigma$ of $\C_v$ satisfies $\sigma(\beta)=\xi\beta$ for a
root of unity $\xi\ne1$ whose order is a power of $2$, $3$ or $5$, then
$f(\beta)$ is transcendental.
\item Let $c\in\Q$ with $0<|c|_2<1$. In every $2$-adic realization,
$f(c\zeta)$ is transcendental for every root of unity $\zeta\ne\pm1$
whose order is divisible by $4$ or is of the form $2^A3^B5^C$.
\item In the complex embedding, $f(\beta)$ is transcendental whenever
$\beta\in K$, $0<|\beta|<1$ and $\overline\beta/\beta\ne1$ is a root of unity whose
order is a power of $2$, $3$ or $5$, for instance when $\beta$ is
purely imaginary.
\item For every $\alpha\in K^\times$ and every place $v$ with
$|\alpha|_v<1$, the numbers $f(\alpha)$ and $f(-\alpha)$ are not both
algebraic.
\end{enumerate}
\end{cor}
\begin{proof}
Write $f=\sum_ic_i\theta^{k_i}F_{a_i}$ with distinct pairs $(a_i,k_i)$
and rational $c_i$, not all zero. Let $\eta\ne1$ be a root of unity
whose order is a power of some $p\in S$. By Lemma~\ref{rotdiff},
Theorem~A(1) applies to the list of the $D_{a_i,k_i,\eta}$, and this
list has full rank. Hence for every $\gamma\in K^\times$ and every place
with $|\gamma|_v<1$ the values $D_{a_i,k_i,\eta}(\gamma)$ are
algebraically independent, and
\[
 f(\eta\gamma)-f(\gamma)=\sum_ic_iD_{a_i,k_i,\eta}(\gamma)
\]
is transcendental. With $\eta=-1$ this proves (4).

(1) Since $f$ has rational coefficients and $|\xi\beta|_v=|\beta|_v<1$,
continuity gives $\sigma(f(\beta))=f(\xi\beta)$. As $\sigma$ fixes $\Q$,
it maps $K$, the algebraic closure of $\Q$ in $\C_v$, onto itself. If
$f(\beta)$ were algebraic, so would be $f(\xi\beta)-f(\beta)$, contrary
to the first paragraph.

(2) Put $\beta=c\zeta$, so that $|\beta|_2=|c|_2<1$, and write
$\zeta=\zeta_2\zeta'$ with $\zeta_2$ of order $2^A$ and $\zeta'$ of odd
order $n'$. The field $L=\Q_2(\mu_{n'})$ is unramified over $\Q_2$, and
its Galois group is generated by the Frobenius automorphism, which acts
on $\mu_{n'}$ by $\eta\mapsto\eta^2$ \cite[Ch.~II, Proposition~(7.12)]{Neukirch}. An
automorphism of a finite extension of $\Q_2$ extends to
$\overline{\Q}_2$, is isometric there, and therefore extends by
continuity to $\C_2$. If $A\ge2$, then $-\zeta_2$ is also a primitive
$2^A$th root of unity. Since $2$ is a uniformizer of $L$, the polynomial
$\Phi_{2^A}(x+1)$ is Eisenstein over $L$, so $\zeta_2$ and $-\zeta_2$ are
conjugate over $L$. This gives $\sigma$ with $\sigma(\beta)=-\beta$,
whatever the odd part $n'$. If $A\le1$, then $\pm1\in\Q_2$ and
$\zeta'\ne1$ has order $3^B5^C$. If $C\ge1$, put $t=2\cdot3^B$. Then
$2^t\equiv1\bmod3^B$ by Euler's theorem, and $2^t\equiv4\bmod5$ since
$t\equiv2\bmod4$. Hence the $t$th power of the Frobenius fixes the
$3$-primary part of $\zeta'$ and multiplies $\beta$ by a root of unity
of order exactly $5^C$. If $C=0$ and $B\ge1$, the Frobenius multiplies
$\beta$ by $\zeta'$, of order $3^B$. In each case (1) applies.

(3) Complex conjugation is a continuous automorphism of $\C$ and maps
$\beta$ to $(\overline\beta/\beta)\beta$.
\end{proof}

Corollary~\ref{movedpoints} concerns one value at a time. Applying
$\sigma$ to a relation among several values gives a relation among
their images, not among the differences. A count of transcendence
degrees still gives a joint bound.

\begin{cor}[Joint transcendence at moved points]\label{movedjoint}
Let $\beta$, $v$ and $\C_v$ be as in Corollary~\ref{movedpoints}(1).
Suppose that continuous automorphisms $\sigma_1,\ldots,\sigma_m$ of
$\C_v$ satisfy $\sigma_j(\beta)=\eta_j\beta$ for distinct roots of
unity $\eta_1,\ldots,\eta_m\ne1$ whose orders are powers of the same
$p\in S$. For $t$ distinct pairs $(a_i,k_i)$ with $a_i\ge1$ and
$k_i\ge0$, the values $(\theta^{k_i}F_{a_i})(\beta)$ have transcendence
degree at least $mt/(m+1)$ over $K$. In particular, in
Corollary~\ref{movedpoints}(2), if $\zeta$ has order $2^An'$ with $n'$
odd and $A\ge2$, these values at $c\zeta$ have
transcendence degree at least $t(1-2^{1-A})$, and they are
algebraically independent when $t<2^{A-1}$.
\end{cor}
\begin{proof}
Let $\mathcal L$ be the field generated over $K$ by the $t$ values, of
transcendence degree $d$. By Lemma~\ref{rotdiff} and Theorem~A(1) the
$mt$ numbers $D_{a_i,k_i,\eta_j}(\beta)$ are algebraically independent.
As in the proof of Corollary~\ref{movedpoints}(1),
$D_{a_i,k_i,\eta_j}(\beta)=\sigma_j(y_i)-y_i$ with
$y_i=(\theta^{k_i}F_{a_i})(\beta)$. These numbers therefore lie in the
compositum of $\mathcal L$ and the fields $\sigma_j(\mathcal L)$, each
of transcendence degree $d$ over $K=\sigma_j(K)$. Hence $(m+1)d\ge mt$.
In part~(2) with $A\ge2$, write $\zeta=\zeta_2\zeta'$ as in the proof
of Corollary~\ref{movedpoints}. The Galois group of $L(\zeta_2)$ over
$L=\Q_2(\mu_{n'})$ acts on $\zeta_2$ by all odd exponents $u$, since
$\Phi_{2^A}$ is irreducible over $L$. These automorphisms extend to
$\C_2$ and multiply $\beta$ by $\zeta_2^{u-1}$, which runs through all
roots of unity of order dividing $2^{A-1}$. Taking the
$m=2^{A-1}-1$ nontrivial ones gives $d\ge t(1-2^{1-A})$, and $d=t$
when $t2^{1-A}<1$.
\end{proof}

At a point fixed by every continuous automorphism, such as $2/3$ in the
real or the $2$-adic realization, parts (1)--(3) of
Corollary~\ref{movedpoints} give nothing. In each realization
part~(4) shows only that $F_{2,3,5}(2/3)$ and $F_{2,3,5}(-2/3)$ are not both
algebraic. Theorem~\ref{main}(c) gives the transcendence of
$F_{2,3,5}(2/3)$ in at least one of the two; neither is decided separately here
(Section~\ref{opencases}).

\subsection{Simultaneous rotations and dilations}
For prime valuations the rank in \hyperref[valrank]{Theorem~B} can be
counted explicitly even when the orders of the rotations share
prime factors with the dilations.

\begin{cor}[Rotations and dilations]\label{valrotations}
Let $L,M\ge1$ and let $S$ be a finite prime set containing the
prime divisors of $L$. Let $\mathcal E\subset\N^S$ be finite, nonempty
and closed under coordinatewise decrease. Put
\[
 \Phi_\beta(z)=\sum_{n\ge1}\prod_{p:\beta_p>0}\nu_p(n)^{\beta_p}z^n,
 \qquad c_p=\nu_p(L),\quad e_p=\nu_p(M),
\]
\[
 M_0=M/\prod_{p\in S}p^{e_p},\qquad
 K_p=p^{e_p}+c_p\varphi(p^{e_p}),\qquad \varphi(1)=1.
\]
For $\alpha$ as in \hyperref[valrank]{Theorem~B},
\[
 \tr_K K\big(\Phi_\beta(\zeta\alpha^m):
 0\ne\beta\in\mathcal E,\ m\mid L,\ \zeta^M=1\big)
 =M_0\sum_{0\ne\beta\in\mathcal E}\prod_{p\in S:\beta_p=0}K_p .
\]
\end{cor}
\begin{proof}
Include $\beta=0$, which adds only algebraic values. For fixed
$\beta$ and $m$, Fourier inversion in $\zeta$ is an invertible linear
change over $K$ from the values at the points $\zeta\alpha^m$ to the
values of the series with weights
\[
 w_{\beta,m,r}(n)={\bf1}_{m\mid n,\ n/m\equiv r\bmod M}
 \prod_{p:\beta_p>0}(\nu_p(n)-\nu_p(m))^{\beta_p},\qquad r\in\Z/M .
\]
Write $m=\prod_pp^{i_p}$ with $0\le i_p\le c_p$. Since $m/p^{i_p}$ is
a unit modulo $p^{e_p}$, the condition on $n$ is the conjunction of
the local conditions $p^{i_p}\mid n$, $n/p^{i_p}\equiv r_p\bmod
p^{e_p}$ for $p\in S$ and of a congruence modulo $M_0$. As $r$ varies,
the residues $r_p$ and the residue modulo $M_0$ vary independently.

Fix $p$ and write $c=c_p$, $e=e_p$. The \emph{cells} at $p$ are the
sets
\[
 \begin{aligned}
 &\{n:\nu_p(n)=i,\ n/p^i\equiv u\bmod p^e\}
   &&(0\le i<c,\ u\in(\Z/p^e)^\times),\\
 &\{n:p^c\mid n,\ n/p^c\equiv\varrho\bmod p^e\}
   &&(\varrho\in\Z/p^e).
 \end{aligned}
\]
They partition the positive integers, and there are
$c\varphi(p^e)+p^e=K_p$ of them. Call $i$ the level of a cell of the
first kind and $c$ the level of a cell of the second kind. On every
cell except the \emph{zero cell} $\varrho=0$ the exponent $\nu_p(n)$
is constant. On the zero cell it takes every value at least $c+e$.
A local condition is a union of cells. Indeed, on a cell of level $i$
we have $p^{i_p}\nmid n$ if $i_p>i$, and otherwise
$n/p^{i_p}=p^{i-i_p}(n/p^i)$ has a residue modulo $p^e$ fixed by the
cell. Conversely every cell is a local condition, except that for
$e=0$ the cell $\nu_p(n)=i<c$ is the difference of the conditions
$p^i\mid n$ and $p^{i+1}\mid n$.

A \emph{product cell} $\Gamma$ is the intersection of one cell at each $p\in S$
with one residue class modulo $M_0$. There are $M_0\prod_pK_p$ product cells.
Let $F(\Gamma)$ be the set of $p$ whose cell in $\Gamma$ is the zero
cell, and put $y_p=\nu_p(n)-c_p$. By the preceding paragraph, on each
product cell every weight $w_{\beta,m,r}$ is a polynomial in the $y_p$ with
$p\in F(\Gamma)$. Its monomials $y^\gamma$ satisfy $\gamma\le\beta$,
hence $\gamma\in\mathcal E$ by downward closure. Conversely, for
$\gamma\in\mathcal E$ with $\operatorname{supp}\gamma\subseteq
F(\Gamma)$, the function ${\bf1}_\Gamma y^\gamma$ is a combination of
the weights $w_{\gamma,m,r}$. Take $i_p=c_p$ and $r_p=0$ on
$\operatorname{supp}\gamma$, and realize the cell of $\Gamma$ at every
other prime by one local condition or a difference of two. Thus the
span of all the weights is the direct sum over the product cells of
${\bf1}_\Gamma$ times the polynomials in $(y_p)_{p\in F(\Gamma)}$ whose
exponents lie in $\mathcal E$.

Each product cell is a union of residue classes modulo $LM$, and $\nu_p(LM)=c_p+e_p$.
On each such class the free exponents of the
\hyperref[valperiod]{periodicity test} are the $\nu_p$ with
$p\in F(\Gamma)$, and they take all values at least $c_p+e_p$
independently. Hence a combination is periodic exactly when its
polynomial on each product cell is constant, and the rank modulo periodic
weights is
\[
 \sum_\Gamma\#\{0\ne\gamma\in\mathcal E:
   \operatorname{supp}\gamma\subseteq F(\Gamma)\}
 =M_0\sum_{0\ne\gamma\in\mathcal E}\prod_{p\in S:\gamma_p=0}K_p .
\]
Indeed a product cell with $F(\Gamma)\supseteq\operatorname{supp}\gamma$ has
the zero cell at each $p\in\operatorname{supp}\gamma$ and any of the
$K_p$ cells at the other primes. Theorem~B gives the result.
\end{proof}
By Corollary~\ref{valfinite} the formula also holds for $\alpha\in K^\times$
at any finite place with $|\alpha|_v<1$. Fourier inversion takes
place over $K$ even when the residue characteristic divides $M$.

For the box $0\le\beta_p\le D_p$ this is
$M_0(\prod_p(K_p+D_p)-\prod_p K_p)$, with products over $S$.
For rotations alone ($L=1$) it reduces to
\[
 M\left(\prod_{p\in S}(1+D_p/p^{\nu_p(M)})-1\right).
\]
For $S=\{2,3,5\}$, $D_p=1$ for every $p$, $L=30$ and $M=2$,
there are $7\cdot8\cdot2=112$ entries. Since $(K_2,K_3,K_5)=(3,2,2)$,
their rank is $4\cdot3\cdot3-3\cdot2\cdot2=24$.

\subsection{Derivatives in the weights}\label{app:jets}
Fix a nonempty finite set $S$ of primes and an algebraic $\alpha$ with
$0<|\alpha|<1$. We can now vary the weight of each prime
independently. For $\Theta(z)=z$ or $z/(1-z)$ put
\[
 E_\Theta(x)=\sum_{u\in\N^S}\Theta(\alpha^{s(u)})x^u .
\]
With $z$ in place of $\alpha$, the series converges locally uniformly
for $|z|<1$ and $x\in\C^S$, since $s(u)\ge 2^{\sum_p u_p}$. Thus
$E_\Theta$ is entire and we may differentiate term by term in $x$.
The following application holds throughout the punctured disc
of algebraic arguments $\alpha$, without \eqref{mark}.

\begin{cor}[Parameter derivatives]\label{app:weightder}
For $\Theta(z)=z$, the family
\[
   \big(\partial_x^j E_\Theta(\lambda)\big)_{
        j\in\N^S,\ \lambda\in K^S\setminus\{0\}}
\]
is algebraically independent over $K$. For $\Theta(z)=z/(1-z)$,
the same conclusion holds for the family in which each coordinate
of $\lambda$ is zero or a root of unity, still excluding the zero
vector.
\end{cor}
These are two separate assertions. At the zero vector every
derivative is algebraic. For $S=\{p\}$ the first assertion is
Nishioka's Theorem~7 \cite[p.~68]{N96} with $d=p$. In the second,
the values at nonzero vectors of zeros and ones recover
Corollary~\ref{smoothlambert} for subsets of $S$.

\begin{proof}
With $\alpha$ replaced by $z$, the derivative has symbol
\[
 B_{\lambda,j}(X)=\prod_{p\in S}
 \frac{j_p!\,X_p^{j_p}}{(1-\lambda_pX_p)^{j_p+1}}
\]
in the $\Theta$ component. Group a linear relation by the pair
$(\lambda_p,j_p)$, working over the field of rational functions
in the other variables. For $\lambda_p\ne0$ the pole at
$1/\lambda_p$ has exact order $j_p+1$. Descending in pole order
at each such point leaves only the factors with $\lambda_p=0$,
which are distinct monomials up to nonzero constants. Thus every
group has zero coefficient. Repeating for the other primes proves
independence of the products. Those at the zero vector span the
polynomials, so the others are independent modulo polynomials.

For $\Theta(z)=z$ we may now apply Theorem~\ref{sp:t}.
For the Lambert seed, Theorem~\ref{main}(a) gives functional
independence. To apply Theorem~B, the Taylor coefficient of index
$n$ is the product over $p\in S$ of
\[
   \sum_{u=j_p}^{\nu_p(n)}
     \frac{u!}{(u-j_p)!}\lambda_p^{\,u-j_p}.
\]
For $\lambda_p=0$ the factor is $j_p!$ times the indicator of
$p^{j_p}\mid n$, taking $0^0=1$. For a root of unity it is
polynomial in $\nu_p(n)$ on each residue class modulo the order
of $\lambda_p$. Indeed, the falling factorial vanishes at the
omitted nonnegative integers below $j_p$, and summing a polynomial
on each progression gives the assertion from index zero onwards.
Thus every finite subfamily has the form \eqref{valform}, as required.
\end{proof}

\begin{cor}[Two seeds together]\label{jointseeds}
For $|S|\ge2$ fix distinct primes $p,q\in S$ and let $\Lambda$
consist of the nonzero vectors $\lambda\in K^S$ such that
\[
 \operatorname{supp}\lambda\subseteq\{p,q\}
 \quad\text{or}\quad |\operatorname{supp}\lambda|=1 .
\]
For $|S|=1$ put $\Lambda=K^S\setminus\{0\}$. For every nonzero
algebraic $\alpha$ and every contracting place $v$, the family
\[
 \big(\partial_x^j E_\Theta(\lambda)\big)_{
 \Theta\in\{\iota,\Theta_{0,1}\},\ j\in\N^S,\ \lambda\in\Lambda}
\]
is algebraically independent over $K$ in the fixed embedding at $v$.
\end{cor}
\begin{proof}
For a single prime adjoin a second with parameter and derivative
order both zero. At a finite place use the termwise differentiated
series. On $|x_\ell|_v\le R$ for all $\ell$, with $R\ge1$, the term of index $u$
has absolute value at most $R^{|u|_1}|\alpha|_v^{2^{|u|_1}}$ even
after differentiation, since the falling factorials are integers.
Thus the series converge and the same symbols $B_{\lambda,j}$ apply.

Take a finite subfamily. The proof of Corollary~\ref{app:weightder}
gives independence modulo polynomials for all nonzero parameter
vectors in each seed separately. The two seeds occupy distinct
summands of $\mathcal Q_S$. When $\lambda_\ell=0$ the factor at
$\ell$ is $j_\ell!X_\ell^{j_\ell}$, so this prime contributes only
the fixed multiplier $\ell^{j_\ell}$ to the dilations. Thus vectors
supported on $\{p,q\}$ give bounded cofactors outside that pair.
For support $\{r\}$ with $r\notin\{p,q\}$ the dilations are $w r^a$
with $w$ fixed for each $(\lambda,j)$. Taking the largest cofactor
on the finite list gives conditions~(i) or~(iii) of
Theorem~\ref{face} for every dilation. Theorem~\ref{localbound}
now gives joint independence.
\end{proof}
Unlike Corollary~\ref{app:weightder}, the coordinates of $\lambda$ need
not be roots of unity; the restriction is on $\operatorname{supp}\lambda$.

For $S=\{2,3,5\}$ we may take $(2,7,0)$ and $(0,0,3)$ together,
with both seeds and all parameter derivatives, for example at
$2/3$ in the real or the $2$-adic realization. The same pair
$\{2,3\}$ works throughout. The vector $(1,1,1)$ is outside this
assertion.

\section{Limits of the methods and Conjecture C}\label{question}
Theorem~\ref{main}(b) restricts the point. Theorem~A(1),
Theorem~\ref{face}, Theorem~\ref{paircones} and Theorem~\ref{thin}
restrict the support of the operators. Theorem~A(3) removes both
restrictions when only the seed $\iota$ occurs, and Theorem~B covers
series whose Taylor coefficients are polynomials in the prime
valuations of the index, on residue classes. A general list with a nonpolynomial right-hand side
remains open. By Corollary~\ref{scalar} and the rationality criterion
of Section~\ref{normal}, Conjecture~C says, in the notation of
Section~\ref{operatorspace}, that for every finite set $S$ of primes,
every list $B_1,\ldots,B_t$ and every algebraic $\alpha$ with
$0<|\alpha|<1$ in the given complex embedding,
\[
 \tr_K K\big(F_{B_1}(\alpha),\ldots,F_{B_t}(\alpha)\big)
      =\dim_K\langle[B_1],\ldots,[B_t]\rangle_{\mathcal Q_S}.
\]

\paragraph{Conjectures C and L.}
Every $f\in\mathcal F$ satisfies an equation
$f=R+\sum_{d\in D}a_dV_df$ with constants $a_d\in K$, a finite set $D$
of integers $d\ge2$ and $R\in K(z)$ regular on the open disc with
$R(0)=0$. Indeed $f=F_B$ by Corollary~\ref{scalar}; for a common
denominator $\Delta$ of the entries of $B$ with $\Delta(0)=1$, the
series $\Delta(V)f=F_{\Delta B}$ is a finite sum of dilated seeds, and
the nonconstant terms of $\Delta(V)$ can be moved to the right. Thus
$\mathcal F$ consists of solutions of the equations of~\cite{II} with
constant weights and inputs whose poles are roots of unity. For such
equations Conjecture~L of~\cite{II} is equivalent to Conjecture~C.

\begin{prop}[Rank preservation and lifting]\label{equivCL}
Let $f_1,\ldots,f_t\in\mathcal F$ and let $\alpha\in K$ with
$0<|\alpha|<1$. The following are equivalent.
\begin{enumerate}
\item The equality of Conjecture~C holds for $f_1,\ldots,f_t$ at
$\alpha$.
\item For every $P\in K[Y_1,\ldots,Y_t]$ vanishing at
$(f_1(\alpha),\ldots,f_t(\alpha))$ there are dilates
$h_j=V_{n_j}f_{i_j}$, $1\le j\le s$, and
$Q\in K(z)[Y_1,\ldots,Y_t,Z_1,\ldots,Z_s]$ whose coefficients have no
pole at $\alpha$, such that $Q(z,f_1,\ldots,f_t,h_1,\ldots,h_s)=0$ and
$Q(\alpha,Y,Z)=P(Y)$.
\end{enumerate}
If (1) holds, $Q$ in (2) can be taken without the variables $Z$.
\end{prop}
\begin{proof}
Choose a sublist $\mathbf g$ whose classes form a basis of the span of
the $[f_i]$, and write $\mathbf f=M\mathbf g+\mathbf r$ with $M$ over $K$
and $\mathbf r\in K(z)^t$. The entries of $\mathbf r$ are holomorphic on the
disc, so they have no pole at $\alpha$.

(1)$\Rightarrow$(2). By (1) the values $\mathbf g(\alpha)$ are
algebraically independent, so by Lemma~\ref{affine} the polynomial $P$
lies in the ideal generated by the forms
$c^{\mathsf T}(Y-\mathbf r(\alpha))$ with $c\in\ker M^{\mathsf T}$. Write
$P=\sum_kA_k(Y)\,c_k^{\mathsf T}(Y-\mathbf r(\alpha))$ and put
$Q=\sum_kA_k(Y)\,c_k^{\mathsf T}(Y-\mathbf r(z))$. Then $Q(z,\mathbf f)=0$,
since $c_k^{\mathsf T}\mathbf f=c_k^{\mathsf T}\mathbf r$, and
$Q(\alpha,Y)=P(Y)$.

(2)$\Rightarrow$(1). It suffices to show that the values of $\mathbf g$
are algebraically independent. Let $P$ be a polynomial in the
coordinates of $\mathbf g$ vanishing at $\mathbf g(\alpha)$, and take
$h_1,\ldots,h_s$ and $Q$ as in (2). The list $(\mathbf f,h_1,\ldots,h_s)$
lies in $\mathcal F$, since $V_n$ commutes with every $V_p$. By
Corollary~\ref{scalar} and Theorem~\ref{main}(a), its ideal of relations
over $K(z)$ is generated by forms $\ell_k(Y,Z)-r_k(z)$ with $\ell_k$
linear over $K$ and $r_k\in K(z)$; each $r_k$ is a combination of the
series, hence holomorphic on the disc. After a linear change of
variables over $K$ the forms are $W_k-r_k(z)$ for part of a system of
coordinates, and $Q$ lies in the ideal if and only if it vanishes after
the substitution $W_k=r_k(z)$. Specializing this identity at $z=\alpha$
shows that $P(Y)=Q(\alpha,Y,Z)$ vanishes on the affine subspace
$\{\ell_k(Y,Z)=r_k(\alpha)\}$, which contains the values. Since $P$
involves only the coordinates of $\mathbf g$, it vanishes on the
projection of this subspace to these coordinates. If the projection
were not the whole space, some combination $\sum_k\lambda_k\ell_k$ would
be a nonzero linear form $\sum_ic_iY_i$ in the coordinates of $\mathbf g$,
and then $\sum_ic_ig_i=\sum_k\lambda_kr_k\in K(z)$, contradicting the
independence of the classes of $\mathbf g$. Thus $P=0$.
\end{proof}

\paragraph{A prescribed place.}
Fix a nonzero algebraic $\alpha$, a contracting place $v$ of
$\Q(\alpha)$ and an embedding of $K$ extending this realization.
Does the rank formula hold at $v$ for every finite list in $\mathcal F$?
Under the additional hypotheses of Theorem~\ref{thin} we have more.
At fixed degree and over a fixed number field, the logarithm of the
reciprocal absolute value of a polynomial in the values, outside the
ideal of relations, is bounded above by a linear function of its
logarithmic affine height. Does this bound also hold in general?

An algebraic relation among values of a $G$-function can hold at one
place and fail at another. At $\xi=1323/1331$ the value
$y=F(\tfrac1{12},\tfrac5{12};\tfrac12\,|\,\xi)$ of the Gauss series
satisfies $256y^4=891$ in $\C$, while its $7$-adic sum satisfies
$256y^4=11$ \cite[p.~23]{Beukers}. Conjecture~C, together with its
analogue at every contracting place of $\alpha$ for a fixed embedding
of $K$, would make the algebraic relations among the values of the
Mahler functions of this article independent of the place.
Once the embeddings are fixed, Theorem~\ref{main}(c) and
Corollary~\ref{singleorbit} give a single contracting place at which
the rank formula holds for all finite lists simultaneously.

\subsection{Lists without the band condition}
\begin{prop}[Small weights and a new relation at a point]\label{bandfailure}
For every integer $b\ge2$ there are three nonnegative integer
weights on powers of two with $\omega_i(s)\le\log(s+2)$ such that
the three Lambert series $\mathbf F=(F_i)$,
$F_i(z)=\sum_s\omega_i(s)\Theta_{0,1}(z^s)$,
of the form in Section~\ref{bandsec} with the single type
$\Theta_{0,1}$, are algebraically independent over $K(z)$, yet their values at $1/b$
are $x,y,xy$ with $x,y$ algebraically independent over $K$.
\end{prop}
\begin{proof}
Start with $x_0=y_0=0$. At an odd step $j$ write
$y_{j-1}=A_j/D_j$ in lowest terms with $D_j>0$. Choose a power of
two $Q_j$ so large that $\log Q_j>\max(2,A_j,D_j)$ and, for $j>1$,
$\log Q_j>(\log Q_{j-1})^j$. At $Q_j$ put the weights
$(D_j,0,A_j)$, set $x_j=x_{j-1}+D_j/(b^{Q_j}-1)$ and keep $y_j=y_{j-1}$.
At an even step interchange the two coordinates and the first two
weights. Put zeros elsewhere. The three partial sums are
$x_j,y_j,x_jy_j$ since only one factor changes at each step.
The bounds ensure convergence and leave arbitrarily large empty
bands in \eqref{bandcondition} for every fixed $B$.

If $P(x,y)=0$, take a nonzero such $P\in\Z[X,Y]$ of least degree.
The denominators of both partial sums divide
$\prod_{i\le j}(b^{Q_i}-1)=\exp(O(Q_j))$. Thus a nonzero
$P(x_j,y_j)$ would have modulus at least $\exp(-O_P(Q_j))$.
The tails give $O_P(b^{-Q_{j+1}/2})$, forcing exact vanishing
for all large $j$. Divide the difference at successive steps by the
nonzero increment. Passing to the limit along each parity makes both
partial derivatives vanish at $(x,y)$, contradicting minimality.
A relation over $K$ would give an integer one by multiplying its
coefficient conjugates and clearing denominators.

Consequently $1,x,y,xy$ are linearly independent over $K$, ruling
out a nontrivial weight combination of finite support. The relation
ideal of the three values is exactly $(Z-XY)$.

In fact the three functions $\mathbf F$ are algebraically independent
over $K(z)$. For every root of unity $\xi$ of $2$-power order the
difference $R_\xi=\mathbf F(\xi z)-\mathbf F(z)$ is rational, since
the tails cancel. Choose a polynomial relation over $K(z)$ with
least leading monomial in graded lexicographic order and leading
coefficient one. Replacing $(z,\mathbf Y)$ by
$(\xi z,\mathbf Y+R_\xi)$ preserves the relation and its leading term.
Subtraction forces invariance. The top homogeneous part therefore has
constant coefficients by Laurent expansion. As in Lemma~\ref{onestepfixed},
one coefficient in the next degree gives
$c\cdot R_\xi=v(z)-v(\xi z)$ for a fixed nonzero $c\in K^3$ and
$v\in K(z)$. Thus $c\cdot\mathbf F+v$ is constant by the same expansion.
Evaluation at $1/b$ (removing any apparent pole) contradicts linear
independence.
\end{proof}
The weights depend on $b$ and have arbitrarily long gaps on the
dyadic ray. Each is nonzero infinitely often, so none satisfies an
eventual linear recurrence. The example rules out replacing
\eqref{bandcondition} by linear independence modulo finite support.
It lies outside the rational operators of Theorem~\ref{main}.

\subsection{Local orbits}
Fix an algebraic $\alpha\ne0$ with at least one contracting place.
Consider all its contracting images in completed algebraic closures
of the completions of $\Q$, including the complex one.
\begin{orbitcor}[A single orbit]\label{singleorbit}
The conclusion of Theorem~\ref{main}(c) holds also when $\alpha$ has a
contracting place but no complex image contracts. If all contracting
images lie over the same rational place and any two are related by a
continuous local Galois automorphism followed by multiplication by a
root of unity, the rank and ideal conclusions hold at each of them.
\end{orbitcor}
\begin{proof}
\emph{No contracting archimedean place.} Let $\V$ be the set of
contracting places of $\Q(\alpha)$. It is nonempty and consists of
finite places. We follow the proof of Theorem~\ref{main}(c) in
Sections~\ref{bandsec}--\ref{proof} with this $\V$ and record where an
archimedean place of $\V$ was used. The prefix estimate of
Lemma~\ref{prefixlemma} applies Lemma~\ref{gaplemma} with $\Sigma=\V$.
It needs only $\V\ne\emptyset$, the coefficient bounds at $\V$ and at
all archimedean places, which now lie outside $\V$, and the common
denominator $M$ at the finite places outside $\V$. The filter and
the window of Sections~\ref{filters} and~\ref{window} are formal.
Lemma~\ref{onestep} uses $\V$ only through
$\lambda=\min_{v\in\V}(-\log|\alpha|_v)>0$ in the choice of $\eps_1$,
and we decrease $\eps_1$ so that also $4\eps_1<\lambda$. The return to
the original coordinates and to all lists in Section~\ref{proof} uses
no archimedean place.

An archimedean place enters only at the end of the proof of
Theorem~\ref{descent}, where a nonzero integer of modulus less than one
at the complex place gives the contradiction. We replace this step.
Fix $v\in\V$ and let $\ell$ be the rational prime below it. Since
$|\cdot|_v$ extends the $\ell$-adic absolute value, a nonzero integer
$c$ satisfies $|c|_v=\ell^{-\nu_\ell(c)}\ge|c|^{-1}$, that is,
$1\le|c|\,|c|_v$. If the initial polynomial has degree $j\ge1$, then
after $j$ steps the descent yields a nonzero integer $c$ with
$|c|_v\le|\alpha|_v^{w_j/2}$, by Lemma~\ref{onestep}, and with
$\log|c|\le\eps_1w_j$, by the size bound in that proof, which includes
the last increment $O_D(b(T_1))$. Hence
\[
  1\le |c|\,|c|_v\le
  \exp\big((\eps_1-\tfrac12\lambda)w_j\big)<1 .
\]
A nonzero constant cannot vanish at any place. Hence no fixed
nonzero integer polynomial vanishes at all the tuples $y_v$. The rest of the proof of
Theorem~\ref{descent} and of Section~\ref{proof} applies unchanged.
This proves the first assertion.

\emph{Transfer along an orbit.} By Theorem~\ref{main}(c), or by the
first assertion, some contracting image $y$ of $\alpha$, in a completed
algebraic closure $\C_v$, satisfies the rank and ideal assertions for
every finite prime set and every list. These assertions depend only on
the image and not on the embedding of $K$, since every embedding of $K$
into $\C_v$ has the same image, the algebraic closure of $\Q$ in $\C_v$,
and the assertions concern every list. Let $y'=\zeta\tau(y)$ be another
contracting image, with $\tau$ a continuous automorphism of $\C_v$ and
$\zeta$ a root of unity. As $\tau$ is continuous and fixes $\Q$, it
acts term by term on convergent series and maps $F_B(y)$ to the value
at $\tau(y)$ of the series whose coefficients are the images under
$\tau$. This is a bijection on lists that preserves class rank and
transcendence degree, so the assertions hold at $\tau(y)$. By
Lemma~\ref{rotclasses}, $F\mapsto F(\zeta z)$ induces a $K$-linear
automorphism of the classes modulo rational functions, over all finite
prime sets. The rotated lists therefore also range over all lists, with
the same class ranks, and their rational parts are regular in the open
disc. Evaluating them at $\tau(y)$ gives the rank at $y'$, and affine
elimination gives the ideal. At the archimedean place the hypothesis
is \eqref{mark}, by the test after Theorem~\ref{main}, and this is the
argument of Section~\ref{proof}.
\end{proof}
For instance $3/2$ contracts only at $3$, so the rank formula
holds at the $3$-adic place for every finite prime set and every list.
For $2/3$ the real and $2$-adic places contract and cannot be
exchanged by these operations. Corollary~\ref{singleorbit} concerns
operator lists, not the weights of Theorem~\ref{scalarcells}.

\subsection{A three-prime family}\label{threeprime}
The weight $\nu_2\nu_3\nu_5$ of Section~\ref{opening} has Lambert
symbol $\prod_{p\in\{2,3,5\}}X_p/(1-X_p)$. Its limiting log proportions
fill the closed triangle.
For any chosen face and distinguished prime, an open set of
interior directions remains off the face and below the prescribed
share of that prime. Finitely many rays cannot cover this set.
The intersection of a region $x\ge b$ with the triangle has relative
area at most $(1-\|b\|_1)^2$, so no cover
satisfying the strict inequality of Theorem~\ref{paircones} contains
the triangle either. At each of $2,3,5$ the trace is an edge, and at
every other prime it is the entire triangle. Thus
Theorem~\ref{thin} does not apply. The support of the denominator
$\prod_p(1-X_p)$ spans three dimensions, so neither does
Corollary~\ref{twodirections}. These criteria give no conclusion at
the real point $2/3$. Theorem~B supplies the missing rank. Thus rank
preservation can hold where every support criterion of Part~I fails.

The distinction between two seeds can already be seen in the operator
$(1-X_2-X_3-X_5)^{-1}$. On $\iota(z)=z$ it gives $G_{\{2,3,5\}}$, covered by
Theorem~\ref{sp:t}. On $\Theta_{0,1}(z)=z/(1-z)$ it gives the series $F_{2,3,5}$
with $F_{2,3,5}-V_2F_{2,3,5}-V_3F_{2,3,5}-V_5F_{2,3,5}=z/(1-z)$ of Section~\ref{opening}, whose value at
$2/3$ in the real embedding is not decided by the results of this
article (Section~\ref{opencases}). The two lists
have the same support. For the seed $\iota$ the Taylor coefficients
are supported on the dilations themselves, and Part~III uses this
sparsity rather than the geometry of the support.

For the Lambert seed the difficulty in Part~III occurs before
the order estimate. Each dilation $d$ is coprime to the modulus
$m$ of Lemma~\ref{sp:mod}, so its multiples $kd$ run through
every residue class. Sparsity of the dilations alone gives no
corresponding bound on the number of occupied Taylor residues.
For instance, is the number
\[
 \sum_{a,b,c\ge0}\frac{(a+b+c)!}{a!\,b!\,c!}
       \frac{(2/3)^{2^a3^b5^c}}{1-(2/3)^{2^a3^b5^c}}
\]
transcendental? The coefficient of $z^{30^j}$ in $F_{2,3,5}$ is at least
$(3j)!/(j!)^3$, whereas every weight \eqref{valform} is $O(j^D)$ at
$n=30^j$. So $F_{2,3,5}$ is not a series $f_a$. More is true: $F_{2,3,5}-f_a$ is not
rational for any weight $a$ of the form \eqref{valform}, so Theorem~B
does not apply even after a rational shift. Indeed, suppose it is. For large $n$ its coefficients are
$c_n=\sum_\omega P_\omega(n)\omega^n$, with finitely many $\omega\ne0$
and polynomials $P_\omega$. Let $L$ be divisible by $30$, by the
modulus $M$ and every prime of the weight, and by the orders of the
roots of unity among the $\omega$. Put $N=30^j$. At the indices
$N(1+Lu)$, $u\ge0$, the residue modulo $M$ and the valuations at these
primes do not depend on $u$, so neither do the coefficients of $F_{2,3,5}$ and
of $f_a$, nor $c_{N(1+Lu)}=c_N$. By uniqueness of exponential
polynomials in $u$, the terms with $\omega^{NL}=1$, that is, with
$\omega$ a root of unity, give $\sum_\omega\omega^NP_\omega(N+NLu)=c_N$
for every $u$, the sum running over these $\omega$. This polynomial in
$N+NLu$ is therefore constant, so $c_N=\sum_\omega\omega^NP_\omega(0)$,
which is bounded in $j$. This
contradicts $|c_N|\ge(3j)!/(j!)^3-O(j^D)$.

\subsection{Open cases}\label{opencases}
In~(1) and~(2) the point is $2/3$ and the question concerns
its real embedding, which is the given complex one. There
Theorem~\ref{main}(c) gives the rank formula at the real or at the
$2$-adic place, and the proof does not identify which; neither place is
decided separately. Question~(3) concerns the hypothesis of
Theorem~\ref{main}(b), and questions~(4) and~(5) concern the constants
and the hypothesis of Theorem~\ref{thin}.
\begin{enumerate}\renewcommand{\labelenumi}{(\arabic{enumi})}
\item \emph{The Lambert seed on the Pascal support.} Let $F_{2,3,5}(0)=0$ and
$F_{2,3,5}-V_2F_{2,3,5}-V_3F_{2,3,5}-V_5F_{2,3,5}=z/(1-z)$. Is $F_{2,3,5}(2/3)$ transcendental in the real
embedding? This is the number displayed at the end of
Section~\ref{threeprime}. The supported dilations are all $2^a3^b5^c$ and the limiting support
is the whole simplex, so none of Theorems~\ref{face}, \ref{paircones}
and~\ref{thin} applies, by the same limiting-support argument as in
Section~\ref{threeprime} (see also Remark~\ref{thinscope}(6)).
The support of the reduced denominator $1-X_2-X_3-X_5$ spans three
dimensions, so Corollary~\ref{twodirections} does not apply. Since the
hypothesis of Theorem~A(1) implies that of the corollary
(Section~\ref{diffsec}), Theorem~A(1) does not apply to any equations
of $F_{2,3,5}$ either. The point $2/3$ does not
satisfy \eqref{mark}, since $3/2$ is not an algebraic integer. If
$P((V_p))F_{2,3,5}=R$ with $R$ a polynomial, Lemma~\ref{seed} compares the
components at $\Theta_{0,1}$: that of $R$ is zero and that of $F_{2,3,5}$ is
$(1-X_2-X_3-X_5)^{-1}$, so $P=0$. Hence Theorem~A(3) does not apply.
No series $f_a$ of Theorem~B differs from $F_{2,3,5}$ by a rational function
(Section~\ref{threeprime}).
\item \emph{Finite traces at different primes.} Let $F_{23}$ and $F_{57}$
be the series of Remark~\ref{thinscope}(5). Are $F_{23}(2/3)$ and
$F_{57}(2/3)$ algebraically independent in the real embedding? Each value
is transcendental at every contracting place, by Theorem~A(1), and the
two classes are independent by Lemma~\ref{privfactors}. For the pair,
the support of $\Delta=(1-X_2-X_3)(1-X_5-X_7)$ spans four dimensions,
so neither Corollary~\ref{twodirections} nor Theorem~A(1) applies. Every trace contains an edge
of the simplex, so Theorem~\ref{thin} does not apply. Covering an edge
by regions $x\ge b$ costs at least one, as for the segment at the end
of Section~\ref{diffsec}, so Theorem~\ref{paircones} does not apply.
In Theorem~\ref{face} let $p$ be the distinguished prime and $q$ the
other prime. If $p\notin\{2,3\}$, the supported dilations $2^a3^b$
have no share of $p$, so (ii) fails on them for large $s$, and their
directions fill the edge $[e_2,e_3]$. Take a sequence of them whose
directions tend to a point of the open edge other than the directions
of the $b_i$. Both exponents are unbounded and at most one of $2,3$
is $q$, which excludes (i), and (iii) fails eventually, since it
contributes only the finitely many directions of the $b_i$. If
$p\in\{2,3\}$, use $5^a7^b$ and the edge $[e_5,e_7]$. Thus
Theorem~\ref{face} does not apply. As in~(1), \eqref{mark} fails and
Theorem~A(3) does not apply. The argument at the end of
Section~\ref{threeprime}, with $L$ divisible by $210$ and the
coefficients of $F_{23}$ at $6^j$ and of $F_{57}$ at $35^j$, each at
least $\binom{2j}j$, shows that no nonzero
combination of $F_{23}$ and $F_{57}$ differs from a series $f_a$ by a
rational function.
\item \emph{Weakening \eqref{mark}.} Does Theorem~\ref{main}(b) hold at
every algebraic $0<|\alpha|<1$ in the given complex embedding? Under
\eqref{mark} every contracting image is obtained from the given one by
conjugation and rotation (Section~\ref{proof}), and
Corollary~\ref{singleorbit} treats the analogous single-orbit case
above a finite rational place.
The proof gives no way to choose between contracting places that are
not related in this way, such as the real and $2$-adic places of $2/3$.
Cases (1) and (2) illustrate this difficulty. In full generality the
question is equivalent to Conjecture~C.
\item \emph{Effective constants.} Can the constants of
Theorem~\ref{thin}(b) and~(c) be made effective? In~(b) our use of
Lemma~\ref{ev} in Lemma~\ref{thinnr} gives no effective threshold. In~(c) the subspace
theorem is avoided, but the thresholds come from the compactness
argument of Lemma~\ref{thinfam} and from Theorem~\ref{fixedorder}, and
we have not made them explicit (Remark~\ref{thineff}). Even an effective threshold
in Lemma~\ref{thinnr} would leave the compactness and order estimates
to be quantified in~(b).
\item \emph{Traces of positive dimension.} Can the finite trace in
Theorem~\ref{thin} be replaced by a trace of positive dimension at one
prime, for lists that admit no strict cover? In~(1) and~(2) every trace
contains a segment. Finiteness enters the proof through
Lemma~\ref{thinfam}. By Proposition~\ref{thintest}, an infinite trace
has a connected component containing two distinct points. Some
coordinate projection of that component contains an interval of
positive length, so the trace has Hausdorff dimension at least one.
Thus even for rank in the complex disc an unrestricted extension would
settle Conjecture~C, by Theorems~\ref{localbound} and~\ref{thin}.
A more restricted question is whether the rank formula holds when
the entire limiting support is the union of two disjoint coordinate
edges, as in (2).
\end{enumerate}

\clearpage
\pdfbookmark[1]{Verification and methodology}{notes}
\section*{Verification and methodology}\phantomsection\label{verification}
\paragraph{Formal verification.}
The Lean~4.34.1 formalization (Mathlib \texttt{d13f23b7}) covers
Theorems~A, B, \ref{main} and \ref{thin}, including all three parts of
the last theorem and the extensions of A(1), A(3) and~B to every
contracting place. It does not cover Corollary~\ref{infiniteprimes}.

\texttt{PublishedInputs.lean} makes the inputs of Section~\ref{normal}
explicit. It derives Theorem~\ref{thin}(b) from Evertse's corollary
via Lemma~\ref{ev}. Supplementary proofs use the effective subspace
theorem in \cite[project~11]{AAC} and adapt \cite{LeanMatveev} to the
real rational case of \cite{BMS}. We have not independently reviewed
the imported proof of the effective subspace theorem.

The written proofs are independent of the formalization.
The proofs sometimes differ in Sections~\ref{ordersec}
and~\ref{thinsec}, notably for the adapted lists in
Proposition~\ref{thinrank}.

Lean sources and build instructions: \url{https://github.com/ezponda/mahler-equations}.

\paragraph{Use of AI.}
I used ChatGPT, Codex and Claude to help formulate and check mathematical
arguments, carry out computations, draft and revise the manuscript,
and formalize proofs in Lean.

\begingroup\small
\pdfbookmark[0]{References}{biblio}\phantomsection\label{references}

\endgroup

\par\nobreak
{\footnotesize\indent\textit{Email address}:\space
\texttt{a.ezpondaburu@gmail.com}\par}
\end{document}